\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.75in,centering,
            headheight=14pt,headsep=17pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,66,98}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            bookmarksnumbered=true]{hyperref}
\hypersetup{
pdftitle={Direct and recursive proofs of Virasoro conjecture for Gromov--Witten invariants},
pdfauthor={Kefeng Liu and Hao Xu},
pdfsubject={Virasoro constraints in all genera by finite reduction and localization at the nodes}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{reductionthm}{Theorem B}
\newtheorem*{verticalthm}{Theorem C}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem*{inputi}{Input I}
\newtheorem*{inputii}{Input II}
\newtheorem*{inputiii}{Input III}
\theoremstyle{plain}
\newtheorem{example}[theorem]{Example}

\hypersetup{pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1}
\begin{document}
\title[Direct and recursive proofs of Virasoro conjecture]{%
Direct and recursive proofs of Virasoro conjecture\\
for Gromov--Witten invariants}
\author{Kefeng Liu}
\author{Hao Xu}
\address{Chongqing University of Technology}
\email[Kefeng Liu]{\href{mailto:kefengliu@cqut.edu.cn}{kefengliu@cqut.edu.cn}}
\email[Hao Xu]{\href{mailto:haoxu@cqut.edu.cn}{haoxu@cqut.edu.cn}}
\date{}
\subjclass[2020]{Primary 14N35. Secondary 14A30, 14C17, 14H10}
\keywords{Gromov--Witten invariants, Virasoro constraints, graph spaces,
virtual localization, cosection localization, Hodge structures}

\begin{abstract}
We prove the Virasoro constraints for ordinary Gromov--Witten
descendants of smooth complex projective manifolds in every genus
and curve class, including odd insertions. Both proofs use a determinant on the universal curve. Localization
at the nodes gives the corrected cubic integral as \(-1/2\) times
the ordered cut sum in mode two. We classify covariant cubics in
the jets of one Atiyah field that vanish on tests of weight above
three and use one supported locally on \(\mathbb C[t]/(t^4)\).

The \emph{direct geometric proof} applies this comparison to every
positive-genus list of the required bidegree. The genus-zero theorem,
the string equation and the Virasoro brackets give all modes.

The \emph{recursive proof} varies the marked Liu--Xu relation
proved by Liu and Pandharipande. For each fixed target, positive
genus and effective curve class, the resulting recursion for the
Virasoro defects and geometric reductions leave finitely many
mode-two tests in a chosen Hodge basis. We apply the comparison
only to these tests and induct on target dimension.
\end{abstract}
\maketitle

\tableofcontents

\section{The projective problem and the independent reductions}\label{sec:intro}

Let \(X\) be a smooth complex projective manifold. Write
\(\mathcal F_X\) for the generating series of its connected
descendant Gromov--Witten invariants and \(Z_X=\exp(\mathcal F_X)\)
for its total descendant potential. The Virasoro conjecture asserts
that \(L_k^X Z_X=0\) for \(k\ge-1\), where \(L_k^X\) is defined
in \eqref{eq:L} with \(m=k\). The genus-\(g\) \emph{Virasoro defect}
in mode \(k\) is
\[
        r^X_{k,g}=[\hbar^{g-1}]\,Z_X^{-1}L_k^X(Z_X),
\]
with the grading and dilaton shift of Section~\ref{sec:operators}.
For insertions \(\tau_{a_i}(x_i)\) in curve class \(\beta\),
we differentiate \([Q^\beta]r^X_{k,g}\) in the directions
\(z^{a_i}x_i\) in label order and set \(\mathbf t=0\).
The constraint requires this value to vanish. For the empty
list the value is the constant term in \(\mathbf t\). Thus the conjecture is equivalent to the
vanishing of all the defects.

\begin{mainthm}[Projective case]\label{thm:projective}
For every smooth complex projective manifold \(X\), the ordinary
descendant potential satisfies
\begin{equation}\label{eq:main}
                   \boxed{L_k^X Z_X=0\qquad(k\ge-1).}
\end{equation}
This holds in every genus and curve class, with arbitrary
\(\tau_{a_i}(x_i)\), \(a_i\ge0\), \(x_i\in H^*(X,\mathbb{C})\),
including odd classes. The convention is
\(\mu|_{H^{p,q}(X)}=(p-\frac12\dim_{\mathbb{C}}X)\mathrm{id}\).
\end{mainthm}

\smallskip\noindent\emph{Historical motivation.}
Approximately two decades ago, we began investigating the Virasoro
conjecture \cite{KL,LLY,LX}. This work was motivated by the observation
that the Virasoro constraints alone do not provide a complete effective
recursion for all invariants even of $\mathbb{P}^n$. We therefore expect the
full Gromov--Witten theory to satisfy a larger, presently unknown algebra
of differential operators containing the Virasoro algebra as a
subalgebra. 

\smallskip\noindent\emph{The comparison and its two applications.}
For a list of the required bidegree in positive genus, the section
divisors on the old universal curve absorb the changes of the old
insertions into one cubic integral \eqref{eq:LW}.
Proposition~\ref{prop:residue} computes this integral by localizing
at the nodes. The three endpoint coefficients in \eqref{eq:balanced}
give the ordered cut with factor \(-1/2\). Thus the mode-two defect
vanishes. Applying this argument to every such list gives the
\emph{direct geometric proof} of Theorem~A, using genus zero,
the string equation and the Virasoro brackets.

The \emph{recursive proof} starts from the universal topological
recursion relation conjectured by Liu and Xu
\cite[Conjecture 5.1]{LX} and proved by Liu and Pandharipande
\cite[Theorem 4]{LP}. Taking its first variation under each
positive Virasoro operator and using the dilaton equation, we
obtain recursion relations for the Virasoro defects themselves
(Lemma~\ref{lem:lpvar} and Proposition~\ref{prop:lp}). Together with dimension constraints
and geometric reductions, these recursions reduce the conjecture to
finitely many mode-two identities for each fixed target, positive
genus and effective curve class (Theorem~\ref{thm:residual}).
We apply Proposition~\ref{prop:residue} only to the remaining lists
and conclude by induction on target dimension.

While we were writing this manuscript, Liu and Wang \cite{LW} and
Tseng \cite{Ts} posted their preprints on the Virasoro conjecture.

\begin{reductionthm}[Finite reduction]\label{thm:reduction}
For a smooth connected projective target put
\[
             v=(1-g)(\dim_{\mathbb{C}}X-3)+\int_\beta c_1(TX).
\]
At a fixed \((g,\beta)\) with \(v\le0\) all positive modes hold.
For the full system \eqref{eq:main} it suffices to check mode two
in positive genus on the lists of Corollary~\ref{cor:cubic-tests}
for all effective classes with \(v\ge1\). For each fixed target,
genus and class these tests form a finite set after a Hodge basis
is chosen. Each test satisfies
\[
             a_i\le\min(2g-1,v),\qquad n\le 2v+2 .
\]
It contains at most three entries among the primary unit, primary
classes of degree two and the dilaton insertion. If \(H^1(X)=0\)
the length bound improves to \(2v+1\), and for Hodge--Tate
cohomology it improves to \(v\).
\end{reductionthm}

In particular, if \(\dim_{\mathbb{C}}X\ge3\) and \(K_X\) is nef, the
genus-zero theorem and the first assertion suffice in every genus
\cite[Theorem 3.3]{GV}. The reduction bounds neither the genus
nor the degree of the classes to be considered.

\begin{verticalthm}[Equations without a trace comparison]\label{thm:C}
Let \(X\to B\) be a smooth projective morphism with connected
fibers between smooth connected projective manifolds. Set
\(m=\dim_{\mathbb{C}} B>0\).
Write \(i:Y\hookrightarrow X\) for a fiber, \({\rm v}\) for
classes of base degree zero and \(i_\#\) for substitution of
the Novikov exponents by \(i_*\). For every \(k\ge1\),
\begin{enumerate}
\item In genus \(g\ge2\) one has \((r^X_{k,g})^{\rm v}=0\)
if \(m\ge3\), or if \(m=2\) and \(c_1(TB)=0\) rationally.
\item If \(X=Y\times B\), or if \(m\ge2\), \(c_{m-1}(TB)=0\)
rationally and the monodromy on \(H^*(Y,\mathbb{C})\) is finite, then
\begin{equation}\label{eq:transfer-intro}
  (r^X_{k,1})^{\rm v}(\mathbf{t})=
       \chi(B)\,i_\#\big(r^Y_{k,1}(i^*\mathbf{t})\big).
\end{equation}
\item For every holomorphic symplectic base both conclusions
hold in all curve classes of \(X\). No simple connectivity
is required. For a surface base with rationally zero \(c_1\)
both conclusions hold in vertical classes.
\end{enumerate}
\end{verticalthm}

Part (1) allows arbitrary monodromy and requires no global lift
of a fiber class. Part (2) transfers the entire genus-one defect
under the stated additional hypotheses. For instance, over a K3
surface part (3) gives the multiplier \(24\) in genus one, while
the higher-genus vanishing on the total space is independent of
the genus-one equations on the fiber. The proof is in
Theorems~\ref{thm:fiber}, \ref{thm:transfer-all}
and~\ref{thm:any-family}, and Corollaries~\ref{cor:family-top}
and~\ref{cor:family-abelian}.

\smallskip\noindent\emph{Where the comparison is avoided.}
A change of grading at a genus-one vertex is cancelled by a
second moment of the Hodge grading on the connected cut. Over
a threefold the only surviving higher-genus vertex is computed
by a trivalent graph. Changes in its two flags cancel across
each edge. To pass from products to families with monodromy,
we move a positive-degree base class across a weighted diagonal
and take a polynomial difference. Section~\ref{sec:slide}
uses the same operation with holomorphic forms and cosection
localization. In particular on any smooth projective threefold
the positive-genus equations hold on every list with an entry
in the ideal generated by \(H^{2,0}\oplus H^{0,2}\).

\smallskip\noindent\emph{The role of the reductions.}
Theorem~\ref{thm:residual} reduces the genus-one lists to
primary inputs and removes the classes covered by the preceding
results. For the assertion over all targets it transfers the
remaining genus-one equations in \eqref{eq:transfer-intro} to a
strictly smaller target. In this argument only
\(\mathcal R_X^\downarrow\) reaches the geometric comparison. For a fixed
target \(\mathcal R_X\) retains the transfer tests unless their
vanishing is known. Proposition~\ref{prop:residue} applies more
generally to every list of the required mode-two bidegree.
Section~\ref{sec:residual} isolates a one-mark identity
that the geometric comparison proves.

\subsection{The geometric question}
How can the corrected cubic on the original universal curve
detect the two Hodge weights at a node? On a smooth disc with
center \(p\), the general transition is \(\exp U(z)\), where
\(U(z)=u_1/z+u_2/z^2+u_3/z^3\). The lift used for the comparison
has \(u_1=t\), \(u_2=u_3=0\) and \(t^4=0\).
Near \(xy=q\) the relative
logarithmic field \((x,-y)\) vanishes precisely at \(x=y=0\).
In its logarithmic coordinate the two restrictions of the
transition at the node have ratio \(w=e^{u_1}\).
The weight \(w\) records the separate holomorphic degrees
on the partial normalization, whether or not it is connected.

\subsection{Why one equation suffices}
The string equation gives \(L_{-1}Z_X=0\). The brackets give
\begin{equation}\label{eq:generators}
\begin{aligned}
  L_1&=-\tfrac13[L_{-1},L_2],&
  L_0&=-\tfrac12[L_{-1},L_1],\\
  L_m&=\frac{(-1)^{m-2}}{(m-2)!}
           (\operatorname{ad}L_1)^{m-2}L_2 &&(m\ge2).
\end{aligned}
\end{equation}
It remains to prove \(L_2 Z_X=0\). The genus-zero constraints
are known \cite[\S4]{Get}. Fix a positive genus, a curve class
and an ordered list of old insertions. The corresponding coefficient
of \(Z_X^{-1}L_2Z_X\) has the form
\begin{equation}\label{eq:frontdefect}
       R_{2,g,\beta}=-J+\sum_{i=1}^nT_i-\tfrac12 B_2 .
\end{equation}
Here \(J\) adds one descendant, \(T_i\) changes the \(i\)-th
descendant, and \(B_2\) cuts a node and sums over the two orders
of its branches. The factor \(1/2\) forgets this order.
The three expressions are given in \eqref{eq:J}--\eqref{eq:B2}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
      every node/.style={font=\small}]
 \begin{scope}
  \draw[black!65,line width=.85pt] (-1.68,-.33) .. controls
     (-.62,1.12) and (.32,-.91) .. (1.65,.31);
  \fill[ink] (-.61,.227) circle (2pt) node[above=10pt] {\(p\)};
  \draw[ink,densely dashed,line width=.65pt] (-.61,.227) circle (.35);
  \node[ink] at (.58,.51) {\(U(z)\)};
  \node at (0,-1.07) {Smooth center};
  \node at (0,-1.58) {\(e_z=\exp U(z)\)};
 \end{scope}
 \begin{scope}[xshift=4.36cm]
  \draw[black!65,line width=.85pt] (-1.32,-.72)--(1.32,.72);
  \draw[black!65,line width=.85pt] (-1.32,.72)--(1.32,-.72);
  \draw[ink,->,line width=1pt] (.16,.087)--(.94,.513);
  \draw[ink,->,line width=1pt] (.94,-.513)--(.16,-.087);
  \fill[ink] (0,0) circle (2.2pt);
  \node[ink] at (-.03,.51) {\(p=\xi\)};
  \node at (0,-1.07) {Nodal center};
  \node at (0,-1.58) {\(x\partial_x-y\partial_y\)};
 \end{scope}
 \begin{scope}[xshift=8.72cm]
  \draw[black!65,line width=.85pt] (-1.43,.69)
       .. controls (.2,.86) and (.33,.23) .. (1.42,.35);
  \draw[black!65,line width=.85pt] (-1.43,-.69)
       .. controls (.2,-.86) and (.33,-.23) .. (1.42,-.35);
  \draw[densely dashed,ink] (0,.525)--(0,-.525);
  \fill[ink] (0,.525) circle (2pt) node[above=2pt] {\(+\)};
  \fill[ink] (0,-.525) circle (2pt) node[below=2pt] {\(-\)};
  \node[ink,right] at (.07,.19) {\(w\)};
  \node[ink,right] at (.07,-.19) {\(1\)};
  \node at (0,-1.07) {Normalization};
  \node at (0,-1.58) {\(w\mathrm{d}\mathrm{ev}_+-\mathrm{d}\mathrm{ev}_-\)};
 \end{scope}
\end{tikzpicture}
\end{center}
The arrows at the node indicate the two opposite logarithmic
velocities. On normalization the outside frame takes values
\(w,1\) at the ordered endpoints. They may lie on the same
connected component.

\subsection{The two values of the trace}
Put \(d=\dim_{\mathbb{C}}X,\ c=c_1(TX)\) and \(s=(3-d)/2\).
The insertion defining \(J\) is
\begin{equation}\label{eq:freeintro}
 \prod_{\nu=0}^{2}\big(\mathrm{ev}_x^*c+(s+\nu)\psi_x\big)
       =A_x^3-A_x\psi_x^2,\qquad A_x=\mathrm{ev}_x^*c+(s+1)\psi_x .
\end{equation}
We absorb all \(T_i\) into a single line on the original curve
before localization. The resulting insertion is \(A^3-AK^2\)
in \eqref{eq:LW}. Theorem~\ref{prop:jet} constructs a cubic
on the finite family of principal parts with this specialization.
With \(\eta\) the common first Chern sign in
\eqref{eq:class-sign}, the determinant compares
\begin{equation}\label{eq:twovalues}
     \eta^{-1}I(0)=J-\sum_iT_i,\qquad
     \eta^{-1}I(1)=-\tfrac12 B_2 .
\end{equation}
The two traces agree by scaling. The work lies in computing
the second trace, including its coefficient at a nonseparating
node.

\subsection{What a node remembers}
For a Hodge basis \(\gamma_\alpha\in H^{p_\alpha,q_\alpha}(X)\)
and its right dual \(\gamma^\alpha\), define
\begin{equation}\label{eq:diagintro}
 \Delta_X(w)=\sum_\alpha (-1)^{|\gamma_\alpha|} w^{p_\alpha}
                            \gamma_\alpha\otimes\gamma^\alpha .
\end{equation}
At \(w=1\) this is the diagonal class. A node fixes the sum of the
holomorphic degrees on its two branches. The Virasoro coefficient
also needs the degree on the first branch. For
\[
      \mathcal B=w\partial_w+\frac{1-d}{2},\qquad P(b)=b^3-b ,
\]
the operator on a cut is
\begin{equation}\label{eq:weightintro}
 \left.
 \big\{\psi_+P(\mathcal B)+\psi_- P(1-\mathcal B)
             +c_+P'(\mathcal B)\big\}
   (\mathrm{ev}_+,\mathrm{ev}_-)^*\Delta_X(w)\right|_{w=1}.
\end{equation}
In particular the third jet at \(1\) suffices. We will obtain
\(w=e^{u_1}\) from the two restrictions of the nodal frame.

\subsection{Two localization calculations}
Kim and Liu \cite[\S6.3]{KL} consider maps to
\(X\times\mathbb{P}^1\). Our calculation instead starts from the graph-space
construction of Lian, Liu, and Yau \cite{LLY}. On a degree-one leg a
bundle of jets has
Euler class
\[
                 F_\rho(C,u)=\prod_{\nu=0}^2(C+(\rho+\nu)u).
\]
The polynomial acts on both halves of the loop space. Its
\(C\)-derivatives give the Chern class terms in \eqref{eq:hessian}.
Section~\ref{sec:cubic} interprets the formulas of \cite[\S7]{Ts}
and \cite[\S3]{LW} on graph spaces. We use one graph for the free
mark in \eqref{eq:onegraph} and two labelled ends for the cut
in \eqref{eq:graphedge}. This determines the terms of
\eqref{eq:frontdefect}. Proposition~\ref{prop:residue} supplies
the equality between contributions on different spaces.
The equivariant weight \(u\), the velocity scalar \(a\) and
the principal-part coefficients \(u_j\) play different roles.

\subsection{Guide to the proofs}\label{sec:guide}
The two proofs of Theorem~A follow Theorem~\ref{thm:implication}
in Section~\ref{sec:proofs}. Both use Proposition~\ref{prop:residue}.
They differ in which lists of insertions reach that comparison.

\smallskip\noindent\emph{The common calculation.}
Section~\ref{sec:operators} fixes the operator conventions.
For a positive-genus list of the bidegree \eqref{eq:weight} with
\(k=2\), Proposition~\ref{prop:target} writes the defect as
\(-(J-\sum_i T_i)-B_2/2\). Equation~\eqref{eq:LW} expresses
\(J-\sum_i T_i\) as a cubic integral on the original universal
curve. Section~\ref{sec:move} constructs the family of principal
parts and evaluates the determinant at \(a=0\).
Section~\ref{sec:nodes} localizes the evaluation at \(a=1\)
to the nodes. Proposition~\ref{prop:residue} expresses the integral
as a sum over ordered cuts. The endpoint calculation
\eqref{eq:balanced} gives \(J-\sum_i T_i=-B_2/2\), so the defect
vanishes. For the three inputs of Section~\ref{sec:inputs},
see Appendix~\ref{app:linear} for Input~I,
Appendices~\ref{app:trace} and~\ref{app:ambient} for Input~II,
and Appendix~\ref{app:cartier} for Input~III.

\smallskip\noindent\emph{Direct geometric proof
\textup{(p.~\pageref{proof:direct})}.}
Apply the comparison to every such list in every effective
class. Together with the genus-zero theorem, this gives
\(L_2Z_X=0\). The string equation and Lemma~\ref{lem:bracket}
give all other modes. This proof bypasses the finite reductions.

\smallskip\noindent\emph{Recursive proof
\textup{(p.~\pageref{proof:recursive})}.}
Section~\ref{sec:lp} varies the marked Liu--Xu relation proved
by Liu--Pandharipande to obtain a recursion for the defects.
Section~\ref{sec:tests} bounds the levels and length of a first
nonzero coefficient in modes one and two. The string equation
then gives finitely many mode-two tests for each fixed
\(X,g,\beta\). Section~\ref{sec:residual} combines the results
on families in Sections~\ref{sec:fiber}--\ref{sec:family},
the genus-one recursion of Lemma~\ref{lem:horizontal} and the
identities for differential forms in Section~\ref{sec:slide}.
Theorem~\ref{thm:residual} gives the tests \(\mathcal R_X\)
for a fixed target. For all targets together,
\eqref{eq:residual-transfer} reduces the specified genus-one
vertical cases to fibers of strictly smaller dimension.
Induction on target dimension thus allows us to apply
Proposition~\ref{prop:residue} only to \(\mathcal R_X^\downarrow\).

\smallskip\noindent\emph{Scope of graph localization.}
Appendix~\ref{sec:fullgraph} locates the cubic coefficient in
the full degree-one graph integral. Appendix~\ref{sec:perturb}
varies the vertex cycles in an example where the identities
of Theorem~\ref{thm:perturb} and the polynomiality of
Proposition~\ref{prop:transport} persist while the one-mark
defect changes.

\section{The operators and their coefficients}\label{sec:operators}

\subsection{Descendants}
We may take \(X\) connected. Indeed, a connected stable map to
\(\coprod X_j\) factors through one component. The state space
is an orthogonal direct sum, and each block in the operator below
respects this splitting. Thus
\[
        Z_X=\prod_j Z_{X_j},\qquad L_m^X=\sum_j L_m^{X_j},\qquad
        Z_X^{-1}L_m^XZ_X=\sum_j Z_{X_j}^{-1}L_m^{X_j}Z_{X_j}.
\]
Use the Novikov variables of each component in the common
completion. Put \(d=\dim_{\mathbb{C}}X\), \(V=H^*(X,\mathbb{C})\),
\(\eta(x,y)=\int_Xxy\), \(c=c_1(TX)\) and \(Cx=cx\). Write
\begin{equation}\label{eq:G}
 G_{g,\beta,\mathbf{a}}(\mathbf{x})=
 \left\langle \prod_{i=1}^k\tau_{a_i}(x_i)\right\rangle_{g,\beta}
 =\int_{[\overline{\mathcal{M}}_{g,k}(X,\beta)]^{\mathrm{vir}}}
            \prod_{i=1}^k\psi_i^{a_i}\mathrm{ev}_i^*x_i .
\end{equation}
Here \(\beta\in H_2(X,\mathbb{Z})\), and \(\psi_i\) is the first Chern class
of the cotangent line on the space of stable maps. Negative descendant
orders and unstable constant maps give zero. We use the ordinary virtual class \cite{BF}. Write
\(v=(1-g)(d-3)+\int_\beta c\), so that the virtual dimension is \(v+k\).

If \(x_i\) has cohomological degree \(n_i\), the dimension condition is
\begin{equation}\label{eq:dimension}
   \sum_i n_i=2N,\qquad
   N=(1-g)(d-3)+\left\langle c,\beta\right\rangle+k-\sum_i a_i .
\end{equation}
In particular \(G\) vanishes on lists of odd total degree.
Products of inputs are always taken in label order with the Koszul
sign. Equivalently, multiply each odd input by a distinct odd scalar
in an auxiliary exterior algebra. The resulting directions are even.
We extract their ordered scalar coefficient with the same sign on
both sides of an identity.

Set \(\mathbf{t}(z)=\sum_{a\geq0}t_a z^a\) and
\begin{equation}\label{eq:potential}
 \mathcal{F}=\sum_{g,\beta,k}\frac{\hbar^{g-1}Q^\beta}{k!}
       \left\langle \prod_{i=1}^k\mathbf{t}(\psi_i)\right\rangle_{g,\beta},
 \qquad Z=e^{\mathcal{F}},\qquad q(z)=\mathbf{t}(z)-z\mathbf{1} .
\end{equation}
The brackets extend by multilinearity, with \(t_a\psi^a\) denoting
\(\tau_a(t_a)\). We use the area completion in the curve classes.
All expressions involving \(Z^{-1}L_m(Z)\) are interpreted by
logarithmic differentiation.

\subsection{Quantization}
We use Getzler's grading \cite{Get} and specify the signs explicitly. Put
\[
 \mu x=(p-d/2)x\quad(x\in H^{p,q}),\quad
 b=\mu+\tfrac12\mathrm{id},\qquad s=\tfrac{3-d}{2},\qquad
 \mu^*=-\mu,\qquad [\mu,C]=C .
\]
The last two identities follow from Poincar\'e duality and the type
of \(c\). On \(V((z^{-1}))\) use
\[
 \Omega(f,g)=\operatorname{Res}_{z=0}\eta(f(-z),g(z))\,\mathrm{d} z,\qquad
 f=\sum_{j\geq0}q_jz^j+\sum_{j\geq0}p_j(-z)^{-j-1}.
\]
The two sums give the polarization. Define
\begin{equation}\label{eq:loop}
 D=z\frac{\mathrm{d}}{\mathrm{d} z}+b+\frac C z,\qquad
 \ell_{-1}=z^{-1},\qquad \ell_m=D(zD)^m\quad(m\geq0).
\end{equation}
Integration by parts gives \(D^*=-D\) for \(\Omega\).
Since \(z^*=-z\), each \(\ell_m\) is infinitesimally symplectic.
For its block matrix use the rule
\begin{equation}\label{eq:q}
 T=\begin{pmatrix}A&B\\ E&-A^*\end{pmatrix},
 \qquad
 \widehat T=(Aq)\cdot\partial+
          \frac{\hbar}{2}\left\langle B,\partial^2\right\rangle
              -\frac1{2\hbar}\left\langle Eq,q\right\rangle.
\end{equation}
The brackets in \eqref{eq:q} denote coordinate contractions. In
particular the multiplication term for \(\ell_m\), \(m\geq-1\), is
\(\eta(C^{m+1}t_0,t_0)/(2\hbar)\).
With \(\operatorname{Str}\) denoting the even trace minus the odd trace, put
\begin{equation}\label{eq:L}
 L_m=\widehat{\ell_m}+\delta_{m0}\kappa,\qquad
 \kappa=\tfrac14\operatorname{Str}(\tfrac14\mathrm{id}-\mu^2),\qquad
 A_m=Z^{-1}L_m(Z).
\end{equation}
For a labeled list \(\xi=(\tau_{a_i}(x_i))_{i=1}^k\), define
\begin{equation}\label{eq:R}
 R_{m,g,\beta,\mathbf{a}}(\mathbf{x})=
 [\hbar^{g-1}Q^\beta]\,
 \left.
 \frac{\partial^k}{\partial u_1\cdots\partial u_k}
 A_m\left(\sum_i u_i z^{a_i}x_i\right)\right|_{u=0}.
\end{equation}
Here and below the even-direction convention is understood. There is
no factorial in \eqref{eq:R}.

\subsection{The two blocks that differentiate}
The first block differentiates the potential once. The second
cuts the domain at a node. Both are read from a single product. For \(m\geq0\) let
\[
 P_{m,j}(x)=[v^j]\prod_{h=0}^{m}(x+h+v).
\]
The relations
\[
 [D,z]=z,\qquad [z\partial_z,C/z]=-C/z,\qquad [b,C/z]=C/z
\]
give \(D(zD)^m=z^m\prod_{h=0}^m(D+h)\). The last two commutators
cancel, so \(C/z\) and \(z\partial_z+b\) commute. Expanding gives
\begin{equation}\label{eq:columns}
 \ell_m(z^a x)
  =z^{a+m}\sum_{j=0}^{m+1} z^{-j}C^jP_{m,j}(a+b)x
                      \qquad(a\in\mathbb{Z}).
\end{equation}
In particular the grading is applied \emph{before} \(C^j\).
Take a Hodge basis \(\gamma_\alpha\) with right dual
\(\eta(\gamma_\alpha,\gamma^\rho)=\delta_\alpha^\rho\) and write
\(b\gamma_\alpha=b_\alpha\gamma_\alpha\).
The ordinary diagonal is
\(\sum_\alpha(-1)^{|\gamma_\alpha|}\gamma_\alpha\otimes\gamma^\alpha\),
where \(|\gamma_\alpha|\) is the parity. Applying
\eqref{eq:columns} to \((-z)^{-v-1}\gamma_\alpha\) gives the block
\(B_m\) in the form
\begin{equation}\label{eq:hessian}
 \sum_{\substack{u,v,j\geq0\\u+v+j=m-1}}\ \sum_\alpha
 (-1)^{v+1+|\gamma_\alpha|}P_{m,j}(b_\alpha-v-1)
  \,\tau_u(c^j\gamma_\alpha)\otimes\tau_v(\gamma^\alpha).
\end{equation}
Here \(\tau_a(x)\) denotes the direction \(z^a x\).
The factor \(\hbar/2\) belongs to \eqref{eq:q}.

\begin{lemma}\label{lem:bracket}
On the full space the operators satisfy
\([L_i,L_j]=(i-j)L_{i+j}\) for \(i,j\geq-1\), \(i+j\geq-1\).
Together with the string equation \(L_{-1}Z=0\), the equation
\(L_2 Z=0\) implies all the others.
\end{lemma}

\begin{proof}
Write \(U=zD\), so \(\ell_m=z^{-1}U^{m+1}\) and
\([U,z^{-1}]=-1\). Thus
\[
 U^r z^{-1}=z^{-1}U^r-rU^{r-1},\qquad
 \ell_i\ell_j=z^{-2}U^{i+j+2}-(i+1)z^{-1}U^{i+j+1}.
\]
Subtracting the two orders gives
\([\ell_i,\ell_j]=(j-i)\ell_{i+j}\). Commuting the normally ordered
terms in \eqref{eq:q}, the single contractions reverse this sign.
A scalar can arise only when a Hessian differentiates both primary
coordinates of a multiplication term. By \eqref{eq:hessian} its
trace contains \(C^{i+j}\), which raises degree if \(i+j>0\).
The only possible pair, up to order, is \((1,-1)\). Its scalar is
\[
        \tfrac12\operatorname{Str}\bigl(b(1-b)\bigr)=2\kappa .
\]
This proves the bracket, including the constant in \(L_0\)
\cite[\S2]{Get}. Now use
\[
 [L_{-1},L_2]=-3L_1,\qquad [L_{-1},L_1]=-2L_0,\qquad
 [L_1,L_m]=(1-m)L_{m+1}\quad(m\geq2).
 \qedhere
\]
\end{proof}

\subsection{The two dimension conditions}
We henceforth use \(n\) for the number of old markings and \(k\)
for the mode. Write \(R_{k,g,\beta}(f_1,\ldots,f_n)\) for
\eqref{eq:R}. If \(f_i=z^{a_i}x_i\), \(x_i\in H^{p_i,q_i}\), a necessary
condition for a nonzero coefficient is
\begin{equation}\label{eq:weight}
 \sum_i(p_i+a_i-1)=\sum_i(q_i+a_i-1)=v-k .
\end{equation}
Indeed, the evaluation pushforward of a product of cotangent
powers against the virtual class is algebraic. It imposes both
degree conditions. In the first block, every term changes the holomorphic
weight \(p+a-1\) by
\[
             (p+j)+(a+k-j)-1-(p+a-1)=k.
\]
The dilaton vector has weight zero before applying the block.
For the second block the weights at the two new flags add to
\[
     (p_\alpha+j+u-1)+(d-p_\alpha+v'-1)
            =d+k-3,\qquad u+v'+j=k-1 .
\]
The unmarked virtual dimension after cutting increases by \(d-3\).
For the multiplication term only \(g=\beta=0\) and two primary
inputs occur. Here \(p_1+p_2=d-k-1\). The same arithmetic with
the antiholomorphic degrees gives the other equality.

We shall use the following interpretation of the factor \(1/2\).
Writing \(\mathcal{F}=\log Z\), differentiation gives
\[
Z^{-1}\partial_i\partial_j Z=\mathcal{F}_{ij}+\mathcal{F}_i\mathcal{F}_j .
\]
Thus one integrates on a connected space of genus \(g-1\) or on
two spaces of genera adding to \(g\). In the second case the old
labels and the curve class are distributed in all ordered ways.
The factor \(1/2\) remains in both cases. Throughout, the order
of odd factors is the order of the original labels.

\section{The cubic on a graph space}\label{sec:cubic}

For \(m=2\) it is convenient to center the polynomial in
\eqref{eq:columns}. If \(P(b)=b^3-b\), then
\[
 \prod_{\nu=0}^2(y+\nu+v)=P(y+1+v),
 \qquad P_{2,j}(y)=\frac{P^{(j)}(y+1)}{j!}.
\]
The first and second derivatives of the potential have quite
different geometric meanings. The same cubic supplies the
coefficients of both.

\subsection{The free mark, the old marks and the cuts}

Take \(g\ge1\), and assume \eqref{eq:weight} for \(k=2\). Put
\(s=(3-d)/2\), \(b_i=p_i+(1-d)/2\), and abbreviate \(P_{2,j}\)
to \(P_j\). With the old labels in their original order set
\begin{align}
 J&=\sum_{j=0}^3P_j(s)\left\langle \tau_{3-j}(c^j)\prod_i\tau_{a_i}(x_i)\right\rangle_{g,\beta},
                                                       \label{eq:J}\\
 T_i&=\sum_{j=0}^3P_j(a_i+b_i)
      \left\langle \cdots\tau_{a_i+2-j}(c^jx_i)\cdots\right\rangle_{g,\beta} .\label{eq:Ti}
\end{align}
The extra mark in \(J\) carries the insertion \eqref{eq:freeintro}.
For the third expression use the weighted diagonal
\eqref{eq:diagintro}. The evaluation at the \(+\) flag always
comes first.

Let \(R\) run over the following ordered cut spaces. For a
nonseparating cut it is \(\overline{\mathcal{M}}_{g-1,n+2}(X,\beta)\). For a separating
cut it is a product
\[
 \overline{\mathcal{M}}_{h,I\cup\{+\}}(X,\beta_+)\times
                  \overline{\mathcal{M}}_{g-h,I^c\cup\{-\}}(X,\beta_-),
                 \qquad \beta_++\beta_-=\beta ,
\]
with both factors stable. Keep the two flags \(+,-\) in that
order. Write \(\Gamma=\prod_i\psi_i^{a_i}\mathrm{ev}_i^*x_i\) on each
space and put \(c_+=\mathrm{ev}_+^*c\). Define
\begin{align}
 W_2(b)&=P(b)\psi_++P(1-b)\psi_-+(3b^2-1)c_+,\label{eq:W2}\\
 B_2&=\sum_R\int_{[R]^{\mathrm{vir}}}\Gamma
           \sum_\alpha(-1)^{|\gamma_\alpha|}W_2(b_\alpha)
                  \mathrm{ev}_+^*\gamma_\alpha\,\mathrm{ev}_-^*\gamma^\alpha .
                                                       \label{eq:B2}
\end{align}

\begin{proposition}\label{prop:target}
The equation \(R_{2,g,\beta}=0\) is equivalent to
\begin{equation}\label{eq:goal}
                       \boxed{J=\sum_i T_i-\tfrac12 B_2.}
\end{equation}
More precisely \(R_{2,g,\beta}=-J+\sum_iT_i-B_2/2\).
\end{proposition}
\begin{proof}
For the first derivatives in \eqref{eq:q} one obtains
\[
 \begin{aligned}
  \ell_2(-z\mathbf{1})&=-\sum_{j=0}^3z^{3-j}c^jP_j(s),\\
  [\ell_2(z^{a_i}x_i)]_{\ge0}
     &=\sum_{0\le j\le\min(3,a_i+2)}
         z^{a_i+2-j}c^jx_iP_j(a_i+b_i).
 \end{aligned}
\]
They give \(-J+\sum_i T_i\). In the Hessian fix a summand of
the diagonal, put \(b=b_\alpha\), and extract its parity sign.
The remaining coefficient in \eqref{eq:hessian} is
\[
 \frac{(-1)^{v+1}}{j!}P^{(j)}(b-v)
  =\begin{cases}
       -P(b)&(u,v,j)=(1,0,0),\\
       -P(1-b)&(u,v,j)=(0,1,0),\\
       -P'(b)&(u,v,j)=(0,0,1).
   \end{cases}
\]
Here \(P(b-1)=-P(1-b)\). The connected and disconnected
derivatives give the two types of cuts in \(B_2\), each with
coefficient \(-1/2\). The multiplication term has genus zero.
\end{proof}

\begin{example}
Take \(X=\mathrm{pt}\), \(g=1\) and two old primary units.
Then \(s=3/2,\ b=1/2,\ W_2=-3(\psi_++\psi_-)/8\).
The string equation, \(\left\langle \tau_1\right\rangle_{1}=1/24\) and
\(\int_{\overline{\mathcal{M}}_{0,4}}\psi_i=1\) give the identity directly,
\[
 \underbrace{\frac{35}{64}}_{J}
   =\underbrace{\frac5{32}}_{\text{two tails}}
    +\underbrace{\frac38}_{\text{connected cut}}
    +\underbrace{\frac1{64}}_{\text{separating cut}} .
\]
For the connected cut each flag contributes one on \(\overline{\mathcal{M}}_{0,4}\)
before the coefficient \(3/16\). For the separating cut the
rational component must carry both old marks, so only the
elliptic cotangent line contributes. There are two orders.
\end{example}

\subsection{A recursion for the defects}\label{sec:lp}

We derive a recursion for the error in \eqref{eq:goal} before
assuming that the equation holds. The same calculation works for
each positive Virasoro mode and for a larger family of polynomial
operators. Our starting point is the marked identity conjectured
by Liu and Xu \cite[Conjecture 5.1, p.~333]{LX} and
proved by Liu and Pandharipande
\cite[Theorem 4 and (9)--(11)]{LP}.

Use the polarization of Section~\ref{sec:operators} and put
\[
 F=\hbar\mathcal{F}=\sum_{h\ge0}\hbar^h F_h,\qquad
 f=q+\sum_{a\ge0}(-z)^{-a-1}\nabla_a F,\qquad
 \eta(\nabla_a F,x)=\partial_{a,x}F .
\]
Write \(f^{[h]}=[\hbar^h]f\) and \(f_I=\partial_I f\) for a
possibly empty list \(I\) of flat derivatives. We work at the full
descendant background. We hold all directional arguments fixed
when forming a tensor of derivatives. Each residue is taken
coefficientwise in the variables, genus and Novikov degree.
In particular the nonnegative part of a loop has only finitely
many levels at any fixed monomial.

For \(h\ge0\) and \(j\ge1\) the marked identity reads
\begin{equation}\label{eq:lp}
 [\hbar^h]\,U_j(I,J)=0,\qquad
 U_j(I,J)=\Omega(z^j f_I,f_J),\qquad
 j\ge 2h-2+|I|+|J|.
\end{equation}
Indeed, in \cite[Theorem 4]{LP} take \(m=j-1\), \(r=|I|\)
and \(s=|J|\). With \(q_I=\partial_I q\) the residue expands as
\begin{align*}
 U_j(I,J)
   &=\sum_{u+v=j-1}(-1)^u
     \eta(\partial_I\nabla_u F,\partial_J\nabla_v F)\\
   &\quad -\mathrm{d}(\partial_J F)(z^j q_I)
         +(-1)^j\mathrm{d}(\partial_I F)(z^j q_J).
\end{align*}
Throughout this subsection \(u,v\) in these sums are nonnegative.
The first sign is \((-1)^{j+v+1}=(-1)^u\). Depending on whether
\(|I|\) is zero, one or larger, \(q_I\) is \(q\), the input or
zero. The second line therefore gives the four corrections in
\cite[(9)]{LP} with ordinary negative descendants set to zero.
For the graded formula apply splitting to the relation in
\cite[\S2.6]{LP} with the superdiagonal in the indicated order.
We make the external directions even by auxiliary exterior
parameters and extract their ordered coefficient afterwards.
All internal contractions use graded tensor products.

\begin{lemma}[Polynomial first variations]\label{lem:lpvar}
Let \(T\) be a finite sum of the form
\[
 T=\sum_{k\ge1}z^k \mathsf P_k(D),\qquad
 \deg \mathsf P_k\le k+1,\qquad \mathsf P_k(-x-k)=(-1)^{k+1}\mathsf P_k(x).
\]
Use the blocks of \eqref{eq:q} and set
\[
 R=\hbar Z^{-1}\widehat T(Z)
   =\mathrm{d} F(Aq)+\tfrac12\left\langle B,\mathrm{d} F\otimes\mathrm{d} F+\hbar F''\right\rangle
                 -\tfrac12\left\langle Eq,q\right\rangle.
\]
Then \eqref{eq:lp} holds in the same range for
\(F_\epsilon=F+\epsilon R\) over \(\mathbb{C}[\epsilon]/(\epsilon^2)\).
In particular one may take \(T=\ell_k\) for any \(k\ge1\).
\end{lemma}
\begin{proof}
The adjoints in \eqref{eq:loop} and \([D,z]=z\) give
\[
 (z^k\mathsf P_k(D))^*=(-1)^kz^k\mathsf P_k(-D-k).
\]
Thus \(T\) is infinitesimally symplectic. The \(k\)-th term
shifts the loop exponent by an integer between \(-1\) and \(k\),
so both off-diagonal blocks involve finitely many levels.
The polynomial \(\prod_{i=0}^k(x+i)\) gives \(\ell_k\).
For \(k=2\) the family also contains \(z^2(D+1)\).

Let a dot denote the coefficient of \(\epsilon\), and put
\(V_T=(Tf)_+=Aq+B\,\mathrm{d} F\). Differentiation gives
\begin{equation}\label{eq:lpflow}
 \dot f=\partial_{V_T} f-Tf+\tfrac{\hbar}{2}
                   \left\langle B,\partial^2 f\right\rangle.
\end{equation}
The nonnegative parts of the first two terms cancel. Their
negative parts give \(F''V_T+A^*\mathrm{d} F-Eq\), and the last term
gives \(\hbar\left\langle B,F'''\right\rangle/2\). For \(D=\ell_0\) the upper right
block is zero. Applying the same differentiation to \(L_0Z=0\)
\cite[Theorem 2.1]{Get} gives
\[
             Df=\partial_{V_0}f,\qquad V_0=(Dq)_+ .
\]
The grading scalar differentiates to zero. We use this equation
only at the original potential.

Differentiate \(U_j\) using \eqref{eq:lpflow}. The transport terms
give \(\partial_{V_T}U_j\) and terms replacing a nonempty sublist
\(I'\subseteq I\) by the single direction \(\partial_{I'}V_T\),
or making the corresponding replacement in \(J\). The derivative
of the whole identity vanishes coefficientwise. A replacement
does not increase the number of slots, and a positive genus in
the direction lowers the genus at which \eqref{eq:lp} is needed.
The terms with two derivatives give
\[
 \tfrac{\hbar}{2}\left\langle B,\partial^2 U_j\right\rangle
  -\hbar\sum_{\lambda,\rho}B^{\lambda\rho}
                 \Omega(z^j f_{I\lambda},f_{J\rho}).
\]
For \(h=0\) these terms have positive \(\hbar\)-order.
For \(h\ge1\) the first summand differentiates an identity in
genus \(h-1\), and the second vanishes by \eqref{eq:lp} since
\(2(h-1)-2+(|I|+1)+(|J|+1)=2h-2+|I|+|J|\).

Skew-adjointness leaves \(\Omega([T,z^j]f_I,f_J)\). We have
\[
 [T,z^j]=\sum_k z^{j+k}\big(\mathsf P_k(D+j)-\mathsf P_k(D)\big).
\]
The \(k\)-th difference has degree at most \(k\). The fixed loop
operator \(D\) commutes with differentiation in the descendant
variables, so \(D^a f_I=\partial_I(\partial_{V_0})^a f\).
The product rule expresses this as a sum of derivatives of \(f\)
of order at most \(|I|+a\), with coefficients independent of
\(\hbar\). For \(a\le k\), the shift from \(j\) to \(j+k\)
absorbs every extra derivative in \eqref{eq:lp}.
\end{proof}

\begin{proposition}[Reduction of the old descendants]\label{prop:lp}
For \(T,R\) as in Lemma~\ref{lem:lpvar}, write
\(R_h=[\hbar^h]R\). Fix \(m\ge0\) and \(x\in V\), and abbreviate
\(K_u(G)=\partial_{m,x}\nabla_u G\).
For \(g\ge1\) and \(j\ge2g\) one has
\begin{equation}\label{eq:lp-errors}
 \begin{aligned}
 \partial_{m+j,x}R_g
   =\sum_{h=0}^{g-1}\frac{g-h}{g}
    \sum_{u+v=j-1}(-1)^u\big\{&
        \mathrm{d} R_{g-h}\big(z^v K_u(F_h)\big)\\
        &+\mathrm{d} F_{g-h}\big(z^v K_u(R_h)\big)\big\}.
 \end{aligned}
\end{equation}
Suppose now that \(R_h=0\) for \(h<g\). With
\(w(x)=\partial_{0,x}f^{[0]}\) and \(e_j(x)=(z^jw(x))_+\),
we have
\begin{equation}\label{eq:lpdefect}
                 \boxed{\mathrm{d} R_g(e_j(x))=0\quad(j\ge 2g).}
\end{equation}
More generally, for \(m\ge0\) and \(j\ge2g\),
\begin{equation}\label{eq:lprec}
 \partial_{m+j,x}R_g
   =\sum_{u+v=j-1}(-1)^u
          \mathrm{d} R_g\bigl(z^v\partial_{m,x}\nabla_u F_0\bigr).
\end{equation}
Thus to prove \(R_g=0\) in every class it suffices to test
old insertions of orders strictly less than \(2g\).
\end{proposition}
\begin{proof}
Set \(G=F+\epsilon R\), \(G_h=[\hbar^h]G\), and let
\(f_G\) be the loop obtained from \(G\). Write
\[
 C_h=\Omega(z^j\partial_{m,x}f_G^{[h]},f_G^{[g-h]}),
 \qquad \mathcal{D}=q\cdot\partial .
\]
Dilaton gives \(\mathcal{D} F_h=(2-2h)F_h\) up to a constant in genus
one. Every flat derivative lowers the dilaton degree by one and
annihilates the constant. In the expression for \(R_h\), the
linear vector restores one degree, the two gradients have
genera summing to \(h\), the Hessian uses \(F_{h-1}\), and
the multiplication term occurs only at \(h=0\). Consequently
\[
 \mathcal{D} R_h=(2-2h)R_h,\qquad
 \mathcal{D}\partial_{m,x}f_G^{[h]}=-2h\partial_{m,x}f_G^{[h]} .
\]
The nonnegative part in the last equality is constant at \(h=0\)
and zero otherwise.

Apply Lemma~\ref{lem:lpvar} with \(I=((m,x))\) and \(J\) empty.
Then add one flat derivative on the first side and contract it
with \(q\) after differentiating. The two identities are
\[
             \sum_{h=0}^g C_h=0,\qquad
             \sum_{h=0}^g(-2h)C_h=0 .
\]
The second uses \(j\ge2g\). Adding \(1/(2g)\) times the second
identity to the first removes \(C_g\), the only term with a
nonnegative part on the second side. On the first side only
\(h=0\) has a nonnegative part, namely \(z^m x\). Its pairing
after multiplication by \(z^j\) contributes
\(-\partial_{m+j,x}G_g\). Expanding the other pairings gives
\[
 \partial_{m+j,x}G_g
 =\sum_{h=0}^{g-1}\frac{g-h}{g}
   \sum_{u+v=j-1}(-1)^u
       \mathrm{d} G_{g-h}\bigl(z^v K_u(G_h)\bigr).
\]
The coefficient of \(\epsilon\) is the asserted recursion.
When all lower-genus defects vanish, only the term with
\(\mathrm{d} R_g\) and \(K_u(F_0)\) remains, proving \eqref{eq:lprec}.
For \(m=0\) this is \eqref{eq:lpdefect} because
\[
 e_j(x)=z^jx+\sum_{u+v=j-1}(-1)^{u+1}
                     z^v\partial_{0,x}\nabla_u F_0 .
\]

Choose \(j=2g\) in \eqref{eq:lprec} and write the chosen high
order as \(m+2g\). All replacement levels \(v\) are below \(2g\).
Apply the other old derivatives and set the background to zero.
If at least one derivative hits \(F_0\), the factor \(R_g\)
has fewer marks. Otherwise the two-point coefficient of \(F_0\)
has positive ample degree by instability in degree zero, so the
ample degree of \(R_g\) decreases. Induct on ample degree and
then on the number of marks. One can also induct on the number
of marks and then on total descendant order in all classes
simultaneously. For a fixed class \(\beta\) it suffices to
include all its effective summands, including zero. There are
only finitely many such classes. Indeed the ample degree bounds
the area and hence the absolute periods of every fixed smooth
two-form on an effective cycle. Take forms representing a basis
of real cohomology in degree two and use finiteness of torsion.
\end{proof}

\smallskip\noindent\emph{Comparison with Gathmann's recursion.}
The constant term in \(\epsilon\) of the identity for \(G_g\)
gives the recursion for \(F_g\) with all lower-genus corrections
at \(j\ge2g\). For \(j\ge3g-1\) one can isolate the genus-zero
factor directly. Add \(a\) flat derivatives to the first side
and contract each with \(q\) after differentiation. For
\(0\le a\le g\) this is allowed since \(j\ge2g-1+a\).
The resulting weights on \(C_h\) are
\(\prod_{i=0}^{a-1}(-2h-i)\), by repeated differentiation of
the dilaton equation. These polynomials form a basis through
degree \(g\), so the weight \(\prod_{i=1}^g(1-h/i)\) is
available. It keeps only \(C_0\). Thus the formula for \(F_g\)
in this range has exactly the genus-zero coefficients in
\eqref{eq:lprec}.

For \(B_{m,u}(x,y)=\partial_{m,x}\partial_{u,y} F_0\), the
genus-zero case of \eqref{eq:lp} with \(j=1\) and one mark on
each side says
\[
 B_{m+1,u}(x,y)+B_{m,u+1}(x,y)
 =\eta(\partial_{m,x}\nabla_0 F_0,\partial_{u,y}\nabla_0 F_0).
\]
Thus \(A_u(m,x,y)=(-1)^u B_{m,u}(x,y)\) starts at
\(A_0=B_{m,0}\) and satisfies
\[
 A_{u+1}(m,x,y)=A_u(m+1,x,y)
    - A_u(0,\partial_{m,x}\nabla_0 F_0,y).
\]
These are precisely the auxiliary two-point functions of
\cite[Corollary 1.6]{Ga} in its setting. For the defect
the induction on genus removes the correction terms already
at \(j=2g\). In the next example take \(T=\ell_2\),
so \(R=\hbar Z^{-1}L_2(Z)\).

\smallskip\noindent\emph{Example in genus two.}
Let \(X=\mathbb{P}^1\), \(H=[\mathrm{pt}]\), and denote the one-input
coefficient \(R_{2,2,e}(\tau_a(y))\) by \(r_e(a,y)\), where \(e\)
is the curve degree. Assuming the lower-genus equations, apply
\eqref{eq:lprec} at zero background to \(j=4,x=H\) in degree two.
One obtains
\[
 r_2(4,H)=r_1(3,\mathbf{1})+r_1(2,H)
           +\tfrac12r_0(1,\mathbf{1})+\tfrac54r_0(0,H).
\]
To check the four coefficients, set
\(A_{u,e}=[Q^e]\partial_{0,H}\nabla_u F_0|_{\mathbf{t}=0}\).
The degree-zero two-point space is unstable. For \(e>0\),
\(\eta(A_{u,e},y)=\left\langle H,\tau_u(y)\right\rangle_{0,e}\) requires
\(1+u+\deg(y)/2=2e\). For \(0\le u\le3\) the possible nonzero vectors are
\[
 A_{0,1}=\mathbf{1},\qquad A_{1,1}=-H,\qquad
 A_{2,2}=\tfrac12\mathbf{1},\qquad A_{3,2}=-\tfrac54H .
\]
Indeed \(\left\langle H\right\rangle_{0,1}=1\) by the degree-one evaluation map,
and \(\left\langle \tau_1(\mathbf{1})\right\rangle_{0,1}=-2\) by dilaton. Divisor gives
the first two vectors. Write \(a=\left\langle \tau_2(H)\right\rangle_{0,2}\),
\(b=\left\langle \tau_3(\mathbf{1})\right\rangle_{0,2}\). Insert two primary \(H\)'s.
Divisor twice gives \(4a\) and \(4b+4a\), respectively.
Genus-zero topological recursion at the descendant puts the
two \(H\)'s on the other component. Its only nonzero primary
triple is \(\left\langle H,H,H\right\rangle_{0,1}=1\). The remaining pairs are
\(\left\langle \tau_1(H),\mathbf{1}\right\rangle_{0,1}=1\) and
\(\left\langle \tau_2(\mathbf{1}),\mathbf{1}\right\rangle_{0,1}=-2\) by string. Thus
\(a=1/4,\ b=-3/4\). One divisor insertion gives \(2a\) and
\(2b+a\), yielding the last two vectors. The four signs in
\eqref{eq:lprec} are \(+,-,+,-\). This calculation uses no
genus-two invariant of \(\mathbb{P}^1\) as an input.

\subsection{A finite set of geometric tests}\label{sec:tests}
We now combine Proposition~\ref{prop:lp} with the one-form
identities of \cite[\S3]{GV}. Fix a connected target, a genus
\(g\) and a class \(\beta\), and put
\[
 r_k=[\hbar^{g-1}Q^\beta]\,Z^{-1}L_k(Z).
\]
Here \(r_k\) denotes a series in all the old variables.
Its derivative on a list \(S\) at the origin is
\(r_k(S)=R_{k,g,\beta}(S)\). We use a Hodge basis including
the unit. By string and grading \(r_{-1}=r_0=0\).

\begin{lemma}[Lowest nonzero Taylor term, cf.\ {\cite[Theorem 3.3 and
Corollary 3.4]{GV}}]\label{lem:lowest}
Let \(k\ge1\) and \(r_{k-1}=0\). If \(r_k\ne0\), every monomial
in its lowest nonzero homogeneous Taylor part has the following
properties.
\begin{enumerate}
\item It contains no primary unit, dilaton \(\tau_1(\mathbf{1})\),
or primary class of type \((1,0)\) or \((1,1)\).
\item If \(h\) counts primary classes of type \((0,1)\) and
\(z_0\) counts those of types \((2,0),(0,2)\), then
\[
              h\le1,\qquad h+z_0\le k+1,\qquad k\le v .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For a homogeneous class \(\gamma\) of degree one or two write
\[
 W_\gamma=z^{-1}(\gamma\cup{}),\qquad
 M_\gamma=\widehat W_\gamma
   =V_\gamma+\frac1{2\hbar}\int_X\gamma\,t_0^2,\qquad
 V_\gamma=-\partial_{0,\gamma}+
                   \sum_{a\ge0}\partial_{a,\gamma t_{a+1}} .
\]
All brackets and derivatives are graded. Equivalently we include
distinct exterior parameters in odd directions, work with even
operators and extract the ordered coefficient.
For \(\theta\in H^1(X)\) and \(\delta\in H^2(X)\), forgetting one
point gives \cite[Lemma 3.1]{GV}
\begin{equation}\label{eq:forget-one}
 M_\theta Z=0,\qquad
 (M_\delta+\Theta_\delta)Z
   =\frac{Z}{24}\int_X\delta\,c_{d-1}(TX),\qquad
 \Theta_\delta Q^\beta=\left(\int_\beta\delta\right)Q^\beta .
\end{equation}
Indeed, for the forgetful curve \(\pi\) the section divisors
\(S_i\) are disjoint and \(S_i^2=-S_i\pi^*\psi_i\). For \(a>0\)
we have
\[
   (\pi^*\psi_i+S_i)^a=\pi^*\psi_i^a+S_i\pi^*\psi_i^{a-1}.
\]
By the virtual forgetful formula, integrating the new evaluation
against the fully pulled-back term gives zero for a one-form
and \(\int_\beta\delta\) for a divisor. On a section the two
evaluations agree, giving the lowering terms in \(V_\gamma\).
The exceptional constant rational triple gives the quadratic
multiplication term. At a constant elliptic map with one mark
the obstruction Euler class is \(c_d-\lambda_1 c_{d-1}\).
Its one-point integral is zero for \(\theta\) and
\(-\int_X\delta\,c_{d-1}/24\) for \(\delta\). This fixes the
sign on the right of \eqref{eq:forget-one}.

Set \(\Theta_\theta=0\). For a Novikov-independent operator \(K\)
formed by iterated commutators of the \(M_\gamma\)'s with \(L_k\),
including \(K=L_k\), put \(E_K=Z^{-1}K(Z)\). The product rule and
\eqref{eq:forget-one} give
\begin{equation}\label{eq:transp}
       (V_\gamma+\Theta_\gamma)E_K=E_{[M_\gamma,K]} .
\end{equation}
The scalar in \eqref{eq:forget-one} cancels. For the unit, use
\(M_{\mathbf{1}}=L_{-1}\), \(\Theta_{\mathbf{1}}=0\) and string instead.

Put \(f_k(x)=\prod_{i=0}^k(x+i)\), \(f_{-1}=1\). Since
\([D,W_\gamma]=(p_\gamma-1)W_\gamma\) for first Hodge index
\(p_\gamma\), the bracket calculation of Lemma~\ref{lem:bracket}
gives, for \(\gamma\) of positive degree,
\[
 [M_\gamma,L_k]=
 \operatorname{Quant}\!\left(z^{k-1}(\gamma\cup{})
   \bigl(f_k(D+p_\gamma-1)-f_k(D)\bigr)\right).
\]
Here \(\operatorname{Quant}(T)=\widehat T\) as in \eqref{eq:q}.
Every possible scalar is a supertrace containing at least one
positive-degree cup factor. The remaining factors preserve or
increase degree, so this supertrace is zero. For \(p_\gamma=1\)
the polynomial difference vanishes. In addition,
\[
   V_{\mathbf{1}}r_k=-(k+1)r_{k-1},\qquad
   (q\cdot\partial+2g-2)r_k=0
\]
by the string bracket and dilaton homogeneity.
Write \(P_*\) for the lowest nonzero part, of Taylor degree \(l\).
At degree \(l-1\) only the constant vector fields acting on \(P_*\)
can contribute. In particular the scalar \(\int_\beta\delta\)
does not contribute. This excludes the entries in part (1).

For \(\theta,\eta'\in H^{0,1}\), use
\(f_k(x-1)-f_k(x)=-(k+1)f_{k-1}(x)\) twice. In the ordered
convention both sides of the following identity quantize
\(k(k+1)z^{k-2}(\theta\eta'\cup{})f_{k-2}(D)\).
\[
 [M_\theta,[M_{\eta'},L_k]]=-(k+1)[M_{\theta\eta'},L_{k-1}].
\]
The product has type \((0,2)\), so its period on every effective
curve class and its elliptic constant are zero. Hence
\[
 V_\theta V_{\eta'}r_k=-(k+1)V_{\theta\eta'}r_{k-1}=0.
\]
At degree \(l-2\) this excludes two primary \((0,1)\) inputs.
Each further commutator in the three primary spaces counted by
\(h+z_0\) takes another finite difference of \(f_k\), since
cup factors supercommute. At depth \(k+2\) the result is zero.
In these spaces all Novikov derivations vanish on effective
coefficients. Thus \eqref{eq:transp} identifies the depth-\(j\)
action in degree \(l-j\) with \((-1)^j\) times the ordered
primary derivative of \(P_*\). This proves \(h+z_0\le k+1\).
Derivatives of order greater than \(l\) impose no condition.

Finally average the two equations of \eqref{eq:weight}. Each
input has weight \(w_i=a_i+(p_i+q_i)/2-1\). The remaining weights
are positive except for the \(z_0\) zeros and at most one
\(-1/2\). Their sum \(v-k\) is an integer, so \(v-k\ge0\).
\end{proof}

\begin{corollary}[Nonpositive virtual dimension, {\cite[\S3]{GV}}]
\label{cor:nonpositive}
If \(v\le0\) then every positive mode vanishes at this \(g,\beta\).
In particular, if \(d\ge3\) and \(K_X\) is nef, all the constraints
hold in every genus and class, with arbitrary odd insertions.
\end{corollary}
\begin{proof}
A first failing positive mode contradicts Lemma~\ref{lem:lowest}.
For \(g\ge1\) and \(\beta\) effective the nef hypothesis gives
\(v=(1-g)(d-3)-K_X\cdot\beta\le0\). A class outside the effective
monoid has no contributing splitting. Use \cite[\S4]{Get} in genus
zero. This proof uses no virtual residue comparison.
\end{proof}

\begin{theorem}[Finite tests in modes one and two]\label{prop:tests}
For each \(g\ge1\) and effective \(\beta\), take the modes
\(1\le k\le\min(2,v)\). Let \(\mathcal S_k(g,\beta)\) consist of
the lists satisfying \eqref{eq:weight}, the restrictions of
Lemma~\ref{lem:lowest} and the following bounds, with \(W=v-k\)
and \(N_+\) the number of positive weights.
\begin{equation}\label{eq:finite-two}
\begin{gathered}
 a_i\le\min(2g-1,W+1),\qquad n=h+z_0+N_+,\\
 N_+\le\min\left(2W+h,\
        \left\lfloor W+\frac{h+b_1(X)+b_3(X)}2\right\rfloor\right).
\end{gathered}
\end{equation}
Here \(b_j(X)\) denotes the \(j\)-th Betti number. Set
\(\mathcal S_k=\varnothing\) for \(k>v\). Vanishing of \(r_k(S)\)
on these lists in all positive genera and classes suffices for
\eqref{eq:main}. In particular the lists have
\(n\le2v-k+1+h\). If \(X\) has Hodge--Tate cohomology, then
\(n\le v-k\).
\end{theorem}
\begin{proof}
Suppose that mode one or two fails. Choose the smallest such
genus, which is positive by \cite[\S4]{Get}. Within this genus
choose a failing class of least degree against a fixed integral
ample divisor, then the smaller failing mode in that class.
Thus \(r_{k-1}=0\), and \eqref{eq:lprec} applies to \(T=\ell_k\).
In the lowest nonzero Taylor part of \(r_k\), a level \(m+2g\)
is impossible. Indeed, after applying the remaining derivatives
in \eqref{eq:lprec}, the defect on the right has either smaller
ample degree or the same degree and fewer labels, as in the
proof of Proposition~\ref{prop:lp}.

By Lemma~\ref{lem:lowest} the positive weights sum to \(W+h/2\).
Each is at least \(1/2\). Weight \(1/2\) occurs only for
\(\tau_1(H^1)\) and \(\tau_0(H^3)\), whose variables are exterior.
At most \(b_1(X)+b_3(X)\) such variables occur. All other positive
weights are at least one, giving both estimates for \(N_+\).
Also \(a_i-1\le w_i\le W+1/2\), so integrality gives \(a_i\le W+1\).
Adding \(h+z_0\le k+1\) gives the length bound. For Hodge--Tate
cohomology only \(H^{p,p}\) occurs, and all remaining weights are
positive integers. The assumed tests now exclude the first failure.
With both modes zero on the whole potential, Lemma~\ref{lem:bracket}
gives every higher mode.
\end{proof}

\begin{corollary}[The cubic tests]\label{cor:cubic-tests}
Keep \(\mathcal S_2(g,\beta)\). For each \(S\in\mathcal S_1(g,\beta)\)
adjoin the list \((\tau_0(\mathbf{1}),S)\) and, for each \(a_i>0\), the
list \(S_i^-\) obtained from \(S\) by lowering just \(a_i\) by one.
Denote this union by \(\mathcal C(g,\beta)\). It suffices to test
\eqref{eq:goal} on \(\mathcal C(g,\beta)\) in all positive genera
and classes. Each list satisfies \eqref{eq:weight} with \(k=2\) and
\begin{equation}\label{eq:finite}
  a_i\le\min(2g-1,v),\qquad n\le 2v+2,\qquad
  \#\{\text{special insertions}\}\le3 .
\end{equation}
Here a special insertion is a primary unit, a primary class in
\(H^2(X)\), or \(\tau_1(\mathbf{1})\). If \(H^1(X)=0\), then \(n\le2v+1\).
For Hodge--Tate cohomology, \(n\le v\).
\end{corollary}
\begin{proof}[Proof of the corollary and Theorem B]
Differentiate \(V_{\mathbf{1}}r_2=-3r_1\) on \(S\) at the origin to obtain
\[
 3r_1(S)=r_2(\tau_0(\mathbf{1}),S)-\sum_{i:\,a_i>0}r_2(S_i^-).
\]
The primary unit is even. The lowering terms preserve the label
order and each reduces both weights by one. Theorem~\ref{prop:tests}
therefore applies. A mode-one list has at most two special entries,
and either operation adds at most one. A mode-two list already has
at most three. The length bounds follow from the theorem, using
\(h=0\) if \(H^1(X)=0\). The tests form a finite set for each
\(g,\beta\) because the basis and the ranges of the indices are
finite. The set is empty for \(v\le0\).
\end{proof}

For example, on a Hodge--Tate target with \(v=1\), the sole
cubic test is \(r_2(\tau_0(\mathbf{1}))\). When \(v=2\) the only initial
mode-two test is the empty list.
The mode-one lists are the single inputs \(\tau_2(\mathbf{1})\),
\(\tau_1(H^{1,1})\), \(\tau_0(H^{2,2})\), subject to the
bound \(a_i<2g\). These tests exclude a first failure. The bounds
do not restrict the monomials of a general descendant potential.

\subsection{The Euler class of three jets}\label{sec:graphjet}

Here we derive the free and old insertions on one graph space.
Let \(D=\overline{\mathcal{M}}_{h,r+1}(X,\beta)\), with last flag \(*\), be stable
as a space of maps. Use the graph space
\[
       G=\overline{\mathcal{M}}_{h,r+1}(X\times\mathbb{P}^1,(\beta,1)).
\]
Let \(u\) be the tangent weight at \(0\) and \(-u\) the weight at
\(\infty\). We use the fixed locus consisting of the core \(D\)
at zero and a line of degree one attached at \(*\), constant in \(X\),
with the last mark \(y\) at infinity. Let \(\Xi\) be an ordered
product of old insertions, pulled back by forgetting the parameter
line and stabilizing the map to \(X\). Write \(c_*=\mathrm{ev}_*^*c\).

Form the bundle of relative jets of order two along the second
factor of \(X\times\mathbb{P}^1\),
\[
 \mathcal J_\rho=
 J^2_{(X\times\mathbb{P}^1)/X}
       \big(\det TX\boxtimes K_{\mathbb{P}^1}^{\,\rho}\big).
\]
For half-integral \(\rho\), take the double cover of the acting torus
and the linearized square root \(\mathcal{O}(-1)\) of \(K_{\mathbb{P}^1}\).
The symbol \(u\) still denotes the pulled-back tangent weight.
Put \(\Lambda_h^\pm(u)=\sum_{i=0}^h(\pm1)^i\lambda_i u^{h-i}\)
and \(\Lambda_h^\vee=\Lambda_h^-\). Here \(\lambda_i=c_i(\mathbb{E})\)
for the Hodge bundle. We regard \(F_\rho\) as a polynomial in
two commuting variables before evaluating it on classes.

\begin{proposition}[One fixed contribution]\label{prop:graphjet}
Write \(\operatorname{CT}_u\) for the constant Laurent coefficient at \(u=\infty\).
Denote by \(\operatorname{Cont}_D\) the integrated contribution of
the indicated fixed locus. For \(x\in H^{p,q}(X)\), \(a\in\mathbb{Z}\) and
\(\rho=a+p+(1-d)/2\), define
\begin{equation}\label{eq:gc}
 \mathcal G_D(a,x;\Xi)=
 \operatorname{CT}_u\,u^{a-1-(2h-2)}\operatorname{Cont}_D
 \left(\Xi\,\Lambda_h^+(u)\,
     \mathrm{ev}_y^*\big((x\boxtimes[\infty])\,e_T(\mathcal J_\rho)\big)\right).
\end{equation}
Then, with negative descendant orders omitted,
\begin{equation}\label{eq:graphjet}
 \boxed{\displaystyle
 \mathcal G_D(a,x;\Xi)=
 \int_{[D]^{\mathrm{vir}}}\Xi\,\mathrm{ev}_*^*x
        \sum_{j=0}^3 P_j(\rho)c_*^j\psi_*^{a+2-j}.}
\end{equation}
We place \(x\) in its prescribed position in the ordered product.
In particular \(J=\mathcal G_S(1,\mathbf{1};\Gamma)\), where
\(S=\overline{\mathcal{M}}_{g,n+1}(X,\beta)\). Taking \(D=M=\overline{\mathcal{M}}_{g,n}(X,\beta)\)
with flag \(i\) and omitting its old insertion from \(\Gamma\)
gives \(T_i=\mathcal G_M(a_i,x_i;\Gamma_{\widehat i})\).
\end{proposition}

\begin{proof}
The filtration of a jet at infinity has quotients given by the
successive powers of the cotangent line. In a local coordinate
\(\zeta\) the three coefficients multiply \(1,\zeta,\zeta^2\).
The weights of these monomials are \(0,u,2u\), since
\(T_\infty^*\mathbb{P}^1\) has weight \(u\). Thus
\begin{equation}\label{eq:eulerjet}
  \mathrm{ev}_y^*e_T(\mathcal J_\rho)|_D
  =F_\rho(c_*,u)
  =(c_*+(\rho+1)u)^3-u^2(c_*+(\rho+1)u).
\end{equation}
The starting weight \(\rho\) is prescribed by the grading in
\eqref{eq:columns}. The jet filtration supplies the spacing of the
three weights.

For completeness compute the normal factor of \cite[Lemma 2.1]{LLY}
with the extra marking. The \(TX\) term on the line cancels the
matching condition at its node. We apply localization to the
virtual cycle and then pair its cycle class with the insertions,
so they need not be algebraic. Write \([v]\) for a weight line.
The parametrized component has tangent sections of weights
\(u,0,-u\). The zero weight cancels the automorphism fixing both
ends. Normalization and smoothing leave
\[
 \underbrace{(1-\mathbb{E}^\vee)[u]}_{\rm core}
 +\underbrace{[u]+[-u]}_{\rm line}
 -\underbrace{[u]}_{\rm matching}
 +\underbrace{T_*\otimes[u]}_{\rm smoothing}.
\]
Consequently virtual localization \cite{GP} gives
\begin{equation}\label{eq:normal}
 e_T(N_D^{\mathrm{vir}})=\frac{-u^2(u-\psi_*)}{\Lambda_h^\vee(u)},\qquad
 \frac{(-u)\Lambda_h^+(u)}{e_T(N_D^{\mathrm{vir}})}
       =\frac{u^{2h-2}}{1-\psi_*/u}.
\end{equation}
Here \([\infty]|_\infty=-u\), and Mumford's relation
\(\Lambda_h^\vee(u)\Lambda_h^+(u)=u^{2h}\) pulls back from
stable curves \cite{FP}. There is a mark if \(h=1\). For \(h=0\)
both Hodge polynomials equal one. Finally
\[
 \operatorname{CT}_u\frac{u^{a-1}F_\rho(c_*,u)}{1-\psi_*/u}
  =\sum_{a+2-j\ge0,\ 0\le j\le3} P_j(\rho)c_*^j\psi_*^{a+2-j}.
\]
This proves the assertion, including the truncation at \(a=0\).
\end{proof}

The same computation works with jets of order \(m\) in place of
two. In fact, for every \(a\in\mathbb{Z}\) one has
\begin{equation}\label{eq:oneproduct}
       \ell_m(z^a x)=
       z^{a-1}\prod_{\nu=0}^{m}
          \big(C+(a+p+(1-d)/2+\nu)z\big)x .
\end{equation}
This is \eqref{eq:columns}. Thus the negative columns are accessible
on the very same graph. For \(a=-v-1\) multiply by \((-1)^{v+1}\)
and pair the input with its dual in the second slot. Projection
to nonnegative powers gives exactly \eqref{eq:hessian}. In particular
the derivative \(P'(b)\) is the coefficient of one copy of \(C\)
in the centered product.

\subsection{The form on the universal curve}
We combine the free-mark contribution and the old-mark corrections
into a single cubic. On the universal curve \(\pi\) over \(M=\overline{\mathcal{M}}_{g,n}(X,\beta)\) put
\[
 K=c_1(\omega_\pi),\quad C_f=f^*c,\quad d_i=p_i+a_i-1,\qquad
 A=C_f+(s+1)K-\sum_i d_i[s_i].
\]
The only unstable old index for \(g\ge1\) is \(g=1,\beta=0,n=0\),
excluded by \eqref{eq:weight}. One has
\begin{equation}\label{eq:LW}
       J-\sum_iT_i=\int_{[M]^{\mathrm{vir}}}\Gamma\,\pi_*(A^3-AK^2).
\end{equation}
Equivalently, the left side is a difference of the graph
contributions \eqref{eq:gc}.
Indeed, for \(F(U,V)=\prod_{\nu=0}^2(U+(s+\nu)V)\), use
\[
 \psi_x=K+\sum_i[s_i],\qquad \psi_x[s_i]=0,\qquad
 [s_i]^2=-[s_i]\pi^*\psi_i .
\]
Write \(\psi'_i\) for the class at the old point on the curve
with \(x\) still present. For \(a_i>0\) one has
\[
 (\psi'_i)^{a_i}=(\pi^*\psi_i+[s_i])^{a_i}
        =\pi^*\psi_i^{a_i}+[s_i]\pi^*\psi_i^{a_i-1},
 \qquad [s_i]F(C_f,\psi_x)=[s_i]C_f^3 .
\]
The first equality uses the forgetful formula and the second
uses \(\sum_{l=1}^{a_i}(-1)^{l-1}\binom{a_i}{l}=1\).
The correction is the \(j=3\) term in \(T_i\). If \(a_i=0\)
both are zero by the negative descendant convention.
Writing \(c_i=\mathrm{ev}_i^*c\), the remaining corrections are
\[
 \pi_*\!\left(F(C_f,K+\textstyle\sum_i[s_i])
              -F(C_f-\textstyle\sum_i d_i[s_i],K)\right)
       =\sum_i\frac{F(c_i+d_i\psi_i,\psi_i)-c_i^3}{\psi_i}.
\]
Indeed, on a single section set \(S=[s_i]\). For each \(m\ge1\),
\(\pi_*(S^m)=(-\psi_i)^{m-1}\), and one restricts the coefficient
of \(S^m\) by setting \(K=\psi_i,\ C_f=c_i\). Applying this rule
to the difference evaluates the numerator at \(S=-\psi_i\)
and divides by \(-\psi_i\). Distinct sections are disjoint.
The displayed quotients are polynomials. Since \(s+d_i=a_i+b_i\),
their products with \(\psi_i^{a_i}\) give the terms \(j=0,1,2\)
of \(T_i\). The identity
\(F(C_f-\sum_i d_i[s_i],K)=A^3-AK^2\) now gives \eqref{eq:LW}.

The calculation uses flat pullback of the virtual class along the
universal curve. Indeed, forgetting \(x\) contracts only rational
trees on which the map is constant. For the contraction \(r\)
one has \(Rr_*\mathcal{O}=\mathcal{O}\) by normalization on the contracted
tree and base change. Hence the relative map obstruction
complex \(R\pi_* f^*TX\) pulls back by the projection formula.
The curve factor is the flat universal curve. Compatibility of
the relative obstruction theories gives the flat pullback of
the virtual class, including above nodes \cite{BF}. On the smooth
part of the curve the centered cubic has a second jet interpretation.
Set \(D_0=C_f+sK-\sum_i d_i[s_i]\). Then
\[
          A^3-AK^2=D_0(D_0+K)(D_0+2K),\qquad A=D_0+K .
\]
When \(D_0\) is the class of a line, the right side is the top
Chern class of its second jet bundle on this open set. The polynomial
defines the expression on the entire nodal curve. This also explains how to realize the universal-curve cubic by a
\emph{single} fixed contribution.

\begin{proposition}[The corrected jet on the graph]\label{prop:corrected}
On \(G=\overline{\mathcal{M}}_{g,n+1}(X\times\mathbb{P}^1,(\beta,1))\) use the two
stabilizations \(G\xrightarrow{\rho} S\xrightarrow{\pi} M\).
Put \(D_i=\rho^*[s_i]\),
\(C_y=\mathrm{ev}_{y,X}^*c\), and
\(U_y=\mathrm{ev}_{y,\mathbb{P}^1}^*c_1^T(K_{\mathbb{P}^1})\).
Define the equivariant class
\begin{equation}\label{eq:corrected}
 \mathcal E=
 \prod_{\nu=0}^2\left(C_y+(s+\nu)U_y
                 -\sum_i(d_i+s+\nu)D_i\right).
\end{equation}
Then
\begin{equation}\label{eq:onegraph}
 \boxed{\begin{aligned}
 &\operatorname{CT}_u\,u^{2-2g}\operatorname{Cont}_S
   \left((\pi\rho)^*\Gamma\,\Lambda_g^+(u)\,
           \mathrm{ev}_{y,\mathbb{P}^1}^*[\infty]\,\mathcal E\right)\\
 &\hspace{35mm}=\int_{[M]^{\mathrm{vir}}}\Gamma\,\pi_*(A^3-AK^2)
      =J-\sum_iT_i .
 \end{aligned}}
\end{equation}
\end{proposition}
\begin{proof}
On the chosen graph \(\rho\) is the identity on the core with its
last flag. In particular \(D_i\) restricts to \([s_i]\) and
\(U_y\) to \(u\). Write \(D_\Sigma=\sum_i[s_i]\). Formula
\eqref{eq:normal} reduces the entire insertion at the moving
point to
\[
  \operatorname{CT}_u\frac{F_s(C_f-\sum_i d_i[s_i],\,u-D_\Sigma)}
                   {1-\psi_x/u}
      =F_s(C_f-\sum_i d_i[s_i],\,\psi_x-D_\Sigma).
\]
Since \(\psi_x-D_\Sigma=K\), the three factors are \(A-K,A,A+K\).
The old insertions here are pulled back from \(M\), so pushforward
gives the first equality. Formula \eqref{eq:LW} gives the second.
All divisor operations take place in rational cohomology. No
square root of the dualizing line of a nodal curve is involved.
\end{proof}

Thus one can correct each jet factor before localization or subtract
the old-mark contributions afterwards. The extraction is the one
in \cite[(2.3)]{AMP}. Its input differs from the cube of an
ambient divisor used for the numerical moment in \cite[(2.2)]{AMP}.

\subsection{The same jet on a cut}\label{sec:cutjet}

There is an ordinary graph formula on the other side of the
equation. Here the two evaluations must remain separate.
Write \(e=(\mathrm{ev}_+,\mathrm{ev}_-)\), \(c_1'=\operatorname{pr}_1^*c\).
With \(U,V\) independent tangent weights, let
\[
  \mathcal J_R(U,V)=
   e_*\left(\frac{\Gamma}{(1-\psi_+/U)(1-\psi_-/V)}
                       \cap[R]^{\mathrm{vir}}\right)
\]
and identify homology and cohomology on \(X^2\) by duality.
Use the operator \(\mathcal B\) of \eqref{eq:weightintro}.
In the next formula all powers of \(\mathcal B\) act on
\(\Delta_X(w)\) before multiplication by target classes.
Projection \([\,\cdot\,]_{\ge0,U}\) discards negative powers of \(U\).
Define
\begin{equation}\label{eq:edgejet}
 \mathcal K(U,V)=
 \left.\left[
   \frac{F_{\mathcal B-1}(c_1',U)}{U^2}
   -V\frac{F_{\mathcal B-2}(c_1',U)}{U^3}
 \right]_{\ge0,U}\Delta_X(w)\right|_{w=1}.
\end{equation}

\begin{proposition}\label{prop:cutjet}
The class \(\mathcal J_R\) is a normalized fixed contribution,
or a product of two such contributions. One has
\begin{equation}\label{eq:graphedge}
   \boxed{\displaystyle B_2=\sum_R\operatorname{CT}_{U,V}
      \int_{X^2}\mathcal K(U,V)\,\mathcal J_R(U,V).}
\end{equation}
\end{proposition}
\begin{proof}
On a separating cut use \eqref{eq:normal} on each side with its
own weight and genus. The old classes retain their original
order. For a connected core of genus \(h\) take maps to
\(X\times\mathbb{P}^1\times\mathbb{P}^1\) of degree \((\beta,1,1)\).
Attach one degree-one leg along each coordinate axis at the
origin and put the two new marks at the respective outer ends.
For each coordinate, the constant direction on the other leg
cancels the extra matching row. The remaining moving terms are
exactly those of \eqref{eq:normal}. Insert the two infinity classes
and \(\Lambda_h^+(U)\Lambda_h^+(V)\). After division by
\((UV)^{2h-2}\), pushforward to \(X^2\) gives \(\mathcal J_R\).

For a diagonal label of degree \(p\), put \(b=p+(1-d)/2\).
The two summands in \eqref{eq:edgejet} are the negative columns
\(a=-1,-2\) of \eqref{eq:oneproduct}, with the overall sign of
the Hessian removed. Indeed
\[
 \left[U^{-2}F_{b-1}(c_1',U)-VU^{-3}F_{b-2}(c_1',U)\right]_{\ge0,U}
       =UP(b)+VP(1-b)+c_1'P'(b).
\]
The two geometric series convert \(U,V\) into \(\psi_+,\psi_-\).
The projection formula now gives \eqref{eq:B2}.
\end{proof}

For example take \(X=\mathbb{P}^2\) with hyperplane class \(H\).
The two tensors \(H^2\otimes1\) and \(1\otimes H^2\) have the
same pullback to the diagonal. Their pairings with the \(U\)
coefficient of \(\mathcal K\) are respectively
\[
                     P(-1/2)=3/8,\qquad P(3/2)=15/8 .
\]
Thus on general tensors this operation cannot factor through
ordinary diagonal pullback. This is precisely why we stop before
the last pullback in the graph gluing of \cite[Theorem 2.5]{LLY}.

\subsection{Gluing and the heat operator}\label{sec:heat}

To compare with the relative gluing convention of the topological
vertex \cite{LLLZ}, recall that a partition \(\lambda\) carries the factor
\(\mathfrak z_\lambda=|\operatorname{Aut}\lambda|\prod_j\lambda_j\).
It is useful to see how this convention enters here. In the
unlabelled basis normalized to have pairing
\(\delta_{\lambda\mu}/\mathfrak z_\lambda\), contraction uses its
inverse. Equivalently, if two symmetric labelled amplitudes are
\(f_\lambda,g_\lambda\), their unlabelled coefficients are
\(f_\lambda/|\operatorname{Aut}\lambda|\) and
\(g_\lambda/|\operatorname{Aut}\lambda|\). Their pairing is
\[
 \mathfrak z_\lambda
 \frac{f_\lambda}{|\operatorname{Aut}\lambda|}
 \frac{g_\lambda}{|\operatorname{Aut}\lambda|}
   =\frac{\prod_j\lambda_j}{|\operatorname{Aut}\lambda|}
                      f_\lambda g_\lambda .
\]
In \eqref{eq:graphedge} the two variables record cotangent
powers on ordinary flags. Forgetting the order of those flags
gives the factor \(1/2\), independently of the two choices of
tangent weight. We use this
gluing convention without assuming a toric vertex formula for \(X\).

There is an equivalent description by a heat operator, as in the
Fock space of the generalized variation of Hodge structure in
\cite[\S4.2, (4.4)]{AMP}. Take the tensor \(\mathsf K\) obtained
from the sum in \eqref{eq:B2} by replacing cotangent powers by
descendant directions, and \(c_+\) by multiplication by \(c\)
on the first input. Take its graded symmetric part. With \(A^{++}\)
denoting the upper left block of \(\ell_2\), write
\[
    Z(y)=\exp\left(\frac{y\hbar}{2}
                    \left\langle \mathsf K,\partial^2\right\rangle\right)Z,\qquad
    \mathcal V=(A^{++}q)\cdot\partial .
\]
These definitions use only the formal variable \(y\).
In particular no variation of Hodge structure on a mirror family
is required. With \(\mathcal{F}=\log Z\) we get
\begin{equation}\label{eq:heat}
 \left.\partial_y\log Z(y)\right|_{0}=
\frac{\hbar}{2}\left\langle \mathsf K,\mathcal{F}''+\mathcal{F}'\otimes \mathcal{F}'\right\rangle,\qquad
Z^{-1}L_2Z=\mathcal V\mathcal{F}-\left.\partial_y\log Z(y)\right|_{0}
                     +\frac{\eta(C^3t_0,t_0)}{2\hbar}.
\end{equation}
The first equality is the product rule. The second follows from
\eqref{eq:hessian}. At the coefficient under consideration the
two derivatives on the right have values
\[
\mathcal V\mathcal{F}\ \leadsto
       -\int_{[M]^{\mathrm{vir}}}\Gamma\,\pi_*(A^3-AK^2),\qquad
  \left.\partial_y\log Z(y)\right|_0\ \leadsto\
       \tfrac12 B_2 .
\]
Our task is to prove that these two numbers agree. The heat
operator organizes the cuts. It imposes no such equality on an
arbitrary potential.

Before seeking a general comparison of these two numbers, we
compute their difference on several classes of targets. The next
sections return to the genus-zero loop \(f^{[0]}\) of
Section~\ref{sec:lp}. The subscript on \(F_g\) will denote genus,
and a superscript on a potential or a defect will specify the
target or the sector of curve classes being retained.

\section{An independent reduction over a holomorphic symplectic base}
\label{sec:fiber}
We give a class of targets for which the geometric tests can be
replaced by genus-one equations on a smaller target. We use the
ordinary virtual class throughout. No comparison of a determinant
trace with virtual integration enters the argument.

\begin{theorem}[Reduction to the fiber in genus one]\label{thm:fiber}
Let \(\pi:X\to B\) be a smooth projective morphism with connected
fibers between smooth connected complex projective manifolds.
Suppose \(B\) is simply connected and carries a nondegenerate
holomorphic two-form, and \(m=\dim_{\mathbb{C}} B>0\).
Fix a fiber \(i:Y\hookrightarrow X\). Write \(i_\#\) for the
substitution \(Q^\gamma\mapsto Q^{i_*\gamma}\) on the Novikov
series of \(Y\). Set
\[
  r^X_{k,g}=[\hbar^{g-1}]Z_X^{-1}L^X_k(Z_X),
  \qquad \chi=\int_B c_m(TB).
\]
With restriction of every descendant input, one has
\begin{equation}\label{eq:fiber-defect}
 \boxed{\begin{aligned}
 r^X_{2,1}(\mathbf{t})&=\chi\,i_\#\big(r^Y_{2,1}(i^*\mathbf{t})\big),\\
 r^X_{k,g}(\mathbf{t})&=0 \qquad (g\ge2,\ k\ge1).
 \end{aligned}}
\end{equation}
In particular all Virasoro equations hold on \(X\) if the
mode-two equation holds in genus one on \(Y\).
\end{theorem}

For example, take any such fibration whose fiber has nef
canonical bundle. Since \(v=-K_Y\cdot\gamma\le0\) in genus one,
Corollary~\ref{cor:nonpositive} supplies the hypothesis in every
fiber dimension. The hypothesis also holds for fibers with known
Virasoro equations such as projective spaces \cite{Tel}. Here the vertical
classes can have arbitrarily large positive \(v\).
The formula includes zero-dimensional fibers.

We first compute the excess class for maps into the fibers.
In genus one the grading shift cancels against the second moment
of the Hodge grading on \(B\). This gives a direct comparison
with the genus-one defect on \(Y\) itself.

\subsection{The virtual classes}
The pullback of the two-form to \(X\) has kernel \(T_{X/B}\).
The cosection for a holomorphic two-form on the target
\cite{KiemLi} is surjective away from maps whose differential
on every normalized irreducible component lies in that kernel.
Indeed contraction with the form followed by the differential
of the map gives \(f^*TX\to\omega_C\), nonzero on a component
moving in \(B\). Duality on the connected nodal curve gives
surjectivity on \(H^1\), and the cosection descends across
domain deformations. Thus the virtual class vanishes if the
degree against the pullback of an ample class of \(B\) is
positive. Every effective summand of a class of base degree
zero again has base degree zero. All maps in these classes are
vertical, meaning that their images lie in individual fibers.

A vertical map in a family factors over a map from the parameter
scheme to \(B\), also on nonreduced parameter schemes. Locally
the map to \(B\) lands in an affine open by properness of the
curve, and \(p_*\mathcal{O}_{\mathcal C}=\mathcal{O}\) universally for the
connected nodal family \(p:\mathcal C\to M\).
Let \(M\) be the moduli space of vertical maps in a fixed
fiber class, \(\rho:M\to B\) its base map and \(f:\mathcal C\to X\)
the universal map. The class is well defined because the local
system of integral second homology groups is constant, including
its torsion. By degeneration of the Leray spectral sequence for a
smooth projective morphism \cite{Del}, restriction gives a
surjection
\[
 H^*(X,\mathbb{C})\longrightarrow H^*(Y,\mathbb{C})
\]
onto the invariant cycles, here the whole space. In particular
\(i_*\) on rational second homology is injective. There are only
finitely many integral lifts of each class in its image, and
the restriction of an ample class controls the Novikov
filtration. Each computation below may be performed on each
open and closed part of fixed fiber class and then summed.
A family class supported only over a proper part of the base
contributes zero after refined restriction to a fiber where
the map space is empty. In particular no effectivity assumption
on that chosen fiber is needed for classes carried by special
fibers. The substitution \(i_\#\) respects products, including all
ordered distributions of the class at a separating node.

Use the obstruction theory of maps to the fibers over \(B\)
and the stack of prestable curves, and denote its resulting
virtual class on \(M\) by \([M]^{\mathrm{vir}}_{\rm fam}\). For a point
\(s\in B\), the refined pullback to \(s\) is the virtual class
for maps to \(Y_s\), by compatibility with base change
\cite{BF}. For the absolute theory of maps to \(X\) one has
\begin{equation}\label{eq:fiber-excess}
 [M]^{\mathrm{vir}}_X=e(\mathbb{E}_g^\vee\otimes\rho^*TB)\cap[M]^{\mathrm{vir}}_{\rm fam},
 \qquad \mathbb{E}_g=p_*\omega_p .
\end{equation}
In fact, relative to prestable curves the tangent complex for
the family theory is the homotopy pullback of
\[
 Rp_*f^*TX\longrightarrow Rp_*\mathcal{O}_{\mathcal C}\otimes\rho^*TB
                 \longleftarrow \rho^*TB .
\]
The last map is induced by the unit on functions.
The map to the absolute stable-map tangent complex has
cofiber \((\mathbb{E}_g^\vee\otimes\rho^*TB)[-1]\), also after adjoining
the common curve deformations. This comparison over the same
classical moduli space identifies the smaller obstruction
bundle stack inside the larger one with the displayed bundle
as quotient. The intrinsic cone factors through the smaller
one. Applying the two zero-section pullbacks gives
\eqref{eq:fiber-excess} by the excess formula
\cite{BF,Ful}. This argument requires no splitting of \(TX\).

Write \(x_1,\ldots,x_g\) for the Hodge roots. A symplectic
bundle has roots in pairs \(y,-y\). Each such pair in \(TB\)
contributes
\[
 \prod_{j=1}^g (y-x_j)(-y-x_j)
       =\prod_{j=1}^g(x_j^2-y^2)=(-y^2)^g
\]
by Mumford's relation \(c(\mathbb{E}_g)c(\mathbb{E}_g^\vee)=1\)
\cite{FP}. In stable curve range this relation pulls back by
stabilization. For \(g=1,n=0\) a stable vertical map has
nonzero class. Add a marking, use the relation there, then
multiply by an ample divisor evaluated at the new marking and
push down. The result is the original relation multiplied by
the positive fiber degree. Equivalently one can do this
calculation after capping with the family virtual class.
Consequently the Euler factor is \(\rho^*c_m(TB)^g\).
For \(g\ge2\) it vanishes. From now on we pass to cohomology
for the numerical pairings. In genus one this class equals
\(\chi\rho^*[\mathrm{pt}]\). In genus zero it is one.
In particular the genus-one vertex is \(\chi\) times the
ordinary fiber vertex after restriction of the insertions and
substitution of Novikov variables.

\subsection{The two kinds of cut}
Choose a homogeneous Hodge basis \(e_j\) of the fiber with
homogeneous lifts \(\tilde e_j\) to \(X\). Such lifts exist
by surjectivity and the Hodge decomposition. They restrict to a
basis on every fiber by flatness, so Leray--Hirsch makes \(H^*(X)\)
free over \(H^*(B)\) on these lifts. There are homogeneous right
duals \(\tilde e^j\) for the relative pairing, satisfying
\[
       \pi_*(\tilde e_i\tilde e^j)=\delta_i^j .
\]
Indeed the pairing reduces to the fiber pairing modulo the
nilpotent ideal of positive base degrees. Its inverse is a finite
series and respects the bidegrees of the pairing. Its restrictions
give the right duals \(e^j\) on the fiber.

For a homogeneous Hodge basis \(a\) of \(B\) with right dual
\(a^\vee\), the right dual of \(\pi^*a\,\tilde e_j\) is
\((-1)^{|a||e_j|}\pi^*a^\vee\,\tilde e^j\).
On a connected cut the two evaluations have the same base point.
In the pullback of the weighted diagonal, commuting \(a^\vee\)
past \(\tilde e_j\) cancels this sign. Since \(aa^\vee=[\mathrm{pt}]\),
the base factor in that pullback is
\[
 \rho^*[\mathrm{pt}]\,\sum_a(-1)^{|a|}w^{p(a)} .
\]
The remaining factor is the lifted fiber sum
\(\sum_j(-1)^{|e_j|}w^{p(e_j)}\mathrm{ev}_+^*\tilde e_j\,\mathrm{ev}_-^*\tilde e^j\).
Thus a connected genus-zero cut evaluates by refined pullback
to the fiber, with the displayed base character. A connected cut
of genus one vanishes, since it has an additional top base class
from \eqref{eq:fiber-excess}. For a separating cut with two
genus-one vertices, each already has top base degree. The two
classes \(a,a^\vee\) cannot both have degree zero, so every
summand vanishes. This proves the second line of
\eqref{eq:fiber-defect} by \eqref{eq:hessian} and the vanishing
of the higher-genus vertices.

In genus one orient the separating cut with the genus-one vertex
first. The Hessian is graded symmetric, so the two orders cancel
the factor \(1/2\) with the Koszul convention of
Section~\ref{sec:operators}. Only \(a=1\) on the first vertex
can survive. Its dual fixes the base point of the rational
vertex. Thus the first index of the first flag is the fiber
index, while its shifted grading \(b\) decreases by \(m/2\).
The same shift occurs on all ordinary inputs of the genus-one
linear terms and on the dilaton vector. The first Chern class
restricts to \(c_1(TY)\) by the tangent sequence.

\subsection{A genus-one identity on the fiber}
We prove the cancellation required by the two shifts. Work on
\(Y\) with its full descendant background. Use \(D,b,C\) and the
pairing for \(Y\), and write \(f=f^{[0]}\) in the notation of
Section~\ref{sec:lp}. Set
\[
 U=z^2(D+1),\qquad B_U=U_{+-},\qquad
 w(z)x=\partial_{0,x}f,\qquad
 w(z)=1+S/z+T/z^2+O(z^{-3}).
\]
Here \(U_{+-}\) denotes the block from negative to nonnegative
modes, and \(w(z)\) is the tangent series, independent of the
weight variable of the preceding subsection. For any such block
\(B'\) write \(B':F_0''\) for contraction with the Hessian.
\begin{lemma}\label{lem:fiber-shift}
One has
\begin{align}
 \mathrm{d} F_1((z^2 f)_+)&=\mathrm{d} F_1((z^2Df)_+)=0,\label{eq:fib-tangent}\\
 \mathrm{d} F_1((z^2D^2f)_+)&=\tfrac1{12}\, B_U:F_0'' .\label{eq:fib-shift}
\end{align}
\end{lemma}
\begin{proof}
Let \(M_h\) be defined by
\(\eta(M_hx,y)=F_0'''(h,x,y)\) for primary \(x,y\), with
\(h\) any descendant direction. All statements may be checked
on total-even vectors with exterior coefficients. For a primary
\(x\), \(M_x\) is multiplication by \(x\) for the genus-zero
product at the given background. We recall explicitly the
genus-zero and genus-one topological recursion relations
\cite{Get} in these coordinates. For a direction \(h\) put
\(k_h=\partial_h\nabla_0 F_0\). Then
\[
 \begin{aligned}
 \partial_{zh-k_h} f &= z\partial_h f,\qquad
 M_{zh-k_h}=0,\qquad
 \mathrm{d} F_1(zh-k_h)=\tfrac1{24}\operatorname{Str} M_h,\\
 \partial_h w &=-z^{-1}w M_h .
 \end{aligned}
\]
The directions on the left are held fixed when differentiating.
For the first identity, the nonnegative part of \(z\partial_h f\)
is \(zh-k_h\). Its negative coefficients follow by genus-zero
two-point recursion, lowering one of the two levels. For the
last identity, the \(z^{-1}\) term is \(-M_h\) and higher terms
follow by three-point recursion at the output flag. The
genus-one boundary relation contributes the rational-tail
term \(\mathrm{d} F_1(k_h)\) and the irreducible-node term with coefficient
\(1/24\). Contracting the two flags in the latter gives the
supertrace.

Writing \(e_j(x)=(z^jw(z)x)_+\), induction now gives
\[
 \partial_{e_j(x)} f=z^jw(z)x,\qquad M_{e_j(x)}=0\ (j\ge1),
 \quad
 \mathrm{d} F_1(e_j(x))=
 \begin{cases}
    \operatorname{Str} M_x/24&j=1,\\
    0&j\ge2 .
 \end{cases}
\]
Indeed \(e_{j+1}(x)=ze_j(x)-k_{e_j(x)}\).
These vectors are triangular in the levels of \(z\). Hence
\(\partial_h f=w u_h(z)\) for a polynomial vector \(u_h\)
coefficientwise, and \(M_h=M_{u_h(0)}\). By dilaton
\(f=\partial_q f\), and \(Df=\partial_V f\) for
\(V=(Df)_+\) by the differentiated grading equation. This proves
\eqref{eq:fib-tangent}.

Differentiate the last grading identity in a primary direction.
Since \(\partial_{0,x}V=bx\), one obtains
\begin{equation}\label{eq:fib-aw}
 Dw-w b=wA/z,\qquad A=-M_V=C+[b,S]-S ,
\end{equation}
where \(Dw\) is applied to constant columns. The second
expression for \(A\) comes from the coefficient of \(z^{-1}\).
As \(Df=w u_V(z)\), applying \(D\) once more gives
\[
 z^2D^2 f=z w A u_V(0)+z^2 w\cdot(\text{polynomial vector}).
\]
Associativity of the primary product at the given background
is WDVV. It implies \(M_{A u_V(0)}=-A^2\). The genus-one
recursion therefore gives
\begin{equation}\label{eq:fib-square}
       \mathrm{d} F_1((z^2D^2f)_+)=-\tfrac1{24}\operatorname{Str} A^2 .
\end{equation}

We check the Hessian sign. The first two coefficients of the
tangent series satisfy
\[
 S=-\partial_{0,\bullet}\nabla_0 F_0,\qquad
 T=\partial_{0,\bullet}\nabla_1 F_0,\qquad
 S^*=S,\qquad T+T^*=S^2 .
\]
The last two identities follow from symmetry and the genus-zero
two-point recursion, or from \(w(-z)^*w(z)=1\).
On a negative column \((-z)^{-1}x\), the nonnegative part of
\(U\) is \(-zbx-Cx\). On \((-z)^{-2}x\) it is \((b-1)x\),
and it vanishes on subsequent columns. Thus
\[
 B_U:F_0''=-2\operatorname{Str}(bT^*)+\operatorname{Str}(CS)
\]
because \(b^*=1-b\). Here the first term combines the two
ordered cotangent insertions. The right-dual sign of
\eqref{eq:hessian} converts each contraction into a supertrace.

The \(z^{-2}\) coefficient of \eqref{eq:fib-aw} gives
\([b,T]-2T+CS=SA\). Multiply by \(b\) and take the supertrace.
Using \([b,C]=C\) and cyclicity, one finds
\[
 \begin{aligned}
 2\operatorname{Str}(bT)&=\operatorname{Str}(CS)-\operatorname{Str}(bS[b,S])+\operatorname{Str}(bS^2),\\
 4\operatorname{Str}(bT)&=2\operatorname{Str}(CS)-\operatorname{Str}([b,S]^2)+\operatorname{Str}(S^2).
 \end{aligned}
\]
Indeed \(2\operatorname{Str}(bS[b,S])=\operatorname{Str}([b,S]^2)\) and
\(2\operatorname{Str}(bS^2)=\operatorname{Str}(S^2)\) by adjunction.
Substitute \(T^*=S^2-T\) to obtain
\[
 4\operatorname{Str}(bT^*)-2\operatorname{Str}(CS)
    =\operatorname{Str}\big(S^2+[b,S]^2-4CS\big)=\operatorname{Str} A^2 .
\]
In the expansion of \(A^2\) we used
\(\operatorname{Str} C^2=0\), \(\operatorname{Str}(C[b,S])=-\operatorname{Str}(CS)\) and
\(\operatorname{Str}(S[b,S])=0\). Hence \(B_U:F_0''=-\operatorname{Str} A^2/2\).
Together with \eqref{eq:fib-square} this proves
\eqref{eq:fib-shift}.
\end{proof}

\subsection{Cancellation of the grading shift}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:fiber}]
Write \(t=m/2\), \(P(y)=y^3-y\), and
\(\ell_2=z^2 P(D+1)\) on \(Y\).
In the next two displays restrict all inputs to \(Y\) and
apply \(i_\#\) to the resulting expressions. The linear and
separating genus-one terms on \(X\) together are
\[
  \chi\,\mathrm{d} F_1\big((z^2P(D+1-t)f)_+\big).
\]
Indeed the nonnegative input of \(f\) gives the old marks and
dilaton shift. Its negative input supplies the genus-zero
vertex, with output on the genus-one side. The shifted polynomial
is used only for this oriented calculation. The difference from
\(\chi\) times the corresponding terms on \(Y\) is
\[
 -3t\chi\,\mathrm{d} F_1((z^2D^2 f)_+)
   =-\frac{m\chi}{8}\,B_U:F_0''
\]
by Lemma~\ref{lem:fiber-shift}, since all terms of lower degree
in \(D\) disappear.

For the connected genus-zero cut the grading shift is
\(\mu_a=p(a)-m/2\) on the first flag. By Poincar\'e duality
its odd supertrace moments vanish. The second moment is
\[
 \sum_a(-1)^{|a|}\mu_a^2
  =\frac{m\chi+2\int_B c_1(TB)c_{m-1}(TB)}{12}
  =\frac{m\chi}{12}
\]
by \cite[Proposition 2.6]{Get} and \(c_1(TB)=0\).
Thus the base-character sum of \(P(y+\mu_a)\) with the parity
sign is \(\chi P(y)+(m\chi/4)y\). This polynomial identity
also holds for \(y=D+1\) and hence for the negative-to-positive
blocks. The connected cut on \(X\) is
\[
 \frac{\chi}{2} B_2^{\rm op}:F_0''
       +\frac{m\chi}{8} B_U:F_0'',
 \qquad B_2^{\rm op}=(\ell_2)_{+-}.
\]
The last term cancels the oriented correction. This proves the
first line of \eqref{eq:fiber-defect}, including \(\chi=0\).
Use the genus-zero theorem \cite[\S4]{Get} and
Lemma~\ref{lem:bracket} to conclude.
\end{proof}

\section{Vertical equations on a product}\label{sec:product}
We now remove the symplectic assumption in the product case.
For \(X=Y\times B\) keep the face of classes \((\gamma,0)\)
coming from \(Y\), denoted by the superscript \({\rm v}\).
This is a face since a map of base degree zero projects to a
point of \(B\). Only this part of the potential is used below.
Write \(i:Y\to X\) for the inclusion at a point of \(B\).
The restriction on the classes imposes no restriction on the
insertions.

\begin{theorem}[Product formula for the defect]\label{thm:product}
For any smooth connected complex projective \(Y,B\), with
\(m=\dim_{\mathbb{C}} B\ge1\), we have
\begin{equation}\label{eq:prod-main}
 \boxed{\displaystyle
 (r^{Y\times B}_{2,1})^{\rm v}(\mathbf{t})
 =\chi(B)\,i_\#\big(r^Y_{2,1}(i^*\mathbf{t})\big).}
\end{equation}
If \(m\ge4\) then \((r^{Y\times B}_{k,g})^{\rm v}=0\)
for all \(k\ge1,\ g\ge2\). Consequently for \(m\ge4\)
the full vertical system holds if and only if either \(\chi(B)=0\)
or \(r^Y_{2,1}=0\). If \(\chi(B)\ne0\), this equivalence uses
the injectivity of \(i_*\) on curve classes and surjectivity
of \(i^*\) on insertions.
\end{theorem}

For a curve factor see \cite{Wang,WangLambda}. We compute the
genus-one defect without assuming any positive-genus constraints
on \(Y\).

\subsection{The two terms in the genus-one vertex}
Write \(R=H^*(B,\mathbb{C})\) and denote by \(\epsilon:R\to\mathbb{C}\)
the projection to degree zero. Regard the background \(\mathbf{t}\)
as an \(R\)-valued background \(t\) on \(Y\) and put
\(t^\circ=\epsilon(t)\). Use \(c_j^B=c_j(TB)\) and
\(\chi=\int_B c_m^B\). In this section suppress \(i_\#\).
The equality \eqref{eq:fiber-excess} for a product gives
\begin{align}
 (F_0^X)^{\rm v}(\mathbf{t})&=\int_B F_0^Y(t),\label{eq:prod0}\\
 (F_1^X)^{\rm v}(\mathbf{t})&=\chi F_1^Y(t^\circ)+
       \frac1{24}\int_B c_{m-1}^B\,\operatorname{Str}_Y S(t)
       \quad\text{up to terms independent of \(\mathbf{t}\)} .
       \label{eq:prod1}
\end{align}
Here \(S(t)=-\partial_{0,\bullet}\nabla_0 F_0^Y(t)\) as in
Lemma~\ref{lem:fiber-shift}. Indeed, with at least one mark,
the genus-one Euler class is \(c_m^B-\lambda_1 c_{m-1}^B\).
The relation \(12\lambda_1=\delta_{\rm irr}\) on
\(\overline{\mathcal{M}}_{1,1}\), pulled back after stabilization, replaces \(\lambda_1\)
by \(1/24\) times the ordered nonseparating gluing. The old
descendants are restricted on the stable-map space. The pullback
of the boundary is the sum of the node divisors on the cycle of
the dual graph, each with multiplicity one, since contraction of
a chain multiplies the smoothing parameters. Splitting therefore
gives the two primary derivatives of \(F_0^Y\), with the diagonal
sign of \eqref{eq:hessian}. The minus sign in \(S\) accounts for
the minus sign of the Hodge term. This proves \eqref{eq:prod1}.
Terms with no marks drop out of every first derivative used here.

\subsection{A trace with coefficients in the base ring}
In the rest of the proof \(f_X\) is the genus-zero loop for the
vertical sector, and \(S_X\) its first tangent coefficient.
The pairing on \(X\) is obtained by integrating the
\(R\)-valued fiber pairing. Thus \eqref{eq:prod0} identifies
\(f_X=f_Y(t)\) and \(S_X=S(t)\), with the latter acting
\(R\)-linearly. Nondegeneracy after integration against arbitrary
base classes justifies these identifications. The symbols
\(\operatorname{Str}_Y\) and \(\operatorname{Str}_X\) refer to different spaces. In particular
\(\operatorname{Str}_Y\) of an even \(R\)-linear endomorphism takes values in
\(R\) and uses only fiber parity.

Put \(V_2^X=(\ell_2^X f_X)_+\) and set
\(A_X=C_X+[b_X,S_X]-S_X\).
For any target the genus-zero identities used above give
\begin{equation}\label{eq:power-three}
             \partial_{V_2^X}S_X=A_X^3 .
\end{equation}
Indeed with the notation of \eqref{eq:fib-aw},
\(Df=w u_V\) and
\[
 D(wu)=w\big((z\partial_z+b)u+z^{-1}Au\big).
\]
Thus \(\ell_2 f=z^2(D^2+3D+2)Df\) is \(w\) times a polynomial
whose constant coefficient is \(A^2u_V(0)\).
The triangular description of tangent vectors and WDVV give
\(M_{V_2}=M_{A^2u_V(0)}=-A^3\).
Now use \(\partial_hS=-M_h\).
All these genus-zero formulas are valid on the vertical face
because no other classes occur in a splitting.

Let \(P_B\) act on \(H^{p,q}(B)\) by \(p\), extended to
\(R\)-valued matrices on \(Y\) by acting on their coefficients.
It is an even derivation. The decomposition of the grading gives
\begin{equation}\label{eq:base-A}
 A_X=A_Y(t)+P_B S(t)+c_1^B\mathrm{id} ,
 \qquad A_Y(t)=C_Y+[b_Y,S(t)]-S(t).
\end{equation}
In this formula the operator commutator \([P_B,S(t)]\)
on \(R\)-valued vectors acts by the matrix \(P_B S(t)\).
The scalar \(-m/2\) in the grading commutes with \(S\).
The chain rule and the multiplication formula for \(M_h\)
show that
\[
  P_B S(t)=\partial_{P_B t}S(t)=-M_{P_B t},\qquad
                 [A_Y(t),P_B S(t)]=0
\]
by WDVV on the fiber. Multiplying by \(A_Y^2\) inside the
supertrace then yields
\[
 P_B\operatorname{Str}_Y A_Y^3
  =3\operatorname{Str}_Y\!\big(A_Y^2([b_Y,P_B S]-P_B S)\big)
  =-3\operatorname{Str}_Y(A_Y^2 P_B S).
\]
This calculation includes products of odd base inputs. Since
every term of \(P_B S+c_1^B\mathrm{id}\) has first Hodge degree at
least one on the base, only its first power can contribute in
type \((1,1)\). In that type \(1-P_B=0\). Expanding
\eqref{eq:base-A} therefore gives the identity
\begin{equation}\label{eq:prod-trace}
  [\operatorname{Str}_Y A_X^3]^{1,1}
       =3c_1^B\,\operatorname{Str}_Y A_Y(t^\circ)^2 .
\end{equation}
The superscript means the type of the coefficient on \(B\).

\subsection{Cancellation and the higher genera}
\begin{proof}[Proof of Theorem~\ref{thm:product}]
For any target the genus-one defect is
\[
   \mathrm{d} F_1\big((\ell_2 f)_+\big)
      +\tfrac12(\ell_2)_{+-}:F_0'' .
\]
This follows by taking genus one in the logarithmic action.
The first summand includes all separating cuts.
Define \(H_B=\int_B c_1^B c_{m-1}^B\).
The first term in \eqref{eq:prod1} contributes the ordinary
fiber derivative times \(\chi\), with the correction
\(-m\chi B_U:F_0''/8\) from the shift \(-m/2\) as in
Section~\ref{sec:fiber}. The second term contributes
\[
  \frac1{24}\int_B c_{m-1}^B\,\operatorname{Str}_Y A_X^3
     =\frac{H_B}{8}\operatorname{Str}_Y A_Y(t^\circ)^2
     =-\frac{H_B}{4} B_U:F_0''
\]
by \eqref{eq:power-three}, \eqref{eq:prod-trace} and
Lemma~\ref{lem:fiber-shift}. All fiber contractions here use
\(t^\circ\).
On the connected genus-zero cut the two base factors of the
diagonal already fill the base dimension. Only the fiber Chern
class survives. The second centered moment is now
\((m\chi+2H_B)/12\) by \cite[Proposition 2.6]{Get}.
The contribution beyond \(\chi\) times the fiber Hessian is
\[
                \Big(\frac{m\chi}{8}+\frac{H_B}{4}\Big)
                       B_U:F_0'' .
\]
This cancels both corrections and proves \eqref{eq:prod-main}.

For \(g\ge2\) write the Euler multiplier as
\[
  \prod_{\nu=1}^m\left(\sum_{j=0}^g
                    (-1)^{g-j}\lambda_{g-j} y_\nu^j\right),
\]
where \(y_\nu\) are the base tangent roots.
Terms of base degree greater than \(m\) vanish, and at most one
exponent \(j\) is zero since \(\lambda_g^2=0\).
Thus the patterns to consider are all ones, one zero and the
rest ones, or one zero, one two and the rest ones. By Mumford's
relation \(\lambda_{g-1}^2=2\lambda_g\lambda_{g-2}\).
When \(m\ge4\), every surviving pattern therefore contains
\(\lambda_g^2\) after substitution and the vertex vanishes.
For \(g=2\) a connected genus-one cut has base degree at least
\(m+(m-1)>m\). A pair of genus-one vertices has total base
degree at least \(m+2(m-1)>2m\), including the two diagonal
labels. Thus these cuts also vanish. For \(g>2\) each cut
contains a vanishing vertex. This argument works for every
positive mode since extra powers of \(c\) can only increase
the base degree. The string bracket and genus-zero theorem
complete the proof.
\end{proof}

\begin{corollary}\label{cor:prod-special}
Let \(Y\) be arbitrary and let \(B\) have dimension at least
four and Euler characteristic zero. Every vertical Virasoro
equation for \(Y\times B\) holds, including all odd inputs.
For instance one may take \(B=E\times\mathbb{P}^3\) with \(E\) an
elliptic curve. This assertion concerns the vertical classes,
even when \(B\) itself contains rational curves.
\end{corollary}
\begin{proof}
Both conclusions follow from Theorem~\ref{thm:product} and the
genus-zero equations.
\end{proof}

\section{The vertical equations over a threefold}
\label{sec:fiber-three}
Here the higher-genus vertices need not vanish. We use the
top Hodge class on the moduli of curves and the action of the
genus-zero Virasoro vector field on a trivalent graph.

\begin{theorem}\label{thm:vertical-three}
Let \(Y\) be any smooth connected projective target, and let
\(B\) be a smooth connected projective threefold. On \(Y\times B\)
in classes \((\gamma,0)\), every positive mode in genera
\(g\ge2\) holds, with arbitrary insertions. In particular, if the
genus-one mode-two equation holds on \(Y\), all Virasoro equations
hold on the vertical sector of \(Y\times B\).
\end{theorem}

\subsection{A point on the moduli of curves}
Write \(c_j=c_j(TB)\) and \(\lambda_j=c_j(\mathbb{E}_g)\).
In genus \(g\ge2\), the excess class of
\eqref{eq:fiber-excess} is
\begin{equation}\label{eq:threeeuler}
 e(\mathbb{E}_g^\vee\boxtimes TB)
  =(-1)^{g-1}\lambda_g\lambda_{g-1}\lambda_{g-2}
      \boxtimes(c_1c_2-c_3).
\end{equation}
Indeed, expanding in the three tangent roots, at most one
exponent can be zero since \(\lambda_g^2=0\).
The pattern \((0,1,1)\) vanishes by
\(\lambda_{g-1}^2=2\lambda_g\lambda_{g-2}\).
The patterns \((1,1,1)\) and \((0,1,2)\), including permutations,
give the common Hodge factor times \(2c_3\) and \(c_1c_2-3c_3\),
respectively, with the sign shown. The formulas also hold
for \(g=2\).

Fix a connected trivalent graph \(\Gamma\) of first Betti number
\(g\) with all vertices rational and no legs. Choose labels on
its flags. Its gluing map is
\[
   \xi_\Gamma:\prod_{v\in V(\Gamma)}\overline{\mathcal{M}}_{0,3}\longrightarrow\overline{\mathcal{M}}_g .
\]
Here \(\overline{\mathcal{M}}_g=\overline{\mathcal{M}}_{g,0}\) denotes the stack of stable curves.
In rational cohomology \(\xi_{\Gamma*}1\) is the top class of
integral one. Indeed integration of this pushforward equals
integration on the source point. This convention uses the
labelled gluing map throughout, even when the resulting curve
has automorphisms. Put
\[
 H_g=\int_{\overline{\mathcal{M}}_g}\lambda_g\lambda_{g-1}\lambda_{g-2},\qquad
 d_g=(-1)^{g-1}H_g\int_B(c_1c_2-c_3) .
\]
Since the Hodge bundle pulls back under stabilization and the
top cohomology of \(\overline{\mathcal{M}}_g\) is one-dimensional, the Hodge factor
in \eqref{eq:threeeuler} is the pullback of
\(H_g\,\xi_{\Gamma*}1\).

Work in the descendant theory of \(Y\). Write
\[
 \mathcal T(x,y,z')=F_0'''(x,y,z')
\]
for its three-primary tensor at the full descendant background.
Denote by \(G_\Gamma\) the scalar series obtained by placing
\(\mathcal T\) at every vertex of \(\Gamma\) and contracting the
flags at each edge by the signed inverse pairing. Denote by
\(\mathbf{t}_Y\) the restriction of the product background to the fiber.
The genus-\(g\) potential in the vertical sector is
\begin{equation}\label{eq:threepotential}
          (F_g^{Y\times B})^{\rm v}(\mathbf{t})
                  =d_g\,G_\Gamma(\mathbf{t}_Y).
\end{equation}

To see this, first \eqref{eq:threeeuler} uses all the degree on
\(B\), leaving exactly the restricted inputs. Apply virtual
splitting for stable maps \cite{BM} to the pullback of the
labelled point class by stabilization to \(\overline{\mathcal{M}}_g\), which forgets
all old markings. We explain the role of contractions here.
On the smooth stack of prestable curves, each smoothing
parameter of the stabilized curve pulls back, up to a unit,
to the product of the smoothing parameters of the nodes in the
corresponding chain. For a chain of length two this follows by
eliminating the coordinate of the two-pointed rational component
in the two plumbing equations. Iteration gives the general case.
Contracting rational tails and forgetting smooth markings do not
alter the surviving node parameters except by units. Distinct
stabilized nodes use disjoint sets of parameters. Therefore
intersection with the labelled point selects one node in each
chain with multiplicity one. This is the splitting sum before
virtual pullback. Compatibility of the stable-map virtual class
with cutting the specified nodes replaces each cut by the
ordinary target diagonal. The pieces are genus-zero stable maps
with three labelled flags and the old marks assigned to that
piece. Conversely, gluing such pieces with their flags recovers
exactly such a choice of nodes, since after forgetting the map
and the old marks each three-flagged piece stabilizes to a
three-pointed rational curve. Cutting replaces node branches by
markings without destabilizing the maps. The old cotangent
lines thus pull back to the ordinary descendant lines on the
pieces. There is no factor \(1/|\operatorname{Aut}\Gamma|\)
with the chosen normalization. Summing the assigned markings
and curve classes gives the product of series with the
exponential factorials and Koszul signs of \(G_\Gamma\).
This proves \eqref{eq:threepotential}.

\subsection{A shifted genus-zero vector field}
For \(t\in\mathbb{C}\), put
\[
  V_k(t)=\bigg(z^k\prod_{a=0}^{k}(D+a-t) f\bigg)_+,\qquad k\ge1,
\]
where \(f=f^{[0]}\) and \(D\) refer to \(Y\). Use the notation
\(w,A,M_h,e_j(x)\) of Lemma~\ref{lem:fiber-shift}. For an
endomorphism \(L\) write \(L^{(j)}\mathcal T\) for the tensor
obtained by applying \(L\) to argument \(j\).

\begin{lemma}\label{lem:shifted-three}
For \(k\ge1\) define
\[
 J_k(t)=\sum_{j=0}^{k} A^j b A^{k-j}
                     -\frac{(k+1)t}{3} A^k .
\]
Then
\begin{align}
 \partial_{V_k(t)}S &=A^{k+1},\label{eq:allpower-three}\\
 \partial_{V_k(t)}\mathcal T
   &=-\sum_{j=1}^{3} J_k(t)^{(j)}\mathcal T,\label{eq:threeshift}\\
 J_k(t)+J_k(t)^*&=(k+1)(1-2t/3)A^k .\notag
\end{align}
Consequently \(\partial_{V_k(3/2)}G_\Gamma=0\).
\end{lemma}
\begin{proof}
First generalize \eqref{eq:power-three}. Since \(Df=w u_V\)
for \(V=(Df)_+\) and \(D(wu)=w((z\partial_z+b)u+z^{-1}Au)\),
the expression defining \(V_k(0)\) before projection is
\(w\) times a polynomial with constant coefficient \(A^ku_V(0)\).
All terms of \(V_k(t)-V_k(0)\) involve \(z^kD^r f\) with \(r\le k\),
and give only directions \(e_j\) with \(j\ge1\) after projection.
For \(r=0\) one has a stronger statement. Differentiating the
genus-zero string equation, just as for the grading equation in
\eqref{eq:lpflow}, gives
\[
  z^{-1}f=\partial_{(z^{-1}q)_+} f=w\,u_{(z^{-1}q)_+}(z).
\]
Thus \(z^k f\) contributes only \(e_j\) with \(j\ge k+1\),
including for \(k=1\). For \(1\le r\le k\), start from
\(Df=w u_V\). Each further application of \(D\) lowers the
smallest possible exponent of the factor after \(w\) by at most
one, so \(j\ge k-r+1\). Consequently
\(M_{V_k(t)}=M_{A^ku_V(0)}=-A^{k+1}\) by associativity.
The first identity follows from \(\partial_h S=-M_h\).

Differentiate the genus-zero mode-\(k\) equation three times in
constant primary directions. For clarity, write
\(\ell_k\) in blocks \(\mathsf A,\mathsf B,\mathsf E,-\mathsf A^*\)
as in \eqref{eq:q}. Its genus-zero expression is
\[
 \mathrm{d} F_0(\mathsf A q)
  +\tfrac12\left\langle \mathsf B,\mathrm{d} F_0\otimes\mathrm{d} F_0\right\rangle
  -\tfrac12\left\langle \mathsf E q,q\right\rangle=0 .
\]
The terms with all three derivatives on a single gradient give
\(\partial_{V_k(0)}\mathcal T\). The terms with one derivative
on \(q\) or the other gradient change the corresponding input
\(x\) to \(\mathsf A x+\mathsf B F_0''x=(\ell_k w x)_+\).
Thus the derivative of \(\mathcal T\) is minus the sum of these
three changes.

By \eqref{eq:fib-aw}, \(D\) acts on the polynomial factor of
\(w u(z)\) by \(z\partial_z+b+A/z\). Hence
\[
 \ell_k w x=w z^k
       \prod_{a=0}^k(z\partial_z+b+a+A/z)x .
\]
The factor after \(w\) has lowest possible power \(z^{-1}\),
which gives no nonnegative part after multiplication by \(w\).
Its constant coefficient uses \(k\) copies of \(A/z\) and one
remaining factor. Taking the factors in increasing order from
left to right, this coefficient is
\[
  \sum_{j=0}^k A^j(b+j-(k-j))A^{k-j}=J_k(0),
\]
since the \(k-j\) copies of \(A/z\) on the right have exponent
\(-(k-j)\) and \(\sum_{j=0}^k(2j-k)=0\).
All its positive powers give directions \(e_j\) with \(j\ge1\)
and hence vanish in a three-point function with two primary
slots. This proves \eqref{eq:threeshift} for \(t=0\).

For the extra transport terms, differentiation of
\(M_{e_j(x)}=0\) in a primary direction \(y\) gives
\[
 \partial_{e_j(x)}\mathcal T(y,u,v)=
  \begin{cases}
    \mathcal T(M_x y,u,v),&j=1,\\
    0,&j\ge2 .
  \end{cases}
\]
Indeed \(\partial_y e_j(x)=-e_{j-1}(M_y x)\) and
\(M_yx=M_xy\) in total-even notation. The top coefficient
of the difference of the two polynomials in \(D\) at \(t\)
and at zero is \(-(k+1)t\) in degree \(k\).
Lower degrees give only \(e_j\) with \(j\ge2\) after
multiplication by \(z^k\) and projection. The \(e_1\)
term of \((z^kD^k f)_+\) is \(e_1(A^{k-1}u_V(0))\),
with \(M_{A^{k-1}u_V(0)}=-A^k\). The extra derivative is
therefore \((k+1)t\,\mathcal T(A^k y,u,v)\). Associativity
and invariance of the pairing allow the multiplication \(A^k\)
on any of the three slots. Distributing the three equal terms proves
\eqref{eq:threeshift}. The adjoint identity follows from
\(A^*=A\) and \(b^*=1-b\).

At \(t=3/2\), the indicated endomorphism is skew-adjoint.
On differentiating the graph, the two changes at the ends of
each edge cancel by invariance of the inverse pairing. This
holds also for a loop at a single vertex. All endomorphisms
are even, and passing back from total-even directions preserves
the graded signs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vertical-three}]
Fix \(g\ge2\). In a connected cut the base diagonal uses three
degrees on \(B\) and the genus \(g-1\) vertex uses at least
two more. For a separating cut with two positive genera, the
two Euler factors use at least two degrees each and the base
diagonal uses three, exceeding the dimension of \(B^2\). These
terms vanish also for the weighted diagonal, since each dual pair
has the same total base degree.

For the remaining separating cuts put the genus-\(g\) vertex
first. By \eqref{eq:threeeuler} only a base unit survives on its
flag. The dual point class fixes the rational vertex over a
point, and the two orders remove the factor \(1/2\). Together
with the linear terms these cuts act on
\eqref{eq:threepotential} by \(V_k(3/2)\), since the grading of
every fiber input on the first side shifts by \(-3/2\) and
\(c_1(T(Y\times B))\) restricts to \(c_1(TY)\). Thus
\[
 (r^{Y\times B}_{k,g})^{\rm v}(\mathbf{t})
    =d_g\,\partial_{V_k(3/2)}G_\Gamma(\mathbf{t}_Y)=0 .
\]
For genus one use Theorem~\ref{thm:product}, and for genus zero
use \cite[\S4]{Get}. Restriction to vertical classes respects
products by nonnegativity of base degree. The string equation
and Lemma~\ref{lem:bracket} give every mode on the stated
sector.
\end{proof}

\section{Genus one in every positive mode}\label{sec:allmodes}

We extend the genus-one formulas of Theorems~\ref{thm:fiber}
and~\ref{thm:product} without assuming that the fiber satisfies
any positive-genus constraint. We first record the descendant
recursion for the genus-one defect. The calculation is related
to the horizontal vector fields of \cite[Theorem 5.7]{Get}.

\begin{lemma}[Genus-one recursion]\label{lem:horizontal}
On every smooth projective target, for every \(k\ge1\),
\begin{equation}\label{eq:horizontal}
 \partial_{e_j(x)}r_{k,1}=0\qquad (j\ge1).
\end{equation}
Here \(r_{k,1}\) includes the Novikov variables, and
\(e_j(x)=(z^j w x)_+\) as in Lemma~\ref{lem:fiber-shift}.
Consequently the genus-one tests in Theorem~\ref{prop:tests}
can be restricted to primary insertions.
\end{lemma}

\begin{proof}
Work on a single target and use the notation \(J_k(0)\)
of Lemma~\ref{lem:shifted-three}. Put \(V_k=V_k(0)\),
\(J=J_k(0)\), and \(B_k^{\rm op}=(\ell_k)_{+-}\). Then
\[
       r_{k,1}=\mathrm{d} F_1(V_k)+\tfrac12 B_k^{\rm op}:F_0'' .
\]
Genus-zero recursion gives \(F_0'''(e_j(x),h,h')=0\)
for arbitrary descendant directions \(h,h'\), since the rational
tail term in a distinguished descendant \(zu\) is exactly
cancelled by the primary direction \(k_u\). Hence the Hessian
summand has derivative zero. Put \(e=e_j(x)\). The derivative
of the first summand is
\begin{equation}\label{eq:comm-d}
 \partial_{V_k}\big(\mathrm{d} F_1(e)\big)+
 \mathrm{d} F_1\big((\ell_k z^j w x)_+-\partial_{V_k}e\big).
\end{equation}
Indeed \(\partial_e f=z^j w x\). Also
\(\partial_{V_k}e=e_{j-1}(A^{k+1}x)\) by
\(\partial_h w=-z^{-1}wM_h\) and \eqref{eq:allpower-three}.
Here \(e_0(y)=y\).

In the expansion of \(\ell_k z^j w x\) as \(w\) times a
polynomial, the lowest power is \(z^{j-1}\) with coefficient
\(A^{k+1}x\). It cancels the preceding derivative. The next
power, \(z^j\), has coefficient
\((J+j(k+1)A^k)x\), since each of the \(k+1\) choices of the
one remaining factor in \eqref{eq:threeshift} adds \(j\).
For \(j\ge2\) both terms of \eqref{eq:comm-d} now vanish by
genus-one recursion. For \(j=1\), multiplication by \(24\)
turns \eqref{eq:comm-d} into
\[
   \partial_{V_k}\operatorname{Str} M_x+
        \operatorname{Str} M_{(J+(k+1)A^k)x}.
\]
By \eqref{eq:threeshift} at zero shift,
\[
 \partial_{V_k} M_x=-M_{Jx}-M_x J-J^*M_x .
\]
Since \(J+J^*=(k+1)A^k\) and \(M_{A^k x}=A^k M_x\),
the two traces cancel. This proves \eqref{eq:horizontal}.
Use the same induction as in Proposition~\ref{prop:lp}, now with
\(j\) equal to the full positive level of the old insertion.
Every other level in \(e_j(x)\) is smaller and its coefficient
is a genus-zero two-point series. This proves the last assertion.
\end{proof}

For instance a Hodge--Tate target in genus one now requires only
the primary classes of complex codimension at least two in the
initial lists. The conversion from mode one to mode two only adds
a primary unit. The preceding lemma does not assert that the
primary equations themselves vanish.

\begin{theorem}[Transfer in every positive mode]\label{thm:transfer-all}
In the setting of Theorem~\ref{thm:fiber}, and on the vertical
sector of every product in Theorem~\ref{thm:product}, one has
\begin{equation}\label{eq:all-genus-one}
 r^X_{k,1}(\mathbf{t})=\chi(B)\,i_\# r^Y_{k,1}(i^*\mathbf{t})
                    \qquad(k\ge1).
\end{equation}
For products with \(\dim B\ge3\) the full vertical system is
therefore equivalent to \(\chi(B) r^Y_{2,1}=0\).
\end{theorem}
\begin{proof}
On either sector,
\[
 i^*f_X=i_\# f_Y(i^*\mathbf{t}),\qquad
 i^* V_k^X=i_\# V_k^Y(m/2),\qquad m=\dim_{\mathbb{C}} B.
\]
For products use \eqref{eq:prod0}. For the fibration pair the
negative part with a fiber class \(x\). The projection formula
inserts \(i_*x=\pi^*[\mathrm{pt}]\,\tilde x\) at the genus-zero
output and the family virtual class restricts to the fiber.
The positive part is immediate. The second identity follows
because \(b_X\) restricts to \(b_Y-m/2\) on homogeneous lifts
and \(C_X\) restricts to \(C_Y\). The shift makes sense on
the quotient by the kernel of restriction.
The first paragraph of the proof of Lemma~\ref{lem:shifted-three}
shows that \(V_k^Y(m/2)-V_k^Y(0)\) is a combination of directions
\(e_j\) with \(j\ge1\). Thus either vector field acts in the
same way on every \(r^Y_{l,1}\) with \(l\ge1\).

The genus-zero equations and the product rule for a second-order
operator give the following identity in genus one for \(k\ge2\),
\[
 (1-k)r_{k+1,1}
       =\partial_{V_1}r_{k,1}-\partial_{V_k}r_{1,1}.
\]
Indeed apply \(Z^{-1}[L_1,L_k]\) to \(Z\). The two products of
normalized defects cancel. The Hessian acting twice on a defect
would require its genus-zero part, which is zero. The derivative
acting once on each factor supplies the gradient part of \(V\).
The string relation similarly gives
\(-3r_{1,1}=\partial_{(z^{-1}q)_+}r_{2,1}\).
The latter direction commutes with restriction, so the mode-two
transfer already proved gives mode one. The displayed bracket
and \eqref{eq:horizontal} give the induction for every \(k\).
For the final assertion use Theorems~\ref{thm:product}
and~\ref{thm:vertical-three} and the projection \(Y\times B\to Y\).
\end{proof}

\begin{example}
For \(B\) a K3 surface the multiplier in
\eqref{eq:all-genus-one} is \(24\). With \(X=Y\times B\),
the vanishing of all positive-mode defects in genus \(g\ge2\)
is independent of the genus-one equations on \(Y\).
The projection from this product detects only genus one. It
cannot recover arbitrary higher-genus defects of \(Y\) by
division by \(24\).
\end{example}

\section{Higher genus in a family of targets}\label{sec:family}
We now remove the product structure in genera at least two.
The issue is the diagonal on a cut. In a family with monodromy
the cohomology of a fiber need not have a basis of global lifts.
Instead we use a difference of two polynomials in the Hodge index.

\begin{theorem}[Higher genus in vertical classes]\label{thm:any-family}
Let \(\pi:X\to B\) be a smooth projective morphism with connected
fibers between smooth connected complex projective manifolds.
Set \(m=\dim_{\mathbb{C}} B>0\). A class is called vertical if it has
degree zero against the pullback of an ample class on \(B\).
For every \(k\ge1\) and \(g\ge2\) one has
\begin{equation}\label{eq:any-family}
                 (r^X_{k,g})^{\rm v}=0
    \quad\text{if}\quad
    m\ge3\quad\text{or}\quad
    \big(m=2,\ c_1(TB)=0\text{ in }H^2(B,\mathbb{Q})\big).
\end{equation}
There is no hypothesis on monodromy, on the Virasoro equations
of a fiber, or on the old insertions.
\end{theorem}

\subsection{A difference on the two flags}\label{sec:flag-difference}
For any polynomial \(P\) let
\[
 \Delta_P=\sum_\alpha(-1)^{|\gamma_\alpha|}
       P(p_\alpha)\,\gamma_\alpha\otimes\gamma^\alpha,\qquad
       \gamma_\alpha\in H^{p_\alpha,q_\alpha}(X).
\]
For a homogeneous class \(\gamma\) of first Hodge index \(a\),
the graded tensor product satisfies
\begin{equation}\label{eq:shift-diagonal}
   (1\otimes\gamma)\Delta_P
     =(\gamma\otimes1)\Delta_{P(\,\cdot+a)} .
\end{equation}
Indeed apply \(P\) of the first Hodge grading on the first
factor to the projection formula for the usual diagonal.
One may use the second index instead, or use polynomials in
both indices with the corresponding two shifts.

\begin{lemma}\label{lem:weight-translate}
Let \(e_+,e_-:T\to X\) be two evaluation maps. Suppose that
\(e_+^*\gamma=e_-^*\gamma\) after capping with a fixed cycle
\(\zeta\), and that \(a>0\). Then for every polynomial \(P\),
\[
 e_+^*\gamma\,(e_+,e_-)^*\Delta_P\cap\zeta=0.
\]
\end{lemma}
\begin{proof}
Write \(U(P)\) for the displayed class. The hypothesis and
\eqref{eq:shift-diagonal} give \(U(P)=U(P(\cdot+a))\).
Every polynomial is a difference \(Q(x+a)-Q(x)\), by induction
on its degree using the leading term of the difference of
\(x^{j+1}\). Thus \(U(P)=0\). The argument works with a fixed
polynomial weight in the other index as well.
\end{proof}

\subsection{The excess class and the cuts}
Write \(c_j^B=c_j(TB)\). Work with the space of vertical maps
in a fixed \emph{total} class \(\beta\). Its projection to
\(B\) will be denoted by \(\rho\). The proof of
\eqref{eq:fiber-excess} compares two obstruction theories on
this space and needs no trivialization of the local system of
fiber classes. In genus \(h\ge1\), with Hodge classes
\(\lambda_j=c_j(\mathbb{E}_h)\), the multiplier of the family class is
\begin{equation}\label{eq:family-roots}
 E_h=\prod_{\nu=1}^m
      \sum_{j=0}^h(-1)^{h-j}\lambda_{h-j}\rho^*y_\nu^j ,
\end{equation}
where the \(y_\nu\) are the roots of \(TB\). We work in
cohomology after applying the excess formula.
Group by total exponent \(j\) of the roots. The symmetric
coefficients are sums of products of Hodge classes with pullbacks
of base classes of type \((j,j)\).
By \(\lambda_h^2=0\), at most one exponent is zero, so
\(j\ge m-1\). For \(m=2\) the degree-one term is a multiple of
\(c_1^B\), hence vanishes in the surface case of the theorem.
In either case each surviving term uses a base class of
degree \((j,j)\) with \(2j>m\).

On a connected cut the normalized vertex has genus \(g-1\ge1\).
The pullback of each such base class agrees at the two flags,
since the map to \(B\) is constant on each connected domain.
Apply Lemma~\ref{lem:weight-translate} with \(\gamma\) its
pullback to \(X\) and \(\zeta\) the family virtual class.
Each coefficient in the Hessian \eqref{eq:hessian} is a
polynomial in the first Hodge index. The remaining Hodge
classes, flag cotangents and powers of \(c\) commute with the
base class and are left in place term by term. The entire cut vanishes.
On a separating cut with two positive genera, transfer the
base class of the second vertex to the first using
\eqref{eq:shift-diagonal}. The two base classes now have product
zero since \(j_1+j_2>m\). This works on the product of the two
map spaces before any numerical matching. It requires no
factorization of the weighted diagonal into fiber classes.

For \(h\ge2,\ m\ge4\) the root calculation in
Section~\ref{sec:product} shows that \(E_h=0\) in cohomology.
For \(h\ge2,\ m=2\) its expansion, using
\(\lambda_{h-1}^2=2\lambda_h\lambda_{h-2}\), is
\[
 E_h=-\lambda_h\lambda_{h-1}\rho^*c_1^B
         +\lambda_h\lambda_{h-2}\rho^*(c_1^B)^2.
\]
This is zero under the surface hypothesis. In these cases
the single derivatives and every remaining separating cut
contain a zero genus-\(g\) vertex. For \(m=3\) that vertex can
survive and the following computation is needed.

\subsection{Restriction to a fiber}
Fix \(i:Y=X_b\hookrightarrow X\), and let \(i_\#\) sum the
coefficients with the same image in \(H_2(X,\mathbb{Z})\). On a given
fiber there are only finitely many effective homology classes
of bounded degree against the restricted polarization. Indeed
a projective embedding bounds the degree of the effective
one-cycles, and the finitely many corresponding Chow varieties
have finitely many connected components on which homology class
is constant. Thus \(i_\#\) respects the completed products
whether or not \(i_*\) is injective.

Let \(f_X^{\rm v}\) be the genus-zero loop on the vertical
classes. For an arbitrary \(x\in H^*(Y,\mathbb{C})\) the evaluation
square of the output mark and the fiber inclusion gives
\begin{equation}\label{eq:fiber-gysin}
\begin{aligned}
  &\int_{[M_\beta]_{\rm fam}^{\mathrm{vir}}}
        \mathrm{ev}_*^*(i_*x)\,\psi_*^a\Gamma\\
  &\qquad=\sum_{i_*\gamma=\beta}
     \int_{[\overline{\mathcal{M}}_{0,n+1}(Y,\gamma)]^{\mathrm{vir}}}
           \mathrm{ev}_*^*x\,\psi_*^a\,\Gamma_Y .
\end{aligned}
\end{equation}
Here \(M_\beta=\overline{\mathcal{M}}_{0,n+1}(X,\beta)\), the star denotes the
output marking, and \(\Gamma_Y\) restricts the old labels.
Indeed the inclusion of \(Y\) is the pullback of \(b\to B\)
by the smooth projection \(\pi\). Its refined pullback on
the map space is therefore restriction of the family class to
\(b\), followed by the ordinary pairing with \(x\). The fiber
space is the disjoint union in the sum. This argument uses
the Gysin image \(i_*x\) and imposes no lifting condition on
\(x\). Since \(E_0=1\), nondegeneracy of the fiber pairing
proves
\begin{equation}\label{eq:fiber-loop}
 i^* f_X^{\rm v}(\mathbf{t})= i_\# f_Y(i^*\mathbf{t}),\qquad
 i^*(\ell_k^X f_X^{\rm v})_+=i_\# V_k^Y(m/2).
\end{equation}
The second equality uses \(i^*c_1(TX)=c_1(TY)\) and the
change \(-m/2\) in \(b\). On the right the background
is \(i^*\mathbf{t}\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:any-family}]
Suppose \(m=3\). The symmetric-polynomial identity
\eqref{eq:threeeuler} applies in \eqref{eq:family-roots}, with
the base factor pulled back by \(\rho\). That factor is top
degree. Restricting the family virtual class to \(b\) and
applying \eqref{eq:threepotential} on the fiber gives
\[
  (F_g^X)^{\rm v}=d_g\, i_\# G_\Gamma(i^*\mathbf{t}),\qquad
  d_g=(-1)^{g-1}H_g\int_B(c_1^Bc_2^B-c_3^B).
\]
After the cut vanishings just proved, the linear part and the
two orders of the genus-zero separating term combine to give
\[
 \begin{aligned}
 (r^X_{k,g})^{\rm v}
    &=\mathrm{d} (F_g^X)^{\rm v}\big((\ell_k^X f_X^{\rm v})_+\big)\\
    &=d_g\,i_\#\!\left(\partial_{V_k^Y(3/2)}
                             G_\Gamma(i^*\mathbf{t})\right)=0.
 \end{aligned}
\]
The middle equality is \eqref{eq:fiber-loop}, applied to the
chain rule and the product of the Novikov series. The last
one is Lemma~\ref{lem:shifted-three}. This proves
\eqref{eq:any-family} in the remaining case.
\end{proof}

\subsection{A genus-one supplement}
\begin{corollary}\label{cor:family-top}
In the setting of Theorem~\ref{thm:any-family}, suppose
\(m\ge2\), \(c_{m-1}(TB)=0\) in rational cohomology, and
the action of \(\pi_1(B,b)\) on \(H^*(Y,\mathbb{C})\) has finite image.
Then
\begin{equation}\label{eq:family-top}
 (r^X_{k,1})^{\rm v}=\chi(B)\,i_\# r^Y_{k,1}(i^*\mathbf{t})
                  \qquad (k\ge1).
\end{equation}
This includes the case in which \(i^*\) is onto, since
restrictions of global classes are monodromy invariant.
\end{corollary}
\begin{proof}
The genus-one excess is \(\rho^*c_m^B\), since
\(\lambda_1^2=0\) and \(c_{m-1}^B=0\). Hence the genus-one
vertex is \(\chi(B)\) times the restricted fiber vertex, with
the sum over the fiber degrees as in \eqref{eq:fiber-gysin}.
By \eqref{eq:fiber-loop} the linear and separating terms act
by the shifted field \(V_2^Y(m/2)\). We calculate the connected
cut in mode two without assuming that fiber classes lift to \(X\).

Take a connected finite \'etale Galois cover
\(B'\to B\) killing the monodromy, with group \(G\), and set
\(u:X'=X\times_B B'\to X\). On \(X'\) restriction to the fiber
is onto by the invariant cycle theorem \cite{Del}. The map
space of a fixed vertical class downstairs, pulled back along
\(B'\to B\), is the union of the map spaces upstairs with
that pushforward class. Indeed a lift of the base point gives
a unique lift of the whole vertical map. The obstruction theory and old cotangent lines
pull back because the cover is \'etale. We may therefore evaluate
the connected cut upstairs with both flags on this lifted map,
divide by \(|G|\), and use the pulled-back weighted diagonal
\[
 (u\times u)^*\Delta_{P,X}
      =\sum_{s\in G}(1\times s)^*\Delta_{P,X'} .
\]
For the ordinary diagonal this follows from the disjoint graphs
of the deck transformations. Applying the Hodge grading polynomial
on the first factor gives the displayed identity.

Choose homogeneous lifts on \(X'\) as in Section~\ref{sec:fiber}.
For \(s\in G\) the second flag uses their transformed duals.
Recording the first Hodge index by a variable \(w\), the base
factor of the contraction at a common base point is the pullback of
\[
 \begin{aligned}
  \sum_a(-1)^{|a|}w^{p(a)} a\,s^*a^\vee
     &=[\mathrm{pt}]\sum_{p,q}(-1)^{p+q}w^p
       \operatorname{Tr}\big((s^{-1})^*|H^{p,q}(B')\big).
 \end{aligned}
\]
Here the sum runs over a homogeneous basis of \(B'\). The equality
uses invariance of integration under \(s\). The signs from the
relative duals cancel exactly as in Section~\ref{sec:fiber}.
For \(s\ne1\) all coefficients vanish by the holomorphic Lefschetz
formula \cite{AB}, applied to \(s^{-1}\) on \(\Omega^p_{B'}\),
since the action has no fixed point. This kills every polynomial
weight, by applying \(P(w\partial_w)\) to the full generating
sum and setting \(w=1\).

For \(s=1\) we recover the calculation of Section~\ref{sec:fiber}
with \(B'\) in place of \(B\). The top class fixes one fiber,
so the answer uses the same sum over the fiber degrees as
\eqref{eq:fiber-loop}. The second moment on \(B'\), divided by
\(|G|\), is
\[
   \frac{m\chi(B)+2\int_B c_1^Bc_{m-1}^B}{12}
      =\frac{m\chi(B)}{12}.
\]
Consequently the shifted field correction cancels the second
moment term, giving \eqref{eq:family-top} for \(k=2\). The proof of
Theorem~\ref{thm:transfer-all} now applies using
\eqref{eq:fiber-loop}. In particular the argument does not
drop a \(\lambda_1c_{m-1}^B\) term on the strength of a
hypothesis on \(c_1^B\) alone.
\end{proof}

\begin{corollary}\label{cor:family-abelian}
For a surface base with \(c_1(TB)=0\) in rational cohomology,
both \eqref{eq:any-family} and \eqref{eq:family-top} apply to
every fibration as above. For a holomorphic symplectic base
of any positive dimension, both formulas hold in all classes,
without a simple connectivity hypothesis.
\end{corollary}
\begin{proof}
In both cases \(c_1(TB)=0\) in rational cohomology.
By the Beauville--Bogomolov decomposition \cite{Beauville}
the fundamental group is virtually abelian. After a connected finite
\'etale base change we may assume it is abelian. Each
\(V=R^j\pi_*\mathbb{C}\) is a polarizable variation of Hodge structure
with an integral lattice modulo torsion. A relative ample
class supplies a flat polarization by the primitive
Lefschetz decomposition. By semisimplicity
\cite{Del}, the representation is a sum of characters. By the
fixed part theorem \cite{Del}, \(\operatorname{End}(V_b)^{\pi_1}\)
is a Hodge subalgebra of \(\operatorname{End}(V_b)\).
Indeed one may apply the invariant cycle theorem to the
fiber square and use the K\"unneth summand corresponding by
duality to endomorphisms of \(H^j(Y,\mathbb{C})\), with its Tate twist.
The Hodge circle therefore acts on this algebra and fixes
each primitive central idempotent, since their set is finite
and the circle is connected. These idempotents project onto the
character summands, grouped by distinct characters. Thus the
monodromy commutes with the Hodge circle at \(b\). It preserves
a flat polarization and hence the positive definite Hodge
metric there. Integral automorphisms preserving this metric lie in a
compact group and form a discrete closed subset. The image
is finite.
The original group is a finite union of cosets of
the subgroup just considered, so it too has finite image.

In the symplectic case \(m\) is even and \(c_{m-1}(TB)=0\)
because the tangent roots occur in opposite pairs.
Theorem~\ref{thm:any-family} and Corollary~\ref{cor:family-top}
give the two vertical statements. For a holomorphic symplectic
base the cosection argument of Section~\ref{sec:fiber} uses no
simple connectivity. In each nonvertical class the uncut space
and at least one vertex of each cut have positive base degree,
so the remaining coefficients vanish.
\end{proof}

\begin{example}
Let \(S\to B\) be the K3 double cover of an Enriques surface
with deck involution \(\sigma\). For a smooth connected
projective \(Y\) with involution \(\iota\), the quotient
\((Y\times S)/\langle\iota\times\sigma\rangle\) fibers smoothly
over \(B\). The base has rationally zero \(c_1\) and Euler
characteristic \(12\). The genus-one vertical defect transfers
with factor \(12\), and all the higher-genus vertical defects
vanish. Taking \(Y=\mathbb{P}^1\times\mathbb{P}^1\) and interchanging the
rulings gives a nontrivial action on \(H^2(Y)\), so restriction
to the fiber is not onto. The assertion here concerns only
vertical classes.
\end{example}

\section{Moving a form between insertions}\label{sec:slide}
We give two reductions which use ordinary virtual classes. The first
removes primary antiholomorphic two-forms from the lowest possible
defect. The second identifies the part of the conjecture involving
the ideal generated by two-forms with a vanishing question about
\emph{connected} invariants. No virtual residue formula enters
either argument.

\subsection{Equality of evaluation classes on virtual cycles}
For an effective class \(\beta\), let
\[
 K_\beta=\left\{\alpha\in H^{1,0}(X):
   \int_\beta\sqrt{-1}\,\alpha\wedge\bar\alpha=0\right\}.
\]
This is the kernel of a positive semidefinite Hermitian form, as
one sees by integration on the normalized components of an effective
cycle. In particular \(K_\beta\subset K_{\beta'}\) for every effective
summand \(\beta'\) of \(\beta\). In this section \(\gamma\) may be
any one of the following homogeneous classes,
\begin{equation}\label{eq:slide-types}
 H^{2,0}(X),\qquad H^{0,2}(X),\qquad K_\beta,\qquad\overline{K_\beta}.
\end{equation}

\begin{lemma}\label{lem:slide}
On \(\overline{\mathcal{M}}_{h,n}(X,\beta')\), for every effective summand
\(\beta'\) of \(\beta\), every genus \(h\) and any two marks \(i,j\),
\begin{equation}\label{eq:slide}
  \big(\mathrm{ev}_i^*\gamma-\mathrm{ev}_j^*\gamma\big)
       \cap[\overline{\mathcal{M}}_{h,n}(X,\beta')]^{\mathrm{vir}}=0
\end{equation}
in homology. Thus a factor \(\gamma\) in an insertion can be moved to
any other insertion in a connected invariant. For an odd factor use
the Koszul sign for passing the intervening factors.
\end{lemma}

\begin{proof}
It suffices to treat holomorphic forms, since the virtual cycle is
rational. For \(\alpha\in K_\beta\), positivity shows that every map
in degree \(\beta'\) pulls \(\alpha\) back to zero on each normalized
component. For a holomorphic two-form \(\omega\), use cosection
localization \cite[Theorem 5.1, Proposition 6.4 and Lemma 6.5]{KiemLi}.
The virtual cycle is the pushforward of a cycle on the locus of maps
\(u:C\to X\) with
\[
             \iota_{\mathrm{d} u(v)}\omega=0 \quad
             (v\in T C_{\rm reg}).
\]
The condition here concerns contraction with an arbitrary second
target tangent vector. Pullback of a two-form to a curve alone would
give no restriction.

Take a smooth proper generically finite cover of a representative
of each integral cycle under consideration. One can take a
projective scheme mapping generically finitely onto the cycle
by taking a dominating component of a finite scheme cover
\cite[Theorem 2.7]{EHKV}. The scheme is finite over the projective
coarse space by properness and quasi-finiteness. Resolve this
scheme \cite{Hir} and divide its pushforward by the generic degree.
It suffices to compare the pulled-back holomorphic forms on a
dense open of this smooth base. Shrink to constant dual graph and
pass to an \'etale cover to label the normalized components and the
branches of the nodes. On each smooth family of normalized
components, the pullback of the form on \(X\) annihilates every
vertical tangent, by the preceding conditions and continuity at the
preimages of the nodes. It is therefore a section of the pullback
of the corresponding bundle of forms on the base. Properness and
connectedness of the component fibers imply that this section
comes from the base. At the two preimages of a node the evaluations
agree, so the forms obtained on adjacent components coincide.
Connectedness gives equality at all the marked sections. The equality
descends from the \'etale cover and extends over the entire smooth
base. The projection formula proves \eqref{eq:slide}.
\end{proof}

\subsection{Weighted cuts}
For the weighted diagonal \(\Delta_P\) of
Section~\ref{sec:flag-difference}, a factor can cross the edge
in either direction if one shifts the corresponding polynomial
as in \eqref{eq:shift-diagonal}. Extra powers of \(c\) and the
flag cotangents can be left in their original positions.

\begin{proposition}[Vanishing on a connected cut]\label{prop:cycle-slide}
Consider an integral on a connected normalization with two labelled
flags \(+,-\), their class \((\mathrm{ev}_+,\mathrm{ev}_-)^*\Delta_P\), and arbitrary
other descendant factors. If an additional factor \(\gamma\) from
\eqref{eq:slide-types} multiplies any evaluation class, including
one at a flag, the integral vanishes for every \(P\).
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:slide} the factor can be placed at either flag.
If the first Hodge index is positive, apply
Lemma~\ref{lem:weight-translate}. Otherwise keep the weight
\(P\) fixed in that index and apply the lemma in the second
Hodge index, which is positive. Take the weight in the second
index to be one at the end.
For odd \(\gamma\) the calculation can be made after multiplication
by a separate odd scalar, and the scalar then extracted.
\end{proof}

\subsection{Primary insertions and the two gradings}
For a nonempty list \(S=(\tau_{a_i}(x_i))_{i=1}^n\), let
\(\gamma S\) mean that \(x_1\) is replaced by \(\gamma x_1\).
For \(a_i>0\), write \(S_i^-(\gamma)\) for replacement of the
\(i\)-th entry by \(\tau_{a_i-1}(\gamma x_i)\). We use total-even
directions, including for \(\gamma\), so the position of the odd
scalar records the sign. Put
\[
 G_{g,\beta}(\gamma S)=\left\langle \tau_{a_1}(\gamma x_1)
                     \prod_{i=2}^n\tau_{a_i}(x_i)\right\rangle_{g,\beta}.
\]
As in Section~\ref{sec:tests}, \(r_k\) denotes the normalized
defect in genus \(g\) and class \(\beta\).

\begin{theorem}[Primary form identities]\label{thm:slide-primary}
Suppose \(g\ge1\) and \(S\ne\varnothing\).
For \(\gamma\in H^{0,2}(X)\) or \(\gamma\in\overline{K_\beta}\)
and every \(k\ge1\),
\begin{equation}\label{eq:slide-primary}
 r_k(\tau_0(\gamma),S)
  =\sum_{i:a_i>0}r_k(S_i^-(\gamma))+(k+1)r_{k-1}(\gamma S).
\end{equation}
For \(\omega\in H^{2,0}(X)\) one has
\begin{equation}\label{eq:slide-holo}
 \boxed{
 r_1(\tau_0(\omega),S)
  =\sum_{i:a_i>0}r_1(S_i^-(\omega))
                        +4g\,G_{g,\beta}(\omega S).}
\end{equation}
\end{theorem}

\begin{proof}
With \(M_\gamma\) as in Lemma~\ref{lem:lowest}, the one-form
or divisor equation gives \(M_\gamma Z=0\) for each of the
displayed forms. In degree two the period on every algebraic
curve and the elliptic constant vanish by type. In particular
\eqref{eq:transp} becomes
\begin{equation}\label{eq:slide-V}
 \begin{aligned}
 &-r_k(\tau_0(\gamma),S)+\sum_{i:a_i>0}r_k(S_i^-(\gamma))\\
 &\hspace{12mm}=
  [\hbar^{g-1}Q^\beta]\,
       \big(Z^{-1}[M_\gamma,L_k](Z)\big)(S),
 \end{aligned}
\end{equation}
where the final parentheses denote the coefficient on \(S\).

If the first index of \(\gamma\) is zero, the finite difference
\(f_k(x-1)-f_k(x)=-(k+1)f_{k-1}(x)\) gives
\[
 [M_\gamma,L_k]=-(k+1)\widehat{(\gamma\cup{})\ell_{k-1}} .
\]
For the first derivatives in the last quantization, the factor
\(\gamma\) can be moved to the first entry by Lemma~\ref{lem:slide}.
If the operator acts on that entry, its coefficients are unchanged
by first multiplying the entry by \(\gamma\), since the first Hodge
index stays fixed. For a cut, move the factor from the first flag
to the first insertion. If the insertion is on the opposite
component, cross the edge by \eqref{eq:shift-diagonal}, with
zero shift. Every component degree is an effective summand of
\(\beta\). The multiplication term occurs only in genus zero,
and the scalar of \(L_0\) has no coefficient on a nonempty list.
The right side of \eqref{eq:slide-V} is therefore
\(-(k+1)r_{k-1}(\gamma S)\).

For the holomorphic two-form the difference instead is
\(f_1(x+1)-f_1(x)=2(x+1)\), so
\[
 [M_\omega,L_1]=2\widehat{(\omega\cup{})(D+1)} .
\]
There is no Hessian in this expression. In the single derivative
terms, move \(\omega\) to the first mark \emph{after} applying
the operator. The two contributions from the shifted unit are
\(- (s+1)\tau_1(\omega)\) and \(-\tau_0(c\omega)\) before that
move. The divisor corrections for \(c\) cancel the lowered old
insertions. By dilaton the coefficient of the quantization, before
the factor two, is
\[
 \left(\sum_i(a_i+b_i+1)
       -(s+1)(2g-2+n)-\int_\beta c\right)G_{g,\beta}(\omega S).
\]
The old space here is stable, including in genus one and class
zero, because \(S\ne\varnothing\). For a nonzero invariant the
first sum is \(v-2+n(s+1)\). Since
\(v=(2g-2)s+\int_\beta c\), the parenthesis equals \(-2g\).
Substitution into \eqref{eq:slide-V} proves
\eqref{eq:slide-holo}.
\end{proof}

In \eqref{eq:slide-primary} the empty list causes no extra test.
A single primary input of either displayed type is excluded by
the two weights in \eqref{eq:weight}. The same holds for the
single primary in \eqref{eq:slide-holo}. Thus, whenever
\(r_{k-1}=0\), the lowest nonzero Taylor part of \(r_k\) has no
primary from \(H^{0,2}\) or \(\overline{K_\beta}\). Use a basis
adapted to these subspaces. If \(\beta\) is represented by a sum
of rational curves, every holomorphic one-form pulls back to
zero on those curves. Then \(K_\beta=H^{1,0}(X)\) and no primary
one-form survives.

\subsection{An equivalent vanishing problem}
Let \(\mathcal J\subset H^*(X,\mathbb{C})\) be the homogeneous ideal for cup
product generated by \(H^{2,0}(X)\oplus H^{0,2}(X)\). Consider the
following assertion for \(X\).
\begin{equation}\label{eq:slide-vanishing}
 \begin{gathered}
   G_{g,\beta}(S)=0\quad\text{for every }g\ge1,\ \beta,\ S
        \text{ with at least one input in }\mathcal J .
 \end{gathered}
\end{equation}
Here \(G_{g,\beta}(S)\) is the ordinary connected descendant
invariant. In particular no normalization or sum over splittings
occurs in \eqref{eq:slide-vanishing}.

\begin{theorem}\label{thm:slide-ideal}
The following assertions are equivalent.
\begin{enumerate}
\item Equation~\eqref{eq:slide-vanishing} holds.
\item Every positive mode vanishes in positive genus on every
list with at least one input in \(\mathcal J\).
\item Mode one vanishes in positive genus on all such lists.
\end{enumerate}
The same equivalence holds on restricting to genera \(1\) through
\(G\) and the effective summands of any fixed effective class.
\end{theorem}

\begin{proof}
Assume (3). Both the left side and every term of the sum in
\eqref{eq:slide-holo} vanish. Dividing by \(4g\) gives (1) for
multiples of holomorphic two-forms, after reordering the old marks.
Conjugating the ordinary invariant gives the same assertion for
multiples of antiholomorphic two-forms, since the virtual cycle and
cotangent classes are rational. This argument does not conjugate
a Virasoro operator.

Conversely assume (1) and work with a multiple of a single
generating form at one old mark. In a single derivative of \(L_k\)
the factor survives, since the column operations multiply by
powers of \(c\) and apply scalar coefficients to Hodge-homogeneous
inputs. For a separating cut the factor is either already on a
positive-genus component or can be moved there. In the latter case
use Lemma~\ref{lem:slide} to move it to the flag of the rational
component, then \eqref{eq:shift-diagonal} to transfer it across the
cut. Any shifted polynomial gives zero term by term on the
positive-genus side by (1). A nonseparating cut vanishes by
Proposition~\ref{prop:cycle-slide}, also when the normalized curve
has genus zero. These are all terms of the positive-genus
coefficient, proving (2). The implication from (2) to (3) is
immediate. All steps stay within the specified genus and degree
ranges.
\end{proof}

\begin{corollary}[Tests after separating the ideal]
\label{cor:slide-tests}
The full Virasoro system is equivalent to
\eqref{eq:slide-vanishing} together with the following tests.
Choose a homogeneous basis adapted to \(\mathcal J\) and
\(\overline{K_\beta}\). In the initial lists of
Theorem~\ref{prop:tests} retain only entries in a chosen basis
complement of the ideal and omit primary inputs from
\(\overline{K_\beta}\). Apply the operations of
Corollary~\ref{cor:cubic-tests} to these lists and test mode two
on the resulting lists. Each has at most one special entry in
the sense of that corollary and
\[
 n\le 2v+1,\qquad
 n\le 2v-1\quad\text{if }K_\beta=H^{1,0}(X).
\]
The earlier bounds still apply whenever stronger.
\end{corollary}
\begin{proof}
Under \eqref{eq:slide-vanishing}, a first failing coefficient in
the proof of Theorem~\ref{prop:tests} cannot involve an input
in the ideal by Theorem~\ref{thm:slide-ideal}. A primary input
in \(\overline{K_\beta}\) is excluded in the lowest Taylor term by
\eqref{eq:slide-primary}. On the remaining lists \(z_0=0\), hence
\(n\le2(v-k)+2h\), where \(h\le1\), and \(h=0\) in the second
case of the statement. No special entry remains. The string
operations from mode one add at most one mark and at most one
special entry. They may reintroduce a primary one-form, which is
why the omission concerns the initial lists. The string bracket
now excludes a first failure as before. Necessity follows from
Theorem~\ref{thm:slide-ideal}.
\end{proof}

For general targets, \eqref{eq:slide-vanishing} follows from
Theorem~A and Theorem~\ref{thm:slide-ideal}. We prove the cases
below independently. The reduction still requires the tests in
the complement, including all tests on a Hodge--Tate target.

\begin{proposition}[Cases of the vanishing problem]\label{prop:slide-cases}
Equation~\eqref{eq:slide-vanishing} holds in degree zero for every
smooth projective target and in all degrees on surfaces. More
generally, for a smooth projective morphism \(p:X\to B\) between
smooth projective manifolds and any vertical class \(\beta\), it
holds with the ideal generated by
\(p^*(H^{2,0}(B)\oplus H^{0,2}(B))\).
\end{proposition}
\begin{proof}
Let \(m=\dim_{\mathbb{C}} B\), which we may take to be at least two.
For maps in a vertical class use the excess formula
\eqref{eq:fiber-excess}. Only the comparison of the two
obstruction theories on the space of maps in the fixed total
class is needed. It uses neither simple connectedness nor a
symplectic form on \(B\). Every base evaluation equals the
projection \(\rho\) to \(B\). If \(y_1,\dots,y_m\) denote the
Chern roots of \(TB\), the excess Euler class is
\[
 \prod_{j=1}^{m}\left(\sum_{l=0}^{g}(-1)^l
                  \lambda_l\,(\rho^*y_j)^{g-l}\right),
 \qquad \lambda_l=c_l(\mathbb{E}_g).
\]
In any term of total degree at most \(m-2\) in the \(y_j\) at
least two factors supply \(\lambda_g\). Such terms vanish by
\(\lambda_g^2=0\), from Mumford's relation \cite{Mum}. We use
this relation on the stable curve space after forgetting the map,
with at least one old mark, so stabilization is available in
genus one as well. Every remaining homogeneous symmetric term in
the roots has type \((j,j)\) on \(B\) with \(j\ge m-1\). Its
product with a holomorphic or antiholomorphic two-form on \(B\)
is zero by dimension. This proves the vertical case. Taking
\(p=\mathrm{id}_X\) gives degree zero.

For a surface and \(\beta\ne0\), localize by the holomorphic form
\(\omega\) in a chosen generator, conjugating the ordinary invariant
if necessary. Any nonconstant component of an \(\omega\)-null
map has image contained in the zero divisor of \(\omega\), since
a nonzero two-form at a surface point is nondegenerate. Constant
components also map to this divisor by connectedness. Every
evaluation therefore pulls \(\omega\) back to zero on the cycles
of the localized class. This proves the remaining assertion.
\end{proof}

\subsection{Products of two-forms and the threefold case}
\label{sec:slide-threefold}
Let \(d=\dim_{\mathbb{C}} X\ge2\), \(r=\lfloor d/2\rfloor\). Denote by
\(\mathcal J_r\) the ideal generated by the image of
\(\operatorname{Sym}^r H^{2,0}(X)\) under cup product and the conjugate image.
Thus \(\mathcal J_1=\mathcal J\). Each generating product has
factors of a single Hodge type. We make no assertion here about
arbitrary mixed products of \(r\) factors.

\begin{theorem}[Products of two-forms]\label{thm:slide-threefold}
For every smooth projective \(X\) of dimension \(d\ge2\) and
every \(\omega_1,\ldots,\omega_r\in H^{2,0}(X)\),
\begin{equation}\label{eq:slide-product}
 \boxed{\mathrm{ev}_i^*(\omega_1\cdots\omega_r)\cap
        [\overline{\mathcal{M}}_{g,n}(X,\beta)]^{\mathrm{vir}}=0\quad(g\ge1,\ 1\le i\le n)}
\end{equation}
in homology, and likewise for the conjugates. The connected
descendant invariant and each positive-mode defect in positive
genus vanish if an input belongs to \(\mathcal J_r\). The same
holds when the \(r\) factors are distributed among the old
insertions.

In particular, on \emph{every smooth projective threefold},
\eqref{eq:slide-vanishing} holds. Corollary~\ref{cor:slide-tests}
therefore applies without any further vanishing hypothesis in
dimension three.
\end{theorem}

In odd dimension a two-form of maximal rank has a one-dimensional
kernel. A dominating family of null curves then leads to a
fibration on an open set. Its excess obstruction bundle is useful
even though this open set need not be proper.

\begin{lemma}[A family of null curves]\label{lem:slide-leaves}
Let \(X\) be smooth connected projective of dimension \(2r+1\)
with \(r\ge1\). Suppose \(\omega\in H^{2,0}(X)\) satisfies
\(\omega^r\ne0\) and an algebraic family of integral curves
tangent to its kernel at general smooth points sweeps out \(X\).
Then there are a nonempty Zariski open \(X^\circ\subset X\),
a smooth quasi-projective \(2r\)-fold \(B\) with a nondegenerate
two-form \(\sigma\), and a smooth projective morphism
\[
  p:X^\circ\longrightarrow B
\]
with connected fibers and \(\omega|_{X^\circ}=p^*\sigma\).
Every connected \(\omega\)-null map meeting \(X^\circ\) has image
in a single fiber. Here nullity means the contraction condition
in the proof of Lemma~\ref{lem:slide}.
\end{lemma}
\begin{proof}
Use the closure of the image of an irreducible dominating family
in the Hilbert scheme, taking the reduced integral image curves
as the objects parametrized. Such a parameter map is defined on
a dense open by taking the scheme-theoretic image of the generic
curve and spreading out after generic flatness. Shrink the
parameter space to a smooth integral open \(B\) over which the
curves are geometrically integral. Write \(U\subset B\times X\)
for the universal family. Replace \(U\) temporarily by its
normalization \(\widetilde U\). After further shrinking \(B\),
this is a smooth proper family of connected curves giving the
normalization on each fiber. Indeed the normalization of the
generic fiber is smooth in characteristic zero. Spread out its
finite birational morphism and shrink to smooth fibers and
fiberwise birationality.

Write \(\widetilde p:\widetilde U\to B\) for the projection and
\(e:\widetilde U\to X\) for evaluation. The contraction condition
holds generically and hence everywhere on this family. Thus
\(e^*\omega=\widetilde p^*\sigma\) for a two-form
\(\sigma\) on \(B\), by the horizontal form argument of
Lemma~\ref{lem:slide}. This descent is algebraic, since
\(\widetilde p_*\mathcal{O}_{\widetilde U}=\mathcal{O}_B\). By dominance and generic
smoothness \(e^*\omega^r\ne0\). Shrink \(B\) so that \(\sigma^r\)
is nonzero at every point. It follows that every point of every
such curve, including points under the branches of a singularity,
lies where \(\omega^r\ne0\).

On that locus the kernel is a regular holomorphic line field.
Locally its leaves are given by fixing \(2r\) transverse coordinates.
A branch of one of our curves has constant transverse coordinates
on the normalization, so its image germ is exactly the smooth
leaf germ. All branches through the same point give the same
germ. The reduced integral curves are therefore smooth. Two
curves meeting at any point have the same germ and hence coincide
as integral closed subvarieties of \(X\). The Hilbert parameters
are distinct for distinct curves. We can thus use \(U\) itself,
whose projection to \(B\) is smooth, and its evaluation to \(X\)
is injective on geometric points. This dominant quasi-finite
map is birational in characteristic zero. By Zariski's main
theorem and normality of \(X\), it is an open immersion.
In particular \(\dim B=2r\) and \(\sigma\) is nondegenerate.
The remaining assertion follows from uniqueness of the leaf germ
and closedness of each fiber curve in \(X\), applied successively
to the components of the connected domain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:slide-threefold}]
It suffices first to prove \eqref{eq:slide-product} with
\(\omega_1=\cdots=\omega_r=\omega\) and \(\omega^r\ne0\).
In degree zero use the excess calculation of
Proposition~\ref{prop:slide-cases} with the identity morphism.
Multiplication by the pulled-back form kills the Euler class in
cohomology before integration, so the argument gives the asserted
homology vanishing.

Assume \(\beta\ne0\). Let \(M=\overline{\mathcal{M}}_{g,n}(X,\beta)\) and \(N\) be
the closed locus of \(\omega\)-null maps. By
\cite[Theorem 5.1 and Proposition 6.4]{KiemLi}, there is a Chow
class \(\zeta\) on \(N\) whose pushforward is \([M]^{\mathrm{vir}}\).

First consider any integral cycle on \(N\) for which the
images of the maps lie in a fixed proper closed subset of \(X\).
Take a smooth generically finite cover as in Lemma~\ref{lem:slide}
and pass to the normalization of one nonconstant component of
the general domain. Such a component exists since \(\beta\ne0\).
Evaluation on this family has differential of rank at most
\(d-1\). At a general point its image contains a nonzero tangent
of the image curve in the kernel of \(\omega\). The restriction
of the form to this image space therefore has rank at most
\(d-2<2r\). Thus the pulled-back \(r\)-th power of the form is
zero on this family. Its descent to the base is zero, and the
node argument of Lemma~\ref{lem:slide} makes it zero at every
marked section. This proves the required annihilation on such
a cycle.

If the universal curve of \(N\) does not dominate \(X\), this
already proves the claim. Otherwise an irreducible family of
nonconstant component images dominates \(X\). To see this,
stratify into finitely many dual graphs, label the components
on covers and use the normalized components. Every point of a
contracted component has the same image as some point of a
nonconstant component, by connectedness. When \(d=2r\), including
\(d=2\), dominance is impossible because \(\omega\) is generically
nondegenerate. For \(d=2r+1\), taking reduced images of the
dominating family of nonconstant components gives the hypotheses
of Lemma~\ref{lem:slide-leaves}. Use its open \(X^\circ\to B\).

Shrink \(B\) further to a nonempty affine open with \(TB\)
trivial and replace \(X^\circ\) by its inverse image. Let
\(M^\circ\) be the open substack of maps with entire image in
\(X^\circ\), open by properness of the universal curve. All such
maps are vertical even in families over nonreduced bases.
Indeed the composite with \(p\) factors through the parameter
scheme since \(B\) is affine and the universal curve has
\(p_{\mathcal C*}\mathcal{O}_{\mathcal C}=\mathcal{O}\) universally.
As \(\omega=p^*\sigma\) on the open, the cosection is zero
there as a sheaf map. In particular \(M^\circ\subset N\) and
\(\zeta|_{M^\circ}=[M^\circ]^{\mathrm{vir}}\). The last equality follows
by restricting the pushforward identity to the open, where the
inclusion of the degeneracy locus is the identity. For a reduced
degeneracy locus we use the canonical identification of Chow
groups under reduction.

The comparison proving \eqref{eq:fiber-excess} works on this
open stack. It uses only the vertical factorization and the
obstruction theories, and requires no properness of the base.
With \(TB\) trivial of rank \(2r\), the excess Euler class is
\(\lambda_g^{2r}=0\) in rational Chow by Mumford's relation
\cite{Mum}. Consequently \(\zeta|_{M^\circ}=0\) in Chow.
By localization for Chow groups on \(N\), represent \(\zeta\)
by a cycle supported on \(N\setminus M^\circ\). Every null
map outside this open avoids \(X^\circ\) altogether, by the
last assertion of Lemma~\ref{lem:slide-leaves}. The preceding
proper-subset argument finishes the proof for \(\omega^r\).
Polarization gives arbitrary products by extracting the
coefficient of \(t_1\cdots t_r\) from
\((\sum t_i\omega_i)^r\) and dividing by \(r!\).
Conjugation of the homology identity gives its antiholomorphic
version.

For products distributed over the old marks of a connected map,
apply Lemma~\ref{lem:slide} one factor at a time to put them on
one mark. This proves the connected assertion. In a positive
mode, each linear term preserves these factors, as its column
multiplies a homogeneous input only by powers of \(c\) and
scalars. A connected cut vanishes by
Proposition~\ref{prop:cycle-slide}, using even a single one of
the factors and absorbing the others in the remaining insertions.
In a separating cut choose a vertex of positive genus. Keep its
own factors there. On the other vertex move all remaining factors
to the flag and use \eqref{eq:shift-diagonal} once for each factor
to transfer them to the chosen vertex. The shifted weight is still
polynomial. Term by term in the resulting diagonal, the chosen
vertex now carries all \(r\) factors, possibly distributed over
old marks and the flag. Its invariant vanishes by the connected
assertion. For \(d=3\) one has \(r=1\), giving the stated
consequence.
\end{proof}

\begin{corollary}[Adding one-forms]\label{cor:slide-oneplus}
Suppose \(d\ge3\). The homology, connected and positive-mode
vanishings of Theorem~\ref{thm:slide-threefold} also hold for
products of \(s\) holomorphic one-forms in \(K_\beta\) and \(t\)
holomorphic two-forms, and for their conjugates, whenever
\[
                     s+2t\ge d-1.
\]
In particular in even dimension one may replace one of the
two-forms there by a holomorphic one-form in \(K_\beta\).
\end{corollary}
\begin{proof}
Polarize in the two-forms and write the product as
\(\xi=\alpha_1\cdots\alpha_s\omega^t\). If \(t=0\), take
\(\omega=0\) and the whole map space as the null locus. Every
map in each effective summand has differential annihilated by
the \(\alpha_j\). On a family in the null locus the forms in
the product therefore all descend along normalized components,
as in Lemma~\ref{lem:slide}. For \(\beta=0\) use the same
excess calculation with the identity, since \(\xi\) has degree
at least two. For \(\beta\ne0\), on families confined to a
proper subset, evaluation on a nonconstant normalized component
has rank at most \(d-1\) and one direction in the image annihilates
every factor. The product on the family thus vanishes.

Only the case of a dominating family with \(\xi\ne0\) remains.
The nonzero kernel direction forces \(s+2t=d-1\). In the proof
of Lemma~\ref{lem:slide-leaves} descend all the factors to the
Hilbert parameter space and shrink so that their product is
nowhere zero. On this family the differential of the general
leaf annihilates every factor. Thus on a dense open of \(X\)
the bundle map
\[
 TX\longrightarrow\Omega_X^1\oplus\mathcal{O}_X^{\oplus s},\qquad
 v\longmapsto(\iota_v\omega,\alpha_1(v),\ldots,\alpha_s(v))
\]
has nontrivial kernel. Its rank is at most \(d-1\) everywhere
by closedness of the rank condition. Wherever \(\xi\ne0\), the
kernel lies in the annihilator line of this nonzero \((d-1)\)-form,
so it is exactly that line. The leaf argument yields a smooth
projective fibration on an open over a base of dimension \(d-1\).
Every null map of the specified class meeting that open has
image in one fiber, since its differential annihilates every
factor. The two-form \(\omega\) itself descends to the base.
Shrinking again to a trivial tangent bundle gives excess
\(\pm\lambda_g^{d-1}=0\), as \(d\ge3\). Localization finishes
the homology proof. Apply the argument also to every effective
summand, using \(K_\beta\subset K_{\beta'}\). The same transfer
of factors proves the connected and mode statements, with odd
scalars at the one-forms as in Proposition~\ref{prop:cycle-slide}.
\end{proof}

\section{Which comparisons are still needed}\label{sec:residual}
We now specify precisely which lists reach the geometric
argument. Everything in this section uses the ordinary virtual
class and the preceding reductions. In particular we have not
used Inputs I--III. Work first with a fixed connected \(X\).

\subsection{Degree zero by comparison with the plane}
\begin{proposition}[The constant sector]\label{prop:constant-all}
For every smooth projective target, all the Virasoro equations
hold in degree zero.
\end{proposition}
\begin{proof}
We use a Chern-root calculation. For a reduction using two tests
see \cite[Theorem 15.4]{GV}. Here the virtual-dimension bound
leaves just one test target. Use the genus-zero theorem, the point
and curve theorems \cite{Get,OP}, and
Corollary~\ref{cor:nonpositive} when \(g=1\) or when
\(g\ge2,\ d\ge3\). This leaves only \(d=2,\ g\ge2\).
Write \(c=c_1(TX)\). For homogeneous old labels let
\(P_0=\sum_i p_i=\sum_i q_i\), as required by
\eqref{eq:weight}. If \(P_0>1\), the defect vanishes.
For \(P_0\le1\) we have
\begin{equation}\label{eq:plane}
 R^X_{k,g,0}(S)=
    \frac{\int_X c^{2-P_0}x_1\cdots x_n}{3^{\,2-P_0}}\,
    R^{\mathbb{P}^2}_{k,g,0}\big((\tau_{a_i}(H^{p_i}))_{i=1}^n\big),
        \qquad k\ge1 ,
\end{equation}
where \(H\) is the hyperplane class. The established
case for \(\mathbb{P}^2\) \cite{Tel,CGT} then proves the assertion.

At a stable vertex of genus \(h\) with \(l\) flags and
markings, the space of constant maps is
\(X\times\overline{\mathcal{M}}_{h,l}\). All evaluations are the same projection.
Applying \eqref{eq:family-roots} to the identity of \(X\)
gives the following Euler multipliers, with pullbacks understood,
\[
 E_0=1,\qquad E_1=c_2(TX)-\lambda_1 c,\qquad
 E_h=-\lambda_h\lambda_{h-1}c+
                   \lambda_h\lambda_{h-2}c^2 \quad(h\ge2).
\]
Every single derivative therefore contains at least one \(c\)
and depends on the target only through a power of \(c\), the
ordered product of the old labels, and the first Hodge indices
in \eqref{eq:columns}. A connected cut has genus \(g-1\ge1\),
so its two equal evaluations carry a positive-degree Chern
factor from the multiplier. Lemma~\ref{lem:weight-translate}
annihilates every weighted contraction.

For a separating cut expand both multipliers. On the first
copy of \(X\) let \(A\) denote the product of its labels,
the target factor of its Euler term and the extra \(c^j\)
of \eqref{eq:hessian}.
Let \(B'\) be the corresponding product on the other copy.
In the integral against \(\Delta_P\), only the first index
\(2-p(A)\) can pair with \(A\). Hence the contraction is
\[
          P(2-p(A))\int_X A B' .
\]
This follows by factoring out the scalar on the contributing
summands and then using the ordinary diagonal. Use total-even
labels with separate exterior parameters. Restoring their
original order gives the ordered product \(x_1\cdots x_n\)
with exactly the sign for distributing the old labels. A term
with \(c_2(TX)\) would have to come from a genus-one vertex.
Its other vertex would also have positive genus, so the term
is zero by dimension. Every surviving product thus contains
a positive power of \(c\).

It follows that \(P_0\le1\) is necessary and every contribution
has the common target integral \(\int_X c^{2-P_0}x_1\cdots x_n\).
Its scalar involves only curve integrals, \(g,k\), the levels
\(a_i\) and the first indices \(p_i\). These data stay fixed
upon replacing \(x_i\) by \(H^{p_i}\) on \(\mathbb{P}^2\), where the
common target integral is \(3^{2-P_0}\). This proves
\eqref{eq:plane}, including odd labels, without division by
a possibly vanishing intersection number on \(X\).
\end{proof}

\subsection{The order of the reductions}
For each \(g\ge1\) and effective \(\beta\), define a subset
\(\mathcal R_X(g,\beta)\) of \(\mathcal C(g,\beta)\) as follows.
All operations on lists use a Hodge basis adapted to
\(\overline{K_\beta}\) and to the homogeneous ideal
\(\mathcal J_{\lfloor d/2\rfloor}\) when \(d\ge2\).
The order of the operations matters.
\begin{enumerate}
\item Start with the lists \(\mathcal S_1,\mathcal S_2\) of
Theorem~\ref{prop:tests}. Omit a list with a primary entry in
\(H^{0,2}(X)\) or \(\overline{K_\beta}\). In genus one also omit
every list with an entry of positive descendant level.
\item Retain the surviving mode-two lists. For each surviving
mode-one list \(S\), add \((\tau_0(\mathbf{1}),S)\) and all the
lowered lists \(S_i^-\) of Corollary~\ref{cor:cubic-tests}.
Do not repeat the primary omissions in step 1 after lowering.
\item Remove lists whose mode-two coefficient vanishes by
Theorem~\ref{thm:slide-threefold} or
Corollary~\ref{cor:slide-oneplus}. This includes products
distributed among several entries. In a vertical class one may
also remove a list with a factor pulled back from \(H^{2,0}(B)\)
or \(H^{0,2}(B)\) under a smooth projective fibration. Indeed
Proposition~\ref{prop:slide-cases} applies to every summand of
that class. The proof of Theorem~\ref{thm:slide-ideal} moves
the chosen factor across any separating cut.
\item Take the empty set for \(d\le1\), \(\beta=0\), or
\(v\le0\). In genus at least two take the empty set for the
vertical classes of Theorem~\ref{thm:any-family}.
For holomorphic symplectic bases, Corollary~\ref{cor:family-abelian}
also removes all nonvertical classes in every positive genus, since
positive base degree forces a zero vertex even after any cut.
\end{enumerate}
In the last step and below, it suffices to use any known
presentations of \(X\) as a fibration. The proof does not
require a classification of all such presentations.

For genus one and the vertical classes in the following table,
write \(i:Y\hookrightarrow X\) for the inclusion of a fiber.
In each row the mode-two coefficient on a list \(S\) equals
\begin{equation}\label{eq:residual-transfer}
   \chi(B)\sum_{\substack{\gamma\ \mathrm{effective}\\i_*\gamma=\beta}}
                R^Y_{2,1,\gamma}(i^*S).
\end{equation}
Here \(\gamma\) ranges over effective integral curve classes on \(Y\),
including zero when \(\beta=0\). If \(H\) is ample on \(X\), then
\(i^*H\) is ample on \(Y\) and
\((i^*H)\cdot\gamma=H\cdot\beta\).
The bounded-degree argument in the proof of
Proposition~\ref{prop:lp}, applied to \(Y\), proves finiteness
even when \(i_*\) has a kernel.
\begin{center}
\small
\begin{tabular}{@{}p{.60\linewidth}p{.33\linewidth}@{}}
\hline
\noalign{\vskip 1.25pt}
Presentation of \(X\) & Formula used\\[.55pt]
\hline
\noalign{\vskip 1.25pt}
\(Y\times B\), with \(\dim B>0\) &
Theorem~\ref{thm:transfer-all}\\[4.8pt]
\raggedright Smooth projective fibration over a holomorphic
symplectic \(B\) of positive dimension or a surface with
rationally zero \(c_1\) &
Corollary~\ref{cor:family-abelian}\\[4.8pt]
\raggedright Smooth projective fibration with \(m=\dim B\ge2\),
\(c_{m-1}(TB)=0\) rationally and finite monodromy
on \(H^*(Y,\mathbb{C})\) &
Corollary~\ref{cor:family-top}\\[.55pt]
\hline
\end{tabular}
\end{center}
All fibrations here have connected fibers and smooth connected
projective base. For fixed \(X\) remove the list if \(\chi(B)=0\),
if one of its restricted entries is zero, or if the fiber
coefficients in \eqref{eq:residual-transfer} have already been
proved zero independently. This completes the definition of
\(\mathcal R_X\).

For the assertion over \emph{all} smooth projective targets,
define \(\mathcal R_X^\downarrow(g,\beta)\) by also removing
\emph{every} genus-one vertical list in the table. For a
holomorphic symplectic base this leaves no tests on \(X\)
in any genus. The justification
is induction on target dimension. The quantum product of
\(Y\) is unrestricted.

\begin{theorem}[Residual tests]\label{thm:residual}
For a fixed \(X\), the full system \eqref{eq:main} is equivalent
to \eqref{eq:goal} on \(\mathcal R_X(g,\beta)\) for all
\(g,\beta\). For the assertion on all targets it is equivalent
to the family of equalities
\begin{equation}\label{eq:residual-goal}
       J=\sum_i T_i-\tfrac12 B_2\qquad
        (S\in\mathcal R_X^\downarrow(g,\beta))
\end{equation}
on all smooth connected projective targets. The bounds of
Theorem B continue to hold. In genus one all entries of the
final lists are primary.
\end{theorem}

\begin{proof}
Necessity follows from Proposition~\ref{prop:target}. For
sufficiency at a fixed target, suppose that one of modes one
and two fails. Choose the genus, ample degree and mode in
the order of Theorem~\ref{prop:tests}. Work in a failing class
of this degree with that mode \(k\). Choose a coefficient in
the lowest nonzero Taylor part. It belongs to \(\mathcal S_k\).
Since \(r_{k-1}=0\), \eqref{eq:slide-primary} excludes the two
types of primaries in step 1. Its lowering terms have fewer
entries, and a lone such primary is excluded by bidegree.
In genus one Lemma~\ref{lem:horizontal} excludes a positive
level by the same minimality. These arguments apply to the
chosen coefficient before invoking string.

If \(k=2\) this coefficient itself is tested. If \(k=1\) then
\[
  3r_1(S)=r_2(\tau_0(\mathbf{1}),S)-\sum_{i:a_i>0}r_2(S_i^-).
\]
Each coefficient on the right is either retained or has been
proved zero by steps 3 and 4 or by \eqref{eq:residual-transfer}.
This is why a newly lowered primary cannot simply be deleted by
step 1. The cases of dimension zero and one use \cite{Get,OP},
and degree zero uses Proposition~\ref{prop:constant-all}.
Thus either choice of \(k\) contradicts the assumed equalities.
The bracket gives all higher modes. When \(g=1\), there are no
lowering terms and the new unit is primary.

For the simultaneous assertion, induct on \(d\), beginning with
the point. Assume the smaller system \eqref{eq:residual-goal}
on every target. By induction \eqref{eq:main} holds for every
fiber in the table, since \(\dim Y=d-m<d\). Consequently the
sum in \eqref{eq:residual-transfer} vanishes for every restricted
list, whether or not that list is a test on the fiber. No
division by \(\chi(B)\), inversion of \(i_\#\), or comparison
of ample degrees on different targets is needed. This restores
the omitted equations on \(\mathcal R_X\) at dimension \(d\).
Apply the fixed-target assertion and combine components as in
Section~\ref{sec:operators}.
\end{proof}

\begin{example}[A strict reduction]
Let \(X=\mathbb{P}^2\), \(g=1\), and let \(\beta\) be the line class.
Here \(v=3\). The original mode-two set allows
\(\tau_1(H)\), of weight one. Step 1 removes it. The initial
mode-two lists now consist of \(\tau_0(H^2)\) alone. The initial
mode-one lists consist of two copies of \(\tau_0(H^2)\), so the
only extra cubic list adds a primary unit to this pair. This
illustrates the change of tests before using any separate
toric or semisimple result. On \(X\times\mathbb{P}^3\) in the
corresponding vertical degree, \eqref{eq:residual-transfer}
has multiplier four. The simultaneous assertion requires no
second comparison on that product.
\end{example}

\subsection{A residual test in virtual dimension one}
For a Hodge--Tate target with \(v=1\) outside the preceding
omissions, the only cubic test is
\(r_2(\tau_0(\mathbf{1}))=3r_1(\varnothing)\). Writing \(s=(3-d)/2\),
the required equality is
\begin{equation}\label{eq:last-number}
\begin{aligned}
 &\int_{[\overline{\mathcal{M}}_{g,1}(X,\beta)]^{\mathrm{vir}}}
      (\mathrm{ev}^*c+s\psi)(\mathrm{ev}^*c+(s+1)\psi)\\
 &\qquad=\frac12\sum_R\sum_\alpha
       (-1)^{|\gamma_\alpha|}b_\alpha(1-b_\alpha)
                \int_{[R]^{\mathrm{vir}}}\mathrm{ev}_+^*\gamma_\alpha\,\mathrm{ev}_-^*\gamma^\alpha .
\end{aligned}
\end{equation}
Only the two flags occur on the cut spaces. This is
\eqref{eq:columns} and \eqref{eq:hessian} for \(k=1\).
For larger \(v\) the reduction retains additional lists.

Appendix~\ref{sec:fullgraph} gives universal relations from
the entire degree-one graph space. Appendix~\ref{sec:perturb}
exhibits cycles for which these polynomiality tests, the
specified splitting and forgetting formulas, and the marked
Liu--Pandharipande identities all persist, while the left side
of \eqref{eq:last-number} changes by \(2gt\) and the right side
stays fixed. These modified cycles are not asserted to come
from a Gromov--Witten obstruction theory. The example separates
the information supplied by those identities from the remaining
geometric question for the genuine virtual class.

We now prove the comparison for every list satisfying
\eqref{eq:weight} in positive genus and mode two. The direct
proof of Theorem~A uses this full statement. The recursive
proof needs it only on the lists in \eqref{eq:residual-goal}.

\section{Determinants, integration and division}\label{sec:inputs}

We state three technical results used on the original curve.
Here \(w=e^t\) is the diagonal weight. The three results control
the passage from the corrected cubic to the ordered cut.
\begin{enumerate}
\item A determinant converts a Koszul class into a class in a
dualizing line. Its value on a fiber is computed by appending rows.
\item A finite counit sends the result to the ambient space.
The composition law in \eqref{eq:compositepair} is needed on the
whole trace domain. On ambient insertions the numerical assertion
is the passage from \eqref{eq:conormalgamma} to \eqref{eq:traceproved}.
\item The zero of the logarithmic velocity at a node contributes
one inverse factor for each branch. This is an equality of maps
before taking cohomology.
\end{enumerate}
Proposition~\ref{prop:order} handles descent of the third formula.
Appendix~\ref{app:linear} proves Input I,
Appendices~\ref{app:trace} and~\ref{app:ambient} prove Input II,
and Appendix~\ref{app:cartier} proves Input III.
The application uses quotient lines that extend to the ambient space.
Section~\ref{sec:division-intrinsic} treats lines defined only
on the corresponding divisors.

\subsection{Conventions}
Use the derived stack of stable maps, with its ordinary obstruction
theory on truncation \cite{STV,BF}. Fiber products, restrictions and
kernels of complexes in the next sections are derived. For a perfect
complex \(U\) put
\[
 \mathcal{A}^j(U)=\operatorname{Sym}^j(U^\vee[1]),\qquad
 \mathcal{A}(U)=\bigoplus_{j\ge0}\mathcal{A}^j(U),\qquad
 \mathcal{K}(U)=(\det U)^\vee[\operatorname{rk} U].
\]
The integer \(j\) is the exterior weight. A class of type \((p,q)\)
has cohomological degree \(q-p\) in weight \(p\). On ordinary
Hodge representatives of bidegrees \((p,q),(p',q')\) the shifted
product inserts \((-1)^{qp'}\) before the ordered cup and wedge
products. The comparison from shifted type \((p,q)\) to the associated graded
of complex de Rham cohomology uses
\((2\pi\sqrt{-1})^{-p}(-1)^{pq+p}\).
The parity is \(p+q\) modulo two. Write \(\mathbb{H}\) for hypercohomology.

\begin{inputi}[Determinants of sections]
For \(U\) of Tor amplitude in \([0,1]\) and nonnegative rank,
a section \(u\) and the zero section \(o\) of \(\mathbb V(U)=\operatorname{Spec}\operatorname{Sym} U^\vee\),
there are natural maps
\begin{equation}\label{eq:eps}
  \epsilon_{U,u}\colon K(U,u)=u^*o_*\mathcal{O}\longrightarrow\mathcal{K}(U).
\end{equation}
They commute with base change and direct sums. They are equivariant
for simultaneous scaling of the section and the Koszul generators,
with output of weight \(\operatorname{rk} U\). At \(u=0\) the
source is \(\mathcal{A}(U)\), and only exterior weight \(\operatorname{rk} U\) contributes.
Write \(\epsilon_U\) for this component. For \(F=\operatorname{fib}(U\to B)\),
\(B\) a bundle with \(\operatorname{rk} B\le \operatorname{rk} U\), its value on forms from \(U\) is obtained by appending
the shifted equations \(B^\vee\to U^\vee\) in exterior product,
including their dual determinant, and applying \(\epsilon_U\).
\end{inputi}

Lemmas~\ref{lem:unit} and~\ref{lem:append} prove Input~I by
change of rings and descent on universal presentation charts
before pullback to a possibly nonreduced base.
For a two-term presentation \(U=[U^0\to U^1]\) the Koszul algebra
has the odd generators \((U^0)^\vee[1]\) and the even generators
\((U^1)^\vee[2]\), with differential contracted by \(u\).
The map in \eqref{eq:eps} is the pullback of a map on the
linear space given by the unit of \eqref{eq:unit}.
At zero the formula on input rows from \((U^0)^\vee\) is the
determinant of the differential with those rows appended.

\begin{inputii}[Integration and trace]
Suppose \(Y\) is a proper quasi-smooth derived Deligne--Mumford
stack with a finite representable quasi-smooth presentation
\(i:Y\to P_0\) unramified on truncations. The ambient stack is
smooth, proper, a Deligne--Mumford quotient with projective coarse
space and the resolution property. There is a presentation-independent
trace on \(\mathbb{H}^0(Y,\mathcal{K}(T_Y))\). It commutes with the counits
of finite representable quasi-smooth morphisms unramified on
truncations, including finite \'etale transfers. The finite counits
commute with composition and derived base change.

If \(i\) is a closed immersion, \(n=\operatorname{vdim} Y\ge0\), and \(\xi\)
is an ambient class of total type \((n,n)\), then
\begin{equation}\label{eq:trace}
          \operatorname{Tr}_Y\epsilon_{T_Y}(i^*\xi)
                  =\int_{[Y]^{\mathrm{vir}}}i^*\xi .
\end{equation}
For stack targets \(P_0\) the normalization is
\eqref{eq:covertrace}. On the left, pullback uses \(i^*\Omega_{P_0}\to\mathbb{L}_Y\). On the
right we use ordinary pullback to the truncation. For the numerical
uses of this formula the stable-map spaces and their products
admit closed presentations extending every evaluation and
cotangent line.
\end{inputii}

\begin{proof}[Proof of Input II]
Appendix~\ref{app:trace} constructs the relative counit by
\eqref{eq:finitecounit} and proves its composition law in
\eqref{eq:compositepair}. For two presentations, take their
product map and factor it through either graph. The graph
counit integrates to one on the extra smooth factor, as
proved after \eqref{eq:pres}. This gives a single functional
on the entire dualizing complex. In particular, for a finite
map as in the statement we can compute the trace of its source
using its composite with a presentation of the target.

For a closed presentation put \(X_0=t_0Y\), let \(C\) be
the normal cone of \(X_0\) in \(P_0\), and write \(N\) for the
restriction of the derived normal bundle to \(X_0\).
By Lemma~\ref{lem:append} the trace of an ambient insertion
is its pairing with the class \(\gamma_i\) of
\eqref{eq:conormalgamma}. Proposition~\ref{prop:coneres} and
finite flat descent by \eqref{eq:covertrace} identify
\[
 \gamma_i\cap[P_0]=\operatorname{cl}\big((i_0)_*0_N^![C]\big),
             \qquad i_0:X_0\longrightarrow P_0 .
\]
The zero-section pullback gives the virtual class of the
induced obstruction theory \cite{BF,STV}. Pairing with \(\xi\)
gives \eqref{eq:traceproved}, hence \eqref{eq:trace}, also
for products with nonalgebraic factors. The last assertion
is Proposition~\ref{prop:ambient}.
\end{proof}

The distinction between the two parts will matter at a node.
We first change presentation on the matched cut, where the
functional is applied to a section of the dualizing complex.
Only after passing to the space before matching do we evaluate
an ambient cohomology class.

\begin{inputiii}[One or two Cartier equations]
Let \(Y\) be quasi-smooth, quasi-compact and quasi-separated
of finite type, with finite cohomological dimension for
quasi-coherent complexes. Let \(i_j:Y_j\to Y\) be
one or two labelled derived Cartier divisors with normals \(N_j\)
and derived intersection \(i:Z\to Y\). Given \(U,u\) as in
Input I of rank at least the number of divisors, and maps
\(U|_{Y_j}\to B_j\) to lines extending to \(Y\), put
\begin{align*}
 U^{\log}&=\operatorname{fib}\bigl(U\to\textstyle\bigoplus_j i_{j*} B_j\bigr),
 &F&=\operatorname{fib}\bigl(U|_Z\to\textstyle\bigoplus_j B_j|_Z\bigr),\\
 M_j&=B_jN_j^\vee,
 &\textstyle\bigoplus_j M_j|_Z&\longrightarrow U^{\log}|_Z
                                     \longrightarrow F .
\end{align*}
In the last row the third arrow is
\(F\to\bigoplus_j M_j|_Z[1]\).
Suppose \(u\) lifts to \(U^{\log}\) and its image in \(F\) has a
specified nullhomotopy. The lift and nullhomotopy give components
\(\nu_j\) in \(M_j\). Write \(e_j=\nu_j+\kappa_j\), with
\(\kappa_j\) the negative of the forward connecting map in the
\(j\)-th direction, viewed as a form. Suppose the \(\nu_j\)
trivialize their lines and there are no other zeros
near \(Z\). Then restriction identifies \(K(U,u)\) near \(Z\) with
\(i_*K(F,0)\), and the contribution of \(Z\) to \(\epsilon_{U,u}\) is
\begin{equation}\label{eq:cartier}
      \operatorname{counit}_i\circ i_*
          \left(\epsilon_F\left(\frac{\,\cdot\,|_Z}{\prod_j e_j}\right)\right).
\end{equation}
This holds as a map, with the determinant lines from the triangle,
and is compatible with derived base change and perfect coefficients.
\end{inputiii}

The proof is in Appendix~\ref{app:cartier}. It treats both
equations together, using the universal equations \(q_jv_j=0\).
For the single line \(q\nu\) with \(\nu\) a unit, the map from
the Cartier resolution takes its odd generator to the Koszul
generator divided by \(\nu\). This fixes the orientation of
\eqref{eq:cartier}. The full resolution is retained even when
\(q\) vanishes after base change.

\subsection{Why the two evaluations agree}

We recall the scaling and matching arguments, specifying the line
twists and the domain of the trace.

\begin{lemma}[Determinant scaling]\label{lem:scalar}
Let \(L\) be a line bundle, \(u:L\to D\), \(E=\operatorname{cofib}(u)\), and
\(N=\operatorname{rk} D\ge0\), with \(D\) as in Input I. Denote by \(a\) the
linear coordinate from \(E\to L[1]\) in a frame of \(L\).
On \(\mathcal{A}^N(E)\) one has
\begin{equation}\label{eq:scalar}
 \epsilon_D\circ\left.\vphantom{\big|}\right|_{a=0}
 =(\epsilon_{D\otimes L^\vee,u}\otimes L^{-N})
                          \circ\left.\vphantom{\big|}\right|_{a=1}.
\end{equation}
\end{lemma}
\begin{proof}
Twist by \(L^\vee\) to make the source trivial. Consider the
section \(au\) over the affine line with coordinate \(a\). Its
Koszul algebra, pushed down to the base, is \(\mathcal{A}(E)\). Indeed,
dualizing the triangle adds one generator \(a\) of cohomological
degree zero and exterior weight one. Its weight \(N\) complex is
\[
             \bigoplus_{j=0}^N a^{N-j}\mathcal{A}^j(D)
\]
with the additional differential given by contraction with \(au\).
The target of the determinant map is \(\mathcal{K}(D)[a]\).
The determinant already has weight \(N\). Equivariance leaves
only constants in \(a\), so the two evaluations agree. Undoing
the twist gives the factor \(L^{j-N}\) on the \(j\)-th summand
and \(L^{-N}\) on the right of \eqref{eq:scalar}. In particular
the evaluation at one has an intrinsic meaning.
\end{proof}

\subsection{How the diagonal acquires its weight}
\begin{lemma}[Weighted matching]\label{lem:match}
Put \(P_\pm=\mathrm{d}\mathrm{ev}_\pm\). For any cut \(R\) of Section~\ref{sec:cubic}
let
\[
 Z=R\times^{\mathbf R}_{X^2}X,\qquad
 U_w=\operatorname{fib}\bigl(T_R|_Z\xrightarrow{wP_+-P_-}\mathrm{ev}^*TX\bigr),
 \qquad w=\exp t .
\]
Here \(\mathrm{ev}\) is the common evaluation on \(Z\). Use the fiber
triangles to identify \(\det U_w\) with \(\det U_1=\det T_Z\).
For a product \(\theta\) of the stated insertions on \(R\) of
type \((l,l)\), \(l=\operatorname{vdim} R-d\), one has coefficientwise
\begin{equation}\label{eq:match}
 \operatorname{Tr}_Z\epsilon_{U_w}(\theta|_Z)
    =\int_{[R]^{\mathrm{vir}}}\theta\,(\mathrm{ev}_+,\mathrm{ev}_-)^*\Delta_X(w).
\end{equation}
Forms on the left are pulled back by \(U_w\to T_R|_Z\).
\end{lemma}
\begin{proof}
The diagonal in \(X^2\) has conormal map
\(\xi\mapsto(\xi,-\xi)\). Taking the top exterior power with
the dual determinant and applying the immersion counit gives
the diagonal class. Indeed, pairing the result with an arbitrary
complementary class on \(X^2\) gives its integral on \(X\)
by Inputs I and II for the diagonal. Poincar\'e duality then
determines the class. Now use the splitting
\[
 \Omega^d_{X\times X}=
    \bigoplus_{p=0}^d\Omega^p_X\boxtimes\Omega^{d-p}_X ,
 \qquad
 \bigwedge^d(w\mathrm{id}\oplus\mathrm{id})\big|_{(p,d-p)}=w^p\mathrm{id} .
\]
After the counit this changes \(\Delta_X(1)\) to \(\Delta_X(w)\).
Before the counit it changes the conormal map
\[
             (\xi,-\xi)\longmapsto(w\xi,-\xi).
\]
The projection formula identifies these operations. The sign
of each summand remains the sign of the original diagonal.

Base change this counit diagram by the evaluation pair. The new
conormal map followed by the map to \(\mathbb{L}_R|_Z\) is dual to
\(wP_+-P_-\). Appending the equations by Input I and composing
the two counits by Input II gives
\[
 \operatorname{Tr}_Z\epsilon_{U_w}(\theta|_Z)=
 \operatorname{Tr}_R\epsilon_{T_R}\bigl(\theta\,(\mathrm{ev}_+,\mathrm{ev}_-)^*\Delta_X(w)\bigr).
\]
Here \eqref{eq:compositepair} and the change of presentation in
Appendix~\ref{app:trace} apply on all of \(\mathbb{H}^0(Z,\mathcal{K}(T_Z))\).
We use \eqref{eq:traceproved} only now, on \(R\), where the
insertions extend to the ambient presentation by
Proposition~\ref{prop:ambient}. This distinction is essential
because \(U_w\) need not be the tangent complex of a deformation
of \(Z\).
\end{proof}

For instance, take \(R=X\) and both evaluations equal to the identity.
The right side for \(\theta=1\) is
\(\sum_{p,q}(-1)^{p+q}h^{p,q}(X)w^p\). For \(\mathbb{P}^1\) it is
\(1+w\). Even at \(w=1\) the derived self-intersection is essential.

\subsection{Integration on the original domain}
\label{sec:curve-trace}
\begin{lemma}\label{lem:curve-trace}
The original universal curve \(\pi:\mathcal C\to M\) admits
a presentation for Input II extending all the old insertions,
the class \(c_1(\omega_\pi)\), the section classes and the
universal map. For \(r=\operatorname{vdim} M\ge2\) and \(\Gamma\) of bidegree
\((r-2,r-2)\), one has
\begin{equation}\label{eq:curve-number}
 \operatorname{Tr}_{\mathcal C}\epsilon_{T_{\mathcal C}}
      \big(\pi^*\Gamma\,(A^3-AK^2)\big)
    =\int_{[M]^{\mathrm{vir}}}\Gamma\,\pi_*(A^3-AK^2)
    =J-\sum_i T_i .
\end{equation}
\end{lemma}
\begin{proof}
Choose \(M\hookrightarrow P_0\) as in
Proposition~\ref{prop:ambient}. The bundle \(V\) of sections
of the relatively very ample line in that proof extends to
\(\bar V\) on \(P_0\), by the representation of the factor
framing \(V\). The complete linear system gives the immersion
\[
  \mathcal C\hookrightarrow\mathbb{P}_M(V^\vee)
       \hookrightarrow \mathbb{P}_{P_0}(\bar V^\vee)
\]
using projective bundles of lines. It is closed on truncations
and quasi-smooth by the cotangent triangle, since \(\pi\)
is nodal and the projective bundle is relatively smooth.
The ambient stack is again a smooth proper quotient with
the resolution property and projective coarse space. Indeed
on the quotient atlas one has an equivariant projective
bundle. A sufficiently divisible positive power of its
tautological polarization descends to the coarse space by
boundedness of stabilizers. Relative ampleness there can be
checked on finite quotient charts. Tensor with an ample line
from the coarse space of \(P_0\).

Adjoin the graph of \(f:\mathcal C\to X\). To extend the
remaining line classes take an ample line pulled back from
the projective coarse space of the ambient stack, and denote
its restriction by \(H\). On the truncation this comes from
an ample line on the coarse space of the curve, since the
induced map of coarse spaces is finite. For \(B=\omega_\pi\)
or \(B=\mathcal{O}(s_i)\) some power \(B^a\) on the truncation
descends to that space. For \(m\gg0\) the generating sections
of \(B^a H^m\) and \(H^m\) on the truncation lift by the
argument of \eqref{eq:ambient-lift}. Adjoin the graphs of both
projective maps. The difference of the hyperplane classes
divided by \(a\) extends \(c_1(B)\). The old insertions extend
by projection to \(P_0\).

Now apply \eqref{eq:trace}. The identity
\([\mathcal C]^{\mathrm{vir}}=\pi^*[M]^{\mathrm{vir}}\) uses ordinary flat
pullback on truncations. Indeed composition of the
quasi-smooth Gysin maps gives the relative pullback by
\cite[\S\S3.2--3.3]{Kh}. On an integral cycle of dimension
\(b\) in the base this is the flat pullback on the relative
smooth locus. The complement is finite over that cycle and
supports no class in dimension \(b+1\), so localization gives
equality everywhere.
The projection formula and \eqref{eq:LW} give the assertion.
\end{proof}

In particular, for the finite maps from an ordered node to
\(\mathcal C\) and to the cut space \(R\) we can compose
either map with a closed presentation of its target.
The two resulting traces on the node agree on its full
dualizing complex by Input II. This avoids a separate
comparison of a relative residue trace with a finite trace.

\section{Principal parts on the original universal curve}\label{sec:move}

We work on the universal curve \(\pi:\mathcal C\to M\) of the
\emph{old} maps. Its center \(p\) can be a node or an old
section. There is no stabilization at \(p\). We construct a
family of lines using all principal parts of order at most three
subject to the finite condition below. This lets us classify
covariant cubics in a single Atiyah field. For the comparison
we use a cubic supported on a length-four quotient of the
parameter algebra. Its evaluations give the corrected insertion
of \eqref{eq:LW} and a sum over nodes.

Fix a list of bidegree \eqref{eq:weight} in mode two.
Write \(r=\operatorname{vdim} M\), \(N=r+1=\operatorname{vdim}\mathcal C\),
\(\delta=d-1\), \(s=1-\delta/2\),
\(\ell_i=p_i+a_i\), \(d_i=\ell_i-1\).
Thus \(\sum_i\ell_i=r-2=N-3\) and \(N\ge3\).
Put
\[
 \omega=\omega_\pi,\quad K=c_1(\omega),\qquad
 L=f^*\det TX\otimes\mathcal{O}_{\mathcal C}(-\textstyle\sum_i d_i s_i),
 \qquad \Lambda=L\otimes\omega .
\]
The shift by the sections is the one in \eqref{eq:LW}.
We recall the deformation complex and the rows at the old
markings. The finite
family in Sections~\ref{sec:principal-space}
and~\ref{sec:principal-node} uses only the relative curve.

\subsection{The relative symbol}

Put \(D=T_{\mathcal C/M}\), \(N_i=s_i^*D\). On the universal curve use
\[
 V=f^*TX\oplus\bigoplus_i s_{i*}N_i,\qquad
 \mathcal N=\operatorname{cofib}\bigl(D\xrightarrow{(\mathrm{d} f,-\mathrm{res})}V\bigr)
   \simeq\operatorname{cofib}\bigl(D(-\textstyle\sum s_i)\to f^*TX\bigr).
\]
The two presentations agree by taking the fiber of restriction
to the sections. The absolute differential of \(f\) and the
negatives of the normal projections along the sections extend
the first arrow to \(T_{\mathcal C}\to V\), hence induce a map
\(\pi^*T_M\to\mathcal N\). Its adjoint identifies
\(T_M\simeq R\pi_*\mathcal N\). Indeed, over the stack of
unmarked prestable curves it is the identity on the relative
deformation complex \(R\pi_*f^*TX\oplus\bigoplus_i N_i\).
On the quotient it is the Kodaira--Spencer isomorphism to
\(R\pi_*D[1]\), by the deformation theory of nodal curves
\cite{STV}. In particular the composite with
\(\mathcal N\to D[1]\) is the boundary of the tangent triangle
for \(\pi\).

Let \(\mathcal H=\operatorname{At}_{\mathcal C/M}(L)\)
denote the relative Atiyah complex, the fiber of the differential
\(D\to\mathcal{O}[1]\) of the classifying map of \(L\). We use
\begin{equation}\label{eq:pp-symbol}
       \theta:\mathcal N\longrightarrow\mathcal H[1],
       \qquad
       \mathcal H[1]\longrightarrow D[1] .
\end{equation}
Their composite is the symbol just described. To construct
\(\theta\), map \(V\) to \(\mathcal{O}[1]\) by the differential of
\(\det TX\) and by \(d_i\) times the boundary for
\(\mathcal{O}(s_i)\) on \(s_{i*}N_i\). The latter is obtained from
the morphism to \([\mathbb A^1/\mathbb G_m]\) classifying the
divisor by forgetting its section. The pulled-back tangent of
this quotient is \([\mathcal{O}\to\mathcal{O}(s_i)]\simeq s_{i*}N_i\).
The composite from \(T_{\mathcal C}\) thus classifies \(L\),
including the minus sign at every mark. Taking fibers over
\(\mathcal{O}[1]\) leaves the same cofiber \(\mathcal N\) for the
relative arrow. Its boundary is \(\theta\). This also identifies
\(\theta\) on \(\pi^*T_M\) with the Kodaira--Spencer map of the
pair \((\mathcal C,L)\).

\subsection{A finite family of principal parts}\label{sec:principal-space}

Use an auxiliary coordinate \(z\) with origin the smooth center \(p\).
A principal part of order at most three and its pairing with
regular differentials are
\begin{equation}\label{eq:principal-space}
 U(z)=\frac{u_1}z+\frac{u_2}{z^2}+\frac{u_3}{z^3},\qquad
 D_z f=\operatorname{Res}_{z=0} U(z)\,\mathrm{d} f(z)=\sum_{j=1}^3 j u_j[z^j]f .
\end{equation}
The same letter \(D\) without a coordinate subscript denotes
the tangent complex. For \(z'=F(z)\) the new principal part
\(\widetilde U\) is defined by requiring
\(\widetilde U(F(z))-U(z)\) to be regular. Equivalently,
\begin{equation}\label{eq:principal-change}
                     j\widetilde u_j=D_z(F^j).
\end{equation}
We impose a finite condition on the exponential of the negative
principal part. Write \(b_i=[z^{-i}]\exp(-U(z))\), with
\(\mathrm{wt}(u_j)=j\). Put
\[
 B=\mathcal{O}[u_1,u_2,u_3]/(b_4,b_5,b_6),\qquad
 \rho:Y=\operatorname{Spec}_{\mathcal C} B\longrightarrow\mathcal C .
\]
Here and below these formulas describe local algebras and their
gluing. Write \(p=\rho\) for the center as a map. In subscripts
such as \(D_t\), \(t\) denotes the full parameter of \(Y\), and
\(0\) denotes the augmentation \(u_1=u_2=u_3=0\).

\begin{lemma}\label{lem:principal-algebra}
The algebra is intrinsic and finite locally free of rank twenty.
Its relative dual \(\mathcal{P}_3=\mathcal{H}om_{\mathcal{O}_{\mathcal C}}(B,\mathcal{O}_{\mathcal C})\),
viewed as a \(B\)-module, is invertible. In \(B\) one has
\begin{equation}\label{eq:principal-monic}
 Q(z)=z^3e^{-U(z)}
  =z^3-u_1z^2+(\tfrac12u_1^2-u_2)z
       -\tfrac16 u_1^3+u_1u_2-u_3 .
\end{equation}
\end{lemma}
\begin{proof}
Differentiate the exponential as a series in \(z^{-1}\).
The recursion \(i b_i=-\sum_{j=1}^3 j u_j b_{i-j}\), with
negative indices zero, implies \(b_i=0\) for every \(i\ge4\).
Over \(\mathbb{C}\) this is possible only at the origin. Indeed a
polynomial \(H\) with constant term one satisfying
\(H'=-(u_1+2u_2 x+3u_3 x^2)H\) forces the multiplier to vanish
by degree. The three homogeneous equations form a system of
parameters in a polynomial ring, hence a regular sequence.
The Hilbert series is
\[
             \frac{(1-q^4)(1-q^5)(1-q^6)}
                  {(1-q)(1-q^2)(1-q^3)} .
\]
Its value at one is twenty. The Artin complete intersection is
Gorenstein, so its vector-space dual is free of rank one as a
module over it. These facts persist by scalar extension. In
particular the augmentation ideal is nilpotent.

Put \(B_F(z)=\exp(\widetilde U(F(z))-U(z))\), a regular unit.
The expression
\[
      F(z)^3\exp(-\widetilde U(F(z)))
            =Q(z)(F(z)/z)^3/B_F(z)
\]
is regular, so in the new variable the coefficients of all
negative powers likewise vanish. This proves invariance of
the ideal. Inverse changes and composition follow from the
principal-part rule. This also shows that weights at least
\(j\) form an intrinsic filtration.
\end{proof}

On the second curve \(\pi':\mathcal C\times_M Y\to Y\) take
the trivial line off the graph of \(p\), with frame \(1\).
Glue in a free rank-one module with frame
\begin{equation}\label{eq:principal-frame}
                     e_z=\exp U(z)
\end{equation}
in outside coordinates. The resulting line is denoted \(P\).
The transition is a finite Laurent series. One may use an
\'etale coordinate near the graph, shrinking so that the
coordinate vanishes only there. Equivalently, the monic
polynomial \(Q\) defines a finite flat divisor \(\mathcal D\)
of length three in the formal disc, supported at \(p\).
It lies on a finite thickening of \(p\) by nilpotence, and
\(P=\mathcal{O}(\mathcal D-3p)\). We use \(P_p,P_i\) for the restrictions
to \(p,s_i\).

For the transition calculation put
\[
 c_F(z,\xi)=\log\frac{F(z)-F(\xi)}{z-\xi}.
\]
Divide by the constant term inside logarithms of units, or take
the logarithm directly for a unit congruent to one modulo a
nilpotent ideal. Divided differences are formed before truncation.
Then
\begin{equation}\label{eq:principal-B}
       e_{z'}=B_F(z)e_z,\qquad
       \log B_F(z)=-D_\xi c_F(z,\xi).
\end{equation}
Indeed, the derivative of \(c_F\) in \(\xi\) is
\(1/(z-\xi)-F'(\xi)/(F(z)-F(\xi))\).
Pair with \(U(\xi)\mathrm{d}\xi\), expanding in \(\xi\) first. The
two residues are \(U(z)\) and \(\widetilde U(F(z))\) by
\eqref{eq:principal-change}. Both \(D\)'s in a double pairing
always use the same parameters.

\subsection{Extension at a nodal center}\label{sec:principal-node}

Use \(xy=q\) for the center and \(uv=q\) for the second
curve. The coordinate \(z\) here is the formal parameter of
the logarithmic field, given by
\((u,v)=(e^z x,e^{-z}y)\). This formula serves to evaluate
jets. The parameters of the line are still \(u_1,u_2,u_3\).
Under an oriented change \(x'=A x\) the change in \(z\) is
\[
       F(z)=z+\log\frac{A(e^zx,e^{-z}y)}{A(x,y)} .
\]
This has invertible linear term near the node, and reduces
to the identity on it. Reversal of the branches changes
\(z\) to \(-z\). Thus \eqref{eq:principal-change} extends
the algebra to this chart.

Write \((X_1,X_2,X_3)\) for the coefficients in the affine
parameter \(\zeta=e^z-1\). Formula~\eqref{eq:principal-change}
gives
\[
 X_1=u_1+u_2+u_3/2,\qquad X_2=u_2+3u_3/2,\qquad X_3=u_3 .
\]
Use the transition
\begin{equation}\label{eq:pp-frame}
 \boxed{\quad R=\exp(X_1 H+X_2 H^2+X_3 H^3),\qquad
             H=\frac{x}{u-x}=-1-\frac{y}{v-y}.\quad}
\end{equation}
The two fractions are defined on their respective opens
off the graph and agree by \(uv=xy\). They give \(1/\zeta\)
on the punctured smooth charts. Hence \(R\) is exactly the
inner frame in the affine coordinate. At the nodal center
\(H=0,-1\) on the punctured \(u,v\) branches, respectively.
The transition values are \(1,w^{-1}\), where
\begin{equation}\label{eq:node-T}
      T=D_\zeta\log(1+\zeta)=X_1-X_2+X_3=u_1,\qquad w=e^T .
\end{equation}
This construction requires no Cartier divisor at the node.

Here and for all finite jet constructions we first work on
smooth charts of the ordinary stack of prestable curves with
the specified bundles. Such charts have independent node
parameters, since obstructions to deforming a bundle on a
curve lie in degree two. Their total curve is regular, and
the locus of nodal centers has codimension two. The product
of two copies over the base is normal, with local equation
\(xy=uv\) at a pair of copies of the same node and smooth
charts at distinct nodes. The preimage of the excluded locus
still has codimension two by flatness. Thus coordinate changes
of the finite parameter algebra and all isomorphisms
between the displayed local line bundles extend uniquely from
smooth centers. Indeed one extends each map and its inverse
as sections of vector bundles, pushing down along the finite
free thickenings first. Identities and cocycles extend by the
same uniqueness. These arguments apply to any fixed order,
so Taylor coefficients can be formed before truncation.
Only then do we take the derived pullback.

\subsection{The intrinsic velocity}

Write \(\Sigma\hookrightarrow\mathcal C\) for the derived
pullback of the universal nodal locus, \(i\) for its inclusion
and \(\mathfrak N\) for its smoothing line. There is a triangle
\[
 \omega^{-1}\xrightarrow{\ \nu\ } D
           \longrightarrow i_*\mathfrak N[-1].
\]
On the ordinary universal chart it is the sequence for
\([\,\mathcal{O}^2\xrightarrow{(y,x)}\mathcal{O}\,]\), with kernel generated
by \((x,-y)\) and cokernel given by the smoothing at the node.
This fixes \(\nu\) in the frame of \(\omega\) of residue one
on the \(x\)-axis. The triangle is pulled back as a whole.

Suppress pullbacks from \(\mathcal C\), and set
\[
\begin{aligned}
 A_t&=R\pi'_*(\mathcal N\otimes P),&
 L_t&=p^*\omega^{-1}\otimes P_p,\\
 D_t&=\operatorname{fib}(A_t\to p^*D[1]\otimes P_p),&
 E_t&=\operatorname{fib}(A_t\to p^*i_*\mathfrak N\otimes P_p).
\end{aligned}
\]
Here evaluation uses the symbol of \eqref{eq:pp-symbol}.
The fiber triangles give
\begin{equation}\label{eq:move}
       L_t\xrightarrow{u_t}D_t\longrightarrow E_t
                           \xrightarrow{a} L_t[1].
\end{equation}
The first map is induced by \(\nu\). We use
\(\operatorname{fib}(f)=\operatorname{Cone}(f)[-1]\), with differential
\((\mathrm{d} a,-f(a)-\mathrm{d} b)\) in source and shifted target order.
In particular, for a fiber over \(B[1]\) the \(B\)-component
is \(\mathrm{d} b-f(a)\). The boundary of the resulting extension
by \(B\) is \(+f\). In particular
\(D_0=T_{\mathcal C}\) by the tangent triangle above. The fiber
criterion gives amplitude \([0,1]\) for \(A_t,D_t\) of ranks
\(r,N\), respectively, since all parameters vanish on
geometric points. The section \(u_t\) is nowhere zero off the
nodes, where \(p^*D\) is a line and \(H^{-1}(A_t)\) vanishes
on geometric fibers.

At an old mark the evaluation row on \(\mathcal N\) takes values
in \(s_{i*}\mathrm{ev}_i^*TX\). In the first presentation it sends a variation
\((\dot f,(\dot s_j)_j)\) to
\(\dot f|_{s_i}+\mathrm{d} f(\dot s_i)\). The restriction square for
\(\mathrm{d} f\) gives the nullhomotopy of its composite with
\((\mathrm{d} f,-\mathrm{res})\). In the pointed presentation this is
restriction of the map variation. At the augmentation its pushforward
is \(\mathrm{d}\mathrm{ev}_i\) by the chain rule for \(f\circ s_i\).

For the cotangent row set \(S=\sum_j s_j\). Restrict the
pointed boundary \(\mathcal N\to D(-S)[1]\) at \(s_i\), where
\(s_i^*D(-S)=N_i\otimes N_i^\vee=\mathcal{O}_M\).
To identify the boundary after pushforward, take the fiber
\(\mathcal B\) of the normal projections
\(T_{\mathcal C}\to\bigoplus_j s_{j*}N_j\).
Taking fibers in the tangent triangle of \(\pi\) gives
\(D(-S)\to\mathcal B\to\pi^*T_M\).
The differential of \(f\) maps this triangle to the pointed
presentation of \(\mathcal N\), by the identity on \(D(-S)\)
and the adjoint \(\pi^*T_M\to\mathcal N\) on the last term.
Thus it suffices to restrict the boundary of this triangle at
\(s_i\). Only the \(i\)-th projection survives, and it is the
differential of the divisor map used in \eqref{eq:pp-symbol}.
Along \(s_i\) the tangent of \([\mathbb A^1/\mathbb G_m]\) pulls back
to \(\mathcal{O}_M[1]\oplus N_i\), since the defining section vanishes there.
In the splitting \(s_i^*T_{\mathcal C}=T_M\oplus N_i\) given by
\(\mathrm{d} s_i\), the normal component maps identically to \(N_i\).
Cancelling this summand leaves on \(T_M\) the differential of
the classifying map of \(N_i\), since the restricted pair is
\((N_i,0)\). Inversion gives the row for the conormal line
\(N_i^\vee=s_i^*\omega\). Thus at the augmentation the cotangent
row, normalized by \eqref{eq:class-sign}, gives
\(\psi_i=c_1(s_i^*\omega)\).

Tensoring both rows by \(P\) before pushing forward gives one copy
of \(P_i=s_i^*P\) on each row by the projection formula.
Thus the ordered insertion gives
\[
 \alpha_t\in\mathbb{H}^0(Y,\mathcal{A}^{N-3}(E_t)\otimes T_t),\qquad
 T_t=\bigotimes_i P_i^{\ell_i}.
\]
Define \(\mathcal{R}_t=\det D_t\otimes(\det D_0)^\vee\otimes T_t^\vee\).
Writing \(\mathcal Q=\mathcal N\oplus
\bigoplus_i(s_{i*}\mathcal{O}_M)^{\oplus\ell_i}[-1]\) gives
\[
 \det\mathcal Q=\Lambda,\qquad
 \operatorname{rk}\mathcal Q=\delta,\qquad \operatorname{rk} R\pi_*\mathcal Q=2 .
\]
For example \(\det s_{i*}N_i=\mathcal{O}(s_i)\) by the divisor
sequence, and \(\det D=\omega^{-1}\). Hence
\begin{equation}\label{eq:pp-detline}
 \mathcal{R}_t=\frac{\det R\pi'_*(\mathcal Q\otimes P)}
{\det R\pi'_*\mathcal Q}\otimes P_p .
\end{equation}
Here we used \(\det D_t=\det A_t\otimes\det(p^*D\otimes P_p)\)
and \(\operatorname{rk} D=1\).

\subsection{The determinant from a residue pairing}\label{sec:principal-det}

Over a smooth center write \(A_Q=\mathcal{O}_{\mathcal D}\) and
\(A_0=\mathcal{O}_{3p}\) for the finite algebras with ordered bases
\(1,z,z^2\). In this subsection \(A_0\) denotes the latter
algebra only. For a finite flat algebra \(A\) use
\(\operatorname{Nm}_A(H)=\det_{\mathcal{O}}H\otimes(\det_{\mathcal{O}}A)^\vee\)
for an invertible \(A\)-module \(H\). Compare the quotients
of the common subsheaf \(z^3\mathcal{O}\) in the two lattices
\(\mathcal{O}\) and \(e_z\mathcal{O}\), tensoring in the derived sense by
\(\mathcal Q\). Since \(z^3=e_z Q(z)\), this gives
\begin{equation}\label{eq:principal-norm}
 \mathcal{R}_t\simeq
 \frac{\operatorname{Nm}_{A_Q}((\Lambda\otimes P^\delta)|_{\mathcal D})}
      {\operatorname{Nm}_{A_0}(\Lambda|_{3p})}
 \otimes\left(\frac{\det_{\mathcal{O}} A_Q}{\det_{\mathcal{O}} A_0}\right)^\delta
 \otimes P_p .
\end{equation}
Indeed for a perfect complex \(J\) of rank \(k\) over \(A\)
one has \(\det_{\mathcal{O}}J=\operatorname{Nm}_A(\det_A J)
\otimes(\det_{\mathcal{O}} A)^k\). For free modules use the chosen
basis on each summand. The determinant of the resulting
block action of a change of basis is the norm of its determinant,
as one sees on elementary matrices, permutations and diagonal
units over local rings. Alternating products give the formula
for complexes. This argument includes intersections with old
sections.

Use the chosen frame of \(L\) times \(\mathrm{d} z\) for \(\Lambda\),
the inner frame \(e_z\) for \(P\) and the two ordered bases.
Call the resulting frame of \(\mathcal{R}_t\) in \eqref{eq:principal-norm}
\(\sigma\). It reduces to one under the augmentation.

\begin{lemma}[Change of determinant frame]\label{lem:principal-det}
For \(z'=F(z)\) and new \(L\)-frame equal to \(G(z)\) times the old,
\begin{equation}\label{eq:principal-det}
 \log\frac{\sigma'}{\sigma}
   =D_z\log G+sD_z\log F'
     -D_z c_F(z,0)-\frac{\delta}{2}D_zD_\xi c_F(z,\xi).
\end{equation}
\end{lemma}
\begin{proof}
We compute using the algebra itself. For a regular series \(f\),
\begin{equation}\label{eq:traceQ}
 \operatorname{tr}_{A_Q}(f)
   =\operatorname{Res}_{z=0} f(z)\frac{Q'(z)}{Q(z)}\,\mathrm{d} z
   =3 f(0)+D_z f .
\end{equation}
In fact multiplication by \(z\) has companion matrix \(M_Q\)
with characteristic polynomial \(Q\). The trace of
\((zI-M_Q)^{-1}\) is \(Q'/Q\), and its expansion terminates
since \(M_Q\) is nilpotent. This proves the first equality.
For the second use \(Q'/Q=3/z-U'\) and integrate by parts.
For \(A_0\) the trace is \(3f(0)\). For units congruent to one
modulo nilpotents, log norm equals trace of the logarithm by
the determinant identity for the matrix exponential.
Thus the \(\Lambda\)-frames contribute \(D_z\log(GF')\) to
the logarithm of the ratio. By \eqref{eq:principal-B} the
log norm of \(B_F\) on \(A_Q\) is
\[
             -3D_z c_F(z,0)-D_zD_\xi c_F(z,\xi),
\]
and the factor \(P_p\) contributes \(-D_z c_F(z,0)\).

For the change of power bases use the perfect pairing
\[
        (f,g)_Q=\operatorname{Res}_{z=0} f(z)g(z)\frac{\mathrm{d} z}{Q(z)}.
\]
It kills multiples of \(Q\), and its matrix in the power
basis has ones on the anti-diagonal and zeros above that
anti-diagonal, hence determinant \(-1\). Put
\(H_F=\widetilde Q(F(z))/Q(z)=(F(z)/z)^3/B_F(z)\).
Changing variables in the residue sends the new pairing
to the old pairing with multiplier \(F'/H_F\).
If \(C_F\) has columns \(1,F,F^2\) in the old basis,
comparison of Gram determinants gives
\[
              (\det C_F)^2\operatorname{Nm}_{A_Q}(F'/H_F)=1.
\]
On \(A_0\) the basis determinant is \(F'(0)^3\). Divide
by the identity at the augmentation before taking logarithms.
By \eqref{eq:traceQ} and the formula for \(H_F\),
\[
 \log\frac{\det C_F}{F'(0)^3}
 =3D_z c_F(z,0)+\tfrac12D_zD_\xi c_F(z,\xi)
                         -\tfrac12D_z\log F'(z).
\]
The ratio reduces to one, so this determines it uniquely.
Adding the basis and \(P\)-norm changes with multiplier
\(\delta\) to the other two contributions gives
\eqref{eq:principal-det}.
\end{proof}

For a nodal chart use the same determinant of direct images
as in \eqref{eq:pp-detline}. The local frames and their inverses
extend from smooth centers by the codimension-two argument
above. For this extension one may compute the determinant
on the ordinary bundle charts with \(\mathcal N\) replaced by
\(V\oplus D[1]\). Determinant additivity identifies the result
after derived pullback. Thus the transition just proved holds
in logarithmic coordinates as well.

\subsection{Evaluation of logarithmic jets}

Let \(h_z\) evaluate a separate jet at \(p\) modulo \(z^4\).
In a smooth chart use its centered coordinate \(z\), and on
a nodal chart use \(h_z=(e^zx,e^{-z}y)\). This auxiliary
variable is independent of the three coefficients of \(P\).
Define
\[
 \mathcal H_{\log}=\operatorname{fib}\bigl(\mathcal H\to
              i_*\mathfrak N[-1]\bigr).
\]
It is an extension of \(\omega^{-1}\) by \(\mathcal{O}\), hence a
bundle. Evaluation of the twisted symbol of \(\theta\) along
\(h_z\) lifts canonically to a map
\begin{equation}\label{eq:pp-jet}
 E_t\longrightarrow
 (\rho_z)_*\bigl(h_z^*(\mathcal H_{\log}\otimes P)\bigr)[1],
\end{equation}
where \(\rho_z\) forgets \(z\) and retains \(t\). To see this,
on the space retaining \(t,z\), consider the maps \(p,h_z\) to the
original ordinary universal curve. Both are flat. They are obtained by
forgetting \(t\) and using projection, with recentering in
\(z\) for the second map. This recentering is invertible in the charts. We make
no flatness assumption about their graphs into the second
curve over \(Y\). The smoothing sheaf is pulled from the
original curve. Both maps pull the nodal ideal back to
\((x,y)\), since \((e^z x,e^{-z}y)=(x,y)\) as ideals.
Their restrictions there coincide, including their maps to
the second curve. Thus their smoothing quotients, including
the restriction of \(P\), are canonically identified.
The two composites from \(A_t\) to that quotient agree by
restriction of one evaluation map. This comparison is the identity at \(z=0\). The defining homotopy
of \(E_t\) supplies the lift. This constructs the morphism
on the entire base, before taking jets of any individual
section.

In a coordinate and a frame of \(L\) use the inner frame
of \(P\). At a node take \(z\) logarithmic, so its symbol
is \(u\partial_u-v\partial_v\). By \eqref{eq:principal-B}
for \(F(z)=e^z-1\), the corresponding frame is
\begin{equation}\label{eq:pp-log}
 e_z=g(z)R,\qquad
 g(z)=\exp\left(D_\xi\log\frac{e^z-e^\xi}{z-\xi}\right).
\end{equation}
The divided difference is a regular unit. Its logarithm is
\((z+\xi)/2+\log S(z-\xi)\), where \(S(t)=2\sinh(t/2)/t\).
This proves the comparison on the two punctured charts,
hence on the ordinary universal chart.

Write \(v(z)=a+\ell z+v_2z^2+v_3z^3\) for the field coefficient
and \(C(z)\) for the negative vertical scaling coefficient of
the lift to the frame torsor of \(L\), both in \(e_z\).
Here \(v(z)\) is the field, distinct from the branch coordinate
\(v\). These are linear forms of exterior weight one and
cohomological degree zero. The value of the field at zero is
the last arrow in \eqref{eq:move} by construction. In particular
restriction to \(D_t\) factors through the subbundle \(a=0\)
using the canonical homotopy from that triangle.

We keep track of a possible convention for the shifted
Atiyah row. Write \(\partial(B)\) for the boundary of the
tangent extension of the frame torsor of a line \(B\), with
positive vertical scaling. Define \(\eta\) locally in this part of the paper by
\begin{equation}\label{eq:class-sign}
                 -\partial(B)=\eta\, c_1(B).
\end{equation}
It is a single sign. In a trivialization the differences
of horizontal lifts are logarithmic derivatives of frame
changes, with one sign from the order of subtraction and
totalization. Equivalently the assertion is pulled back from
the universal line on \(B\mathbb G_m\), where the vertical
generator is the derivative of scalar multiplication.
In the convention identifying the positive scaling boundary
with \(c_1\), one has \(\eta=-1\). We keep \(\eta\) throughout
so that the calculation also applies to the opposite convention.
For an old cotangent insertion we always use the actual class
\(\psi_i\), converting the boundary by \eqref{eq:class-sign}.

\begin{lemma}\label{lem:pp-zero}
On \(D_0=T_{\mathcal C}\), the forms \(\ell,C(0)\) give
\(\eta K,\eta c_1(L)\), respectively.
\end{lemma}
\begin{proof}
At the augmentation the jet evaluation factors through the
Kodaira--Spencer map of the pair by \eqref{eq:pp-symbol}.
Apply the same construction on the ordinary stack of prestable
curves with a line, replacing \(A_0\) by the pullback of its
tangent. The fiber of the evaluation of the symbol at the
center is the tangent of its universal curve. The classifying
map of our pair induces a map of these fibers by naturality
of the tangent triangles. It suffices to prove both identities
on that ordinary universal curve.

On the open of smooth centers the point is a smooth section
after base change to the universal curve. The symbol preserving
it has the form \(z b(z)\partial_z\). Its linear coefficient
is the infinitesimal scaling of the tangent line of the fiber
at the point. The vertical coefficient of the Atiyah lift
is the infinitesimal scaling of the line \(L\) there.
These assertions concern extensions. Indeed, in the tangent
triangle of the pointed pair, take the action on the two frame
torsors at the section. A change of parameter
\(z'=A z+O(z^2)\) changes the tangent frame by \(A^{-1}\).
The first action is the derivative of \(z\mapsto
z+\varepsilon z b(z)\), and the second is the derivative of
fiber scaling. Taking boundaries thus gives
\(\ell=\partial(\omega^{-1})\) and \(-C(0)=\partial(L)\)
with the same cone orientation. This gives the claimed pair
by \eqref{eq:class-sign}.

The absolute cotangent of the smooth Artin stack has amplitude
\([0,1]\). Local cohomology of its vector bundle terms with
support at the nodal centers vanishes below degree two on
smooth charts by the regular sequence \(x,y\). This vanishing
descends by the smooth nerve since further simplicial degrees
are nonnegative. Hence restriction on \(\mathbb{H}^1\) of the
cotangent is injective. The identities hold globally there
and pull back with the differential to our family.
\end{proof}

\subsection{Covariant cubics on the finite family}\label{sec:covariant}

The line \(\mathcal{P}_3\) of Lemma~\ref{lem:principal-algebra} has
a canonical functional after finite pushdown,
\[
            \operatorname{Res}_B:\rho_*\mathcal{P}_3\longrightarrow\mathcal{O}_{\mathcal C},
                     \qquad \lambda\longmapsto\lambda(1).
\]
Multiplication by \(b_0\in B\) on the dual sends
\(\lambda(f)\) to \(\lambda(b_0 f)\). In particular coefficients
of a field or a determinant frame which depend on the parameters
must be moved inside the test \(f\) before evaluation.

Work first with independent jet variables. For the cubic and
its supporting quotients abbreviate \((u_1,u_2,u_3)=(X,Y,Z)\)
and put
\[
 \begin{aligned}
 v(z)&=a+bz+cz^2+ez^3, & C(z)&=m+nz+oz^2\bmod z^3,\\
 b&=\ell, & h&=s+1,\qquad A_*=m+hb .
 \end{aligned}
\]
In jet formulas \(X,Y,Z\) denote tests and \(c\) is a jet coefficient.
The \(Y\) in hypercohomology denotes the parameter space. Give the coefficients
\(v_i,C_i\) weights \(i,i+1\), respectively. A cubic with
values in the dual is specified by its polynomials \(W_f\)
on a basis of tests \(f\). We require vanishing on the part
of weight greater than three. The seven remaining tests are
\(1,X,X^2,Y,X^3,XY,Z\), since the defining relations start
in weight four.

\begin{theorem}[Classification of the cubic]\label{prop:jet}
Among universal homogeneous cubics in these jets with this
weight cutoff, the expressions \(\sigma W\) invariant under
changes of coordinate and \(L\)-frame form a three-dimensional
space. The parameters \(K_1,K_2,K_3\) are determined by
\[
        (W_{X^3},W_{XY},W_Z)=a^3(K_1,K_2,K_3).
\]
The remaining four polynomials are
\begin{equation}\label{eq:principal-table}
\begin{aligned}
 W_{X^2}&=a^2(-A_*K_1+2bK_2),\\
 W_Y&=a^2(-A_*K_2+\tfrac32 bK_3),\\
 W_X&=K_1(\tfrac12 a A_*^2+\tfrac23a^2c-\tfrac16 ab^2)\\
    &\quad-K_2(a A_*b+2a^2ch+a^2 n)+K_3(a^2 c+\tfrac12 ab^2),\\
 W_1&=K_1(-\tfrac16 A_*^3-\tfrac23 A_*ac+\tfrac16 A_*b^2-\tfrac16 a^2 e)\\
    &\quad+K_2(2A_*ach+A_*an+2a^2 e)\\
    &\quad+K_3(-3a^2eh+\tfrac12 a^2e-a^2o-abch-\tfrac12 abn).
\end{aligned}
\end{equation}
Write \(\mathcal W(K_1,K_2,K_3)=\sigma W\) for the resulting
tensor. For the comparison we take
\begin{equation}\label{eq:pp-cubic}
 \boxed{\mathcal W=\mathcal W(-6,0,0)
       \ \in\ \mathbb{H}^0(Y,\mathcal{A}^3(E_t)\otimes\mathcal{R}_t\otimes\mathcal{P}_3).}
\end{equation}
For any \(K_2,K_3\) the restriction of
\(\mathcal W(-6,K_2,K_3)\) to \(D_t\) is supported on the augmentation
and gives \(\eta^3(A^3-AK^2)\) times evaluation at zero,
where \(A\) is as in \eqref{eq:LW}.
\end{theorem}

\begin{proof}
The transformation rules on the jets are
\begin{equation}\label{eq:principal-jets}
 \begin{aligned}
  \widetilde v(F(z))&=F'(z)v(z)/B_F(z),\\
  \widetilde C(F(z))&=(C(z)+v(z)G'(z)/G(z))/B_F(z).
 \end{aligned}
\end{equation}
These follow by the chain rule and inversion of the fiber
coordinate under a frame change. The sign in the second
line uses the negative vertical coefficient. For a dilation
\(z'=\lambda z\), \(u_i\) acquires \(\lambda^i\), while
\(v_i,C_i\) acquire \(\lambda^{1-i},\lambda^{-i}\).
Thus \(W_f\) has weight \(3-j\) on a test of weight \(j\).
This gives the three leading polynomials in the statement.

\smallskip\noindent\emph{Equations for the other coefficients.}
Use \(F(z)=z+\epsilon z^{r+1}\) or \(G(z)=1+\epsilon z^r\),
with \(r\ge1\), \(\epsilon^2=0\). For indices outside the
given ranges set the coefficients equal to zero. Define
derivations by
\[
\begin{aligned}
 P_r(u_i)&=(i+r)u_{i+r},\\
 \mathsf{X}_r(v_i)&=(2r+1-i)v_{i-r},&
 \mathsf{X}_r(C_i)&=-(i-r)C_{i-r},\\
 M_j(v_i)&=v_{i-j},&M_j(C_i)&=C_{i-j},\\
 G_r(v_i)&=0,& G_r(C_i)&=r v_{i+1-r}.
\end{aligned}
\]
Here \(P_r\) acts on tests and the other derivations act on
the jets. Invariance, tested on the monomial in the new
coordinates, is equivalent infinitesimally to
\begin{equation}\label{eq:covariance}
\begin{aligned}
 0&=G_r W_f+r W_{u_r f},\\
 0&=\mathsf{X}_r W_f+\sum_{j=1}^r jM_{r-j}W_{u_jf}
                   +r((r+1)s-1)W_{u_rf}\\
  &\hspace{16mm}
     -\frac{\delta}{2}\sum_{j=1}^{r-1}j(r-j)W_{u_ju_{r-j}f}
                   - W_{P_r f}.
\end{aligned}
\end{equation}
Indeed \(c_F=\epsilon\sum_{j=0}^r z^{r-j}\xi^j\).
The reciprocal of \(B_F\) contributes the \(M\)-sum by
\eqref{eq:principal-B}. Formula~\eqref{eq:principal-det}
gives the next two terms. On the old side of the equality
the transformed test is \(f+\epsilon P_r f\), which accounts
for the last sign. For \(G\) the determinant contributes
\(r u_r\). This derivation takes place in the free polynomial
algebra before the jets are evaluated as forms.

\smallskip\noindent\emph{Verification.}
We give the reduction of the substitution into
\eqref{eq:covariance}. Since \(M_0\) acts by three, put
\[
 \begin{aligned}
  U_f&=\mathsf{X}_1 W_f+2h W_{Xf},\\
  V_f&=\mathsf{X}_2 W_f+M_1W_{Xf}+(6h-2)W_{Yf}-(2-h)W_{X^2f}.
 \end{aligned}
\]
These are the coordinate equations for \(r=1,2\) before
subtracting the changed test. The first frame equation uses
\(G_1=a\partial_m+b\partial_n+c\partial_o\).
For clarity the other derivatives needed are
\[
\begin{aligned}
 \mathsf{X}_1&=2a\partial_b+b\partial_c-n\partial_o,&
 \mathsf{X}_2&=3a\partial_c+2b\partial_e,\\
 M_1&=a\partial_b+b\partial_c+c\partial_e
                 +m\partial_n+n\partial_o .
\end{aligned}
\]
Substitution of \eqref{eq:principal-table} gives
\[
\begin{array}{c|ccc}
 f&G_1W_f&U_f&V_f\\ \hline
 X^2&-a^3K_1&4a^3K_2&0\\
 Y&-a^3K_2&3a^3K_3&0\\
 X&-W_{X^2}&2W_Y&3a^3K_3\\
 1&-W_X&0&0
\end{array}
\]
For example in \(V_1\) the three contributions
\(\mathsf{X}_2W_1,M_1W_X,(6h-2)W_Y-(2-h)W_{X^2}\), divided formally by
\(a^2\), have coefficients of \(K_1\)
\[
     -2A_*-b/3,\qquad h A_*+b/3,\qquad (2-h)A_* .
\]
The \(K_2\) coefficients are
\(6hA_*+4b,\ -2A_*-2hb,\ -(6h-2)A_*-2(2-h)b\).
The \(K_3\) coefficients are
\((1-9h)b,\ 2b,\ (9h-3)b\).
Each sum vanishes. The last two columns are precisely
\(W_{P_1 f},W_{P_2 f}\). All entries on weight-three tests
vanish by weight.

These three generators suffice. The brackets of
\(z^2\partial_z\) with \(z^{r+1}\partial_z\) for \(r\ge2\)
give \((r-1)z^{r+2}\partial_z\), and its action on the
frame multipliers \(z^r\) gives \(r z^{r+1}\).
The equations are derivatives of an actual action on
polynomials with values in the determinant and dual, so
invariance passes to brackets. Equivalently one can check
\eqref{eq:covariance} for \(r\le3\) directly. All higher
equations vanish by weight. The action factors through finite
jets because the coefficient algebra is nilpotent and the
field jets have fixed order. Over \(\mathbb{C}\) the unipotent jet
groups are generated by the exponentials of their Lie algebras.
Dilations were checked above, and constant frame changes
act trivially. This proves invariance under the full changes
of charts.

\smallskip\noindent\emph{Uniqueness and restriction.}
Subtract two solutions with the same leading values and
descend in the weight of \(f\). If their difference vanishes
on higher tests its value on \(f\) is killed by \(G_r,\mathsf{X}_r\).
In succession \(G_3,G_2,G_1\) eliminate \(o,n,m\) since the
respective leading coefficients are \(3a,2a,a\). Next
\(\mathsf{X}_3,\mathsf{X}_2,\mathsf{X}_1\) eliminate \(e,c,b\) with coefficients
\(4a,3a,2a\). The remaining polynomial in \(a\) has weight
zero, while the required weight is positive. It vanishes.
This proves uniqueness in the stated class.

The polynomial now descends on the jet bundles and can be
applied to \eqref{eq:pp-jet}. On \(D_t\) we set \(a=0\).
All positive tests then vanish and the value on the unit is
\[
           -\tfrac16 K_1 (A_*^3-A_*b^2).
\]
Evaluation at the augmentation kills its ideal, so all
remaining coefficients, including \(\sigma\), restrict to
zero parameter. Apply Lemma~\ref{lem:pp-zero} and
\(A=c_1(L)+hK\). Taking \(K_1=-6\) proves the assertion.
\end{proof}

\subsection{Which cubics require more than one parameter?}\label{sec:pp-support}

\begin{lemma}[Rigidity for a single moving point]\label{lem:principal-rigid}
Fix the outside trivialization on a punctured disc and the
trivial line at \(t=0\). Suppose a transition reducing to one
depends only on the center and one point \(z=t\), \(t^4=0\),
and is natural under \((z,t)\mapsto(F(z),F(t))\). Up to a
regular change of inner frame it has the form \((1-t/z)^{-\lambda}\).
With ordered logarithmic gluing weight \(e^t\) on the universal
nodal chart one must have \(\lambda=1\).
\end{lemma}
\begin{proof}
The finite logarithm modulo regular terms is a principal
part. Dilations force its form to be
\(l(s)=l_1s+l_2s^2+l_3s^3\), \(s=t/z\).
The change \(F(z)=z+\epsilon z^2\) sends \(s\) to
\(s+\epsilon t(s-1)\). Regularity of the difference requires
the coefficients of \(s,s^2\) in \((s-1)l'(s)\) to vanish.
Thus \(2l_2=3l_3=l_1=\lambda\). Conversely divided differences
show that \((1-t/z)^{-\lambda}\) has regular frame ratios.
In logarithmic coordinates its extension has transition
\((1-H(e^t-1))^{-\lambda}\), using \(H\) of \eqref{eq:pp-frame}.
This follows by the coordinate change \(z\mapsto e^z-1\)
and extends uniquely by the codimension-two argument.
The branch values give \(e^{\lambda t}\) for the gluing
weight, which proves the claim by comparison in degree one.
\end{proof}

\begin{remark}[Comparison on a fixed curve]\label{rem:pp-distinct}
Fix a smooth curve of genus at least three and a non-Weierstrass
point \(p\). Then \(h^0(\mathcal{O}(3p))=1\), so the principal-parts
boundary injects the span of \(z^{-1},z^{-2},z^{-3}\) into
\(H^1(\mathcal{O})\). The three parameters of the full family are independent modulo
the square of the augmentation ideal. The differential of the
Picard map of \eqref{eq:principal-frame} therefore has rank
three. A simple pole of vanishing strength gives at most the
direction of \(z^{-1}\), even with moving center. For a difference
of two sections through \(p\), the first variation likewise uses
only their relative velocity times \(z^{-1}\). The bound persists
for products of differences of sections through \(p\) defined
over \(B\) itself. It need not hold when only the line descends.

There is a relation after base change. Map \(B\) to
\(\mathcal{O}[r_1,r_2,r_3]/(r_1^4,r_2^4,r_3^4)\) by
\(j u_j=\sum_i r_i^j\). The finite logarithm gives
\(Q(z)=\prod_i(z-r_i)\). This identifies \(B\) with the
symmetric subalgebra. Indeed the elementary symmetric
polynomials are the coefficients of \(Q\) up to signs,
averaging lifts invariants through the quotient, and there
are twenty monomial orbits. Here \(e_z=\prod_i z/(z-r_i)\),
a tensor product of three reciprocal difference lines.
The map sends \(u_2,u_3\) into the square of the new
augmentation ideal, explaining the change in tangent rank.
No choice of these parameters enters the preceding proofs.

This rank concerns the entire family. A given cubic may factor
through a smaller parameter algebra.
\end{remark}

\begin{proposition}[A criterion for one parameter]\label{prop:pp-essential}
At a smooth center work in the fiber algebra \(B\) over \(\mathbb{C}\), with
the jets still free. Say that a quotient \(B\to B/I\) supports a
tensor if its dual factor lies in the image of
\((B/I)^\vee\hookrightarrow B^\vee\).
For \(K_1\ne0\), a quotient with principal maximal ideal supports
\(\mathcal W(K_1,K_2,K_3)\) if and only if
\begin{equation}\label{eq:pp-conic}
                   \boxed{3K_1K_3=4K_2^2.}
\end{equation}
On this locus the smallest supporting quotient is \(\mathbb{C}[t]/(t^4)\).
Off it the smallest quotient has length five and embedding
dimension two. Every tensor with \(K_1=1\) is the average of
two tensors on \eqref{eq:pp-conic} with \(K_1=1\).
\end{proposition}
\begin{proof}
In the frame of Theorem~\ref{prop:jet}, write
\((X,Y,Z)=(u_1,u_2,u_3)\). Let \(J\) be the kernel of
\(f\mapsto W_f\) on \(B\). A quotient supports the tensor exactly
when \(I\subseteq J\). We show that \(J\) itself is an ideal,
so that every supporting quotient maps onto \(B/J\).

Test weight \(j\) gives jet weight \(3-j\).
In weights zero and one the coefficients of \(m^3\) and \(am^2\)
are nonzero. In weight two, \eqref{eq:principal-table} gives the
matrix of \(X^2,Y\) in the basis \(a^2 A_*,a^2 b\),
\[
 \begin{pmatrix}-K_1&2K_2\\-K_2&3K_3/2\end{pmatrix},
 \qquad \det=\tfrac12(4K_2^2-3K_1K_3).
\]
Put \(\alpha=K_2/K_1\) and \(\lambda=K_3/K_1\).
If the determinant is nonzero, only the relations in weight
three and the cutoff contribute. Thus
\[
 J=(B_{\ge4},\,XY-\alpha X^3,\,Z-\lambda X^3).
\]
This is an ideal since a positive-weight multiple of either
displayed relation has weight at least four. The classes of
\(1,X,X^2,Y,X^3\) form a basis of \(B/J\), and \(X,Y\)
are independent modulo the square of its maximal ideal.
A principal maximal ideal would remain principal in every
quotient, which proves necessity.

If the determinant vanishes, then \(\lambda=4\alpha^2/3\).
The three identities
\[
 W_Y=\alpha W_{X^2},\qquad W_{XY}=\alpha W_{X^3},\qquad
 W_Z=\lambda W_{X^3}
\]
show that the tensor factors by duality through
\begin{equation}\label{eq:pp-phi}
 \phi_\alpha:B\twoheadrightarrow\mathbb{C}[t]/(t^4),\qquad
 (X,Y,Z)\longmapsto(t,\alpha t^2,\lambda t^3).
\end{equation}
All defining relations of \(B\) start in weight four, so this
map is well defined. The surviving tests \(1,X,X^2,X^3\)
have nonzero images of distinct jet weights. Consequently
\(J=\ker\phi_\alpha=(X^4,Y-\alpha X^2,Z-\lambda X^3)\).
In both cases \(J\) is the annihilator for the dual module
action. Indeed \(b_0 W=0\) means \(W_{b_0f}=0\) for every
\(f\), and \(J\) is an ideal. This description is invariant
under changes of jet and determinant frames.

For the coordinate change \(z'=F(z)\), suppose first that
\(\alpha\ne0\). Modulo \(t^4\) we have
\[
 U_\alpha(z)=-\frac{\log(1-2\alpha t/z)}{2\alpha},\qquad
 D_z f=\frac{f(2\alpha t)-f(0)}{2\alpha},\qquad
 \widetilde t=\frac{F(2\alpha t)}{2\alpha}.
\]
Indeed, substituting \(f=F^j\) gives \eqref{eq:principal-change}
for each \(j=1,2,3\). At \(\alpha=0\) the limits are \(t/z\), \(tf'(0)\)
and \(F'(0)t\). The moving point in Lemma~\ref{lem:principal-rigid}
has the rule \(\widetilde t=F(t)\), corresponding to
\(\alpha=1/2\).

Finally set \(\mathcal W_\alpha=\mathcal W(1,\alpha,4\alpha^2/3)\).
For \(u,v\in\mathbb{C}\), choose \(\alpha_\pm=u\pm\sqrt{3v/4-u^2}\).
The averages of \(\alpha_\pm\) and \(4\alpha_\pm^2/3\) are \(u\)
and \(v\), respectively. Linearity of the table gives
\begin{equation}\label{eq:pp-average}
 \mathcal W(1,u,v)=\tfrac12
       \big(\mathcal W_{\alpha_+}+\mathcal W_{\alpha_-}\big).
\end{equation}
When the square root vanishes the two summands coincide.
\end{proof}

\smallskip\noindent\emph{The case \(K_1=0\).}
No nonzero tensor on this plane has a supporting quotient with
principal maximal ideal. If \(K_2\ne0\), the weight-two matrix
is invertible. The terms in \(A_*an\) and \(a^2n\) show that
the images of \(1,X\) are nonzero. The kernel is then
\((B_{\ge4},X^3,K_2Z-K_3XY)\), and \(X,Y\) remain independent
modulo the square of the maximal ideal. If \(K_2=0\) and
\(K_3\ne0\), the tests \(1,X,Y,Z\) have nonzero images in
distinct weights and the kernel is the square of the maximal
ideal of \(B\). The minimal quotient now has embedding dimension
three.

\smallskip\noindent\emph{Two lifts of the same numerical identity.}
For example, \(\mathcal W(-6,0,-6)\) has minimal quotient
\(\mathbb{C}[X,Y]/(X^4,XY,Y^2)\). It requires exactly two
one-parameter summands, since \eqref{eq:pp-conic} fails and
\eqref{eq:pp-average} gives
\[
 \mathcal W(-6,0,-6)=-3\big(\mathcal W_{\sqrt{3}/2}
                                      +\mathcal W_{-\sqrt{3}/2}\big).
\]
The three directions \(0,1/2,-1/2\) also suffice, since
\[
 \mathcal W(1,0,1)=\tfrac32
     \big(\mathcal W_{1/2}+\mathcal W_{-1/2}\big)-2\mathcal W_0 .
\]
Our choice in \eqref{eq:pp-cubic} is \(-6\mathcal W_0\).
By Theorem~\ref{prop:jet} at \(a=0\) and by the nodal moments
\eqref{eq:node-moments}, both lifts have the same two evaluations.
The length-five obstruction concerns the tensor \(\mathcal W(-6,0,-6)\)
before evaluation.

We retain the full family throughout. Locally let \(t\) denote
the parameter of \(\phi_0\), so \(Y=Z=X^4=0\) in the test
coordinates of \eqref{eq:pp-phi}. This quotient glues by the
linear rule above, also in the logarithmic charts of
Section~\ref{sec:principal-node}. The affine change
\(\zeta=e^z-1\) has derivative one at zero, so on this quotient
\((X_1,X_2,X_3)=(t,0,0)\) and \(T=t\) in \eqref{eq:node-T}.
For a functional \(\ell\) on the quotient and \(b_0\in B\),
\begin{equation}\label{eq:pp-dual}
 b_0\,\phi_0^\vee\ell=\phi_0^\vee(\phi_0(b_0)\ell),
 \qquad \operatorname{Res}_B(\phi_0^\vee\ell)=\ell(1).
\end{equation}
Both statements follow by testing on functions. Thus the
parameter-dependent factors act inside the test, and we use the
inclusion \(\phi_0^\vee\) of the quotient dual into \(B^\vee\).
This does not require identifying the quotient dual with the
restriction of \(B^\vee\).

\subsection{The first evaluation}

Put \(\Theta=\alpha_t\mathcal W\). Apply
Lemma~\ref{lem:scalar} to \eqref{eq:move} with coefficients
\(T_t\otimes\mathcal{R}_t\otimes\mathcal{P}_3\). The output line in both
evaluations is \(\rho^*\mathcal{K}(T_{\mathcal C})\otimes\mathcal{P}_3\).
Pushing down to \(\mathcal C\), taking the residue and
applying its trace gives
\begin{equation}\label{eq:twotraces}
\begin{aligned}
 I(0)&=\operatorname{Tr}_{\mathcal C}\operatorname{Res}_B
          \epsilon_{D_t}(\Theta|_{a=0}),\\
 I(1)&=\operatorname{Tr}_{\mathcal C}\operatorname{Res}_B
       (\epsilon_{D_t\otimes L_t^\vee,u_t}\otimes L_t^{-N})
                         (\Theta|_{a=1}),\qquad I(0)=I(1).
\end{aligned}
\end{equation}
Here the residue is evaluation of the dual at the unit and
is used only after pushdown. For any finite counit in Input II
pulled back to the parameter space, the projection formula
and derived base change identify its pushdown with the original
counit tensored by \(\rho_*\mathcal{P}_3\). Hence residue commutes with
that map, including for the ordering transfer.

At \(a=0\), evaluation at the augmentation is the inclusion
\(\mathcal{O}_{t=0}\to\mathcal{P}_3\) dual to restriction of functions.
Its residue is one. Tensoring with each perfect factor
therefore restricts that factor to the augmentation by
the projection formula.
Theorem~\ref{prop:jet} and Lemma~\ref{lem:curve-trace} give
\begin{equation}\label{eq:free}
    I(0)=\eta^3\int_{[\mathcal C]^{\mathrm{vir}}}
       \pi^*\Gamma\,(A^3-AK^2)=\eta^3\big(J-\sum_i T_i\big).
\end{equation}

\section{Localization at a single node}\label{sec:nodes}

The support calculation is on the curve with its original
sections. On the smooth locus the restriction of the velocity
to a geometric point at \(t=0\) is the inclusion of its relative
tangent line into the tangent of the total curve. This is
injective on \(H^0\), since the stable-map stack is
Deligne--Mumford. The same holds at the old sections. At a
node the vector is \((x,-y)\), which is zero. Geometric points
see the entire topological support of the Koszul complex,
since the augmentation ideal is nilpotent. The derived structure
of its zero will be computed by Input III.

\subsection{Ordering the branches}\label{sec:order}
Let \(\Sigma\subset\mathcal C\) be the derived pullback of the
ordinary node locus of the universal prestable curve. Its
ordering cover \(\Sigma_o\) chooses one of the two branches first.
On the ordered chart we take the \(x\)-axis to be the minus
branch and the \(y\)-axis to be the plus branch. In particular
\(H_x=(x=0)\) has normal the tangent to the minus branch.
We retain this convention even if both branches lie on a
single irreducible component.

\begin{lemma}[A neighborhood with two divisors]\label{lem:order-open}
There is a representable \'etale neighborhood of \(\mathcal C\)
whose pullback to \(\Sigma\) is \(\Sigma_o\), with two labelled
derived Cartier divisors \(H_x,H_y\) intersecting in \(\Sigma_o\).
On each divisor the node persists and the center has a lift to
a specified branch of the partial normalization.
\end{lemma}
\begin{proof}
On the ordinary prestable stack first label a node by the
finite unramified node space. Over it normalize that node only.
Map the resulting family to the total universal curve, remembering
the image of the center on the normalization and forgetting
the chosen node. The map is representable, finite and unramified.
Indeed the node space is finite unramified over the base and the
partial normalization is finite, with branch immersions in the
split local chart. In this chart the two preimages of a center
at the chosen node are on the two divisors \(x=0\) and \(y=0\)
of the smooth total space \(xy=q\).
If the center is elsewhere there is a single lift for that node.

Use the \'etale envelope of this map
\cite[Theorem 1.2]{Rydh}, in which its source is a closed
substack. The latter is Cartier near the chosen branches, by
the same local model. Take the fiber square of the envelope
over the universal curve. In the intersection of the two closed
substacks retain just the pairs of lifts over the same chosen
node that are distinct. These are open and closed conditions
there, since both labelling maps are separated and unramified.
Remove the closed complement. The retained intersection is
the branch ordering cover of the ordinary node locus, since at
an ordered pair of distinct lifts the equations are \(x,y\).
These form a regular sequence. The map from this intersection
to the pullback of the node locus is a monomorphism of \'etale
objects over that locus, hence an open immersion. Its complement
is closed in the neighborhood. Remove the complement, and shrink
to the indicated Cartier charts. This construction is symmetric
under swapping the two factors. Over an arbitrary old family
take the derived base change. The regular intersection upstairs
then gives the claimed derived intersection. Apply the same
base change to the finite parameter space.
\end{proof}

We work on this neighborhood until descent. All arguments are
on the bounded part of the prestable stack met by the family.
The relevant opens are quasi-compact on noetherian truncations.
The neighborhoods over the stack of maps are representable of
finite presentation with finite geometric stabilizers. Thus they
and the intersections have the cohomological dimension bound of
\cite[Definition 1.1.8 and Theorem 11.2.6(a)]{DG}. The finite
nilpotent parameter does not change this bound.

\subsection{The two normal maps}\label{sec:pp-normal}
On the ordered neighborhood write \(H_x,H_y\) for the two
divisors, \(Q_b=\mathcal{O}(H_b)\) for \(b=x,y\), and \(Z\) for their
derived intersection. Locally \(p=(x,y)\), \(xy=q\), and
\(H_x\) is \(x=0\). On \(H_x\) the chosen node \(\xi\) persists,
while \(p\) varies on its \(y\)-branch. Denote the smoothing
line at \(\xi\) by \(\mathfrak N\). We use the same notation
on \(H_y\). The two choices agree on \(Z\). Write \(D_p=p^*D\).

\begin{lemma}\label{lem:pp-normal}
For \(U=D_t\otimes L_t^\vee\) there are canonical rows
\[
 U|_{H_b}\longrightarrow
 B_b=\mathfrak N\otimes P_\xi\otimes\mathcal{O}_{H_b}(-Z)
                         \otimes L_t^\vee|_{H_b}.
\]
After restriction to a neighborhood of \(Z\), the lines \(B_b\)
extend to \(Q_b\otimes L_t^\vee\). The section defined by
\(u_t\) has a lift for these rows as in Input III.
\end{lemma}
\begin{proof}
We first construct the rows without the common factor \(L_t^\vee\).
On \(H_x\) put \(E_x=\mathfrak N\otimes P_\xi\), and let
\(j:Z\to H_x\). Project the source deformation at \(\xi\) to
the smoothing line, giving \(S_\xi:A_t|_{H_x}\to E_x\).
On \(Z\), evaluation at the center followed by the smoothing
projection gives the same map, since \(p=\xi\) there. This
identification is pulled back from equality of the sections on
the prestable node. The defining fiber of \(D_t\) therefore
supplies a specified nullhomotopy of the composite
\[
 D_t|_{H_x}\longrightarrow A_t|_{H_x}
       \xrightarrow{S_\xi} E_x\longrightarrow j_*j^*E_x .
\]
The resulting map to the fiber of the last arrow is the desired
row, since the Cartier triangle identifies that fiber with
\(E_x\otimes\mathcal{O}_{H_x}(-Z)\). Exchanging \(x,y\) gives the other row.

For a local description take \(uv=q\) on the second copy of the
curve. Use the same frame of \(P\) at \(p\) and \(\xi\). Write
\(s\) for the equation component of the source deformation
in this frame, and \(\alpha,\beta\) for the two tangent entries
in the fiber. With equation \(y\alpha+x\beta-s(p)\), the rows
on \(H_x,H_y\), respectively, have expressions
\begin{equation}\label{eq:pp-rows}
 \alpha-\frac{s(0,y)-s(0,0)}{y},\qquad
 \beta-\frac{s(x,0)-s(0,0)}{x}.
\end{equation}
Indeed, on \(H_x\) multiplication of the first row by \(y\)
gives \(s(0,0)\) plus the fiber equation. The latter is exactly
the homotopy in the Cartier resolution. For a source field with first component \(a\), the
two components of its differential are \(-a(0,y)\)
and \(-v a(0,v)\) in the center and equation entries
on that branch. Their contributions cancel in the first row.
Divided differences here are formed in
the branch variable \(v\) or \(u\) before evaluation. The
construction uses no cancellation by \(x\) or \(y\) on the
stable-map space.

We verify the extension assertion on the ordinary prestable
neighborhood with its finite locally free parameter algebra.
The map from the normal of \(H_x\) to the chosen smoothing
line, induced by the differential of the map to prestable
curves, is multiplication by \(y\), since \(q=xy\).
It vanishes simply along \(Z\) on \(H_x\), after shrinking
around \(Z\). This gives the intrinsic isomorphism
\[
 Q_x|_{H_x}\simeq\mathfrak N\otimes\mathcal{O}_{H_x}(-Z).
\]
Moreover the outside section \(1\) of \(P_\xi\) away from
\(Z\) extends as a unit on \(H_x\) and on \(H_y\) separately.
In \eqref{eq:pp-frame} at the chosen node the value of \(H\)
is zero on \(H_x\setminus Z\) and \(-1\) on \(H_y\setminus Z\).
Thus the outside section is \(R|_\xi\) on \(H_x\) and
\(wR|_\xi\) on \(H_y\), with \(w\) in the chosen chart.
These identities extend uniquely over each divisor because its
remaining branch parameter is regular on the prestable chart,
also after the finite free thickening. Thus the separate
trivializations descend. Their restrictions to \(Z\) differ,
so in comparing the rows we keep the common frame \(R|_\xi\).
Pulling back proves the claimed extensions. Alternatively
Proposition~\ref{prop:division-intrinsic} works directly with
the lines \(B_b\) on the divisors.

Finally, on the tangent summand mapping to \(D_t\) from
\(D_p\otimes P_p\), the rows come from the prestable family
alone. Indeed the composite to \(A_t\) is canonically zero,
and the homotopy on \(Z\) is the smoothing projection of
\(D_p[1]\otimes P_p\) there. In \eqref{eq:pp-rows} the
rows on this summand are simply \(\alpha,\beta\). The log
vector \((x,-y)\) gives zero on the respective divisors.
This is a vanishing of maps between lines on the ordinary
thickening, hence has a unique nullhomotopy there. Its derived
pullback gives the asserted lift.
\end{proof}

\begin{lemma}\label{lem:pp-split}
Put \(F_t=\operatorname{fib}(A_t|_Z\to\mathfrak N\otimes P_\xi)\).
The fiber \(F\) of Input III is identified with
\(F_t\otimes L_t^\vee|_Z\). The projected section has a
specified nullhomotopy, and the two scalar components in the
common frame \(R|_\xi\) and the log frame \(x\partial_x-y\partial_y\)
are \(1,-1\), respectively.
\end{lemma}
\begin{proof}
Let \(W=(T_-\oplus T_+)\otimes P_\xi\), where the two tangents
are those of the branches in the order \(x,y\). On the prestable
node the truncation of the relative tangent complex has terms
the sum of the two branch tangents and the smoothing line
in degrees zero and one. Pulling back its truncation triangle
and tensoring gives
\[
 W\longrightarrow (D_p\otimes P_p)|_Z
       \longrightarrow (\mathfrak N\otimes P_\xi)[-1].
\]
Since the last arrow shifted by one gives the smoothing
projection, comparison of the two evaluation fibers gives
\[
 W\longrightarrow D_t|_Z\longrightarrow F_t .
\]
The first arrow has a retraction given by the two rows before
twisting by \(L_t^\vee\). Indeed \(Q_x|_Z=T_-\),
\(Q_y|_Z=T_+\), and on the tangent terms the rows are the
two coordinate projections. This identity holds already for
the prestable maps of vector bundles. Taking the fiber of the
retraction and then twisting proves the identification of \(F\).

The nullhomotopy and scalar calculation can likewise be made
before pullback. The log vector vanishes in the relative tangent
complex on the ordinary node, and the composite nullhomotopies
in the two quotient lines coincide there by uniqueness.
This gives a path to zero in the fiber of the two tangent rows.
Use the map of fiber triangles induced by
\(D_p\otimes P_p\to D_t\) to carry the path to \(F\).
To compute the resulting components in
\(B_b Q_b^\vee|_Z\), use the two-term chart
\([\mathcal{O}^2\xrightarrow{(y,x)}\mathcal{O}]\) for \(D_p\).
The modified tangent term in degree zero has entries
\(x\alpha',y\beta'\) by the two Cartier resolutions.
The lift of the log vector has \((\alpha',\beta')=(1,-1)\).
Restriction of these two entries gives precisely the scalar
components in the triangle of Input III, with its convention
for the line equation \(q_j\nu_j\). The computation is
functorial in the map to \(D_t\) and survives derived pullback.
\end{proof}

\begin{lemma}[Compatibility with the pointed normalization]
\label{lem:pp-pointed}
The splitting \(F_t\to D_t|_Z\) from
Lemma~\ref{lem:pp-split} agrees with the one obtained by
evaluating fields of the partial normalization vanishing at the
two endpoints. In particular the \(x\)-row on
\((T_-\otimes P_\xi)\oplus F_t\) is the first projection,
with its nullhomotopy on the second factor. The analogous
statement holds for the \(y\)-row.
\end{lemma}
\begin{proof}
Work first on the prestable curve over \(H_y\), near its
chosen node. Write \(D\) for the relative tangent complex,
and put \(K=\operatorname{fib}(D\to\xi_*\mathfrak N[-1])\).
Near \(\xi\), this is the sheaf of fields on the normalization
vanishing at the two endpoints, pushed down to the curve.
Indeed in \(uv=0\) the kernel of \((v,u)\) consists of
\((u a(u),v b(v))\), and its cokernel is the smoothing line
at the node. These descriptions commute with base change
in the prestable node stratum. The two branch ideals are
flat over the base.

The map \(K\to p_*D_p\) factors through evaluation on the
lift of \(p\) to the \(u\)-branch, followed by inclusion of
the pointed tangent line in the unpointed one and the
differential of normalization. This is an equality of maps
on the prestable family. Near the section \(K\) is a sheaf in
degree zero and \(p_*D_p\) has terms in degrees zero and one.
Thus the mapping space is discrete and maps are determined by
the induced map on \(H^0\), here evaluation of \(u a(u)\) at
\(u=x\). This gives a unique comparison homotopy. On \(Z\)
the pointed inclusion evaluates to zero and gives the lift
of \(F_t\) into \(D_t|_Z\).

For the compatibility with the \(x\)-row, perform its
construction on the curve over \(H_x\) before direct image.
It factors through the sheaf fiber
\[
 \operatorname{fib}\big(D[1]\otimes P\longrightarrow
              p_*(D_p[1]\otimes P_p)\big)
    \longrightarrow \xi_*\big(E_x\otimes\mathcal{O}_{H_x}(-Z)\big).
\]
Indeed the same smoothing projection and homotopy as in
Lemma~\ref{lem:pp-normal} give this arrow by the Cartier
triangle along \(\xi\). Both section pushforwards commute
with derived change of the base. At \(Z\) the preceding
vanishing of evaluation lifts \(K[1]\otimes P\) into the
displayed fiber. The mapping space from this source to the
row target is contractible. Indeed, near the support of the
target the source is a sheaf in degree \(-1\) and the target
is a sheaf in degree zero. Orthogonality for the standard
\(t\)-structure applies also to every nonnegative shift of
the source. Hence the nullhomotopies agree on overlaps of the
ordinary prestable thickening. Pull this comparison back,
compose with projection of the
fixed-node map deformations to \(K[1]\otimes P\), and take
direct image. This supplies the required homotopy on \(F_t\).
The lift projects to the identity on \(F_t\) by construction,
so both rows together identify it with the splitting of
Lemma~\ref{lem:pp-split}.
\end{proof}

\subsection{The matching fiber and the two connecting maps}
Let \(R_{\rm cut}\) denote one ordered cut space of
Section~\ref{sec:cubic}. Write \(R\) for the nodal frame
\eqref{eq:pp-frame} when discussing local coefficients.
Put \(Z=R_{\rm cut}\times^{\mathbf R}_{X^2}X\), retaining
the parameters of the line as coefficients. These are exactly
the pieces of the ordered nodal locus. Locally the ring of
the nodal domain is the fiber product of the ring of the
partial normalization and the node over the two endpoint rings.
This is a homotopy pullback by surjectivity at the endpoints.
It stays one after derived base change by exactness on modules.
A map to an affine neighborhood of the common image imposes the
derived matching of the two endpoint images. Glue with the
complement of the node. Stability is preserved since each branch
is replaced by one marked point. The distribution of labels,
genera and degrees is locally constant on these normalizations,
so the pieces are open and closed.

\begin{lemma}\label{lem:pp-match}
There is an identification, specializing at zero to the
ordinary tangent comparison,
\begin{equation}\label{eq:pp-match}
 F_t\simeq
 \operatorname{fib}\big(T_{R_{\rm cut}}|_Z
      \xrightarrow{\,w\mathrm{d}\mathrm{ev}_+-\mathrm{d}\mathrm{ev}_-\,}\mathrm{ev}^*TX\big),
                     \qquad w=e^T .
\end{equation}
The old rows in the outside frame pull back from \(R_{\rm cut}\).
If \(k_x,k_y\) are the coefficient rows of the fields
\(u b_x(u)\partial_u,v b_y(v)\partial_v\) at the respective
endpoints in frame \(R\), then
\[
          k_x=\eta\psi_-,\qquad k_y=\eta w\psi_+ .
\]
\end{lemma}
\begin{proof}
We compute the two weights by partial normalization.
Let \(\nu:\widehat{\mathcal C}\to\mathcal C_Z\) be partial
normalization, with endpoint divisor \(J'=z_-+z_+\),
and put \(D'=T_{\widehat{\mathcal C}/Z}(-J')\).
The conductor is \(\nu_*\mathcal{O}(-J')\). Composition of the
differential of normalization with inclusion of this ideal
gives the triangle
\[
 \nu_*D'\longrightarrow D|_{\mathcal C_Z}
             \longrightarrow \xi_*\mathfrak N[-1].
\]
The sequence is the kernel and cokernel calculation of
Lemma~\ref{lem:pp-pointed} near the node, and the identity
off it. It is constructed before derived pullback.
Tensor by \(P\). Its pullback to the normalization has the
outside frame \(1\), whose endpoint values in \(R\) are \(1,w\).
The normalized complex for \(V\otimes P\) is the fiber of
the difference \(w\,\mathrm{res}_+-\mathrm{res}_-\) on
\(\nu^*V\), with target the common copy of \(TX\).
The composite from \(D'\) lifts through
\((\nu^* V)(-J')\) by the chain rule with the endpoint ideal.
This supplies the two matching homotopies. The cofiber of
\(R\Gamma D'\to R\Gamma\nu^*V\), for relative \(R\Gamma\)
on the cut curve, is \(T_{R_{\rm cut}}|_Z\).
Indeed eliminating the two moving endpoint terms by their
negative restriction maps gives exactly the pointed
presentation. With those terms retained the evaluation is
map variation plus the differential of the map on endpoint
velocity. Thus the induced maps after elimination are the
two evaluation differentials. Taking the fiber of their
weighted difference gives \eqref{eq:pp-match}.
At \(t=0\) these are the differentials of the above gluing
diagram. The chosen smoothing projection is the derivative
of \(q\) in \(uv=q\), since a first-order lift records the
product of the two lifted coordinates modulo \((u,v)\).

The conductor is the unit ideal at an old section, so both
old rows agree with the rows on the cut. At a new endpoint the
coefficient \(b(0)\) acts on its tangent frame by multiplication
by \(1+\varepsilon b(0)\), as in Lemma~\ref{lem:pp-zero}.
Thus the coefficient row in the outside frame is
\(\partial(T_\pm)=\eta\psi_\pm\). Changing from the outside
frame to \(R\) multiplies the coefficient by the value of
the transition at that endpoint, since the field vanishes
there. This proves the formulas.
\end{proof}

\begin{lemma}[The two normal factors]\label{lem:pp-euler}
Use the logarithmic generator \(x\partial_x-y\partial_y\)
and the common frame \(R\) of \(P_\xi\). With \(a_R\)
recording the scalar in this frame, the factors of Input III
before setting the scalar to one are
\begin{equation}\label{eq:factors}
        e_x=a_R-\eta\psi_-,\qquad
        e_y=-a_R-\eta w\psi_+ .
\end{equation}
\end{lemma}
\begin{proof}
We compute a single backward boundary first. Projecting the
triangle for the two modifications to the one for \(H_x\)
gives its \(x\)-component on the simultaneous fiber, by the
map of fibers forgetting the \(y\)-row. Base change this
one-divisor calculation to \(H_y\). The pulled-back divisor
is \(Z\), given by the endpoint on the \(x\)-branch. Write
\(j:Z\to H_y\) and temporarily omit the factor \(L_t^\vee\).

Over \(H_y\), let \(A_t^{\rm fix}\) be the fiber of the
chosen-node smoothing on \(A_t\). Let \(T\) be the relative
tangent line at the lifted center on the normalization, tensored
with \(P_p\), on the open where this lifted center is smooth.
The evaluation of pointed fields gives a morphism
\[
     b:A_t^{\rm fix}\longrightarrow T(-Z)[1].
\]
Indeed on the normalization the symbol belongs to \(D'\);
restriction of its endpoint ideal to the varying center is
the ideal of \(Z\). This is a map obtained from the conductor
on the entire branch family. Its composite to \(T[1]\)
followed by the differential of normalization is the original
symbol evaluation on \(A_t^{\rm fix}\), by
Lemma~\ref{lem:pp-pointed}. Consequently
\[
    D'_{\rm cen}:=\operatorname{fib}(A_t^{\rm fix}\to T[1])
                      \longrightarrow D_t|_{H_y}.
\]
At \(Z\) the left complex splits as \(F_t\oplus T|_Z\) by the
vanishing of the endpoint ideal map. The \(x\)-row on it is
projection onto the second summand, with the specified
homotopy on \(F_t\). This is exactly the compatibility
proved in Lemma~\ref{lem:pp-pointed}.

The fiber of \(D'_{\rm cen}\to j_*T|_Z\) is
\(\operatorname{fib}(b)\), by the triangle \(T(-Z)\to T\to j_*T|_Z\).
Restrict this triangle of modified complexes to \(Z\).
The resulting extension of \(F_t\) by \(T(-Z)|_Z\)
has forward boundary \(b|_Z\). In the cone convention of
Appendix~\ref{app:cartier}, the term of the differential
of a lift in \(T(-Z)\) is \(-b\). Under
\(T(-Z)|_Z=P_\xi\) the row \(b|_Z\) is precisely \(k_x\),
since removing the endpoint ideal from \(u b_x(u)\)
gives \(b_x(0)\) there. The map of modification triangles
identifies the kernel line by the identity and the quotient
by the inclusion of the simultaneous fiber. This proves
that the required backward boundary is \(-k_x\). All ideal
identifications are pulled from the smooth branch with its
endpoint before base change to maps. Interchanging the
branches gives \(-k_y\). Restoring the common line twist
and adding the two scalar components from
Lemma~\ref{lem:pp-split} gives \eqref{eq:factors}.
\end{proof}

\smallskip\noindent\emph{The two normal rows and the matching row.}
On \(Z\) omit the common twist by \(L_t^\vee\) and denote the
rows of \eqref{eq:pp-rows} by \(\rho_x,\rho_y\). The following
two squares are homotopy Cartesian by
Lemmas~\ref{lem:pp-split}--\ref{lem:pp-match}.
\begin{equation}\label{eq:pp-fiber-diagram}
\begin{tikzpicture}[x=1cm,y=1cm,baseline=(middle.base),>=stealth]
 \node (source) at (0,1.05) {\(D_t|_Z\)};
 \node (target) at (6.15,1.05) {\((T_-\oplus T_+)\otimes P_\xi\)};
 \node (middle) at (0,0) {\(F_t\)};
 \node (zero) at (6.15,0) {\(0\)};
 \node (lower) at (0,-1.05) {\(T_{R_{\rm cut}}|_Z\)};
 \node (eval) at (6.15,-1.05) {\(\mathrm{ev}^*TX\)};
 \draw[->] (source) -- node[above] {\(\scriptstyle(\rho_x,\rho_y)\)} (target);
 \draw[->] (middle) -- (source);
 \draw[->] (zero) -- (target);
 \draw[->] (middle) -- (zero);
 \draw[->] (middle) -- (lower);
 \draw[->] (zero) -- (eval);
 \draw[->] (lower) -- node[above] {\(\scriptstyle\mu_w=w\mathrm{d}\mathrm{ev}_+-\mathrm{d}\mathrm{ev}_-\)} (eval);
\end{tikzpicture}
\end{equation}
The upper square uses the pointed lift with its two specified
nullhomotopies. The lower square identifies the same fiber
with the pullback of the matching row along zero. The first
square uses the common frame \(R\) at the node. The second
uses the outside frame \(1\) on the normalization, with
\(1_-=R\) and \(1_+=wR\) at the endpoints.

Under reversal the new minus endpoint is the old plus endpoint.
Thus \(R'=wR\), \(w'=w^{-1}\), and the logarithmic generator
changes sign. Before specializing \(a_R\), we have
\[
 a_{R'}=-w^{-1}a_R,\qquad \mu'_{w'}=-w^{-1}\mu_w,\qquad
 (e'_x,e'_y)=w^{-1}(e_y,e_x).
\]
For the last equality substitute
\((\psi'_-,\psi'_+)=(\psi_+,\psi_-)\) in \eqref{eq:factors}.

The upper square accounts for the two normal determinants.
For \(N_b=Q_b|_Z\) and \(B_b^0=(B_b\otimes L_t)|_Z\) we have
\(B_b^0 N_b^\vee=P_\xi\) for \(b=x,y\). This explains the
common factor \(w^{-1}\) in their coordinates. The two
permutation signs in the quotient and normal determinants cancel.
In Input III each ratio also carries \(L_t^\vee\).
The lower square gives
\[
 \det F_t=\det(T_{R_{\rm cut}}|_Z)\otimes(\det\mathrm{ev}^*TX)^\vee .
\]
The sign from reversing the matching row occurs also at the
augmentation, so it cancels in \(\det F_t/\det F_0\).
Proposition~\ref{prop:residue} combines this ratio with the
normal factors and the powers of \(L_t\). Descent of the
restriction map itself is proved in Proposition~\ref{prop:order}.
\subsection{The single field at a nodal center}

Use the chosen orientation \(xy=q\) and the nodal frame \(R\)
of \eqref{eq:pp-frame}, retaining its value at the node \(\xi\).
The scalar coordinate in this frame will be denoted \(a_R\).
Let \(c_x,c_y\) denote the pullbacks of \(c=c_1(TX)\) by
evaluation on the two branches in the \emph{outside} frame
\(1\), viewed as rows on the matching fiber by normalization.

\begin{lemma}\label{lem:pp-endpoint}
Use the map
\[
       F_t\oplus L_t[1]\longrightarrow E_t|_Z
\]
induced by Lemmas~\ref{lem:pp-split}
and~\ref{lem:pp-pointed} and the specified zero of \(u_t\).
In the frame \(R\) the field and negative scaling jets of
\eqref{eq:pp-jet} pull back to constants in \(z\),
\[
       v_R(z)=a_R,\qquad C_R(z)=\eta c_x=\eta w c_y.
\]
Consequently the two coefficients in the logarithmic frame
of \eqref{eq:pp-log} are \(a_R/g(z),\eta c_x/g(z)\).
\end{lemma}
\begin{proof}
It is essential to take the fiber of smoothing on the second
curve before restricting to its node. On the ordinary family of
pairs with a chosen persistent node \(\xi\), set
\[
 \mathcal H'=
 \operatorname{fib}\big(\mathcal H\longrightarrow\xi_*\mathfrak N[-1]\big).
\]
Near the node this is a sheaf in degree zero. In a frame of
\(L\) its sections are
\[
          (u\,b_x(u),\,v\,b_y(v),\,m(u,v))
                    \qquad (uv=0),
\]
by the two branch ideals and a single scaling function. This
description is valid on the ordinary thickening in \(t\), with
\(P\) trivialized near the node. The projection from fixed-node
deformations to \(\mathcal H'[1]\otimes P\) is supplied by
\eqref{eq:pp-symbol} and its compatibility with smoothing.
The pullback to the nodal center of the \emph{logarithmic}
symbol bundle has a map to the branch tangent components
which is zero. Its coefficient therefore cannot be read by
simply evaluating the ordinary symbols at that center.

We explain why the following calculation on an ordinary
chart suffices to identify the morphisms. The evaluation
fibers defining \(D_t,E_t\) can first be formed at sheaf level
on the second curve, using \(\mathcal H[1]\otimes P\) in
place of \(A_t\), and pushing their targets from the graph of
\(p\). Similarly push the evaluations in \eqref{eq:pp-jet}
from the graph of \(h_z\). The two sections coincide over the
nodal locus, so the smoothing projections still agree there.
Restriction of all these diagrams to the locus of nodal
centers is derived. By Lemma~\ref{lem:pp-pointed} the
fixed-node lift uses the map from
\(\mathcal H'[1]\otimes P\) to the first sheaf fiber given by
the pointed symbol with its zero evaluation at \(\xi\).
In the second fiber it therefore uses the same smoothing
homotopy as evaluation at the center. For the composite to
the jet target, cancelling the common shift gives a map
of ordinary sheaves near \(\xi\), since the displaced
section there is just \(\xi\) over the entire \(z\)-algebra.
Away from the section the target vanishes. Such a map has
discrete mapping space, so the chart calculations identify
it globally before pullback. The \(L_t[1]\)-term is a map of
equally shifted bundles on the ordinary node and can likewise
be checked on charts. Only then do we pull back these
comparisons and precompose with the fixed-node symbol of the
actual maps.

On the smooth prestable chart write
\(A_0'=\mathcal{O}[[x,y]]\), including the truncated parameters among
the coefficients, and \(B_0'=A_0'[[u,v]]/(uv-xy)\). Here the
coefficient ring for \(A_0'\) contains the remaining smooth
parameters. The calculation may be performed in completions
since the maps to be tested are supported at the node. Before
restricting the center use the transport
\((e^{-z},e^z)\) on the two tangent components of \(D_{h_z}\)
and the identity on its equation. It identifies the differential
at \(h_z\) with \((y,x)\), preserves the smoothing projection,
and fixes the log generator. For a function \(s\) write
\(s_z=s(e^z x,e^{-z}y)\). The difference of the transported
and original evaluations on the symbol complex has components
\[
 G_0(b,c)=(e^{-z}b_z-b_0,e^z c_z-c_0),\qquad
 G_1(s)=s_z-s_0 .
\]
This is the difference after forgetting to complexes over
the center on the affine chart. Its composite with the
smoothing projection is zero. Indeed on the ordinary chart
the projection is reduction of the equation modulo \((x,y)\).
The resulting homotopy is unique since the source after
shifting is concentrated in degrees \(-1,0\) and the
smoothing quotient in degree zero. Thus the difference on
the logarithmic fields is obtained by lifting \(G\) to the
fiber of the smoothing projection, independently of the
choice of homotopy used for the original evaluation.

Choose \(A_0'\)-linear operators \(U,V\) with
\(s_z-s_0=xU(s)+yV(s)\). After reducing mixed monomials by
\(uv=xy\), put, for \(j\ge1\),
\[
 U(u^j)=(e^{jz}-1)x^{j-1},\qquad
 V(v^j)=(e^{-jz}-1)y^{j-1}.
\]
Each operator kills constants and positive powers of the
other variable. These formulas extend continuously to the
completed rings. Subtract the homotopy \((V,U)\) on the
equation term. The resulting degree-zero map is
\[
      (b,c)\longmapsto G_0(b,c)-(V,U)(vb+uc).
\]
It takes values in the kernel of \((y,x)\), hence equals
\((x,-y)\) times a regular linear functional \(\lambda\).
It computes the lift just described, since subtracting
the homotopy kills the equation component. On the fixed
node the pointed pair can be lifted to
\(b=u b_x(u)\), \(c=v b_y(v)\). For these lifts
\(vb+uc=xy(b_x+b_y)\). By \(A_0'\)-linearity the corrected
first component is
\[
 x\lambda=x\big(b_x(e^z x)-b_x(x)\big)-xyV(b_x+b_y)
                \ \in\ x^2A_0'+xyA_0'.
\]
The first difference is divisible by \(x\). On this ordinary
prestable chart \(x\) is a nonzerodivisor even with the finite
free parameter algebra. Hence \(\lambda\in(x,y)\) and its
restriction to the node vanishes. The division precedes
derived base change to stable maps. The scaling difference
vanishes at the node by ordinary evaluation.
We have proved that on the pointed lift no positive
coefficient in \(z\) survives. Its value of \(a_R\)
is zero by the factorization through \(D_t\).

On \(L_t[1]\) the two lifts differ only in their common
smoothing homotopy. The transported difference above factors
through the original field and therefore vanishes on this
summand. Equivalently, in the Koszul resolution of the
two node coordinates the jet translation acts on the generators
by \(e^z,e^{-z}\), with product one on the top exterior
term. The value at \(z=0\) is the log coefficient
\(a_R\) by \eqref{eq:move}. There is no scaling term from
this summand, since in the local frame the Atiyah complex
splits into the symbol and the scalar, with smoothing only
on the former. This proves the field formula.

Finally, restrict \eqref{eq:pp-symbol} along the pointed
normalization. The old sections miss the new endpoints, so the
line there is the pullback of \(\det TX\). In the outside frame
the positive vertical row is its classifying differential.
By \eqref{eq:class-sign} its negative gives \(\eta c_x\) or
\(\eta c_y\), respectively. In the common frame \(R\) these
become \(\eta c_x\) and \(\eta w c_y\).
Indeed, write \(\delta_{\det}:\mathrm{ev}^*TX\to\mathcal{O}_Z[1]\) for the
differential normalized to the first Chern row of \(\det TX\).
On \(T_{R_{\rm cut}}|_Z\) the difference factors as
\[
 w c_y-c_x=\delta_{\det}\circ(w\mathrm{d}\mathrm{ev}_+-\mathrm{d}\mathrm{ev}_-).
\]
The lower square of \eqref{eq:pp-fiber-diagram} gives the
specified nullhomotopy on \(F_t\), proving the formula for \(C_R\).
\end{proof}

\subsection{The determinant on an ordered node}
\label{sec:pp-det}

Use the affine formal coordinate \(\zeta=e^z-1\). Its inner
frame is \(R\) by \eqref{eq:pp-frame}. Write \(\sigma_{\rm aff}\)
for the frame of \eqref{eq:principal-norm} in this coordinate
using the same local frame of \(L\).

\begin{lemma}[Determinant in the affine coordinate]
\label{lem:pp-det}
Relative to the matching presentation with row
\(w\mathrm{d}\mathrm{ev}_+-\mathrm{d}\mathrm{ev}_-\), one has
\[
                     \sigma_{\rm aff}=w^{1-\delta},
              \qquad w=e^T .
\]
This identity holds over the full rank-twenty algebra \(B\).
\end{lemma}
\begin{proof}
On the ordinary bundle chart keep the node fixed and vary the
center along the normalized minus branch. Write \(x\) for the
parameter of the center, \(u,v\) for the minus and plus
branch coordinates on the second curve and \(\xi\) for the node.
With \(Q_{\rm aff}\) given by \eqref{eq:principal-monic} in
the \(X_j\) of \eqref{eq:node-T}, the two monic polynomials
on the minus branch are
\[
       (u-x)^3,\qquad x^3 Q_{\rm aff}((u-x)/x).
\]
The second expression is polynomial even at \(x=0\).
Their ratio gives the inner frame \(R_-\) on the normalization.
On the plus branch use the trivial line with frame \(1\).
The pullback of \(R\) is \(R_-\) on the first branch and
\(w^{-1}1\) on the second by \eqref{eq:pp-frame}. These
transition identities on the punctured branches specify
the frames at the endpoints. At \(x=0\) the two polynomials
coincide and \(R_-=1\). Thus in the common frame \(R\) the
outside frames of the central normalization have values
\(\lambda_-=1,\ \lambda_+=w\).

For \(x\ne0\) the two divisors miss \(\xi\). At \(u=0\)
the variable \(H\) is \(-1\), so the outside generator
there is \(1=wR\). The normalization sequence tensored
with \(\mathcal Q\otimes P\) contributes the \emph{inverse}
determinant of \(\mathcal Q|_\xi\otimes P_\xi\). Expressing
the outside generator as \(wR\) therefore gives \(w^{-\delta}\)
relative to \(R\). The factor \(P_p\) of \eqref{eq:pp-detline}
already uses \(R\).

On the normalization use \(u-x\) in place of \(\zeta=(u-x)/x\)
in both polynomial bases. Their identical powers of \(x\)
cancel. With a fixed regular frame of \(\nu^*\Lambda\), where
\(\nu\) is normalization at \(\xi\), the quotient comparison
specializes to one by coincidence of the polynomials. The
regular dualizing frame on this branch is \(\mathrm{d} u/u\) in
\(\nu^*\omega\). The affine differential \(\mathrm{d}\zeta=\mathrm{d} u/x\)
differs from it by \(u/x=1+\zeta\). By \eqref{eq:traceQ}
the ratio of the two norms of this unit on the punctured disk is
\[
             \exp(D_\zeta\log(1+\zeta))=w .
\]
This proves \(w^{1-\delta}\) relative to normalization.
The comparisons extend across the center since \(x\) is a
nonzerodivisor on the ordinary disk with its finite free
parameters. One can use \(V\oplus D[1]\) in place of
\(\mathcal N\) by determinant additivity before derived pullback.

Finally the target normalization row is exactly the matching
row. To compare the source determinants,
remove the pointed fields on each branch from the pullback
of \([\,\mathcal{O}^2\xrightarrow{(v,u)}\mathcal{O}\,]\).
On the minus branch this removes \(u\mathcal{O}\partial_u\) and
leaves multiplication by \(u\) on the transverse summand.
Thus each branch leaves its endpoint tangent in degree zero
and an equation line in degree one. In plus, minus order
the map on tangents to the two node directions is
\(\operatorname{diag}(\lambda_+,-\lambda_-)\), and the
equation lines give
\[
 0\longrightarrow\mathcal{O}
 \xrightarrow{(\lambda_+^{-1},\lambda_-^{-1})^{\rm t}}
 \mathcal{O}^2\xrightarrow{(\lambda_+,-\lambda_-)}\mathcal{O}
 \longrightarrow0 .
\]
From the node data to the two branch terms the tangent
determinant is \(-1/(\lambda_+\lambda_-)\). The equation
determinant has the same value, using
\((\lambda_+^{-1},0)^{\rm t}\) to lift the last generator.
They cancel in the graded ratio. All fixed ordering signs
agree with their values at \(t=0\). The comparison is
local at the chosen node for either type of normalization.
\end{proof}

\subsection{Descent of the restriction map}

\begin{lemma}[Transfer of a map]\label{lem:desc}
Let \(p:Z_o\to Z\) be a finite \'etale double cover with involution
\(\tau\), over \(\mathbb{C}\). For any two quasi-coherent complexes \(A,B\)
on \(Z\), pullback identifies maps in the derived category
from \(A\) to \(B\) with the invariant maps \(p^*A\to p^*B\).
\end{lemma}
\begin{proof}
For a map \(f\) upstairs put
\[
 D(f)=\tfrac12\bigl(A\longrightarrow p_*p^*A
         \xrightarrow{p_* f}p_*p^*B
         \xrightarrow{\operatorname{Tr}_p} B\bigr).
\]
The projection formula gives \(D(p^*g)=g\). The two graphs of
\(1,\tau\) in the fiber square give
\(p^*D(f)=(f+\tau^* f)/2\). These identities prove the assertion.
\end{proof}
This argument requires the complexes downstairs and equality on
the entire cover. Agreement of maps on geometric fibers alone
would be insufficient.

\begin{proposition}[Division on the unordered locus]\label{prop:order}
The contribution of the zero of \(u_t\) is the sum of the
ordered contributions of \eqref{eq:cartier}, divided by two.
Both factors are given by \eqref{eq:factors}. The assertion
holds for the relative dual of the parameter algebra and before applying
the numerical formula for a virtual class.
\end{proposition}
\begin{proof}
Work over the finite parameter family. The inclusion
\(i:\Sigma\to\mathcal C\) is pulled back to \(Y\), and we
denote the resulting maps by the same letters. In this
paragraph \(\rho_o:\Sigma_o\to\Sigma\) denotes the ordering
cover. The unordered pair of quotient rows on \(\Sigma\) is
defined by finite direct image of the row for a chosen branch.
Let \(F\) be the fiber of the resulting map from \(U|_\Sigma\).
The homotopies in Lemmas~\ref{lem:pp-normal}
and~\ref{lem:pp-split} are independent of order and give
a restriction
\[
                  K(U,u_t)\longrightarrow i_*K(F,0).
\]
It is an equivalence over the neighborhood of
Lemma~\ref{lem:order-open} by Input III. Off the nodal locus
both sides vanish, so it is an equivalence globally.

For \(G=\mathcal{K}(U)\), let \(B_o,N_o\) be the quotient and normal
lines on the cover for the chosen direction. The determinant
identifications in Input III give
\[
  i^!G=\mathcal{K}(F)\otimes M_{\rm un}^\vee,\qquad
  M_{\rm un}=\det((\rho_o)_* B_o)\otimes
                       \det((\rho_o)_* N_o)^\vee .
\]
The two permutation signs cancel. The product of the two
normal factors with its lines is equivariant since the
two maps of modification triangles are interchanged.
In particular its inverse descends by Lemma~\ref{lem:desc}.
By adjunction the determinant map on the supported complex
can now be compared to \eqref{eq:cartier} as a map into
\(i^!G\). The adjoints agree after pullback to the whole
ordering cover by Input III on the indicated neighborhood,
hence agree by Lemma~\ref{lem:desc}. The same holds after
tensoring by the perfect coefficients in \eqref{eq:twotraces}.
The finite trace of the pulled-back class is twice the
original by Input II. This yields the factor \(1/2\), also
in the presence of branch-interchanging automorphisms.
\end{proof}

The three coefficients \(u_j\) in logarithmic coordinates
are global on the ordered node. Indeed the change of \(z\)
in Section~\ref{sec:principal-node} restricts to the identity
there. Reversal sends \(u_j\) to \((-1)^j u_j\) and \(T\)
to \(-T\). The frame \(R\) at the ordered node is characterized
by the outside frame on the minus branch and the logarithmic
generator by residue one on that branch. Thus the scalar
computations have global meaning. We return to \(R\) for
the cut space in all integrals.

\section{The corrected cubic and the cut}\label{sec:residue}

\subsection{From the determinant to a coefficient}
For a cut space \(R\) put \(E_R=(\mathrm{ev}_+,\mathrm{ev}_-)\). Write \(a\)
for \(a_R\) in the algebraic node frame. The matching complex,
normal factors and old insertions depend on the parameters
only through \(T\) of \eqref{eq:node-T}. In the coefficient
formula \(t\) is a single formal variable representing \(T\).
Write \(w=e^t\) and \(S(t)=2\sinh(t/2)/t\).

\begin{proposition}[Principal parts in mode two]\label{prop:residue}
Let \(X\) be smooth, connected and projective. For \(g\ge1\),
an effective class \(\beta\) and a list of Hodge-homogeneous
insertions of bidegree \eqref{eq:weight} for \(k=2\), one has
\begin{equation}\label{eq:residue}
\begin{aligned}
 J-\sum_i T_i
  &=\frac12\sum_R \int_{[R]^{\mathrm{vir}}}
          \Gamma\,[t^3]\big(\mathcal U(t)\, E_R^*\Delta_X(w)\big),\\[-2pt]
 \mathcal U(t)&=6S(t)^{-4} e^{-(d+1)t/2}
                        (\psi_--w\psi_+-twc_+).
\end{aligned}
\end{equation}
The coefficient is taken on the whole product, including the
diagonal weight.
\end{proposition}

\begin{proof}
The only unstable old index in positive genus is excluded by
the bidegree. In the notation of Section~\ref{sec:move},
\(N=r+1=3+\sum_i\ell_i\ge3\). The two evaluations
\eqref{eq:twotraces} of the same determinant agree. The first
is \(\eta^3(J-\sum_iT_i)\) by \eqref{eq:free}.
For the second, use the zero locus and the simultaneous division
of Section~\ref{sec:nodes}. The two scalar parts at \(a=1\)
are \(1,-1\), so both are units. Proposition~\ref{prop:order}
gives the weight \(1/2\) on each ordered cut.

Here are the line identifications in the division. Write
\(B_b^0=B_b\otimes L_t\) and \(N_b=Q_b|_Z\) for \(b=x,y\).
In the outside frames at the old sections we have
\[
 \mathcal{R}_t|_Z=
    \frac{\det F_t}{\det F_0}
                \otimes\bigotimes_{b=x,y}(B_b^0N_b^\vee).
\]
The inverse factors in Input III contribute
\(L_t^2\otimes\bigotimes_b(B_b^0N_b^\vee)^\vee\).
The dual determinant of \(F_t\otimes L_t^\vee\) contributes
\(L_t^{N-2}\) besides \((\det F_t)^\vee\). Thus after multiplying
by \(\mathcal{R}_t\) and by \(L_t^{-N}\) from \eqref{eq:scalar}, the
coefficient is \((\det F_0)^\vee[N-2]=\mathcal{K}(T_Z)\) together
with \(\mathcal{P}_3\). At the augmentation the normal rows are
the two differentials of the normal coordinates, as follows
from the lift of smoothing in Lemma~\ref{lem:pp-normal}
or by differentiating \(xy=q\) on the prestable chart.
This identifies the determinant at zero by the tangent
triangle of the node immersion. Input III uses precisely
that identification. The identification with the matching
presentation over \(B\) is Lemma~\ref{lem:pp-det}.

For the weight calculation reinsert \(a\) as a formal variable
of weight one. After division, the term of exterior weight
\(j\) is multiplied by \(a^{N-2-j}\). Input I keeps exactly
\(j=N-2\). Thus setting \(a=1\) and applying the determinant
amounts to taking \(\operatorname{CT}_a\) in the homogeneous expression,
expanded in descending powers of \(a\). This procedure uses
no inverse of a cohomology class. The old rows have weight
\(N-3\), so exactly one endpoint class survives.

By Lemma~\ref{lem:pp-endpoint}, in the affine coordinate
\(\zeta=e^z-1\) and frame \(R\) the jets are
\[
            v(\zeta)=a(1+\zeta),\qquad C(\zeta)=m,
                     \qquad m=\eta w c_+ .
\]
Indeed the symbol acquires \(\mathrm{d}\zeta/\mathrm{d} z=1+\zeta\).
First keep \(m\) independent of the parameters. In
\eqref{eq:principal-table} take \((X,Y,Z)=(X_1,X_2,X_3)\)
and \(b=a,\ c=e=n=o=0\). For \(A_*=m+ha\) and
\(T=X-Y+Z\) this gives
\begin{equation}\label{eq:node-moments}
\begin{aligned}
 W_1&=K_1(-A_*^3+A_*a^2)/6,&
 W_T&=K_1(a A_*^2/2-a^3/6),\\
 W_{T^2}&=-K_1a^2 A_*,&
 W_{T^3}&=K_1a^3 .
\end{aligned}
\end{equation}
In fact \(W_T=W_X-W_Y+W_Z\),
\(W_{T^2}=W_{X^2}-2W_{XY}\) and \(W_{T^3}=W_{X^3}\).
Thus \(K_2,K_3\) cancel before we take the trace. All higher
powers of \(T\) are killed by the cutoff. For our choice
\eqref{eq:pp-cubic}, the same four moments follow immediately
from \(T=X=t\), \(Y=Z=0\) in \eqref{eq:pp-phi} with \(\alpha=0\).

Multiply the test \(e^{pT}\), with \(p\) indeterminate, by
\(\sigma_{\rm aff}=e^{(2h-3)T}\) from Lemma~\ref{lem:pp-det}.
The four values in \eqref{eq:node-moments} give
\[
 W_{\sigma_{\rm aff} e^{pT}}
   =\tfrac16 K_1(L_p^3-a^2L_p),\qquad
 L_p=a(p+h-3)-m .
\]
Since \(h-3=-(d+1)/2\) and
\(S(t)^{-4}=1-t^2/6+O(t^4)\), comparison of coefficients
in \(p\) gives, for every series \(f\) and \(K_1=-6\),
\begin{equation}\label{eq:pp-factor}
 W_{\sigma_{\rm aff} f(T)}
 =-6a^3[t^3]\, S(t)^{-4}e^{-(d+1)t/2}
                   \exp(-tm/a) f(t).
\end{equation}
We proved this polynomial identity with \(m\) independent.
For the actual jet, a term \(m^j\) on the left acts on the
test by multiplication by \((\eta e^T c_+)^j\) as in
\eqref{eq:pp-dual}. Thus \(m=\eta e^t c_+\) belongs
\emph{inside} \([t^3]\) on the right. The same rule applies
to the normal denominators and the matching weight. With
\(w=e^t\), \eqref{eq:factors} gives
\[
  \frac{\exp(-t\eta w c_+/a)}{e_xe_y}
   =-a^{-2}\left(1+
     \frac{\eta(\psi_--w\psi_+-twc_+)}a+O(a^{-2})\right).
\]
Multiplication by \(-6a^3 S(t)^{-4}e^{-(d+1)t/2}\) leaves
\(\eta\mathcal U(t)\) as the constant term in \(a\).
The coefficient \([t^3]\) is still taken on the entire product.

For each surviving monomial \(\theta\) in
\(\Gamma\mathcal U(t)\), the bidegree is \((N-2,N-2)\).
The remaining complex has rank \(N-2\) and is \(U_w\)
by Lemma~\ref{lem:pp-match}. The trace on the ordered
node is the one induced by the finite counit into
\(\mathcal C\). By Input II it can equally be taken using
the immersion into \(R\). Thus Lemma~\ref{lem:match} gives
\[
 \operatorname{Tr}_Z\epsilon_{U_w}(\theta|_Z)
     =\operatorname{Tr}_R\epsilon_{T_R}(\theta E_R^*\Delta_X(w))
     =\int_{[R]^{\mathrm{vir}}}\theta E_R^*\Delta_X(w).
\]
The first equality uses the determinant of the matching row and
trace transitivity \eqref{eq:compositepair} on the entire trace
domain. Only the second uses \eqref{eq:traceproved}, on \(R\)
of virtual dimension \(N-2+d\). The residue commutes with the finite
counits by Section~\ref{sec:move}. Summing, we obtain \(\eta\)
times the right side of \eqref{eq:residue} as \(I(1)\).
Since \(\eta^3=\eta\), equality with \(I(0)\) gives the formula.
\end{proof}

\subsection{The three endpoint coefficients}\label{sec:proofs}
\begin{theorem}[Geometric implication]\label{thm:implication}
For every list in Proposition~\ref{prop:residue}, identity
\eqref{eq:residue} implies \(R_{2,g,\beta}=0\).
For a fixed target it suffices to check that comparison on
\(\mathcal R_X\), and for the collection of all targets on
the lists \(\mathcal R_X^\downarrow\).
\end{theorem}
\begin{proof}
Take a diagonal term of first holomorphic degree \(p\) and
set \(\mu=p-d/2,\ b=\mu+1/2\). The two normalizations of
matching are related by
\(e^{t/2}P_+-e^{-t/2}P_-=e^{-t/2}(wP_+-P_-)\).
There are \(d\) rows, so the balanced weight is
\(e^{-dt/2}w^p=e^{\mu t}\). In particular
\begin{equation}\label{eq:balanced}
\begin{aligned}
 [t^3]\big(w^p\mathcal U(t)\big)
   &=-6[t^3]S(t)^{-4} e^{\mu t}
       (e^{t/2}\psi_+-e^{-t/2}\psi_-+t e^{t/2}c_+)\\
   &=P(b-1)\psi_--P(b)\psi_+-P'(b)c_+\\
   &=-W_2(b).
\end{aligned}
\end{equation}
Indeed \(S(t)^{-4}=1-t^2/6+O(t^4)\), so
\(6[t^3] S(t)^{-4}e^{ut}=u^3-u=P(u)\).
Apply this at \(b,b-1\), then differentiate once at \(b\).
Oddness gives \(P(b-1)=-P(1-b)\). The right-dual sign
in \eqref{eq:diagintro} is unchanged. The two node labels
have even total parity, and the old labels stay in order.
This proves
\begin{equation}\label{eq:cancellation}
  \boxed{\displaystyle
   R_{2,g,\beta}=-\big(J-\sum_i T_i\big)-\tfrac12 B_2=0 .}
\end{equation}
Use Proposition~\ref{prop:target} and
Theorem~\ref{thm:residual} for the remaining assertions.
\end{proof}

\begin{proof}[\normalfont\bfseries Direct geometric proof of Theorem A]\phantomsection\label{proof:direct}
Let \(X\) be connected of dimension \(d\). We prove the equation for
\(L_2^X\) by comparing its two differentiating blocks on the same
ordered list of insertions. Throughout this proof the list may have
arbitrary length and arbitrary descendant levels.

\smallskip\noindent\emph{Which coefficients require a comparison.}
Fix \(g,\beta\) and write \(S=(\tau_{a_i}(x_i))_{i=1}^n\), with
\(x_i\in H^{p_i,q_i}(X)\). Take the labelled derivative
\eqref{eq:R} of \(Z^{-1}L_2(Z)\), multiplying each odd direction by
a separate odd parameter. Polarization cancels the factorial in
\eqref{eq:potential}, even when several even directions agree.
Extracting the parameters in label order recovers the graded
coefficient. These derivatives, including the value for \(n=0\),
determine the series by multilinearity and Taylor expansion.

For genus zero we use \cite{LT}, with the graded convention
of \cite[\S4]{Get}. Assume \(g\ge1\).
Write \(A_2^{\rm op},B_2^{\rm op}\) for the two upper blocks of
\(\ell_2\) in \eqref{eq:q}, reserving \(B_2\) for the numerical sum
\eqref{eq:B2}. The logarithmic derivative is
\[
 \begin{aligned}
 Z^{-1}L_2(Z)
  ={}&\mathrm{d}\mathcal F(A_2^{\rm op}q)
    +\tfrac{\hbar}{2}\big\langle B_2^{\rm op},
       \mathcal F''+\mathrm{d}\mathcal F\otimes\mathrm{d}\mathcal F
                          \big\rangle\\
    &+\tfrac1{2\hbar}\eta(C^3t_0,t_0).
 \end{aligned}
\]
The last term has no coefficient in this genus. We may take
\(\beta\) effective, since a sum of effective vertex classes is
effective. Put \(M=\overline{\mathcal M}_{g,n}(X,\beta)\),
\(r=v+n\) and \(N=r+1\).

Here is the degree check on the two remaining terms. A change
\(\tau_{a_i}(x_i)\mapsto\tau_{a_i+2-j}(c^jx_i)\) adds two to
each Hodge degree of the old product. The extra mark arising
from the dilaton shift adds three to each degree and one to the
virtual dimension. For either cut in the Hessian the sum of
unmarked virtual dimensions increases by \(d-3\) and there are
two extra markings. Thus the cut has dimension \(r+d-1\).
Its two flags contribute \((d+1,d+1)\), since the diagonal has
type \((d,d)\) and the three nonnegative indices in
\eqref{eq:hessian} sum to one. All three calculations give
the same condition \eqref{eq:weight},
\[
       \sum_i(p_i+a_i)=\sum_i(q_i+a_i)=r-2=N-3 .
\]
Thus \(N\ge3\), and the old product \(\Gamma\) has bidegree
\((r-2,r-2)\). The unstable constant index \((g,\beta,n)=(1,0,0)\)
would give \(0=-2\). In nonzero degree we use stability of maps.
In particular the argument includes the empty list whenever the
bidegree permits it.

\smallskip\noindent\emph{The first derivatives on the old universal curve.}
Let \(f_i=z^{a_i}x_i\) and let \(\partial_S\) be the product of
the labelled derivatives. Since \(q\) is affine in the variables,
the product rule gives
\[
 \begin{aligned}
 \left.\partial_S\big(\mathrm{d}\mathcal F(A_2^{\rm op}q)\big)\right|_0
 ={}&\left.\mathrm{d}(\partial_S\mathcal F)
                     \big(A_2^{\rm op}(-z\mathbf1)\big)\right|_0\\
 &+\sum_i\left.\mathrm{d}(\partial_{S\setminus i}\mathcal F)
                         (A_2^{\rm op}f_i)\right|_0 .
 \end{aligned}
\]
Here \(S\setminus i\) deletes the label \(i\). On extracting
the odd parameters the replacement is made in its old position.
For \(x\in H^{p,q}(X)\), put \(b_x=p+(1-d)/2\). By
\eqref{eq:columns} the relevant column is
\[
 A_2^{\rm op}(z^a x)
  =\sum_{j=0}^{\min(3,a+2)}
        z^{a+2-j}c^j x\,P_j(a+b_x),\qquad
 P_j(y)=\frac{P^{(j)}(y+1)}{j!}.
\]
Since \(1+b_{\mathbf1}=s=(3-d)/2\), the constant direction
gives \(-J\) and the other directions give \(+\sum_iT_i\).
The term \(j=3\) is absent from an old primary column.

We spell out the pushforward that combines these directions.
Write \(\pi:\mathcal C\to M\) for the universal curve and \(f\)
for its map to \(X\). Put
\[
 \begin{gathered}
  C_f=f^*c,\qquad K=c_1(\omega_\pi),\qquad D_i=[s_i],\\
  F_s(U,V)=\prod_{\nu=0}^2(U+(s+\nu)V),\qquad
  A=C_f+(s+1)K-\sum_i(p_i+a_i-1)D_i .
 \end{gathered}
\]
The extra mark \(x\) in \(J\) carries \(F_s(C_f,\psi_x)\).
On forgetting \(x\) the old evaluation classes pull back, while
\(\psi'_i=\pi^*\psi_i+D_i\) and \(\psi_x=K+\sum_iD_i\).
The virtual pullback used in \eqref{eq:LW} allows us to compare
these products on \(\mathcal C\). For \(a_i>0\), the relation
\(D_i^2=-D_i\pi^*\psi_i\) gives
\[
 (\psi'_i)^{a_i}-\pi^*\psi_i^{a_i}
 = D_i\pi^*\psi_i^{a_i-1}
        \sum_{l=1}^{a_i}(-1)^{l-1}\binom{a_i}{l}
 = D_i\pi^*\psi_i^{a_i-1}.
\]
As \(D_iD_j=0\) for \(i\ne j\), the difference of the products
contains at most one such correction in each summand. Since
\(D_i\psi_x=0\), restriction to this section replaces the free
polynomial by \(c_i^3\), where \(c_i=\mathrm{ev}_i^*c\).
Pushing forward therefore gives precisely the \(j=3\) summand
of \(T_i\). For \(a_i=0\) the difference and that summand both
vanish.

For the three remaining terms put \(d_i=p_i+a_i-1\) and
compare \(F_s(C_f,K+\sum_iD_i)\) with
\(F_s(C_f-\sum_i d_iD_i,K)\). Their difference at the
\(i\)-th section is described by the polynomial
\[
    G_i(u)=F_s(c_i,\psi_i+u)-F_s(c_i-d_i u,\psi_i).
\]
Indeed every monomial of the difference contains a section
factor, and its coefficient restricts by \(K|_{s_i}=\psi_i\),
\(C_f|_{s_i}=c_i\). Since \(G_i(0)=0\), the pushforward rule
\(\pi_*D_i^l=(-\psi_i)^{l-1}\) for \(l\ge1\) gives the multiplier
\[
 \frac{G_i(-\psi_i)}{-\psi_i}
  =\frac{F_s(c_i+d_i\psi_i,\psi_i)-c_i^3}{\psi_i}
  =\sum_{j=0}^2 P_j(a_i+b_i)c_i^j\psi_i^{2-j}.
\]
The numerator is divisible by \(\psi_i\) as a polynomial, and
\(s+d_i=a_i+b_i\). Multiplying by the old \(\psi_i^{a_i}\)
therefore gives exactly the remaining levels in \(T_i\).
Subtracting all corrections leaves the three factors \(A-K,A,A+K\)
on \(\mathcal C\). Thus the first block contributes \(-\mathcal I\),
where
\[
   \mathcal I=J-\sum_iT_i
     =\int_{[M]^{\mathrm{vir}}}\Gamma\,\pi_*\big((A-K)A(A+K)\big).
\]

There is also a check on this centering from the fixed locus
of Proposition~\ref{prop:corrected}. For a polynomial \(G\)
in the tangent weight \(u\),
\(\operatorname{CT}_u\big(G(u)/(1-\psi_x/u)\big)=G(\psi_x)\), by
expanding at \(u=\infty\). In \eqref{eq:onegraph} the polynomial
is \(F_s(C_f-\sum_i d_iD_i,u-\sum_iD_i)\). Its second argument
therefore becomes \(K\), giving the same \(\mathcal I\).

\smallskip\noindent\emph{The ordered cuts in the Hessian.}
For directions \(U,V\) at the two flags denote by
\(\langle U,S_I\rangle_{h,\beta_+}\) the correlator with the
sublist of labels \(I\) in their induced order. Use total-even
directions for this calculation. Write \(\partial_U,\partial_V\)
for the two flat derivatives. Before contracting the flags we have
\[
 \begin{aligned}
 &[\hbar^{g-1}Q^\beta]\,
   \left.\partial_S\big(\hbar Z^{-1}\partial_U\partial_V Z\big)
          \right|_{\mathbf t=0}\\
 &\quad=\langle U,V,S\rangle_{g-1,\beta}
  +\sum_{\substack{h=0,\ldots,g\\ \beta_++\beta_-=\beta}}
        \ \sum_{I\subseteq\{1,\ldots,n\}}
    \langle U,S_I\rangle_{h,\beta_+}
    \langle V,S_{I^c}\rangle_{g-h,\beta_-}.
 \end{aligned}
\]
Indeed \(Z^{-1}\partial_U\partial_V Z
=\mathcal F_{UV}+\mathcal F_U\mathcal F_V\). In the first term
the outside \(\hbar\) raises the exponent \(g-2\) to \(g-1\).
In the product the exponent is \(1+(h-1)+(g-h-1)=g-1\).
The subsets come from the labelled product rule. Constant
unstable factors give zero, and extracting the auxiliary
parameters restores the ordered Koszul sign on each product.

Contract using the right dual of \(\gamma_\alpha\) and write
\(b=b_\alpha\). After taking out \((-1)^{|\gamma_\alpha|}\)
the scalar in \eqref{eq:hessian} is
\[
 \frac{(-1)^{v'+1}}{j!}P^{(j)}(b-v')
   =\begin{cases}
      -P(b) & (u,v',j)=(1,0,0),\\
       P(b-1) & (u,v',j)=(0,1,0),\\
      -P'(b) & (u,v',j)=(0,0,1).
     \end{cases}
\]
The entries multiply \(\psi_+,\psi_-,c_+\), respectively.
Since \(P(b-1)=-P(1-b)\), the polynomial at the two flags
is \(-W_2(b)\). Each cut is still ordered. In particular the
subset sum has no further symmetry divisor. Including the
factor \(1/2\) in \eqref{eq:q} gives Proposition~\ref{prop:target}
in the form
\[
              R_{2,g,\beta}(S)=-\mathcal I-\tfrac12 B_2 .
\]

\smallskip\noindent\emph{A single determinant on the universal curve.}
We apply Proposition~\ref{prop:residue} to \(S\). To exhibit the
comparison with the Hessian, we follow the two traces and evaluate
the four moments of \eqref{eq:node-moments} on each diagonal
summand separately.

Let \(\rho\) denote the projection from the parameter space to
\(\mathcal C\). In the triangle \eqref{eq:move} the \(i\)-th old
insertion uses \(p_i\) evaluation rows and \(a_i\) cotangent rows.
Thus the product \(\alpha_t\) has weight \(N-3\) and cohomological
degree \(\sum_i(q_i-p_i)=0\). Its coefficient line is
\(T_t=\bigotimes_i P_i^{p_i+a_i}\). The cubic
\(\mathcal W(-6,0,0)\) in \eqref{eq:pp-cubic} supplies the missing
three rows with coefficients in
\(\mathcal R_t\otimes\mathcal P_3\). Using
\(\mathcal R_t=\det D_t\otimes(\det D_0)^\vee\otimes T_t^\vee\),
we get
\[
 \mathcal K(D_t)\otimes T_t\otimes\mathcal R_t\otimes\mathcal P_3
       \simeq \rho^*\mathcal K(T_{\mathcal C})\otimes\mathcal P_3 .
\]
In fact \(\operatorname{rk}D_t=N\), and \(D_0\) is the tangent
complex of the original curve, pulled back to the family.

This identifies the common target of the two evaluations. In a
frame of \(L_t\) the summands of weight \(N\) have the form
\(a^{N-l}\mathcal A^l(D_t)\). The determinant already has weight
\(N\), so its value on their sum is constant in the scaling
parameter \(a\) by Lemma~\ref{lem:scalar}. Taking the finite
pushforward, evaluation of the dual parameter algebra at \(1\),
and the trace on \(\mathcal C\) gives \(I(0)=I(1)\) as in
\eqref{eq:twotraces}.

Write \(\varepsilon\) for the sign in \eqref{eq:class-sign}.
At \(a=0\) the cubic is supported at the augmentation by
Theorem~\ref{prop:jet}.
The two rows of Lemma~\ref{lem:pp-zero} give
\(\ell=\varepsilon K\) and \(C(0)=\varepsilon c_1(L)\), with
\(c_1(L)=C_f-\sum_i d_iD_i\). Thus
\(C(0)+(s+1)\ell=\varepsilon A\). Substituting \(a=0\)
and \(K_1=-6\) into the constant test of
\eqref{eq:principal-table} gives
\((\varepsilon A)^3-(\varepsilon A)(\varepsilon K)^2\).
The old rows specialize to \(\pi^*\Gamma\) and the residue of
evaluation at the augmentation is one. Therefore \eqref{eq:free}
reads
\[
  I(0)=\varepsilon^3\int_{[\mathcal C]^{\mathrm{vir}}}
             \pi^*\Gamma\,(A^3-AK^2)=\varepsilon^3\mathcal I .
\]

\smallskip\noindent\emph{Matching on an ordered normalization.}
At \(a=1\) the velocity is nonzero at every smooth center,
including an old section. At a node the local expression
\(x\partial_x-y\partial_y\) vanishes. Proposition~\ref{prop:order}
passes from this locus to its cover ordering the two branches.
The finite trace of a pulled-back class is twice the original
trace. Hence the sum over ordered normalizations is multiplied by
\(1/2\), including nonseparating nodes and nodes with an
automorphism exchanging the branches.

Fix one such cut \(R\), with evaluations
\(E_R=(\mathrm{ev}_+,\mathrm{ev}_-)\). The endpoints of the
partial normalization must agree in \(X\), so the matched space is
\(Z_R=R\times^{\mathbf R}_{X^2}X\). We describe the two
operations in \eqref{eq:pp-fiber-diagram} that lead from the
velocity to the weighted diagonal.

On the ordered chart \(xy=q\) the center lies at the chosen
node precisely on the intersection \(x=y=0\). The two rows
of Lemma~\ref{lem:pp-normal} record the normal directions to
these divisors. Lemma~\ref{lem:pp-split} gives the required
nullhomotopy on their common fiber and scalar components
\(1,-1\). Both are units, so Input~III applies to the two
equations together. Formula~\eqref{eq:cartier} divides by
\(e_xe_y\) and takes the determinant on that fiber. The derived
intersection keeps both equations even over maps for which the
smoothing parameter vanishes identically.

The upper square of \eqref{eq:pp-fiber-diagram} identifies the
fiber, with the common twist suppressed, with \(F_t\).
The two inverse normal factors supply \(L_t^2\), and the dual
determinant of \(F_t\otimes L_t^\vee\) supplies \(L_t^{N-2}\).
These powers cancel \(L_t^{-N}\) in \eqref{eq:twotraces}.
The remaining normal lines cancel against the factors of
\(\mathcal R_t|_{Z_R}\) computed in Proposition~\ref{prop:residue}.
The lower square, by Lemma~\ref{lem:pp-match}, identifies the
same \(F_t\) with
\[
  U_w=\operatorname{fib}\big(
    T_R|_{Z_R}\xrightarrow{\,w\,\mathrm{d}\mathrm{ev}_+
                                   -\mathrm{d}\mathrm{ev}_-\,}
        \mathrm{ev}^*TX\big),\qquad w=e^T .
\]
Here \(T\) is the node parameter in \eqref{eq:node-T}.
At \(w=1\) this is \(T_{Z_R}\). For general \(w\) the fiber
triangle identifies its determinant with \(\det T_{Z_R}\).
Its rank is \((r+d-1)-d=N-2\). The old rows still have weight
\(N-3\), so precisely one endpoint class must enter the trace.

For \(\theta=\Gamma\psi_-,\Gamma\psi_+\) or \(\Gamma c_+\)
the type is \((N-2,N-2)\). The trace on \(Z_R\) may be computed
through its map to \(\mathcal C\) or its immersion into \(R\)
by Input~II. Appending the \(d\) matching equations as in
Input~I gives the conormal map \(\xi\mapsto(w\xi,-\xi)\).
In its top exterior power, the summand with \(p\) holomorphic
differentials on the first factor acquires \(w^p\). This is
the origin of \(\Delta_X(w)\) in Lemma~\ref{lem:match}. More
explicitly,
\[
 \begin{aligned}
  \operatorname{Tr}_{Z_R}\epsilon_{U_w}(\theta|_{Z_R})
    &=\operatorname{Tr}_R\epsilon_{T_R}
                 \big(\theta\, E_R^*\Delta_X(w)\big)\\
    &=\int_{[R]^{\mathrm{vir}}}\theta\,E_R^*\Delta_X(w).
 \end{aligned}
\]
The first equality is an equality of traces with the determinant
identification just given. The second applies \eqref{eq:traceproved}
on \(R\), where the additional \(d\) degrees of the diagonal
give the full virtual dimension. We can consequently evaluate
the parameter functional on the scalar \(w^p\) for each
K\"unneth summand.

\smallskip\noindent\emph{From the four nodal moments to the three coefficients.}
Fix \(p=p_\alpha\) and \(b=p+(1-d)/2\). Use the local scalar
\(a=a_R\) of \eqref{eq:factors}. After division at \(a=1\)
we restore \(a\) to record exterior weight as in
Proposition~\ref{prop:residue}. A term of weight \(l\) carries
\(a^{N-2-l}\), so Input~I selects \(\operatorname{CT}_a\).
In the frame based on the minus branch the two cotangent
rows are \(\varepsilon\psi_-\) and \(\varepsilon w\psi_+\).
Subtracting them from the two scalar components gives
\[
 \frac{1}{(a-\varepsilon\psi_-)(-a-\varepsilon w\psi_+)}
    =-a^{-2}-\varepsilon a^{-3}(\psi_--w\psi_+)+O(a^{-4}).
\]

Keep the jet coefficient \(m\) independent for the moment.
Lemma~\ref{lem:pp-det} gives
\(\sigma_{\rm aff}=e^{(2-d)T}\). Put
\(\lambda=p+2-d\), \(h=s+1\), and \(A_*=m+ha\).
Since the functional kills powers of \(T\) above three,
\eqref{eq:node-moments} with \(K_1=-6\) gives
\[
 \begin{aligned}
 H_p(m)&:=W_{\sigma_{\rm aff}e^{pT}}
   =W_1+\lambda W_T+\tfrac{\lambda^2}{2}W_{T^2}
                           +\tfrac{\lambda^3}{6}W_{T^3}\\
 &=A_*^3-a^2 A_*+\lambda(-3aA_*^2+a^3)
                           +3\lambda^2 a^2 A_*-\lambda^3a^3\\
 &=(A_*-\lambda a)^3-a^2(A_*-\lambda a).
 \end{aligned}
\]
Now \(\lambda-h=b-1\). Expanding the last line yields
\[
 H_p(m)=-a^3P(b-1)+a^2mP'(b-1)-3a(b-1)m^2+m^3 .
\]
The inverse normal product begins in \(a^{-2}\), so the last
two summands cannot contribute to the constant coefficient.

By Lemma~\ref{lem:pp-endpoint}, the actual coefficient is
\(m=\varepsilon w c_+\). Equation~\eqref{eq:pp-dual} places
every factor \(w\) inside the test. Thus the \(w\) in the
\(\psi_+\) term of the inverse normal factors and the \(w\)
in \(m\) each change the test \(e^{pT}\) to \(e^{(p+1)T}\).
Here \(p+1\) is an exponent in the parameter algebra, so this
calculation also applies to \(p=d\). The three contributions
to the constant term are
\[
 \begin{aligned}
 -\varepsilon\psi_-\,[a^3]H_p(0)
      &=\phantom{-}\varepsilon P(b-1)\psi_-,\\
 \phantom{-}\varepsilon\psi_+\,[a^3]H_{p+1}(0)
      &=-\varepsilon P(b)\psi_+,\\
 -\varepsilon c_+\,[a^2m]H_{p+1}(m)
      &=-\varepsilon P'(b)c_+ .
 \end{aligned}
\]
The last line explains why the derivative is evaluated at \(b\).
Their sum is \(-\varepsilon W_2(b)\), equivalently
\(\varepsilon[t^3](e^{pt}\mathcal U(t))\) in \eqref{eq:balanced}.

The right-dual sign is the one in \eqref{eq:diagintro}. The two
flags together have even parity, so moving the pair past the
ordered old product adds no sign. Summing and using the
ordering cover once gives
\[
 \begin{aligned}
  I(1)&=-\frac{\varepsilon}{2}
      \sum_R\int_{[R]^{\mathrm{vir}}}\Gamma
         \sum_\alpha(-1)^{|\gamma_\alpha|}W_2(b_\alpha)\,
                \mathrm{ev}_+^*\gamma_\alpha\,
                \mathrm{ev}_-^*\gamma^\alpha\\
      &=-\tfrac{\varepsilon}{2}B_2 .
 \end{aligned}
\]
Since \(I(0)=I(1)\) and \(\varepsilon^3=\varepsilon\), we
obtain \(\mathcal I=-B_2/2\). The factor \(1/2\) here belongs
to the evaluation of the first block. The other \(1/2\) comes
from quantizing the Hessian. Substitution gives
\[
         R_{2,g,\beta}(S)=-(-B_2/2)-B_2/2=0 .
\]

\smallskip\noindent\emph{From the coefficients to all modes.}
Reassembling the coefficients gives \(L_2Z=0\). We can now take
commutators on the full partition function. By string and
Lemma~\ref{lem:bracket},
\[
  -3L_1Z=[L_{-1},L_2]Z=0,\qquad
  -2L_0Z=[L_{-1},L_1]Z=0 .
\]
In the second bracket the double contraction contributes
\(-\tfrac12\operatorname{Str}(b(1-b))=-2\kappa\), since
\(b=\mu+\tfrac12\mathrm{id}\) as an endomorphism. This supplies
the scalar in \eqref{eq:L}.
For the higher modes we use
\[
     (1-m)L_{m+1}Z=[L_1,L_m]Z=0
               \qquad(m\ge2,\ L_mZ=0).
\]
Since \(1-m\ne0\), induction starting at \(m=2\) proves every mode.
For a disconnected target the normalized defects add over the
components by Section~\ref{sec:operators}.
\end{proof}

\begin{proof}[\normalfont\bfseries Recursive proof of Theorem A]\phantomsection\label{proof:recursive}
We start with the marked relation of Liu and Xu
\cite[Conjecture~5.1]{LX}, proved by Liu and Pandharipande
\cite[Theorem~4]{LP}. We give the induction explicitly to specify
where the geometric comparison enters. We will use
Proposition~\ref{prop:residue} only on the lists in
\(\mathcal R_X^\downarrow(g,\beta)\) of Section~\ref{sec:residual}.

\smallskip\noindent\emph{Order of induction.}
Induct first on the dimension \(d\) of a connected target.
The point and curves are covered by \cite[\S6]{Get} and
\cite{OP}, respectively. Fix \(X\) of dimension \(d\ge2\) and
assume the full system for all connected targets of smaller
dimension. Choose an integral ample divisor \(H\) on \(X\).
For \(k=1,2\) we prove \(R_{k,g,\beta}(S)=0\) in the order
\[
                   (g,\ H\cdot\beta,\ k,\ |S|)
                 \qquad\text{lexicographically}.
\]
Classes of equal ample degree can be treated separately. The
genus-zero equations hold by \cite[\S4]{Get}, and only effective
classes occur. Degree zero and \(v\le0\) are settled by
Proposition~\ref{prop:constant-all} and Corollary~\ref{cor:nonpositive}.

Fix the indices in this induction. Write \(r_k=[Q^\beta]r^X_{k,g}\)
as in Section~\ref{sec:tests}, and suppose that
\(r_k(S)\ne0\) for a list \(S\) of length \(n\) in the adapted
Hodge basis of Section~\ref{sec:residual}. All shorter coefficients
of \(r_k\) vanish, so \(S\) occurs in its lowest nonzero Taylor part.
Also \(r_{k-1}=0\) as a series in this class, by grading for \(k=1\)
and by induction in the mode for \(k=2\).

Two features of this order will be used. At genus \(g\) we
know both modes in smaller genera in \emph{all} classes, so
their derivatives at a general background vanish. For the current mode in the chosen class, the induction at
fixed genus only supplies the shorter coefficients. In particular, when \(k=1\) we cannot appeal to
mode two in the same class. All sums over effective splittings
below are finite. In fact the area of either summand is bounded
by \(H\cdot\beta\). Integration of each member of a fixed set
of closed two-forms representing a basis of \(H^2(X,\mathbb R)\) is then
bounded on the summands. The integral lattice and finiteness of
torsion give the assertion, as in Proposition~\ref{prop:lp}.

\smallskip\noindent\emph{Varying the marked relation.}
Set \(F=\hbar\log Z\), \(T=\ell_k\), \(B=T_{+-}\), and put
\[
 \begin{gathered}
  G=F+\epsilon\,\hbar Z^{-1}L_k(Z),\qquad \epsilon^2=0,\\
  f_G=q+\sum_{a\ge0}(-z)^{-a-1}\nabla_a G,\qquad
  f=f_G|_{\epsilon=0}.
 \end{gathered}
\]
Thus \(G_h=[\hbar^h]G=F_h+\epsilon r^X_{k,h}\). At this
stage the coefficient of \(\epsilon\) is an unknown series.
For lists \(I,J\) of flat directions the identity used in
Lemma~\ref{lem:lpvar} is
\[
  [\hbar^g]\Omega(z^j\partial_I f_G,\partial_J f_G)=0
  \qquad (j\ge1,\ j\ge2g-2+|I|+|J|).
\]
We recall how its first-order part follows from \eqref{eq:lp}.
Write \(V_T=(Tf)_+\). Differentiating the three terms of
\(\hbar Z^{-1}L_k(Z)\) in the loop coordinates gives \eqref{eq:lpflow},
\[
    [\epsilon]f_G=\partial_{V_T}f-Tf+
                            \tfrac{\hbar}{2}\langle B,\partial^2 f\rangle .
\]
The part in which no derivative hits \(V_T\) differentiates the
original relation along \(V_T\). When a
nonempty sublist of the old derivatives falls on \(V_T\), this
sublist is replaced by a single direction. The number of slots
does not increase, and a positive genus in the direction lowers
the genus required of the marked relation.

For clarity let \(f_I=\partial_I f\) and
\(U_j=\Omega(z^jf_I,f_J)\). The second derivatives in the
variation of the two factors give
\[
 \tfrac{\hbar}{2}\langle B,\partial^2 U_j\rangle
   -\hbar\sum_{\lambda,\rho}B^{\lambda\rho}
                     \Omega(z^jf_{I\lambda},f_{J\rho}).
\]
The subtracted term is the cross term of the product rule.
At genus \(g-1\) the two new slots
are allowed by the bound,
\[
 2(g-1)-2+(|I|+1)+(|J|+1)=2g-2+|I|+|J|.
\]
Thus both terms vanish after extraction of \(\hbar^g\).
Finally skew-adjointness combines the two terms involving \(-T\)
into \(\Omega([T,z^j]f_I,f_J)\). Writing
\(f_k(u)=\prod_{l=0}^k(u+l)\) as in Lemma~\ref{lem:lowest},
we have
\[
 \begin{aligned}
 [T,z^j]&=z^{j+k}\big(f_k(D+j)-f_k(D)\big),\\
 f_k(D+j)-f_k(D)&=
 \begin{cases}
  2jD+j(j+1),& k=1,\\
  3jD^2+3j(j+2)D+j(j+1)(j+2),& k=2 .
 \end{cases}
 \end{aligned}
\]
At the original potential the differentiated grading equation
gives \(Df=\partial_{(Dq)_+}f\). Since \(D\) commutes with
flat derivatives, \(D^a f_I\) is a sum of derivatives of \(f\)
of order at most \(|I|+a\) with genus-independent coefficients.
The increase from \(j\) to \(j+k\) therefore allows every
term of the polynomial difference. This proves preservation of
the marked identity to first order for both modes.

\smallskip\noindent\emph{The cutoff and the signs of the recursion.}
Fix a level \(m\ge0\) and an input \(x\). For \(j\ge2g\) use
the identity with a single direction \((m,x)\) in the first
slot and no direction in the second. In the notation of
Proposition~\ref{prop:lp}, put
\[
 C_h=\Omega\big(z^j\partial_{m,x} f_G^{[h]},f_G^{[g-h]}\big),
       \qquad f_G^{[h]}=[\hbar^h]f_G .
\]
Then \(\sum_{h=0}^g C_h=0\). Apply the marked identity again
with a second flat derivative in the first slot, contracting
it with \(q\) after differentiation. This is allowed since the
new bound is \(2g-2+2=2g\). Dilaton homogeneity of \(G_h\)
gives \(2-2h\) up to the genus-one additive constant. The
gradient and \(\partial_{m,x}\) remove that constant and lower
the degree twice. The nonnegative loop term \(z^m x\) at
\(h=0\) is constant. Thus
\[
 (q\cdot\partial)\partial_{m,x} f_G^{[h]}
       =-2h\,\partial_{m,x} f_G^{[h]},\qquad
 \sum_{h=0}^{g}(-2h)C_h=0 .
\]
Adding \(1/(2g)\) times the second sum to the first eliminates
\(C_g\), the only pairing with a nonnegative part in the
second slot. For \(h<g\) the residue now reads
\[
 \begin{aligned}
 C_h={}&-\delta_{h0}\,\partial_{m+j,x}G_g\\
 &+\sum_{u+v'=j-1}(-1)^u
       \mathrm{d}G_{g-h}
          \big(z^{v'}\partial_{m,x}\nabla_u G_h\big).
 \end{aligned}
\]
Indeed the pairing of \(z^{m+j}x\) with the matching negative
power has sign \((-1)^{m+j}(-1)^{m+j+1}=-1\).
Two negative powers contribute only for \(u+v'=j-1\),
with sign \((-1)^{j+v'+1}=(-1)^u\).

Take the coefficient of \(\epsilon\) in
\(\sum_{h=0}^{g-1}(g-h)C_h/g=0\). The product in the sum
gives the two terms of \eqref{eq:lp-errors}. Varying \(G_h\)
in the gradient gives zero for every \(h<g\) by induction.
Varying the outside differential gives zero for \(h>0\)
because \(g-h<g\). At \(h=0\) its multiplier is one, leaving
\[
 \partial_{m+j,x}r^X_{k,g}
   =\sum_{u+v'=j-1}(-1)^u\,
      \mathrm{d}r^X_{k,g}\big(z^{v'}\partial_{m,x}\nabla_u F_0\big).
\]
The surviving defect still has genus \(g\). The next step
explains why this suffices for induction.

\smallskip\noindent\emph{Descent in degree or length.}
To see how it acts on \(S\), single out an entry
\(\tau_{m+j}(x)\) with \(j=2g\) and \(m\ge0\), and call the
remaining list \(I\). For a sublist \(I_0\) put
\[
 y_{u,\beta_0,I_0}=[Q^{\beta_0}]
    \left.\partial_{I_0}\partial_{m,x}\nabla_u F_0
    \right|_{\mathbf t=0}.
\]
Use total-even directions and keep the order within each sublist.
Differentiating \eqref{eq:lprec} by \(I\) at the origin gives
\[
 \begin{aligned}
 &R_{k,g,\beta}\big(\tau_{m+j}(x),I\big)\\
 &\quad=\sum_{u+v'=j-1}(-1)^u
    \sum_{\substack{\beta_0+\beta_1=\beta\\I_0\sqcup I_1=I}}
    R_{k,g,\beta_1}\big(\tau_{v'}(y_{u,\beta_0,I_0}),I_1\big).
 \end{aligned}
\]
Here the partitions are of the labels, so repeated even entries
have their full multiplicities. Extracting the odd parameters in
the original order gives the Koszul signs. If \(\beta_0\ne0\),
then \(H\cdot\beta_1<H\cdot\beta\). If \(\beta_0=0\) and \(I_0\)
is empty, the vector \(y_{u,0,\varnothing}\) is zero by instability
of the constant rational two-point space. Otherwise in degree zero
we have \(1+|I_1|<n\). Every term thus vanishes, even if the new
direction is a linear combination of basis vectors. This excludes
all \(a_i\ge2g\).

For example take \(g=2\), \(m=0\), \(j=4\), with just one
other insertion \(\tau_0(y)\). When \(\beta_0=0\), this other
label must be on the rational factor. Pairing its output with
a primary \(z_0\) gives
\[
  \langle x,y,\tau_u(z_0)\rangle_{0,0}
              =\delta_{u0}\int_X xy z_0 ,
\]
because \(\overline{\mathcal M}_{0,3}\) is a point.
The entire degree-zero part of the rational factor therefore
contributes \(R_{k,2,\beta}(\tau_3(xy))\). It has one mark.
The terms with the other label still on the defect all have
strictly smaller ample degree. In this example the equality
of weights is visible as well, since replacing the two levels
\(4,0\) by \(3\) removes one subtraction of \(1\) in \eqref{eq:weight}.

\smallskip\noindent\emph{The remaining level in genus one.}
When \(g=1\) the cutoff has left levels zero and one.
For \(e=e_1(x)=zx-\partial_{0,x}\nabla_0 F_0\),
Lemma~\ref{lem:horizontal} gives
\[
   \partial_{1,x}r^X_{k,1}
        =\mathrm{d} r^X_{k,1}\big(\partial_{0,x}\nabla_0 F_0\big).
\]
We explain the cancellation at this particular level, where
the irreducible genus-one boundary contributes. In the notation
of Lemmas~\ref{lem:fiber-shift} and~\ref{lem:shifted-three},
write \(V=V_k(0)\), \(J_*=J_k(0)\), and let \(A\) be the
endomorphism of \eqref{eq:fib-aw}. For a primary \(x\)
let \(M_x\) be multiplication by \(x\) for the genus-zero
product at the given background. The genus-one defect is
\(\mathrm{d}F_1(V)+\tfrac12 B:F_0''\). Genus-zero recursion
gives \(F_0'''(e,-,-)=0\), so the Hessian term drops out.

In \eqref{eq:comm-d} write \(w(z)x=\partial_{0,x}f^{[0]}\).
The product rule for the two varying directions gives
\[
 \partial_e r^X_{k,1}
    =\partial_V\big(\mathrm{d}F_1(e)\big)
     +\mathrm{d}F_1\big((\ell_k z w(z)x)_+-\partial_Ve\big).
\]
Indeed \(\partial_e f^{[0]}=zw(z)x\). Here
\(J_*=\sum_{i=0}^k A^i b A^{k-i}\).
Using \(D(wu)=w((z\partial_z+b)u+z^{-1}Au)\) successively
in the \(k+1\) factors of \(\ell_k\) gives, modulo the
directions \(e_j\) with \(j\ge2\),
\[
  (\ell_k z w(z)x)_+
       \equiv A^{k+1}x+e_1\big((J_*+(k+1)A^k)x\big).
\]
The first term chooses \(A/z\) in every factor. In the second
term one factor preserves the power of \(z\), giving the sum
\(J_*\) and the \(k+1\) contributions from the initial \(z\).
The first term cancels \(\partial_V e=A^{k+1}x\) by
\eqref{eq:allpower-three}. Since \(\mathrm{d}F_1(e_j)=0\)
for \(j\ge2\), using
\(24\,\mathrm{d}F_1(e_1(x))=\operatorname{Str}M_x\) gives
\[
 \begin{aligned}
 24\,\partial_e r^X_{k,1}
 &=\operatorname{Str}\big(\partial_V M_x+
                   M_{(J_*+(k+1)A^k)x}\big)\\
 &=\operatorname{Str}\big(((k+1)A^k-J_*-J_*^*)M_x\big)=0 .
 \end{aligned}
\]
Indeed \eqref{eq:threeshift} gives
\(\partial_V M_x=-M_{J_*x}-M_xJ_*-J_*^*M_x\)
and \(J_*+J_*^*=(k+1)A^k\). Associativity gives
\(M_{A^kx}=A^kM_x\), and the supertrace is cyclic on the
total-even operators. The level-one formula now has just the
case \(u=v'=0\) of the preceding coefficient calculation.
Again the genus-zero series either lowers the ample degree
or takes another label. Thus only primaries remain in genus one.

\smallskip\noindent\emph{Restrictions on the lowest Taylor part.}
Write \(P_n\) for the homogeneous part of degree \(n\) of
\(r_k\). Here degree counts markings. We describe the
argument of Lemma~\ref{lem:lowest} in the order in which the
induction uses it. String and dilaton give
\[
  V_{\mathbf1}r_k=-(k+1)r_{k-1}=0,\qquad
                   (q\cdot\partial+2g-2)r_k=0 .
\]
At degree \(n-1\) only the constant parts of the two vector
fields act on \(P_n\). Hence
\(\partial_{0,\mathbf1}P_n=\partial_{1,\mathbf1}P_n=0\).
For a class \(\gamma\) of type \((1,0)\) or \((1,1)\) the
commutator in \eqref{eq:transp} vanishes, since its polynomial
difference has shift \(p_\gamma-1=0\). The period term, when
present, preserves Taylor degree. Thus \(-\partial_{0,\gamma}P_n=0\)
as well. These statements are vacuous at \(n=0\).

For \(\theta,\theta'\in H^{0,1}(X)\) two successive differences
use \(f_k(u-1)-f_k(u)=-(k+1)f_{k-1}(u)\), giving
\[
   V_\theta V_{\theta'}r_k
                =-(k+1)V_{\theta\theta'}r_{k-1}=0 .
\]
Its degree \(n-2\) part excludes a pair of these primaries.
More generally each commutator for a primary from
\(H^{0,1},H^{2,0},H^{0,2}\) takes a finite difference of shift
\(-1,1,-1\), respectively. Their Novikov derivations vanish by
type. Any scalar contraction contains a positive-degree cup
factor and has zero supertrace. After \(k+2\) differences the
polynomial of degree \(k+1\) vanishes. In degree \(n-k-2\)
the only possible term is \((-1)^{k+2}\) times the ordered
derivative of \(P_n\) in those primary directions. This proves
the asserted bound on their total number. If the order of any
of these derivatives exceeds \(n\), the corresponding bound
already holds by length.

\smallskip\noindent\emph{Finiteness of the lists.}
For the weights
\(w_i=a_i+(p_i+q_i)/2-1\), put \(W=v-k\). Let \(h\) count primaries of type
\((0,1)\), \(z_0\) those of types \((2,0),(0,2)\), and \(N_+\)
the positive weights. The first two groups have weights \(-1/2\)
and zero, respectively, with \(h\le1\) and \(h+z_0\le k+1\).
All other entries have positive weight. By \eqref{eq:weight},
\[
       \sum_{w_i>0}w_i=W+h/2,\qquad
       N_+\le 2W+h,\qquad a_i\le W+1 .
\]
Indeed each positive weight is at least \(1/2\), and
\(a_i-1\le w_i\le W+1/2\). Weights equal to \(1/2\) occur only
among the exterior variables from \(\tau_1(H^1)\) and \(\tau_0(H^3)\).
If \(l\) of these occur, then \(l\le b_1(X)+b_3(X)\),
since a repeated exterior variable is zero. The other positive
weights are at least one. It follows that
\[
 W+h/2\ge N_+-l/2,\qquad
 N_+\le\left\lfloor W+\frac{h+b_1(X)+b_3(X)}2\right\rfloor .
\]
Also \(W\) is an integer and \(W\ge-h/2\ge-1/2\), so
\(k\le v\). Combining these inequalities with the descendant
cutoff gives
\[
 a_i\le\min(2g-1,W+1),\qquad
 n=N_++h+z_0\le 2W+h+k+1=2v-k+1+h .
\]
This proves membership in \(\mathcal S_k(g,\beta)\) by
\eqref{eq:finite-two}.

If \(S=(\tau_0(\gamma),I)\) with \(\gamma\in H^{0,2}(X)\) or
\(\gamma\in\overline{K_\beta}\), a lone such entry violates the
two equalities in \eqref{eq:weight}. For nonempty \(I\),
Theorem~\ref{thm:slide-primary} gives
\[
 r_k(\tau_0(\gamma),I)
   =\sum_{i\in I:\,a_i>0}r_k(I_i^-(\gamma))
                         +(k+1)r_{k-1}(\gamma I)=0 .
\]
In the first terms one removes the primary and replaces an
entry \(\tau_{a_i}(x_i)\) of \(I\) by
\(\tau_{a_i-1}(\gamma x_i)\). The resulting list has \(n-1\)
entries. In the last term one multiplies the first class of
\(I\) by \(\gamma\) and uses the preceding mode. These two
applications of the induction justify the primary omissions
at this stage.

\smallskip\noindent\emph{Passage to mode two.}
For \(k=2\) keep \(S\) itself. For \(k=1\) we need an identity
that holds before mode two is known in the given class. Put
\(A_m=Z^{-1}L_m(Z)\) as in \eqref{eq:L}. The string operator
is a vector field plus multiplication, so its product rule gives
\[
 \begin{aligned}
  [L_{-1},L_2]Z
  &= L_{-1}(A_2Z)-L_2(L_{-1}Z)\\
  &= (V_{\mathbf1} A_2)Z+A_2 L_{-1}Z
   = (V_{\mathbf1} A_2)Z .
 \end{aligned}
\]
By Lemma~\ref{lem:bracket} the left side is \(-3A_1Z\).
Divide by \(Z\) and take the coefficient of
\(\hbar^{g-1}Q^\beta\). Since
\[
 V_{\mathbf1}=-\partial_{0,\mathbf1}
                    +\sum_{a\ge0}\partial_{a,t_{a+1}},
\]
a labelled derivative can hit the coefficient \(t_{a+1}\)
only at a positive level \(a+1\). All other derivatives then
act on \(r_2\). Evaluating at the origin gives
Corollary~\ref{cor:cubic-tests},
\[
        3r_1(S)=r_2(\tau_0(\mathbf{1}),S)
                       -\sum_{i:\,a_i>0}r_2(S_i^-).
\]
Both operations decrease each sum in \eqref{eq:weight} by one.
Every resulting list is therefore admissible for mode two.
If \(S\) is empty, the unit term alone remains, as happens for
\(v=1\) on a Hodge--Tate target. In genus one there are also no
lowering terms. In higher genus we retain every lowered primary
with its multiplicity. Indeed, when proving mode one we have
neither vanishing of \(r_1\) nor minimality of the new lists for
\(r_2\), the hypotheses used for the primary restrictions above.

For instance, for an even divisor \(D\) of type \((1,1)\)
and \(S=(\tau_1(D),\tau_1(D))\), the identity reads
\[
 3r_1(S)=r_2(\tau_0(\mathbf1),S)
                     -2r_2(\tau_0(D),\tau_1(D)).
\]
Here the two labels give the same lowered list up to permutation.
If \(r_1\) were already zero, Lemma~\ref{lem:lowest} would
exclude this primary divisor from the lowest nonzero Taylor
part of \(r_2\). Here \(r_1\) is the unknown, so we retain
the last term with its factor of two.

\smallskip\noindent\emph{Which mode-two coefficients remain.}
Let \(S'\) be any list just obtained, including \(S\) itself
when \(k=2\). For \(k=1\) the original length bound is \(2v+h\)
and at most one new mark is added. For \(k=2\) the bound is
\(2v-1+h\). Neither operation increases the largest level.
Consequently
\[
       |S'|\le 2v+2,\qquad a'_i\le\min(2g-1,v)
\]
as in \eqref{eq:finite}. The basis and the ranges of all
indices are finite for fixed \(X,g,\beta\). We now account for
each list by the last reductions of Section~\ref{sec:residual},
which do not require minimality of \(S'\).

First, Theorem~\ref{thm:slide-threefold} removes a product of
\(\lfloor d/2\rfloor\) holomorphic two-forms or its conjugate.
For \(d\ge3\) Corollary~\ref{cor:slide-oneplus} also applies to
a product of \(s\) forms in \(K_\beta\) and \(t\) holomorphic
two-forms with \(s+2t\ge d-1\), or to its conjugate. The factors
may be distributed among the old insertions.

For a vertical class of a smooth projective fibration
\(p:X\to B\), consider also a factor
\(\gamma\in p^*(H^{2,0}(B)\oplus H^{0,2}(B))\) of pure type.
Every effective summand is vertical by nonnegativity of its base
degree. Proposition~\ref{prop:slide-cases} therefore applies to
the single derivatives and to any positive-genus vertex carrying
this factor. On a connected cut use
Proposition~\ref{prop:cycle-slide}, including when the
normalization is rational. On a separating cut there is at least
one vertex of positive genus. If the factor lies on the other,
rational vertex, use \eqref{eq:slide} to move it to its flag.
For example, to move it from minus to plus use
\[
 (1\otimes\gamma)\Delta_P
                =(\gamma\otimes1)\Delta_{P(\,\cdot+p_\gamma)}
\]
from \eqref{eq:shift-diagonal}. This changes only the polynomial
in the diagonal weights. On the positive-genus vertex every term
then vanishes by the same proposition. This explains why these
special cases suffice without assuming the general vanishing
\eqref{eq:slide-vanishing}.

Next, for a smooth projective fibration as in
Theorem~\ref{thm:any-family}, the vertical equations in genus
\(g\ge2\) hold when \(\dim B\ge3\), or when \(\dim B=2\) and
\(c_1(TB)=0\) rationally. For a holomorphic symplectic base,
Corollary~\ref{cor:family-abelian} also gives the nonvertical
equations in positive genus.

\smallskip\noindent\emph{Where the target dimension decreases.}
The remaining transfer concerns genus-one vertical equations.
Take a smooth connected fiber \(i:Y\hookrightarrow X\) over a
base of dimension \(m>0\) in the table following
\eqref{eq:residual-transfer}. For a product use
Theorem~\ref{thm:transfer-all}. For a holomorphic symplectic
base or a surface with rationally zero \(c_1(TB)\) use
Corollary~\ref{cor:family-abelian}. The remaining row uses
Corollary~\ref{cor:family-top} for \(m\ge2\) with
\(c_{m-1}(TB)=0\) rationally and finite monodromy on
\(H^*(Y,\mathbb C)\).

In each case the series identity and its coefficient are
\[
 \begin{aligned}
 (r^X_{2,1})^{\rm v}(\mathbf t)
     &=\chi(B)\,i_\# r^Y_{2,1}(i^*\mathbf t),\\
 r_2(S')&=\chi(B)
       \sum_{\substack{\gamma\ \mathrm{effective}\\ i_*\gamma=\beta}}
                  R^Y_{2,1,\gamma}(i^*S') .
 \end{aligned}
\]
Indeed each flat derivative in \(z^a x\) on the first line
acts on the fiber series in \(z^a i^*x\). The map \(i_\#\)
takes \(Q^\gamma\) to \(Q^{i_*\gamma}\), so all fiber classes
with the indicated image contribute, each with its coefficient.
The sum is finite since \((i^*H)\cdot\gamma=H\cdot\beta\) and
\(i^*H\) is ample. As \(\dim Y<d\), the outer induction gives
zero on every restricted list, even if it is outside the test
set on \(Y\). This justifies passing from \(\mathcal R_X\) to
\(\mathcal R_X^\downarrow\) without dividing by \(\chi(B)\)
or choosing a unique lift of \(\beta\).

\smallskip\noindent\emph{The residual comparison and conclusion.}
Every \(S'\) that has survived these operations belongs to
\(\mathcal R_X^\downarrow(g,\beta)\). We verify the comparison
simultaneously for all members of this set. Fix any member \(U\),
whether or not it came from the chosen \(S\). It has the
mode-two bidegree, and hence satisfies the hypotheses of
Proposition~\ref{prop:residue}. For that list the diagonal term
of first Hodge index \(p_\alpha\) has, by \eqref{eq:balanced},
\[
 \begin{aligned}
 [t^3]\big(e^{p_\alpha t}\mathcal U(t)\big)
    &=P(b_\alpha-1)\psi_- -P(b_\alpha)\psi_+
                            -P'(b_\alpha)c_+\\
    &=-W_2(b_\alpha).
 \end{aligned}
\]
Summing with the right-dual signs and the factor \(1/2\)
gives \eqref{eq:residual-goal} on the whole set. In particular,
with \(J,T_i,B_2\) evaluated on \(U\),
\[
         J-\sum_iT_i=-\tfrac12 B_2,\qquad
         r_2(U)=-J+\sum_iT_i-\tfrac12 B_2=0
\]
by Proposition~\ref{prop:target}. This is the only application of
Proposition~\ref{prop:residue} in this proof. If the residual
set is empty, the preceding vanishings and transfer already
account for all the mode-two coefficients required here.

For \(k=2\) we have contradicted \(r_2(S)\ne0\) directly.
For \(k=1\) every term of the string identity vanishes, giving
the same contradiction to \(r_1(S)\ne0\).

We have proved both modes in every genus and class on the fixed
target. Thus \(L_1Z_X=L_2Z_X=0\) as identities of series.
Lemma~\ref{lem:bracket} now gives all higher modes. Together with string and grading this
establishes the full system in dimension \(d\), completing the
outer induction. Finally apply the component formula of
Section~\ref{sec:operators}.
\end{proof}

The reduction limits the lists to be checked, while the direct
proof uses every admissible list. Both arguments depend on
Proposition~\ref{prop:residue}.
Theorems~B and~C, Proposition~\ref{prop:constant-all} and
Theorem~\ref{thm:slide-threefold} are independent of this
trace comparison.

\begin{corollary}[The graph equality]\label{cor:graph-equality}
For every positive-genus list satisfying \eqref{eq:weight}
in mode two,
\begin{equation}\label{eq:combined}
 \boxed{\begin{aligned}
 \mathcal G_S(1,\mathbf{1};\Gamma)
   -\sum_i\mathcal G_M(a_i,x_i;\Gamma_{\widehat i})
  &=\int_{[M]^{\mathrm{vir}}}\Gamma\,\pi_*(A^3-AK^2)\\
  &=-\tfrac12 B_2 .
 \end{aligned}}
\end{equation}
\end{corollary}
\begin{proof}
The first equality follows from Propositions~\ref{prop:graphjet}
and~\ref{prop:corrected}. The second is precisely vanishing
of the indicated coefficient by Theorem A and
Proposition~\ref{prop:target}.
Equivalently, if \(\mathcal G_{\rm corr}\)
denotes the single fixed contribution on the left of \eqref{eq:onegraph},
Proposition~\ref{prop:cutjet} gives
\begin{equation}\label{eq:graphsum}
 \boxed{\displaystyle
 \mathcal G_{\rm corr}+\frac12\sum_R\operatorname{CT}_{U,V}\int_{X^2}
                     \mathcal K(U,V)\,\mathcal J_R(U,V)=0.}
\end{equation}
This proves the equality of the positive-genus derivatives in
\eqref{eq:heat}.
\end{proof}

Ordinary localization and the forgetful identities give the first
equality. In the independent cases the second follows without
weighted matching of determinant complexes. On the remaining
lists \eqref{eq:graphsum} follows from the comparison and
cannot serve as a premise for \eqref{eq:residue}.

\begin{remark}[The coefficient for a higher mode]
There is also an algebraic check in arbitrary positive mode \(k\).
Put \(m=k+1\). Consider the formal multiplier
\[
            (-1)^m m!\,a^m e^{-(\delta+m-1)t/2} S(t)^{-m-1}.
\]
For \(m=3\) this is the multiplier of \eqref{eq:pp-factor}
before the line exponential. For \(u+v+j=m-2\) expand the
two normal denominators and the line exponential as above,
dividing by \(\eta^m\).
The coefficient of \(\psi_+^u\psi_-^v c_+^j\) including
\(w^p\) is
\[
 \frac{(-1)^{v+1}}{j!}\partial_b^j
 \left(m![t^m]\frac{e^{(b+(m-3)/2-v)t}}{S(t)^{m+1}}\right)
     =(-1)^{v+1}P_{k,j}(b-v-1).
\]
Indeed, with \(y=e^t-1\) the expression inside parentheses
is \(m![y^m](1+y)^{b+m-2-v}\), the rising product starting
at \(b-v-1\). This recovers \eqref{eq:hessian} after restoring
diagonal parity. This is a coefficient calculation. The proof
of Theorem A uses the geometric comparison only in mode two.
\end{remark}
\subsection{Calibration by constant maps and a ruling}\label{sec:degreezero}

Keep the notation of \eqref{eq:LW} and separate the ordered cuts in
\eqref{eq:B2} according to whether their normalization is connected.
Thus
\[
 I_2=\int_{[M]^{\mathrm{vir}}}\Gamma\,\pi_*(A^3-AK^2)=J-\sum_iT_i,\qquad
 B_2=B_{\rm irr}+B_{\rm sep},\qquad r=\operatorname{vdim} M=v+n .
\]
The desired equation \eqref{eq:goal} is \(I_2=-B_2/2\).
Neither column of cut integrals includes the factor \(1/2\).
The expression for the defect in Proposition~\ref{prop:target}
alone does not give uniform coefficients at fixed \(d,r\).
The following tests determine the coefficients once uniformity
is known.

\begin{proposition}[One coefficient]\label{prop:calibration}
Fix \(d\ge0\) and \(r\ge2\). Suppose that \(I_2=\lambda_{d,r}B_2\)
on the positive-genus stable data of bidegree \eqref{eq:weight} in
mode two, with the same coefficient at fixed \(d,r\).
Then \(\lambda_{d,r}=-1/2\). It suffices to impose the comparison
on the data under consideration and the single list
\[
 X=\mathbb{P}^d,\qquad g=1,\quad\beta=0,\qquad
 \tau_0(\mathbf{1})^2\tau_1(\mathbf{1})^{r-2}.
\]
\end{proposition}

\begin{proposition}[Two coefficients]\label{prop:twocalibration}
Fix \(d\ge1\) and \(r\ge2\). Suppose instead that the comparison is
\begin{equation}\label{eq:twocalibration}
 I_2=\lambda_{\rm irr}B_{\rm irr}+\lambda_{\rm sep}B_{\rm sep}.
\end{equation}
If the same pair of coefficients applies to the data under
consideration and the following two genus-one lists, then
\(\lambda_{\rm irr}=\lambda_{\rm sep}=-1/2\).
Take \(X=\mathbb{P}^1\times\mathbb{P}^{d-1}\), with \(H\) the hyperplane class
of the first factor and \(F\) the first ruling. Use
\[
 \begin{array}{c|c|c}
 \text{row}&\beta&\text{old insertions}\\ \hline
 0&0&\tau_0(\mathbf{1})^2\tau_1(\mathbf{1})^{r-2}\\
 1&F&\tau_0(H)^{r-2}
 \end{array}
\]
The second list is empty for \(r=2\).
\end{proposition}

The first proposition avoids any calculation in positive degree.
The second uses a ruling to distinguish separating from
nonseparating cuts. We compute the rows for an arbitrary
second factor.

\subsubsection*{The Hodge sum}
For a smooth projective \(e\)-fold \(Y\), set
\[
 y=\int_Y c_e(TY)=\chi(Y),\qquad
 w=\int_Y c_1(TY)c_{e-1}(TY),\qquad c_{-1}=0 .
\]
The second moment of the first Hodge index is
\begin{equation}\label{eq:calmoment}
 \sum_{p,q}(-1)^{p+q}(p-e/2)^2 h^{p,q}(Y)=ey/12+w/6 .
\end{equation}
Indeed, apply Hirzebruch--Riemann--Roch to
\(\sum_p(-e^t)^p\Omega^p_Y\) and multiply by \(\exp(-et/2)\).
The factor at a Chern root \(x\) is
\[
 x\,\frac{\sinh((x-t)/2)}{\sinh(x/2)}
 =x\bigl(1-\tfrac12t\coth(x/2)+t^2/8+O(t^3)\bigr).
\]
In the second derivative the single-factor terms give \(ey/4\).
For \(i<j\), the degree-zero part of
\(\tfrac12\coth(x_i/2)\coth(x_j/2)\) is
\((x_i/x_j+x_j/x_i)/6\). After multiplication by \(\prod_i x_i\)
the denominators cancel. The sum over pairs integrates to
\((w-ey)/6\), giving \eqref{eq:calmoment}.

\subsubsection*{The constant row}
For a smooth projective \(d\)-fold \(X\) put
\[
 U=\frac{\chi(X)}{24},\qquad V=-\frac1{24}\int_X c\,c_{d-1}(TX),
 \qquad D_*(x)=P(x)U+P'(x)V,\qquad P(x)=x^3-x .
\]
Denote the three integrals of row zero divided by \((r-1)!\)
by \(I^0,B^0_{\rm irr},B^0_{\rm sep}\). We obtain
\begin{equation}\label{eq:calzero}
 \begin{aligned}
 I^0&=D_*(s+1)-2D_*(s),\\
 B^0_{\rm irr}&=-12(sU+V),\qquad B^0_{\rm sep}=2D_*(s-1).
 \end{aligned}
\end{equation}
At \(r=2\) the constant elliptic obstruction bundle
\(\mathbb{E}^\vee\otimes TX\) has Euler class
\(c_d(TX)-\lambda_1 c_{d-1}(TX)\), since \(\lambda_1^2=0\).
Here \(\lambda_1=c_1(\mathbb{E})\) on the curve space.
The two integrals of \(\psi_1\) and \(\lambda_1\) on
\(\overline{\mathcal{M}}_{1,1}\) are \(1/24\), giving
\(\left\langle \tau_1(\mathbf{1})\right\rangle_{1,0}=U\) and \(\left\langle \tau_0(c)\right\rangle_{1,0}=V\).
Apply string twice to \(J\) and once to each \(T_i\).

On the connected cut the two cotangent integrals on \(\overline{\mathcal{M}}_{0,4}\)
are one, and \(c_+\) gives excess target degree. The signed diagonal
and \(P(b)+P(1-b)=3b(b-1)\) give
\[
 3\sum_{p,q}(-1)^{p+q}
       \bigl((p-d/2)^2-1/4\bigr)h^{p,q}(X)=-12(sU+V)
\]
by \eqref{eq:calmoment}. On the separating cut the rational side
carries both units. Its flag cotangent vanishes. With this side
first, a top-degree label leaves the unit at the elliptic flag,
with coefficient \(P(s-1)\). For \(c_+\) the rational label has
degree \(2d-2\), leaving \(c\) on the elliptic side with coefficient
\(P'(1-s)=P'(s-1)\). This term is absent for \(d=0\).
The reverse order gives the same answer.

With \(n\ge2\) old marks, a further dilaton mark multiplies \(J\)
by \(n+1\) and each existing \(T_i\) by \(n\). Its own replacement
is the old \(J\). Thus \(I_2\) acquires the factor \(n\), as does
the connected cut. On each separating cut the two possible dilaton
factors add to \(n\). A rational component destabilized by forgetting
the new mark gives zero because the dilaton class on \(\overline{\mathcal{M}}_{0,3}\)
vanishes. This explains the factorial in \eqref{eq:calzero}. In
particular,
\[
 I^0+\tfrac12 B^0_{\rm sep}
  =D_*(s+1)-2D_*(s)+D_*(s-1)=6(sU+V)=-\tfrac12 B^0_{\rm irr}.
\]

\begin{proof}[Proof of Proposition~\ref{prop:calibration}]
For \(X=\mathbb{P}^d\), the Euler sequence gives
\(U=(d+1)/24\), \(V=-\binom{d+1}{2}U\). Thus
\[
 I^0=\frac{d+1}{192}(3d^4-2d^3-34d^2-50d+75).
\]
For \(d=0,1,2,3,4\) the quartic takes the values
\(75,-8,-129,-192,-29\). Its expansion in \(d-5\) has strictly
positive coefficients. Thus \(I^0\ne0\) and the computed ratio
is \(-1/2\). The same reasoning works at a fixed target whenever
its own \(I^0\) is nonzero.
\end{proof}

\subsubsection*{The ruling row}
Let \(X=\mathbb{P}^1\times Y\) with \(Y\) connected of dimension \(e=d-1\).
Write \(c_Y=c_1(TY)\). We have \(s=1-e/2\), \(c=2H+c_Y\),
\(U=y/12\) and \(V=-(y+w)/12\). Keep the ruling row unscaled.
Its entries are
\begin{equation}\label{eq:calruling}
 \begin{aligned}
 B^1_{\rm irr}&=(e-2)y+2w,\qquad B^1_{\rm sep}=2P'(s-1)V,\\
 I^1&=\frac{y+w}{12}P'(s+1)-(s+1)w .
 \end{aligned}
\end{equation}

First take \(r=2\). The spaces of degree-one rational maps to
\(\mathbb{P}^1\) with one and two marks identify via evaluation with
\(\mathbb{P}^1\) and \(\mathbb{P}^1\times\mathbb{P}^1\). In the latter the diagonal
represents the contracted bubble carrying both marks.
Consequently \(\psi_+=-2H_++[\Delta]=H_--H_+\) and
\(\psi_-=-\psi_+\). The constant \(Y\)-factor contributes no
obstruction in genus zero. For a Hodge basis vector on \(Y\) of
first index \(p\) put \(t=p-e/2\) and \(D_0(t)=P(t)-P(1-t)\).
In the first flag the \(\mathbb{P}^1\) classes \(\mathbf{1},H\) give respectively
\(-D_0(t)+2P'(t)\) and \(D_0(t+1)\). Indeed the second flag then
carries \(H,\mathbf{1}\), respectively, and the \(c_Y\) term has excess
degree on \(Y\). Their sum is \(12t^2-2\).
Summing with the parity sign in \eqref{eq:B2} and using
\eqref{eq:calmoment} proves the connected formula.

For a separating cut, stability forces a degree-one rational map
and a constant elliptic map. Put the rational side first. Dimension
sets \(b_\alpha=e/2\) in the \(\psi_+\) and \(c_+\) terms and
\(b_\alpha=1+e/2\) in the \(\psi_-\) term. Thus
\(P(1-b_\alpha)=-P(e/2)\) in the last term.
The ordinary diagonal now gives the integral on \(X\times\overline{\mathcal{M}}_{1,1}\)
of
\[
 \bigl(P(e/2)(-2H-\lambda_1)+P'(e/2)c\bigr)
        \bigl(c_d(TX)-\lambda_1 c_{d-1}(TX)\bigr).
\]
The cotangent contribution cancels because
\(2\int_X Hc_{d-1}(TX)=\int_Xc_d(TX)=2y\).
The other contribution is \(P'(e/2)V\). The reverse order gives
the same result since the cotangent terms exchange and
\(P'(-e/2)=P'(e/2)\) for the \(c\) term.

For the free integral, write \(\lambda=\lambda_1\) and take the
following four brackets in degree one on \(\mathbb{P}^1\).
\begin{equation}\label{eq:calfour}
 \begin{aligned}
 \left\langle \tau_3(\mathbf{1})\right\rangle_1&=0,&\left\langle \tau_2(H)\right\rangle_1&=1/24,\\
 \left\langle \lambda\tau_2(\mathbf{1})\right\rangle_1&=-1/12,&
 \left\langle \lambda\tau_1(H)\right\rangle_1&=1/12 .
 \end{aligned}
\end{equation}
Indeed \(12\lambda=\delta_{\rm irr}\) on \(\overline{\mathcal{M}}_{1,1}\),
and the Hodge line pulls back under stabilization.
The factor \(1/2\) for the two orders of normalization cancels
the two terms of the \(\mathbb{P}^1\) diagonal. Pullback and splitting
give
\[
 \left\langle \lambda\tau_a(x)\right\rangle_1
       =\frac1{12}\left\langle \tau_a(x),\mathbf{1},H\right\rangle_0 .
\]
For \((a,x)=(2,\mathbf{1}),(1,H)\), string reduces the right-hand
brackets to \(\left\langle \tau_1(\mathbf{1}),H\right\rangle_0=-1\) and
\(\left\langle H,H\right\rangle_0=1\), respectively. To obtain the first line of
\eqref{eq:calfour}, compare \(\psi\) with its stabilization
\(\lambda\) on \(\overline{\mathcal{M}}_{1,1}\). The excess divisor puts the mark
on a positive-degree rational tail. Its elliptic component is
constant, and only \(\left\langle H\right\rangle_{1,0}=-1/24\) contributes. Hence
\[
 \left\langle \tau_a(x)\right\rangle_1=\left\langle \lambda\tau_{a-1}(x)\right\rangle_1
          -\frac1{24}\left\langle \tau_{a-1}(x),\mathbf{1}\right\rangle_0,\qquad a\ge1 .
\]
For \((a,x)=(3,\mathbf{1}),(2,H)\), the last two rational brackets are
\(-2,1\) by string and the one-marked calculation
\(\psi=-2H\), \(\int_{\mathbb{P}^1}H=1\).

In class \(F\) the projection to \(Y\) is constant. In a family
it factors through the base by rigidity and \(\pi_*\mathcal{O}=\mathcal{O}\).
The moduli space therefore has the additional factor \(Y\).
The summand \(R\pi_*\mathcal{O}\otimes TY\) of the deformation complex
supplies its tangent bundle and the excess obstruction bundle
\(\mathbb{E}^\vee\otimes TY\). By the excess formula
\cite[Propositions 5.6 and 7.3]{BF} the virtual class acquires
the Euler factor \(c_e(TY)-\lambda c_{e-1}(TY)\). Thus two or more powers
of \(c_Y\) give zero. From \(H^2=0\) and \eqref{eq:calfour},
\[
 \begin{array}{c|cccc}
 \text{input}&\tau_3(\mathbf{1})&\tau_2(c)&\tau_1(c^2)&\tau_0(c^3)\\ \hline
 \text{integral on }X&0&(y+w)/12&-w/3&0
 \end{array}
\]
The coefficients \(P(s+1),P'(s+1),3(s+1),1\) yield \(I^1=J\)
as claimed.

To add old divisors, let \(A(k)\) denote the free integral with
\(k\) old \(H\)'s, and \(D(k)\) the integral of one changed \(H\)
with \(k\) unchanged ones. Since \(b_H=s\), \(H\cdot F=1\) and
\(H^2=0\), the divisor equation gives
\[
 A(k+1)=A(k)+D(k),\qquad D(k+1)=D(k).
\]
Thus \(I_2=A(k)-kD(k-1)=A(0)\) for \(k>0\).
In either cut the degree terms sum to the old integral.
The flag corrections from lowering \(\psi_+\) with first label
\(\mathbf{1}\) and lowering \(\psi_-\) with first label \(H\) both
put \(H\) on each \(\mathbb{P}^1\) flag. Their respective coefficients
for the same \(Y\)-label are \(P(t)\) and \(P(-t)\), so they
cancel. The other corrections contain \(H^2\). A destabilized
constant rational component carries two old \(H\)'s and also
vanishes. This proves \eqref{eq:calruling} for every \(r\ge2\).
Since \(P'(s+1)-P'(s-1)=12s\),
\[
 I^1+\tfrac12(B^1_{\rm irr}+B^1_{\rm sep})
   =s(y+w)-(s+1)w-sy+w=0 .
\]

\begin{proof}[Proof of Proposition~\ref{prop:twocalibration}]
For \(Y=\mathbb{P}^{d-1}\), the Euler sequence gives \(y=d\) and
\(w=d^2(d-1)/2\). Set \(L=d^2-d+2\) and
\(f=-dL(3d^2-6d-1)/48\).
By \eqref{eq:calzero} and \eqref{eq:calruling} the matrix of the
two cut columns, with only row zero divided by \((r-1)!\), is
\[
 M_d=
 \begin{pmatrix}
 d(d^2-1)/2 & f-\dfrac{d(d-1)(d-3)(d+1)}{48}\\[3pt]
 d(d^2-3) & f
 \end{pmatrix}.
\]
Its determinant is
\[
 \frac{d^2}{96}\Bigl((d^2-5)L(3d^2-6d-1)
      +2(d^2-3)(d-1)(d-3)(d+1)\Bigr).
\]
The parentheses equal \(32,-2\) for \(d=1,2\), respectively.
For \(d\ge3\) the first term is positive and the second
nonnegative. Subtracting the two computed identities from
\eqref{eq:twocalibration} now gives
\[
 M_d\binom{\lambda_{\rm irr}+1/2}{\lambda_{\rm sep}+1/2}=0 .
\]
Invertibility proves the claim. The same argument applies to
coefficients uniform on a fixed product whenever its two rows
have nonzero determinant.
\end{proof}

For example \(M_3=\left(\begin{smallmatrix}12&-4\\18&-4\end{smallmatrix}\right)\).
In dimension three all genus-one constant rows of the specified
form satisfy \(B^0_{\rm irr}=-12V,\ B^0_{\rm sep}=4V\) since \(s=0\).
The ruling distinguishes the two coefficients.

\subsubsection*{The point target}
At \(d=0\) the scaled constant row is
\((B^0_{\rm irr},B^0_{\rm sep})=(-3/4,-1/32)\).
For \(r\ge4\) a second test uses genus two and
\(\tau_2(\mathbf{1})\tau_1(\mathbf{1})^{r-4}\). At \(r=4\), suppressing
unit labels, the two cut entries are
\[
 \left(-\tfrac34\left\langle \tau_2\tau_1\tau_0\right\rangle_1,\,
       -\tfrac34\left\langle \tau_2\tau_0\right\rangle_1\left\langle \tau_1\right\rangle_1\right)
       =(-1/16,-1/768).
\]
Here \(P(1/2)=-3/8\). On the connected cut the two cotangent
terms are equal. On the separating cut only the split into two
elliptic components is stable, and dimension places the cotangent
on the component without the old mark. The two orders give the
factor two. String and dilaton give the displayed values.
The established point theory \cite[\S6]{Get} gives
\(\left\langle \tau_3\tau_2\right\rangle_2=29/5760\) and
\(\left\langle \tau_4\right\rangle_2=1/1152\), so
\[
 I_2=\frac{105}{8}\frac{29}{5760}
      -\frac{315}{8}\frac1{1152}=\frac{49}{1536}
      =-\tfrac12(B_{\rm irr}+B_{\rm sep}).
\]
Each added dilaton multiplies all three entries by \(2g-2+n\)
with \(n\) the previous number of marks. The ratios of the two
cut entries are \(24\) and \(48\), hence they distinguish the
coefficients for \(r\ge4\). At \(r=2,3\) the conditions
\(r=3g-3+n\) and \(\sum_i a_i=r-2\) leave only the genus-one
row up to permutation. In particular at \(g=2,r=3\) there is
no mark to carry the required degree one. Exactly the combination
\(24\lambda_{\rm irr}+\lambda_{\rm sep}=-25/2\) is determined
in these two cases.

The calibration lists can lie outside the reduced tests of
Section~\ref{sec:tests}. A comparison on those tests must also
cover the calibration lists with the same coefficients at fixed
\(d,r\) for the argument to apply. The proof of Theorem~A
computes the two contributions directly, without a uniformity
assumption.

\begin{corollary}[An alternative geometric implication]\label{cor:uniform}
For each \(d\ge1\) and \(r\ge2\), suppose \eqref{eq:twocalibration}
holds with a common pair of coefficients on the residual tests
\(\mathcal R_X^\downarrow\) of that \(d,r\) and on the two rows of
Proposition~\ref{prop:twocalibration}. Then \eqref{eq:main} holds
for every smooth projective target.
\end{corollary}
\begin{proof}
The weight condition gives \(r=v+n=2+\sum_i(p_i+a_i)\ge2\).
For positive target dimension Proposition~\ref{prop:twocalibration}
therefore gives \eqref{eq:goal} on every required list. Apply
Theorem~\ref{thm:residual}. The two calibration rows are needed
as explicit additional instances of the comparison even when
the reduction removes them from the tests. In dimension zero use the point theorem
\cite[\S6]{Get} and the component decomposition in
Section~\ref{sec:operators}.
\end{proof}

\subsection{Scope of the comparison}
Equation~\eqref{eq:residue} compares the corrected integral with
the contributions at the original nodes. The section divisors
in \eqref{eq:LW} have already accounted for the old marks.
The balanced coefficient in \eqref{eq:balanced} is the negative
of \(W_2\) in \eqref{eq:W2}.

Theorem~\ref{prop:jet} and Proposition~\ref{prop:pp-essential}
allow us to use the simple pole \(t/z\) on the original universal
curve. The comparison still requires the global trace and the
identification of the nodal terms. Lemma~\ref{lem:pp-endpoint}
computes the field at the node, Lemma~\ref{lem:pp-euler} supplies the two normal factors
for the simultaneous division of Appendix~\ref{app:cartier},
and Lemma~\ref{lem:pp-det} determines the affine determinant.
The moments \eqref{eq:node-moments} explain why the same
comparison holds for every lift with \(K_1=-6\).
\appendix
\section{Determinants of sections}\label{app:linear}
We construct the determinant used in Section~\ref{sec:inputs}.
Appendix~\ref{app:trace} constructs the finite counit and
compares its trace with the virtual class.
Appendix~\ref{app:ambient} extends the insertions and
Appendix~\ref{app:cartier} proves simultaneous division.

Only complexes of nonnegative rank enter the calculation.
In this range a single normalization on a space of matrices
suffices.
Write \(T_V=\det V[\operatorname{rk} V]\) for a bundle and use the symmetry
of graded lines. All tensor products in the next four sections are derived.

\begin{lemma}\label{lem:unit}
Let \(P\) be perfect of amplitude \([-1,0]\) and rank \(n\ge0\).
For \(B=\operatorname{Sym} P\) over \(A\) there is a base-change compatible unit
\begin{equation}\label{eq:unit}
 A\simeq \mathcal D(P):=
 R\operatorname{Hom}_B(A,B\otimes\det_{\mathbb{Z}}P),
 \qquad \det_{\mathbb{Z}}P=\det P[n].
\end{equation}
It is multiplicative for direct sums of such complexes and agrees
with the ordered Koszul unit for bundles.
\end{lemma}
\begin{proof}
Locally choose \(P=[W\to V]\), and set \(B_0=\operatorname{Sym} V\).
Two finite calculations suffice. The polynomial Koszul resolution
and the exterior top-coefficient pairing, respectively, give
\[
 R\operatorname{Hom}_{B_0}(A,B_0\otimes T_V)=A,\qquad
 R\operatorname{Hom}_{B_0}(B,B_0)=B\otimes T_W^\vee .
\]
In the second formula the top projection kills the Koszul
differential and complementary monomials pair perfectly. Since
\(\det_{\mathbb{Z}}P=T_V\otimes T_W^\vee\), coinduction gives
\[
 \mathcal D(P)\simeq
 R\operatorname{Hom}_{B}\bigl(A,
 R\operatorname{Hom}_{B_0}(B,B_0\otimes T_V)\bigr)
 \simeq R\operatorname{Hom}_{B_0}(A,B_0\otimes T_V).
\]
The two finite resolutions commute with every derived base change.
This proves the base-change assertion for the Hom object itself.
It would be unsafe to assume \(A\) perfect over \(B\).

To normalize, perform the calculation over the ordinary affine
space of matrices \(W\to V\) with \(\dim V=\dim W+n\). Both
top projections include their determinant factors, so the resulting
trivialization is equivariant under \(\mathrm{GL}(W)\times\mathrm{GL}(V)\).
On the injective locus the complex is its cokernel bundle. The ratio
to the ordinary Koszul unit is an invariant invertible function
on one orbit. Divide by this constant on the entire matrix space.
For square matrices this procedure also works across the determinant
divisor.

Here are details of descent. The charts of framed presentations
smoothly cover the stack of perfect complexes of this amplitude
and fixed rank. Indeed, the fiber of the presentation chart over \(P\) is the
open stack of maps from a framed \(V\) surjective on fiberwise
\(H^0\), with a frame on the fiber of the map. To see the
smoothness explicitly, locally write \(P=[P^{-1}\to P^0]\).
Before imposing the open condition and framing the fiber, the
choice of \(V\to P\) is the smooth quotient stack
\([\,\operatorname{Hom}(V,P^0)/\operatorname{Hom}(V,P^{-1})\,]\),
with translation action through the differential. Surjectivity on \(H^0\) on geometric fibers is open.
There the fiber complex is a bundle \(W\), and choosing its frame
is smooth. Thus iterated overlaps have smooth classical atlases
with open projections to the matrix charts. The locus where \(P\)
is a bundle is intrinsic and dense on these atlases. Two pulled-back
units agree there, hence agree everywhere since the atlases are
reduced. The equivalences between ordinary lines on these charts
are discrete, so the equalities supply the descent compatibilities
in every degree. Pull the resulting unit back to any derived base.
The same argument on a product of two matrix charts proves the
direct-sum assertion.
\end{proof}

Apply \eqref{eq:unit} to \(P=U^\vee\). Evaluation at the unit
gives \(o_*\mathcal{O}\to p^*\mathcal{K}(U)\) on the linear space with projection
\(p\). Pullback by \(u\) gives \eqref{eq:eps}. At zero the bar
resolution, or the Koszul resolution with generators \(P[1]\),
gives \(\operatorname{Sym}(P[1])\). Scaling \(P\) singles out weight \(n\).

\begin{lemma}\label{lem:append}
For \(F=\operatorname{fib}(U\to D)\), with \(D\) a bundle of rank \(b\le n\),
the restriction of \(\epsilon_F\) to forms from \(U\) is given by
appending the \(b\) equations, in that order after the forms.
\end{lemma}
\begin{proof}
Write \(P=[W\to V]\). On a chart for the additional map
\(D^\vee\to P\) use the joint matrix
\[
                   W\oplus D^\vee\longrightarrow V .
\]
Choices of a lift into \(V\) differ by the action of
\(\operatorname{Hom}(D^\vee,W)\), so these are again smooth
charts. Both maps have source \(\operatorname{Sym}^{n-b}(P[1])\) and target
\(\det_{\mathbb{Z}}(F^\vee)\). Over the ordinary charts the source has
terms in degrees at most \(-(n-b)\), the target just in degree
\(-(n-b)\). The Hom complex therefore has no negative terms.
Equality can be tested on its degree-zero bundle of cochains.
On the dense locus of injective joint matrices this is the usual
exterior formula
\[
  \omega\longmapsto
  (\omega\wedge f^*e^1\wedge\cdots\wedge f^*e^b)
          \otimes(e^1\wedge\cdots\wedge e^b)^\vee ,
\]
where the \(e^i\) frame \(D^\vee\) and \(f:U\to D\).
The graded order here specifies the determinant identification.
Density and the same descent argument prove the assertion.
\end{proof}

In both lemmas density is used only on the universal smooth
classical presentation charts and their overlaps over \(\mathbb{C}\),
before pullback to the possibly nonreduced derived base.

\section{The trace and the virtual fundamental class}\label{app:trace}
We separate two questions. Does the functional depend on the
chosen ambient stack? What is its value on ambient Hodge classes?
The first concerns all sections of the dualizing complex. The
second can be tested by specialization to a cone.

\subsection{Finite duality and the determinant of a tower}
We use the filtration on the diagonal summand of a derived
self-intersection. To compare the adjunctions we retain the full
self-products until the last step, where the determinant lives
on the diagonal.

Let \(i:Y\to P\) be finite representable and quasi-smooth,
unramified on classical truncations. Put
\[
 E_i=\mathbb{L}_{Y/P}[-1],\qquad b=\operatorname{rk} E_i,\qquad T_i=\det E_i[b].
\]
Work componentwise for the ranks. By the fiber criterion for
amplitude, \(E_i\) is a vector bundle. The following argument uses
the derived self-intersection to fix the orientation. We give the
composition argument as an identity of morphisms, since checking
only the induced maps of cohomology sheaves would not suffice.

On an affine chart write \(A=\mathcal{O}_P\), \(B=i_*\mathcal{O}_Y\). The
algebra \(B\) is perfect over \(A\). Indeed, after passing to
a strict henselization the finite classical algebra splits into
local factors. Their nonempty closed fibers are the residue
field by unramifiedness, so each factor is generated by its
unit by Nakayama. The idempotents descend to an \'etale
neighborhood, where each branch is a derived closed immersion.
By \cite[Proposition 2.3.8]{KR} these immersions have local
Koszul presentations. This proves perfection, including when
the equations become zero after base change.

Restriction of scalars has right adjoint
\(i^!G=R\operatorname{Hom}_A(B,G)\), with evaluation at \(1\)
as counit. Put \(D_i=R\operatorname{Hom}_A(B,A)\), with its
usual \(B\)-module structure. Perfection over \(A\) gives
\(i^!G\simeq i^*G\otimes_B D_i\), compatibly with arbitrary
derived base change. We next identify \(D_i\) with \(T_i^\vee\).

Write \(S_i=B_1\otimes_A B_2\), where both copies are \(B\).
The multiplication module \(B\) is supported on the open and
closed diagonal summand \(H_i\) of \(S_i\). This summand exists
because the classical diagonal is both open and closed. Via
the first copy of \(B\), it is an augmented \(B\)-algebra.
For any \(B_1\)-module \(L\) there is a natural equivalence
\[
 R\operatorname{Hom}_{S_i}(B,S_i\otimes_{B_1}L)
       \simeq R\operatorname{Hom}_{B}(D_i,L).
\]
Indeed \(S_i\otimes_{B_1}L\) is
\(R\operatorname{Hom}_{B_1}(B_1\otimes_A D_i,L)\) with
the second action given by precomposition. Apply tensor--Hom
adjunction and \(B\otimes_{S_i}(B_1\otimes_A D_i)\simeq D_i\).
In particular the object
\(\mathcal L_i=R\operatorname{Hom}_{S_i}(B,S_i)\) is \(D_i^\vee\),
where the latter dual is over \(B\).

We describe the canonical map \(T_i\to\mathcal L_i\).
Filter \(H_i\) by the derived powers of its augmentation ideal.
Explicitly resolve in augmented commutative \(B\)-algebras
by the simplicial free resolution on the augmentation ideal.
On a free algebra \(\operatorname{Sym}_B(V)\) take the sums of terms of
weight at least \(a\) for \(F^a\), and realize level by level.
The filtered free algebra is free on \(V\) in step one.
Mapping it to a filtered algebra with zeroth graded part \(B\)
amounts to sending \(V\) to the fiber of the augmentation.
This describes the mapping spaces and hence lifts augmented
free maps compatibly with their homotopies. The construction
is functorial, commutes with derived base change, and gives
\begin{equation}\label{eq:topfil}
 \operatorname{Gr}^a H_i=\operatorname{Sym}_B^a(\mathbb{L}_{Y/P})=\bigwedge^a E_i[a],
 \qquad F^{b+1}H_i=0,\qquad F^bH_i=T_i .
\end{equation}
For the first assertion the linear quotient computes derived
indecomposables \(B\otimes_{H_i}\mathbb{L}_{H_i/B_1}\), canonically
\(\mathbb{L}_{Y/P}\). Symmetric powers commute with realization.
For termination one can work on the Koszul charts above.
If \(\mathrm{d}\eta_j=s_j\) describes the chosen branch, its
self-intersection over the first copy is freely generated by
the closed odd differences \(1\otimes\eta_j-\eta_j\otimes1\).
For a free augmented algebra the resolution has the extra
degeneracy induced by its generators, and the filtration is
the ordinary weight filtration. Thus there is no unobserved
tail in \eqref{eq:topfil}.

The top step defines an \(S_i\)-linear morphism
\(\alpha_i:T_i\to H_i\to S_i\), with source acted on through
multiplication. Adjunction gives \(T_i\to\mathcal L_i\),
or equivalently a pairing
\(\lambda_i:D_i\otimes_B T_i\to B\). Explicitly insert
\(\alpha_i\), then evaluate the functional on the second copy
of \(B\), leaving the first copy as coefficient.
Our evaluation places the functional on the left. In passing
from \(T_i\to D_i^\vee\) to a pairing on \(D_i\otimes T_i\),
the symmetry of the factors cancels the biduality sign.
With \(t=\eta_1\cdots\eta_b\) and \(\tau\) the ordered determinant
generator, the functional extracting the coefficient of \(t\)
pairs to \(1\) with \(\tau\). Only \(1\otimes t\) contributes
in the product of differences. The other monomials pair by
complementary subsets. This verifies that the map is an
equivalence, a property which can be checked locally. Hence
\begin{equation}\label{eq:finitecounit}
 i^!G\simeq i^*G\otimes T_i^\vee,\qquad
 i_*i^!G\longrightarrow G,\qquad h\longmapsto h(1).
\end{equation}
For a coefficient generator \(g\) in degree \(-N\), the
tensor model sends \(t\otimes g\otimes\tau^\vee\) to
\((-1)^{bN+b^2}g\). The two signs come from passing \(g\)
and acting by \(t\) on the extractor. In particular the sign
is \(+1\) for \(N=b\). The construction, including the
ordered differences and the pairing, commutes with arbitrary
derived base change. For clarity, the base-change map for \(\mathcal L_i\)
is an equivalence even though \(B\) need not be perfect over
\(S_i\). The natural pairing above identifies it with the
base-change map for the \(B\)-dual of \(D_i\), now known to
be an invertible complex. In relative rank zero the counit
adds the branches of a finite \'etale map.

\smallskip\noindent\emph{Composition before applying the trace.}
For \(Y\xrightarrow{i}P\xrightarrow{j}Q\) write \(A\to B\to C\)
for the algebra maps in the reverse direction. In this paragraph
put
\[
 S=B\otimes_A B,\qquad H=C\otimes_A C,\qquad
 J=C\otimes_B C=H\otimes_S B.
\]
These are the full self-products. The object \(H\) is perfect
over \(S\) by perfection of \(C\) over \(B\) on both factors.
It follows that
\[
 R\operatorname{Hom}_H(J,H)
       \simeq H\otimes_S R\operatorname{Hom}_S(B,S)
       \simeq J\otimes_B\mathcal L_j .
\]
Indeed the first comparison, after adjunction, is
\(H\otimes_S R\operatorname{Hom}_S(B,S)
\to R\operatorname{Hom}_S(B,H)\). The comparison is \(J\)-linear by naturality in \(B\).
After forgetting the action it is an equivalence for \(H=S\)
and hence for every perfect \(S\)-module in the last slot.
The forgetful functor detects equivalences. This argument does
not require perfection of \(B\) over \(S\).
Coinduction along \(H\to J\) and invertibility of \(\mathcal L_j\)
now give
\[
 \mathcal L_{ji}
  =R\operatorname{Hom}_H(C,H)
  \simeq R\operatorname{Hom}_J(C,J\otimes_B\mathcal L_j)
  \simeq\mathcal L_i\otimes_C i^*\mathcal L_j .
\]
In the reverse direction this is composition of the two maps
\[
 T_i\otimes_C i^*T_j
 \xrightarrow{\alpha_i\otimes 1}J\otimes_B T_j
 \simeq H\otimes_S T_j
 \xrightarrow{1\otimes\alpha_j} H .
\]
Here the first \(C\)-action is used on \(J\).
We verify globally that the composite is \(\alpha_{ji}\)
under the determinant identification.

Project to the diagonal summands and put
\(G=C\otimes_{B_1} H_j\). The comparison of self-products gives
\(H_{ji}\otimes_G C\simeq H_i\), because the diagonal
idempotents restrict to the same diagonal on the fiber product.
Use the filtration above and ordinary, uncompleted convolution
of decreasing filtrations indexed by nonnegative integers.
The comparison is filtered, and on associated graded it is
the equivalence
\[
 \operatorname{Sym}(E_{ji}[1])\otimes_{\operatorname{Sym}(i^*E_j[1])}C
      \simeq\operatorname{Sym}(E_i[1])
\]
from the conormal triangle. In fact associated graded preserves
realizations and takes convolution to graded tensor product.
The latter identity follows first on step filtrations, where it
just adds the two step indices, and then by colimits, since
step filtrations on free modules generate the category of
filtered modules. Apply it to each term of the two-sided bar
resolution. Compare \cite[Proposition 2.25]{GwiPav} for the
associated graded functor. Step zero is the underlying object,
so the comparison there is already an equivalence. The triangles
for successive grades give equivalences at every finite step.

Let \(c=\operatorname{rk} E_j\). With the action of \(G\) through its
augmentation on the determinant factor, the source of the
extended top map on the diagonal is therefore
\[
 H_{ji}\otimes_G(C\otimes_B T_j)
    \simeq H_i\otimes_C i^*T_j
\]
as a filtered module, with \(i^*T_j\) in step \(c\).
Thus the first arrow on this summand is \(\alpha_i\otimes1\),
with \(\alpha_i\) the inclusion of step \(b\) in \(H_i\). The
extension of \(\alpha_j\) is filtered, so the composite is
filtered with source in step \(b+c\). A filtered
\(H_{ji}\)-module map from an augmentation module in weight
\(b+c\) into \(H_{ji}\) is determined by the map on that
grade. To see this, resolve the source by the filtered free
module bar resolution. In every term maps into the target
use only \(F^{b+c}H_{ji}\). All tensor factors of strictly
positive filtration vanish there since \(F^{b+c+1}H_{ji}=0\).
This leaves exactly the bar resolution for
\(\operatorname{Gr}^0H_{ji}=C\) and the same identification after taking
the limit of the mapping spaces. On the top grade the
composite is exterior multiplication for
\(0\to i^*E_j\to E_{ji}\to E_i\to0\), with the \(E_i\)
block placed first. The interchange of the two blocks has
sign \((-1)^{bc}\).
This identification is global. On associated graded, the entire
calculation is functorial in the exact sequence of three bundles.
It pulls back from the universal flag on the classifying stack
of the parabolic subgroup preserving a \(c\)-plane. There maps
between the equally shifted determinant lines are ordinary
equivariant maps of lines. The exterior product on the standard
flag therefore identifies the morphism itself. This proves the
asserted equality of the filtered maps. The other diagonal branches contribute zero
since the source is acted on by multiplication.

We spell out why this composition of diagonal maps corresponds
to the ordinary adjunction for the tower. This is important when
the multiplication module is not perfect over the self-product.
Insert the intermediate algebra
\[
 K=C_1\otimes_A B_2,\qquad C_1\longrightarrow K
                         \longrightarrow H=C_1\otimes_A C_2,
 \qquad T=C_1\otimes_B T_j .
\]
Use \(K\to C_1\) given by multiplication to act on \(T\).
Then \(J=H\otimes_K C_1\). Write \(\alpha_j^K:T\to K\)
for the extension of \(\alpha_j\) on the first factor. The
two maps whose composite we just computed are
\[
 T_i\otimes_C T \xrightarrow{\alpha_i\otimes1}
      H\otimes_K T \xrightarrow{1\otimes\alpha_j^K}H .
\]

For any \(H\)-module \(U\) and \(K\)-module \(M\), perfection
of \(H\) over \(K\) gives the natural adjunction
\begin{equation}\label{eq:middleadj}
 R\operatorname{Hom}_H(U,H\otimes_K M)
  \simeq R\operatorname{Hom}_K(D_{H/K}\otimes_H U,M),
 \qquad D_{H/K}=C_1\otimes_A D_i .
\end{equation}
Indeed \(D_{H/K}=R\operatorname{Hom}_K(H,K)\), so
\(H\otimes_K M\simeq R\operatorname{Hom}_K(D_{H/K},M)\).
The adjoint of a map is obtained by evaluating \(D_{H/K}\)
on its \(H\)-factor, with the functional on the left.
Take \(U=T_i\otimes_C T\) acted on through \(H\to C\).
Since \(D_{H/K}=H\otimes_{C_2}D_i\), the first argument
on the right becomes \(D_i\otimes_C T_i\otimes_C T\).

For \(M=T\), the adjoint of \(\alpha_i\otimes1\) is exactly
\(\lambda_i\otimes1_T\), viewed as a \(K\)-map by restriction
along \(K\to C_1\). Indeed its evaluation is the evaluation
of \(D_{H/K}\) after base change to \(C_1\), where \(H\)
becomes \(J\) and \(D_{H/K}\) becomes \(C_1\otimes_B D_i\).
These are the two objects in the definition of \(\lambda_i\).
Naturality in \(M\) for the map \(\alpha_j^K:T\to K\) now
identifies the adjoint of the composite with
\(\alpha_j^K\circ(\lambda_i\otimes1_T)\).
Apply the same adjunction for \(C_1\to K\). Its dual is
\(C_1\otimes_A D_j\), and the adjoint of \(\alpha_j^K\)
is \(i^*\lambda_j\) by base change on the first factor.
The two evaluations together are evaluation for \(H/C_1\),
since the ordinary Hom adjunction
\[
 D_{ji}=R\operatorname{Hom}_A(C,A)
  \simeq R\operatorname{Hom}_B(C,D_j)
  \simeq D_j\otimes_B D_i
\]
pairs \(\phi\otimes\psi\) with \(x\) by \(\phi(\psi(x))\).
This identifies the composite adjunction, including its order
of factors, as an identity of natural transformations. Thus
\begin{equation}\label{eq:compositepair}
 \lambda_{ji}=i^*\lambda_j\circ(1\otimes\lambda_i\otimes1),
 \qquad T_{ji}\simeq T_i\otimes_C i^*T_j .
\end{equation}
Evaluation at \(1\) twice is evaluation at \(1\) for the tower.
On a coefficient line the parity check is
\[
 bc+b(N-c+1)+c(N+1)\equiv (b+c)(N+1)\pmod2 .
\]
All these identifications were constructed by functorial maps
of the self-products and their filtered modules. On affine
charts they commute with pullback, so they give the same maps
on the stack by descent. Only their invertibility and the
termination of a filtration were checked on Koszul charts.

\subsection{The ambient class}
For the numerical comparison we use two properties of
\eqref{eq:finitecounit}, namely compatibility with derived base
change and the top coefficient for \(N=b\). Its composition law
will enter separately in the change of presentation. Work on
the open and closed summands where \(E_i\) has constant rank \(b\).
For smooth \(P\) define \(\gamma_i\in H^b(P,\Omega_P^b)\) by
\begin{equation}\label{eq:conormalgamma}
 \mathcal{O}_P\to i_*\mathcal{O}_Y
 \xrightarrow{\ \bigwedge^b d_i\ }
 i_*(i^*\Omega_P^b\otimes\det E_i^\vee)
 \xrightarrow{\ \mathrm{counit}\ }\Omega_P^b[b],
 \qquad d_i:E_i\to i^*\Omega_P .
\end{equation}
Here the conormal arrow takes the generator corresponding to
\(\mathrm{d}_{\rm int}\eta=f\) to \(\mathrm{d} f\). For a map \(h:P'\to P\)
between smooth spaces the new conormal bundle is the pullback
of \(E_i\), and its arrow is the pullback of \(d_i\) followed
by the differential of \(h\). Functoriality of the cotangent
triangle and \eqref{eq:finitecounit} therefore give
\begin{equation}\label{eq:gammapull}
 h^*\gamma_i=\gamma_{Y\times_P P'\to P'} .
\end{equation}
The fiber product is derived, even for classical inputs.
The class restricts to zero off the image. In ordinary cohomology
we use the comparison of Section~\ref{sec:inputs} throughout.

\begin{lemma}\label{lem:zerosection}
Use lines for projective bundles. Let \(D\) be a rank \(b\)
bundle on a smooth projective scheme \(T\). On
\(P=\mathbb{P}_T(D\oplus\mathcal{O})\), with tautological quotient \(Q\) of
rank \(b\), the section \(z\) corresponding to the last summand
satisfies \(\gamma_z=c_b(Q)\).
\end{lemma}
\begin{proof}
The assertion in rank zero is the identity. Otherwise put
\(h=c_1(\mathcal{O}(1))\). Both classes vanish on \(\mathbb{P}_T(D)\), where
\(Q\) has a trivial summand. In bidegree \((b,b)\) the kernel of
that restriction is generated over \(H^0(T,\mathcal{O}_T)\) by
\[
                 c_b(Q)=\sum_{j=0}^b h^{b-j}c_j(D).
\]
Indeed the powers below \(b\) are independent at infinity. It
remains by \eqref{eq:gammapull} to integrate the class of a
point on \(\mathbb{P}^b\). We check the normalization including the shift.

Let a hyperplane be cut out by \(s=f_i e_i\) in local frames
of \(\mathcal{O}(1)\), with \(e_j=g_{ij}e_i\). Its conormal
determinant has lifts \(\mathrm{d} f_i\otimes e_i\). Their difference is
\[
      \mathrm{d} f_j\otimes e_j-\mathrm{d} f_i\otimes e_i
                           =-s\,\mathrm{d}\log g_{ij}.
\]
Write \(K=[\mathcal{O}(-1)\xrightarrow{s}\mathcal{O}]\) in degrees
\(-1,0\). In \(K\otimes\Omega^1(1)\) the lifts together with
the overlap term \(-\mathrm{d}\log g_{ij}\) in internal degree
\(-1\) form a cocycle. Indeed the total differential is
\(\delta_{\rm Cech}+(-1)^q\mathrm{d}_{\rm int}\) in \v Cech degree
\(q\), and \(\delta_{\rm Cech}\mathrm{d}\log g=0\).
The counit projects onto the term in degree \(-1\) with
sign \(+1\). The comparison of the total complex of a sheaf
shifted by \(r\) with the shift of its total complex multiplies
\v Cech degree \(q\) by \((-1)^{rq}\). Thus the ordinary
representative for the hyperplane is \(+\mathrm{d}\log g_{ij}\),
giving \(h\) in our normalization.

A point is the transverse intersection of \(b\) coordinate
hyperplanes. Order their equations and tensor the preceding
cocycles, wedging the forms in this order. This represents
the conormal determinant since the tensor product of the \(K\)'s
resolves the point and the local lifts restrict to the ordered
wedge of the differentials. Only the term with all \(b\)
overlap factors survives projection onto the top Koszul term.
Each such factor contributes a minus sign, and each earlier
internal degree \(-1\) passes a later \v Cech degree \(1\).
The counit itself has sign \(+1\) for \(N=b\). For these regular
intersections the dual Koszul complex has cohomology only in
the codimension. Thus the local top projection determines the
global morphism by the local-to-global Ext sequence. On passing to
ordinary \v Cech representatives the resulting sign is
\[
    (-1)^{b+\binom b2}(-1)^{b^2}=(-1)^{\binom b2}.
\]
This is exactly the sign of the shifted product of \(b\)
classes of type \((1,1)\). Hence the class integrates to
\(\int_{\mathbb{P}^b}h^b=1\), as required on each component.
\end{proof}

\subsection{Specialization on a smooth compactification}
The class \(\gamma_i\) lives on a smooth space, while the normal
cone can be singular even over a point. To compare them we keep
two blow-ups. The derived blow-up carries a family of immersions.
The ordinary blow-up carries the cycle with its multiplicities.
We pull the family back to a smooth resolution of the latter
to compare the two classes by specialization.

\begin{proposition}\label{prop:coneres}
Suppose \(i:Y\hookrightarrow P\) is a quasi-smooth closed immersion
with \(\operatorname{rk} E_i=b\), and \(P\) is a smooth projective scheme of
pure dimension \(m\).
Let \(X_0=t_0Y\), \(i_0:X_0\hookrightarrow P\),
\(N=E_i^\vee|_{X_0}\), \(C=C_{X_0/P}\subset N\).
Then in ordinary complex homology
\begin{equation}\label{eq:coneclass}
 \gamma_i\cap[P]=\operatorname{cl}\big((i_0)_*0_N^![C]\big).
\end{equation}
In particular \(\gamma_i\) is Poincar\'e dual to the pushforward
of the ordinary virtual class of \(Y\).
\end{proposition}
\begin{proof}
Work on one connected component. We can assume \(X_0\ne\varnothing\).
If \(b>m\) both sides vanish by degree. Write \(I\) for the
ideal of \(X_0\) in \(P\). The cone embedding comes from the
surjections
\[
 \operatorname{Sym}(E_i|_{X_0})\longrightarrow\operatorname{Sym}(I/I^2)
              \longrightarrow\operatorname{gr}_I\mathcal{O}_P .
\]
In a Koszul presentation the first map sends each generator
to its equation modulo \(I^2\).

\smallskip\noindent\emph{The deformation.}
Let \(0\in\mathbb{P}^1\) have parameter \(s\). Form
\[
  \mathcal B=\operatorname{Bl}^{\rm der}_{Y\times0}(P\times\mathbb{P}^1),
  \qquad j:Y\times\mathbb{P}^1\hookrightarrow\mathcal B .
\]
The arrow comes from blowing up \(Y\times\mathbb{P}^1\) in its Cartier
divisor \(Y\times0\). It is a quasi-smooth closed immersion by
\cite[Theorem 4.1.5(iii),(iv),(viii)]{KR}. Away from zero it is the
constant family. Near zero use the compactification in the proof
of \cite[Theorem 4.1.13]{KR}. The exceptional divisor is
\(\mathcal E=\mathbb{P}_Y(E_i^\vee\oplus\mathcal{O})\) in our lines convention.
The immersion misses the transform of \(P\times0\), and
\[
 (Y\times\mathbb{P}^1)\times^{\mathbf R}_{\mathcal B}\mathcal E
                   \longrightarrow\mathcal E
\]
is the last-summand section. Indeed, for local Koszul equations
\(f_1,\ldots,f_b\), the blow-up near zero is the derived base
change of the blow-up of the origin in \(\mathbb A^{b+1}\) by
\((f_1,\ldots,f_b,s)\) \cite[Theorem 4.1.5(ii),(vi)]{KR}.
In the \(s\)-chart the equations are \(f_\ell-sv_\ell\),
the immersion is the derived zero locus of the \(v_\ell\),
and the exceptional equation is \(s=0\). Setting \(s=0\)
in this Koszul presentation gives the vector bundle over the
derived locus of the \(f_\ell\), with its zero section. There
are no further points of the intersection at infinity.

\smallskip\noindent\emph{The ordinary central cycle.}
Now let
\[
 B=\operatorname{Bl}_{X_0\times0}(P\times\mathbb{P}^1),\qquad
 \bar C=\mathbb{P}_{X_0}(C\oplus\mathcal{O})
       \subset\mathbb{P}_{X_0}(N\oplus\mathcal{O}).
\]
Let \(J\) be the ordinary ideal of \(X_0\times0\) and
\(\mathcal I\) the homotopy fiber of the map of structure
sheaves defining \(Y\times0\). By
\cite[Theorem 4.1.5(vii) and \S4.1.11]{KR}, the surjection
\[
 \operatorname{Sym}(\pi_0\mathcal I)\longrightarrow\operatorname{Sym}(J)
        \longrightarrow\bigoplus_{d\ge0}J^d
\]
gives \(B\hookrightarrow t_0\mathcal B\to\mathcal B\), an
isomorphism off the center. The exceptional divisor of \(B\)
is \(\bar C\), since locally \(J=(I,s)\) and
\(\operatorname{gr}_J=(\operatorname{gr}_I\mathcal{O}_P)[\bar s]\).
The induced map \(\bar C\to t_0\mathcal E\) is the displayed
cone embedding. Indeed the homogeneous coordinates correspond
to \(f_1,\ldots,f_b,s\) in \(J/J^2\), so on every projective
chart the map sends each ratio to the ratio of the corresponding
initial forms. This includes the directions with \(\bar s=0\).
As a cycle the divisor of the zero fiber is
\begin{equation}\label{eq:central}
                       [B_0]=[P^{\rm str}]+[\bar C].
\end{equation}
To check this, the \(s\)-chart has only the exceptional divisor.
Over \(\operatorname{Spec}A\subset P\) a nonempty \(f_\ell\)-chart
has coordinate ring \(A[I/f_\ell][u]\) with \(u=s/f_\ell\).
Here \(s=f_\ell u\) cuts out the sum of the exceptional divisor
and the strict transform \(u=0\), of multiplicity one.
If \(X_0=P\) the strict transform is empty. Thus \([\bar C]\)
retains the lengths at its generic points.

\smallskip\noindent\emph{Restriction to smooth components.}
Take a projective log resolution \(W\to B\), an isomorphism off
the zero fiber \cite{Hir}. Write \(p:W\to P\) for the projection
and \(W_0=\sum_a m_a T_a\), with each \(T_a\) smooth. Set
\[
        \alpha=\gamma_{j_W}\in H^b(W,\Omega_W^b),
        \qquad j_W=j\times_{\mathcal B}W .
\]
This construction only uses \eqref{eq:conormalgamma} on a smooth
ambient scheme. Its restriction to the fiber over \(1\) is
\(\gamma_i\). For any \(\theta\in H^{2m-2b}(P,\mathbb{C})\),
linear equivalence of the fibers on \(W\) gives
\begin{equation}\label{eq:special}
 \int_P\theta\,\gamma_i
  =\sum_a m_a\int_{T_a}p_a^*\theta\,\alpha|_{T_a},
                       \qquad p_a=p|_{T_a}.
\end{equation}
The ordinary strict transform lies over \(P\times0\), and its
exceptional directions have zero \(s\)-coordinate. It therefore
misses \(j\), which meets the exceptional divisor only in the
pure \(s\)-direction. Components mapping into \(P^{\rm str}\)
give zero. Each remaining \(T_a\) is irreducible and reduced,
and its image is contained in the exceptional divisor.
Every local section of the ideal of \(\bar C\) thus restricts
to a function vanishing at every point of \(T_a\). It is zero
by reducedness of the source. This gives a morphism
\(r_a:T_a\to\bar C\), even when \(\bar C\) is nonreduced.
Compose with the cone inclusion into the truncation of the
derived exceptional divisor. Write \(u_a:T_a\to X_0\) for
the structure map and put
\[
 P_a=\mathbb{P}_{T_a}(u_a^*N\oplus\mathcal{O}),\qquad
 z_a:T_a\to P_a
\]
for the last-summand section. The exceptional direction of
\(r_a\) gives another section \(\sigma_a:T_a\to P_a\).
The section \(j\) restricted to the derived exceptional divisor
is its last-summand section by the Cartesian calculation above.
Base change of that square along \(T_a\to Y\) and then along
\(\sigma_a\) gives
\[
 (Y\times\mathbb{P}^1)\times^{\mathbf R}_{\mathcal B}T_a
    \simeq T_a\times^{\mathbf R}_{\sigma_a,P_a,z_a}T_a .
\]
On the left we use \(T_a\to W\to\mathcal B\), which factors
through the exceptional divisor as just described. No map
\(P_a\to W\) is needed. Apply \eqref{eq:gammapull} separately
to \(T_a\to W\) and \(T_a\xrightarrow{\sigma_a}P_a\), both
between smooth schemes. The two base changes are the same
immersion over \(T_a\). Lemma~\ref{lem:zerosection} therefore
gives
\[
                  \alpha|_{T_a}=c_b(Q|_{T_a}),
\]
where \(Q\) is the tautological quotient on \(\mathbb{P}_{X_0}(N\oplus\mathcal{O})\).
In particular no smoothness assumption has been made on \(X_0\).

\smallskip\noindent\emph{Recovering the cycle.}
Let \(q:\bar C\to X_0\) be the projection and let \(A\) index
the \(T_a\) whose images are not contained in \(P^{\rm str}\).
As cycles on \(\bar C\) we have
\[
                \sum_{a\in A}m_a(r_a)_*[T_a]=[\bar C].
\]
Indeed the proper pushforward of \([W_0]\) to \(B_0\) equals
\([B_0]\) in \(A_m(B_0)\) by birationality and compatibility of
refined pullback by \(0\hookrightarrow\mathbb{P}^1\) with proper
pushforward \cite[\S6.2]{Ful}. Since \(\dim B_0=m\), this
is equality of cycles. Retain the coefficients of the
\(m\)-dimensional components of \(\bar C\) in
\eqref{eq:central}. None is contained in \(P^{\rm str}\),
and components of \(W_0\) with lower-dimensional image
push forward to zero. This argument compares cycles before
passing to homology. Thus \eqref{eq:special} and the projection
formula for ordinary cohomology give
\[
 \int_P\theta\,\gamma_i
 =\big\langle q^*i_0^*\theta\,c_b(Q),[\bar C]\big\rangle
 =\int_{0_N^![C]}i_0^*\theta .
\]
For the last equality set \(h=c_1(\mathcal{O}_{\bar C}(1))\). The
cone \(C\) is pure of dimension \(m\), being the open part of
the exceptional Cartier divisor of the integral blow-up.
The dimension \(m-b\) component of the Segre formula is
\[
\begin{aligned}
 \{c(N)\cap s(C)\}_{m-b}
  &=\sum_{j=0}^b c_j(N)\cap q_*
                 \big(h^{b-j}\cap[\bar C]\big)\\
  &=q_*\big(c_b(Q)\cap[\bar C]\big)=0_N^![C].
\end{aligned}
\]
Here we used \cite[\S\S4.1, 5.2]{Ful} and the quotient sequence
on the projective bundle. The relative obstruction
theory is \(E_i[1]|_{X_0}\to\mathbb{L}_{X_0/P}\), so
\(0_N^![C]=[Y]^{\mathrm{vir}}\) by \cite{BF}. Duality proves
\eqref{eq:coneclass}.
\end{proof}

\begin{example}[Why the multiplicity enters]
Take \(P=\mathbb{P}^1\) and a section of \(\mathcal{O}(m)\) with its only zero
at \(x\), of order \(m>0\). In a local coordinate the algebra is
\(\mathbb{C}[z]/z^m\). The residue functional on the dualizing module
in the equation frame extracts the coefficient of \(z^{m-1}\).
It sends the conormal derivative \(m z^{m-1}\) to \(m\).
On the cycle side the zero section of the normal line meets
the normal bundle over the length-\(m\) subscheme, giving
\(m[x]\). Replacing the central cycle by its reduced support
would give one. This calculation checks the normalization in a
regular embedding with nonreduced truncation.
\end{example}

\subsection{Descent and change of ambient stack}
Use smooth proper Deligne--Mumford quotient stacks \(P\) with
projective coarse space. By Kresch--Vistoli \cite[Theorem 2.1]{KV}
choose a finite flat surjection \(h:P'\to P\) of degree \(e\)
with \(P'\) smooth projective, working componentwise.
Only integration in top Hodge degree is needed on the ambient
stack. Put \(m=\dim P\) and define
\begin{equation}\label{eq:covertrace}
       \int_P\zeta=\frac1e\int_{P'}h^*\zeta ,
       \qquad \zeta\in H^m(P,\Omega_P^m).
\end{equation}
For connected \(P\) this group is one dimensional by Serre
duality \cite[Theorem 2.22]{Nir}. If \(H\) is ample on the
coarse space \(\bar P\), the pullback of \(c_1(H)^m\) spans it,
since its pullback to \(P'\) has positive degree. Let \(h_0\)
denote the order of the generic stabilizer. The coarse degree of
\(P'\to\bar P\) is \(e/h_0\). Indeed, over a general geometric
point of the stack, each point of the coarse fiber is counted
with the \(h_0\) choices of an isomorphism to that object.
Consequently \eqref{eq:covertrace} on this generator equals
\(h_0^{-1}\int_{\bar P}c_1(H)^m\), independent of the cover.
Product covers give the product rule for smooth traces.
The morphism \(R\Gamma(P,\Omega_P^m[m])\to\mathbb{C}\) is obtained by
projection to \(H^0\) and this functional. There is no positive
cohomology by Serre duality.

For mixed insertions use the ordinary Hodge comparison on the
smooth projective scheme \(P'\). The shifted sign in
Section~\ref{sec:inputs} makes this a ring comparison. Indeed the
\v Cech--de Rham product has sign \((-1)^{pq'}\), and
\[
  (p+p')(q+q')+p+p'+qp'
       \equiv pq+p+p'q'+p'+pq'\pmod 2 .
\]
The comparison sends \(\mathrm{d}\log g_{ij}\) to the usual first
Chern class. Our insertions are obtained by pullback from smooth
projective targets and by taking Chern classes of lines.
Thus on every such cover they are the ordinary cohomology
classes of the corresponding maps and bundles. More generally
for an ambient Hodge class the integral on the right of
\eqref{eq:trace} can be read after flat pullback and division
by \(e\). This description suffices without choosing a splitting
of the de Rham filtration on the stack.

For a closed presentation \(i\), \eqref{eq:gammapull} pulls
\(\gamma_i\) to the class for the closed presentation over \(P'\).
The ordinary normal cone pulls back by flatness, and zero-section
Gysin commutes with flat pullback. Applying
Proposition~\ref{prop:coneres} over \(P'\) and dividing by \(e\)
therefore gives the comparison on \(P\).

For any finite presentation \(i\) of the kind in
\eqref{eq:finitecounit} define the functional by
\begin{equation}\label{eq:pres}
 R\Gamma(Y,\mathcal{K}(T_Y))=R\Gamma(Y,i^!\mathcal{K}(T_P))
 \longrightarrow R\Gamma(P,\mathcal{K}(T_P))\xrightarrow{\int_P}\mathbb{C} .
\end{equation}
The first identification is the determinant of the cotangent
triangle. We keep the absolute coefficient to the left. Thus
in a presentation of \(T_Y\) as the fiber of
\(i^*T_P\to E_i^\vee\), rows of \(E_i\) are appended after
the forms from \(Y\), in the order of Lemma~\ref{lem:append}.
For a composite the inner rows precede the outer rows, exactly
the order in \eqref{eq:compositepair}.

We check that the functional is independent of \(i\).
Given a second presentation \(k:Y\to Q\), factor \((i,k)\) as
the graph of \(k\) followed by \(i\times\mathrm{id}_Q\). The graph is
a base change of the diagonal of \(Q\), which is finite unramified
and may have several local branches. By transitivity and the
projection formula it suffices to check that the diagonal counit
followed by integration in the second variable acts by one.
Here are the details. For the projections of \(Y\times Q\) one has
\[
 Rp_{1*}p_2^*\mathcal{K}(T_Q)
             \simeq\mathcal{O}_Y\otimes R\Gamma(Q,\mathcal{K}(T_Q)).
\]
This is derived base change from the point. On an affine chart
it follows by tensoring the complex computing cohomology on
\(Q\) with the coefficient algebra, using bounded cohomological
dimension. Under the identification of the graph conormal by
projection to the second summand its differential is
\(\xi\mapsto(-\mathrm{d} k^*\xi,\xi)\), where \(\mathrm{d} k^*\) denotes the
cotangent map. Thus the matrix with the base forms first and
the appended rows last is triangular with identity diagonal.
In particular its determinant introduces no sign. If
\(r=\operatorname{vdim} Y\) and \(a=\dim Q\), moving the top Koszul
monomial past the first coefficient gives \((-1)^{ar}\).
It cancels the counit sign \((-1)^{a(r+a)+a^2}\)
in \eqref{eq:finitecounit}. Cancelling the coefficient leaves
the map obtained from
\[
 \mathcal{O}_Q\longrightarrow Rp_{1*}p_2^*\mathcal{K}(T_Q)
       \simeq\mathcal{O}_Q\otimes R\Gamma(Q,\mathcal{K}(T_Q))
       \xrightarrow{\ 1\otimes\int_Q\ }\mathcal{O}_Q
\]
on \(Q\times Q\), pulled back along \(k\). The first arrow is
the diagonal counit pushed along \(p_1\) after the graph
identification. Everything in this display commutes with base
change, including the coefficient, which stays on the left.

We first evaluate this regular function for a connected smooth
projective scheme \(Q\). At a geometric point \(q\) it is
\(\int_Q\gamma_q\) by derived base change. These values are
constant since \(Q\) is proper, connected and reduced. Intersect
\(m=\dim Q\) general hyperplanes in a projective embedding.
The resulting scheme \(D\) consists of
\(N=\int_Q c_1(\mathcal{O}_Q(1))^m>0\) reduced points, by Bertini.
The ordered Koszul and \v Cech calculation in
Lemma~\ref{lem:zerosection} applies to these \(m\) hyperplanes
on \(Q\), since it uses only the line sections and their
transverse intersection. It gives
\(\gamma_D=c_1(\mathcal{O}_Q(1))^m\). On the disjoint union the
Hom model is a direct sum and evaluation at the unit adds the
point functionals. The sum of the \(N\) equal point integrals
is therefore \(N\), so each is one. This argument also works
for \(m=0\) with the empty intersection.

For a stack \(Q\) take a general geometric point \(q\) in each
component over which the smooth finite flat scheme cover in
\eqref{eq:covertrace} is \'etale. Such an open exists in
characteristic zero. Base change of \(q\to Q\) to the cover
gives \(e\) reduced points counted as maps, possibly with
repeated images. The evaluation on their unit
\((1,\ldots,1)\) sums all \(e\) point integrals just computed.
Division by \(e\) gives one, including with nontrivial generic
stabilizer. The regular function is therefore identically one.
Interchanging \(i,k\) proves presentation independence.
Composing a presentation with a further finite map gives trace
compatibility on the whole domain of \eqref{eq:pres}.
This part of the proof uses only the divisor normalization and
is independent of the comparison with virtual classes.

Finally, if \(i\) is closed and \(n=m-b\ge0\), then
\(T_Y=\operatorname{fib}(i^*T_P\to E_i^\vee)\). Appending the conormal
rows after the ambient forms makes the determinant map the
ordered wedge of those forms with the map defining
\(\gamma_i\). In the tensor model the interchange
\((-1)^{bn}\) cancels the counit sign
\((-1)^{b(n+b)+b^2}\). Hence Lemma~\ref{lem:append} and
the projection formula give
\begin{equation}\label{eq:traceproved}
 \boxed{\displaystyle
 \operatorname{Tr}_Y\epsilon_{T_Y}(i^*\xi)
   =\int_P\xi\,\gamma_i
   =\int_{[Y]^{\mathrm{vir}}}i^*\xi .}
\end{equation}
The middle expression accommodates arbitrary ambient Hodge
classes of type \((n,n)\), including products of odd classes.
The order of these products is the one fixed in Section~\ref{sec:inputs}.

This proves the trace assertions of Input II.

\section{Extending the insertions}\label{app:ambient}

The numerical comparison \eqref{eq:traceproved} requires ambient
classes. A projective coarse moduli space alone does not specify
a polarization on a derived enhancement. We construct one using
the determinant of Fulton and Pandharipande \cite[\S4.3]{FuPa}.
We then construct the frame bundle and lift the equations
needed to separate frames.

\begin{proposition}\label{prop:ambient}
The derived moduli stack of stable maps to a smooth projective
variety, with fixed genus, number of marks and curve class, admits
a quasi-smooth closed immersion into a smooth proper
Deligne--Mumford quotient stack with projective coarse space
and the resolution property. All evaluation maps and cotangent
lines extend to the ambient stack. The assertion persists under
finite products and requires no lower bound on virtual dimension.
\end{proposition}

\begin{proof}
Write \(Y\) for the derived stable-map stack and
\(p:Y_0=t_0Y\to M_0\) for the coarse morphism. We may assume
\(Y\) nonempty. Let \(\pi\) be its universal curve, \(s_i\)
the \(k\) markings and \(f\) the composite of the universal map
with a projective embedding \(X\hookrightarrow\mathbb{P}^r\). Put
\[
 L=\omega_\pi\Big(\sum_i s_i\Big)\otimes f^*\mathcal{O}(3),
 \qquad V=R\pi_* L^a .
\]
For \(a\) large, \(V\) is a vector bundle and the complete
linear system of \(L^a\) embeds every geometric fiber
\cite[\S2.3]{FuPa}. Indeed \(L\) is relatively ample by
stability. Uniform very ampleness and vanishing of \(H^1\)
hold on the bounded family on the truncation. Perfect base
change and the fiber criterion give Tor amplitude zero on \(Y\).
An automorphism acting trivially on \(V\) consequently acts
trivially on the curve. Thus \(V\) is faithful on the stabilizers.

\smallskip\noindent\emph{An ample line on the truncation with a derived lift.}
In positive degree choose \(a\ge2\) as above for maps to \(\mathbb{P}^r\).
For \(b\) sufficiently large form on \(Y\)
\begin{equation}\label{eq:hilbert}
 B=(L^a\otimes f^*\mathcal{O}(1))^b,\qquad
 Q=R\pi_*B\oplus\bigoplus_{i=1}^k s_i^*B .
\end{equation}
Again \(Q\) is a vector bundle by fiberwise vanishing. Its
restriction to \(Y_0\) is the pullback of the quotient in
\cite[\S4.3, (29)]{FuPa}. In that construction the graph has
the polarization \(\mathcal{O}(1,1)\), which restricts to
\(L^a\otimes f^*\mathcal{O}(1)\), and the point quotients are the
restrictions to the sections. The conclusion of
\cite[\S4.3, following Proposition 7]{FuPa} is that a positive
power of the determinant of this quotient descends to an ample
line on the coarse space of stable maps to \(\mathbb{P}^r\).
The map from \(M_0\) to that space is proper
and injective on geometric points, since composition with the
embedding preserves stability and determines the map to \(X\).
Thus the map of coarse spaces is proper and quasi-finite, hence
finite. Pullback along this finite map gives the
desired coarse polarization. In degree zero \(Y_0\) is
\(\overline{\mathcal{M}}_{g,k}\times X\). The pointed source curve is stable and
a mark exists or \(g\ge2\). The universal stable curve
on \(Y\) defines a map to \(\overline{\mathcal{M}}_{g,k}\). To obtain the factor from
\(X\) when \(k>0\), use evaluation. When \(k=0\) and \(g\ge2\)
one may use instead
\[
 \det R\pi_*(\omega_\pi^a\otimes f^*\mathcal{O}(1))
         \otimes(\det R\pi_*\omega_\pi^a)^{-1}.
\]
On \(Y_0\) this is the pullback from \(X\) of the positive
power \(\mathcal{O}_X(1)^{\chi(\omega^a)}\). Tensor with the pullback
of an ample coarse line for \(\overline{\mathcal{M}}_{g,k}\). In all cases we have
a line \(H\) on \(Y\) restricting to \(p^*H_0\) for \(H_0\)
ample on \(M_0\).

\smallskip\noindent\emph{Equations for the frames.}
Let \(T\) be the product of the frame torsors of \(V\) and
the \(k\) cotangent lines on \(Y\). Its group \(G\) is a product
of general linear groups. The map \(T_0=t_0T\to M_0\) is affine
of finite type. Indeed on an \'etale chart of the coarse space
the stack is an affine scheme modulo a finite group
\cite[Lemma 2.2.3]{AV}. On its
affine frame torsor that group acts freely by faithfulness, and
the quotient is affine. These charts also show that \(p_*\)
is exact on quasi-coherent sheaves and preserves coherence, by
taking invariants in characteristic zero
\cite[Lemma 2.3.4]{AV}.

For any fixed vector bundle \(E\) on \(Y\) and \(m\gg0\),
\begin{equation}\label{eq:ambient-lift}
 \mathbb{H}^0(Y,E\otimes H^m)\longrightarrow
 H^0(Y_0,E|_{Y_0}\otimes p^*H_0^m)
 \quad\text{is onto}.
\end{equation}
Indeed \(E\) has bounded coherent cohomology since \(Y\)
is quasi-compact and quasi-smooth. Apply Serre vanishing on
\(M_0\) to the finitely many pushed-forward cohomology sheaves
and use the hypercohomology spectral sequence. Thus after
replacing \(H\) by a power we may lift sections embedding
\(M_0\) in \(\mathbb{P}^s\). Their lifts still generate by the fiber
criterion and give \(Y\to\mathbb{P}^s\) pulling back \(\mathcal{O}(1)\) to \(H\).

Write \(T_0=\operatorname{Spec}_{M_0}\mathcal D\). Choose
a coherent subsheaf generating \(\mathcal D\) as algebra,
twist it by \(H_0^{m_0}\) to generate it by global sections,
and take the \(G\)-span of finitely many such sections. This
span is finite-dimensional, as can be checked on a finite affine
cover of the base with the action on the base trivial. Writing
the span as \(W^\vee\) gives an equivariant surjection
\[
 \operatorname{Sym}(W^\vee\otimes H_0^{-m_0})
                  \longrightarrow\mathcal D .
\]
The corresponding map to \(W\otimes H_0^{m_0}\) is a section on
\(Y_0\) of the associated bundle tensored by \(p^*H_0^{m_0}\).
To lift it, multiply by all monomials of degree \(m-m_0\) on
\(\mathbb{P}^s\). They have no common zero, so the resulting sections
still generate the algebra locally. Each lifts by
\eqref{eq:ambient-lift} for \(m\gg0\), since the associated
bundle is fixed and extends by the frame torsor \(T\).
Let \(W'\) be the direct sum of one copy of \(W\) per monomial.
This gives an equivariant map
\[
 T\longrightarrow\operatorname{Tot}_{\mathbb{P}^s}(W'\otimes\mathcal{O}(m))
\]
which is a closed immersion on truncations by the algebra
surjection and the closed embedding of \(M_0\). Include also
the evaluations to \(X^k\) by taking their graph. This preserves
closedness since \(X\) is separated.

\smallskip\noindent\emph{Compactifying the ambient quotient.}
Compactify the last target to the smooth projective variety
\[
 A=\mathbb{P}_{\mathbb{P}^s}(\mathcal{O}\oplus W'\otimes\mathcal{O}(m))\times X^k
\]
using lines. Tensor the dual tautological line by sufficiently
ample pullbacks from the bases with trivial group action.
The image of \(T_0\) is stable. Indeed in each affine fiber
its nonempty reduced image is one closed \(G\)-orbit with
finite stabilizers, since a geometric coarse point specifies
a single isomorphism class. If the vector at \([1:v]\) had
only nonnegative weights for a nontrivial one-parameter subgroup,
the limit at zero would lie in the same orbit and be fixed
by that subgroup. This contradicts finiteness. Thus every such
subgroup has a negative weight present, which gives stability
by Hilbert--Mumford.

Apply Kirwan's partial desingularization \cite{Kir}. It leaves
the stable open unchanged and yields a smooth semistable open
\(A'\) with only stable points of finite stabilizer and projective
geometric quotient. The quotient stack \([A'/G]\) is smooth
Deligne--Mumford and proper. Indeed the coarse morphism is
\'etale locally a finite group quotient by the slice theorem
\cite{Luna}. It has the resolution property by twisting by an
ample linearized line, taking the finite-dimensional span of
generators under \(G\), and untwisting. The map
\(Y=[T/G]\to[A'/G]\) is a closed immersion on truncations by
descent from the frame construction over the unchanged open
and properness of \(Y_0\). After pulling back to an
\'etale atlas of the ambient stack, the criterion of
\cite[\S2.3.6]{KR} gives a derived closed immersion.
The relative cotangent complex is perfect of amplitude
\([-1,0]\) by the cotangent triangle, and its degree-zero
cohomology vanishes on geometric fibers by closedness.
Its shift by \([-1]\) is therefore a bundle. This verifies
quasi-smoothness and gives the local presentations used above
by \cite[Proposition 2.3.8]{KR}. The associated lines extend the cotangent
lines, and the blow-down followed by projection extends the
evaluations. Products use product groups, ample external products,
and the product of the immersions.
\end{proof}

For a matched cut one can compose its immersion into \(R\)
with the presentation of \(R\). The ordering covers require
only the finite counit of Appendix~\ref{app:trace}.

\section{Simultaneous division on a universal zero locus}\label{app:cartier}

We use the determinant and finite duality conventions of
Section~\ref{sec:inputs}. The key observation is that on a space
of universal lifts the equations
are the products \(q_jv_j\). Inverting the \(v_j\)'s at the
same time permits comparison of two global maps without imposing
a condition on an intermediate modification.

\subsection{The two universal zero loci}
Let \(r\) be the number of divisors, \(n=\operatorname{rk} U\ge r\).
Write \(q_j\) for their sections of \(Q_j\), and extend the
quotient lines by \(\bar B_j\) on \(Y\). Set
\[
 \bar B=\bigoplus_j\bar B_j,\quad
 \bar M=\bigoplus_j\bar M_j,\quad
 \bar M_j=\bar B_j Q_j^\vee,\quad
 P=\bigoplus_j i_{j*} B_j,\quad L=U^{\log}.
\]
The Cartier resolutions present \(P\) as
\([\bar M\xrightarrow{q}\bar B]\) in degrees \(-1,0\).
We use the map \(U\to P\) by adjunction, with no extension
of the individual rows to \(Y\). Write \(M=\bar M|_Z\),
and \(V=\mathbb V_Y(L)\). Both \(L\) and \(F\) have amplitude
\([0,1]\) by their fiber triangles. Let \(\ell\) be the
tautological lift on \(V\) and \(u\) its image in \(U\).
In this appendix pullbacks of bundles to linear spaces are implicit.

The zero of \(u\) in \(V\) is the derived scheme over \(Y\)
\begin{equation}\label{eq:univD}
 \mathcal Z=\mathbb V_Y(\operatorname{fib}(L\to U))
       \simeq\mathbb V_Y(P[-1])
       \simeq \{q_j v_j=0\text{ for all }j\}
                                  \subset\mathbb V_Y(\bar M).
\end{equation}
Here \(v_j\) is the \(j\)-th tautological component in \(\bar M_j\).
Indeed, the linear-space functor takes fibers to derived zeros,
as one sees by testing sections over any derived \(Y\)-scheme.
The last description uses the rotated Cartier resolution, choosing
the coordinate of the line so the map to \(U\) in the split
example below is \(q\). In particular
\(K(U,u)=\mathcal{O}_{\mathcal Z}\) pushed to \(V\). Even if a \(q_j\)
vanishes identically the last term of \eqref{eq:univD} retains
its Koszul generator.

On \(V_Z=V\times_Y Z\) consider the zero of the projected lift
in \(F\). Its underlying linear space is
\[
 H=\mathbb V_Z\bigl(\operatorname{fib}(L|_Z\to F)\bigr)=\mathbb V_Z(M).
\]
The equality follows from the map of triangles induced by
\(P|_Z\to\bar B|_Z\). More explicitly the fiber of this last
map is \(M[1]\), one term for each Cartier equation. The
canonical map \(H\to\mathcal Z\) forgets the trivialization
of the projection to \(F\) except for its image in \(U\).
Under \eqref{eq:univD} it is the map from the zeros of \(q_j\)
to the zeros of \(q_jv_j\). It multiplies their respective
nullhomotopies by \(v_j\). To see this functorially, the map of
fibers is induced by
\(\operatorname{fib}(P|_Z\to\bar B|_Z)[-1]\to P|_Z[-1]\).
A tautological nullhomotopy of \(q_j\) identifies the shifted
fiber with \(M_j\) and supplies the nullhomotopy of \(q_jv_j\)
by tensoring with \(v_j\). In the Cartier resolution this sends
the generator with differential \(q_jv_j\) to \(v_j\) times the
generator with differential \(q_j\). This description uses the
specified homotopies on the derived intersection.

Delete from \(V\) the closed image of the union of the
\(v_j=0\) in \(\mathcal Z\), and call the open \(V^\circ\).
The image is closed because \(\mathcal Z\to V\) is a derived
closed immersion. Write \(H^\circ\) for the retained open in
\(H\). Multiplication by the units identifies the two Koszul
resolutions. Consequently
\begin{equation}\label{eq:simiso}
 H^\circ\xrightarrow{\ \sim\ }\mathcal Z|_{V^\circ},
 \qquad H^\circ=\prod_Z\big(\mathbb V_Z(M_j)\setminus 0\big).
\end{equation}
The product denotes the fiber product of punctured line
bundles. The identification is symmetric in the equations.

\subsection{Comparison of morphisms on the open}
Let \(k:V_Z^\circ\to V^\circ\) and \(h:H^\circ\to V_Z^\circ\)
be the maps above, and set \(G=\mathcal{K}(U)\). Denote pushforward
along \(kh\) by \((kh)_*\). On \(Z\) put
\[
 \mathcal N=\det\left(\bigoplus_j B_j|_Z\right)
          \otimes\det\left(\bigoplus_j N_j|_Z\right)^\vee .
\]
Cartier adjunction contributes \(\det(\bigoplus Q_j)|_Z[-r]\).
The quotient defining \(F\) gives
\(\mathcal{K}(F)=\mathcal{K}(U)|_Z\otimes\det(\bar B|_Z)[-r]\).
Thus \(k^!G=\mathcal{K}(F)\otimes\mathcal N^\vee\).
The two determinant signs cancel under a permutation.
We get an equivalence of complexes
\begin{equation}\label{eq:homcart}
 \begin{aligned}
 R\operatorname{Hom}_{V^\circ}((kh)_*\mathcal{O}_{H^\circ},G)
  &\simeq R\operatorname{Hom}_{V_Z^\circ}
(h_*\mathcal{O}_{H^\circ},\mathcal{K}(F)\otimes\mathcal N^\vee)\\
   &\simeq R\Gamma(H^\circ,\mathcal N^\vee).
 \end{aligned}
\end{equation}
For the last equivalence the inverse sends a section to
multiplication by that section followed by the universal
determinant for the projected lift. This is a global morphism
of relative Hom complexes before taking sections. To test it,
split \(M\to L|_Z\to F\) on a derived affine. Such a splitting
exists since \(H^1(F^\vee\otimes M)=0\) there. The projection to
\(\mathbb V_Z(F)\) is then a product with \(\mathbb V_Z(M)\).
To check restriction to the open, absorb the factor
\(\mathbb V_Z(M)\) into the affine base \(\operatorname{Spec} A\).
Write \(F^\vee=[W\to V_0]\), \(B_0=\operatorname{Sym}_A V_0\) and
\(B=\operatorname{Sym}_A(F^\vee)\). A principal open in \(\operatorname{Spec}B\)
is obtained by inverting a lift in \(\pi_0 B_0\) of its defining
function in \(\pi_0 B\), since \(\pi_0 B_0\to\pi_0 B\) is surjective.
Both \(B\) and the augmented module \(A\) are perfect over \(B_0\).
Thus the exterior pairing and the adjunction in \eqref{eq:unit}
identify the localization map for the Hom over \(B\) with that
for the finite polynomial Koszul resolution over \(B_0\).
In particular the comparison is an equivalence on these principal
opens, including those disjoint from the zero section. These
calculations commute with changes of the affine base, so they
test the relative comparison on \(V_Z^\circ\). This argument tests
invertibility of a specified morphism. It does not infer
equality of two global maps from their local equality.

\begin{lemma}\label{lem:sim}
Under \eqref{eq:simiso} and \eqref{eq:homcart} the universal
determinant for \(U,u\) corresponds to
\begin{equation}\label{eq:partcounit}
               (v_1\otimes\cdots\otimes v_r)^{-1}.
\end{equation}
Here \(\mathcal N\) is identified with \(\bigotimes_j M_j\).
Identifying this line with \(\det M\) requires a fixed order.
\end{lemma}
\begin{proof}
Divide the representing section by the nowhere vanishing
section \eqref{eq:partcounit}. The resulting function on
\(H^\circ\) will be computed on a split family.
Write \(f_j:U|_{Y_j}\to B_j\) for the given rows. Over the affine
line with coordinate \(s'\), replace these data by
\[
 U_{s'}=U\oplus
   [\bar B\xrightarrow{s'}\bar B]^{0,1},\qquad
 f_{j,s'}=(s'f_j,\operatorname{pr}_j).
\]
The second component is the projection from the degree-zero
term of the added complex on \(Y_j\). At one the inclusion
of \(U\) is a quasi-isomorphism over \(P\). At zero, writing
\(U'=U\oplus\bar B[-1]\), the data become
\[
 U_0=U'\oplus\bar B,\quad L_0=U'\oplus\bar M,\quad
 F_0=U'|_Z,\qquad L_0\xrightarrow{\,\mathrm{id}\oplus q\,}U_0.
\]

Consider the action with weights
\[
 \begin{array}{c|rrrrrr}
 &s'&U&\bar B^{\,0}&\bar B^{\,1}&B_j&Q_j\\ \hline
 \text{weight}&1&-1&0&1&0&0 .
 \end{array}
\]
Here the superscripts label degrees of the added complex.
Both the differential and the rows are equivariant. The
action fixes \(P\), so \eqref{eq:univD} identifies the
family of retained zeros with \(H^\circ\times\mathbb A^1\),
with action only on \(\mathbb A^1\). The maps in
\eqref{eq:homcart} are equivariant, including the determinant
identifications, by naturality. Thus the ratio is an invariant
function there. Restriction to \(s'=0\) identifies its invariant
mapping complex with \(R\Gamma(H^\circ,\mathcal{O})\). Indeed the
projection to \(H^\circ\) is affine and the invariant part of
\(\mathcal{O}_{H^\circ}[s']\) consists exactly of the constant term,
before taking derived sections. This argument does not discard
functions of ratios of two nonzero \(v_j\)'s. All such functions
are tested on the split fiber.

At zero the common factor is \(K(U',u')\). What remains is the
ordered tensor product of the line complexes with differentials
\(q_jv_j\). On the open where all the \(v_j\)'s are invertible
the inverse restriction sends the Cartier generator in row
\(j\) to the corresponding generator divided by \(v_j\).
At the split fiber this open contains the entire support under
consideration, so the computation gives the map on \(V^\circ\)
by excision. Top projection on these factors gives
\eqref{eq:partcounit}. To check the sign, order \(U'\) first.
Moving the block of \(r\) generators past its determinant gives
\((-1)^{r(n-r)}\), and the counit with coefficient of degree
\(-n\) gives \((-1)^{rn+r^2}\) by \eqref{eq:finitecounit}.
The product is \(+1\). These are tensor maps of the line
resolutions globally, independent of local frames. This proves
the ratio is the constant one on the split fiber, hence also at
\(s'=1\).
\end{proof}

\subsection{Pullback and the connecting form}
Pull the universal construction back along the given lift
\(\ell:Y\to\mathbb V_Y(L)\). Over \(Z\) we have
\(M\to L|_Z\to F\). The pullback of \(H\) is the derived zero of
the projected section \(u_Z\). Its specified nullhomotopy
identifies its algebra with \(\mathcal{A}(F)\). Under this identification
the pullback of \(v_j\) is \(e_j=\nu_j+\kappa_j\). We detail the
identification because replacing it by its geometric value
would lose the cotangent classes in the node calculation.

Let \(C_\ell=\operatorname{cofib}(\mathcal{O}_Z\xrightarrow{\ell} L|_Z)\) and
\(C_u=\operatorname{cofib}(\mathcal{O}_Z\xrightarrow{u_Z}F)\). The fiber triangle
\[
 M\longrightarrow C_\ell\longrightarrow C_u
        \xrightarrow{\bar\delta} M[1]
\]
is obtained by pushing out the two source sections. The
tautological vector of \(M\) on the zero of \(u_Z\) records
\(\ell\) and the universal path from \(u_Z\) to zero. In the
homogeneous algebra \(\operatorname{Sym}(C_u^\vee[1])\) its linear form is
the shifted dual of \(-\bar\delta\), evaluated at the extra
scalar generator equal to one. Indeed the defining cone uses
\((y,x)\mapsto(\mathrm{d} y+fx,-\mathrm{d} x)\), so the backward boundary is
the differential of a lift. In the splitting
\(C_u=F\oplus\mathcal{O}[1]\) supplied by the specified path, the
\(F\)-component is the negative forward connecting map for
\(M\to L|_Z\to F\), and the scalar component is the actual lift
\(\nu\). For the latter sign, the subcomplex
\([\mathcal{O}\xrightarrow{\nu} M]\) has forward boundary \(-\nu[1]\).
This computes the map of triangles, including the changes of
splitting on overlaps. Projection to \(M_j\) proves the formula.

Every \(\nu_j\) is a unit, so the given lift takes the support
over \(Z\) to \(V^\circ\). Restrict to its open inverse image
near \(Z\). The pullback of \eqref{eq:simiso} is the stated
restriction equivalence. The pullback of
Lemma~\ref{lem:sim}, using base change of the determinant and
of the Cartier counit, proves \eqref{eq:cartier}.

More explicitly, multiplication by
\(x_j=\kappa_j/\nu_j\) is nilpotent as a morphism of the
free rank-one \(\mathcal{A}(F)\)-module in the derived category.
Indeed \(x_j^m\in\mathbb{H}^0(Z,\mathcal{A}^m(F))=0\) for \(m\) greater
than the cohomological dimension bound, since
\(\mathcal{A}^m(F)\) lies in degrees \(\le-m\).
The action map from \(\mathbb{H}^0(Z,\mathcal{A}(F))\) to endomorphisms
preserves products. Thus a finite geometric sum is a two-sided
inverse in that category. Equivalently the inverse is the one
pulled back from the punctured lines. This needs no choice of
a terminating series of cochains in an arbitrary resolution.
Permuting the rows acts on both determinant blocks with the
same sign. The formula commutes with permutation and with
tensoring by a perfect coefficient, as required.
\subsection{Quotient lines defined only on the divisors}\label{sec:division-intrinsic}

We now remove the extension hypothesis by a deformation.
Keep the intrinsic coefficient \(\mathcal N\)
of \eqref{eq:homcart} and write
\[
 B_Z=\bigoplus_j B_j|_Z,\qquad N_Z=\bigoplus_j N_j|_Z,\qquad
 M=\bigoplus_j (B_j\otimes N_j^\vee)|_Z.
\]

\begin{proposition}\label{prop:division-intrinsic}
Let \(Y\) and \(U\) be as in Input III, with \(n=\operatorname{rk} U\).
Take any finite number \(1\le r\le n\) of labelled derived
Cartier equations \(q_j\) in lines \(Q_j\) on \(Y\).
Write \(i_j:Y_j\to Y\) for their zeros and \(i:Z\to Y\)
for the derived common zero. Give a line \(B_j\) and a map
\(U|_{Y_j}\to B_j\) on each \(Y_j\). Suppose that
\(Z\) has finite cohomological dimension for quasi-coherent complexes.
With the lift, specified nullhomotopy and invertible \(\nu_j\)
of Input III, the restriction equivalence and \eqref{eq:cartier}
hold on an open neighborhood of \(Z\), with coefficient
\(\mathcal N^\vee\) inside the counit. No extension of \(B_j\)
to \(Y\) is required.
\end{proposition}

\begin{proof}
Put \(P=\bigoplus_j i_{j*}B_j\), \(L=\operatorname{fib}(U\to P)\) and
\(F=\operatorname{fib}(U|_Z\to B_Z)\). Each \(i_{j*}B_j\) is perfect of
amplitude \([-1,0]\), as one sees locally by choosing a frame
on the divisor and using its Cartier resolution. The fibers
\(L,F\) have amplitude \([0,1]\). There is a canonical identification
\[
 \operatorname{fib}(i_j^*i_{j*}B_j\to B_j)
      \simeq (B_j\otimes N_j^\vee)[1].
\]
Indeed the multiplication map on the derived self-intersection
has square-zero kernel generated by the difference of the two
odd Cartier generators. This difference transforms by the
conormal transition function, and both module actions on the
kernel factor through multiplication. Tensoring on the second
copy with \(B_j\) gives the identification. Pulling back to \(Z\)
and taking fibers yields \(M\to L|_Z\to F\).

On \(V=\mathbb V_Y(L)\) the two universal zeros are still
\(\mathcal Z=\mathbb V_Y(P[-1])\) and \(H=\mathbb V_Z(M)\).
The map \(H\to\mathcal Z\) is the map of fibers constructed
above \eqref{eq:simiso}. For each \(j\) the projection of
\(\mathcal Z\) to \(\mathbb V_Y((i_{j*}B_j)[-1])\) has a closed
locus on truncations where it meets the zero section. Delete
the images of these loci from \(V\). They are closed since
\(\mathcal Z\to V\) is a derived closed immersion. In local frames
the omitted conditions are \(v_j=0\), and the map on the retained
open sends the generator for \(q_jv_j\) to \(v_j\) times that for
\(q_j\). Thus \eqref{eq:simiso} holds globally. The local splitting
test for \eqref{eq:homcart} applies verbatim, with coefficient
\(\mathcal N^\vee\). Both tests concern equivalences of specified
global maps.

It remains to compute the global class \(\rho\) obtained by
dividing the section corresponding to the universal determinant
by \((\bigotimes_j v_j)^{-1}\) on \(H^\circ\).
Introduce one parameter \(s\) and the tautological coordinates
\(z_j\) of \(\mathbb V_Y(\bigoplus_j Q_j)\). Form the derived zeros
\begin{align*}
 \mathcal Y&=\{q_j-sz_j=0\ \text{for all }j\}
    \subset\mathbb V_Y\Bigl(\bigoplus_j Q_j\Bigr)\times\mathbb A^1_s,\\
 \mathcal Y_j&=\{z_j=0\}\subset\mathcal Y .
\end{align*}
Each \(\mathcal Y_j\) has a specified map to \(Y_j\). In a frame,
if \(\mathrm{d}\alpha_j=q_j-sz_j\) and \(\mathrm{d}\beta_j=z_j\), the generator
with differential \(q_j\) pulls back to \(\alpha_j+s\beta_j\).
This sum is the corresponding sum of nullhomotopies of sections
of \(Q_j\), so the map is independent of the frame. Pull back
the lines and rows along these maps and \(U\) from \(Y\).
At the common zero change generators from \(\alpha_j\) to
\(\alpha_j+s\beta_j\) and cancel the pairs \(z_j,\beta_j\).
The common zero and the fibers at one and zero are therefore
\[
 \bigcap_j\mathcal Y_j\simeq Z\times\mathbb A^1,\qquad
 \mathcal Y|_{s=1}\simeq Y,\qquad
 \mathcal Y|_{s=0}\simeq\mathbb V_Z(N_Z).
\]
At one the original equations and rows are recovered. At zero
the map from each divisor to \(Y_j\) factors through \(Z\),
since its chosen homotopy is \(\alpha_j\). The quotient lines
therefore extend over that fiber by projection from \(Z\).

Let \(\mathbb G_m\) scale \(s\) with weight \(1\) and \(z_j\)
with weight \(-1\), acting trivially on \(Y\). Give \(U\)
and every \(B_j\) weight \(-1\). The normal to \(z_j=0\)
also has weight \(-1\). Hence each \(M_j\) on the common zero
has weight zero, and the retained product of punctured lines is
\(H^\circ\times\mathbb A^1\) with action only on the second factor.
By naturality and base change the comparison in this family gives
an equivariant class restricting to \(\rho\) at one. Along the
affine projection to \(H^\circ\) the invariant part of
\(\mathcal{O}_{H^\circ}[s]\) is \(\mathcal{O}_{H^\circ}\). Taking invariants
is exact, so this computation applies before derived global
sections. The class is pulled back from its value at zero.
In particular, this argument retains all functions of the
punctured line coordinates.

On that fiber Lemma~\ref{lem:sim} computes the class as \(1\).
Its split calculation works for every \(r\le n\). The common
factor has rank \(n-r\), the remaining \(r\) line resolutions
give \((\bigotimes_jv_j)^{-1}\), and the sign is
\((-1)^{r(n-r)+rn+r^2}=1\). Thus \(\rho=1\) at one.
The comparison up to this point uses universal lifts only.
No deformation of the given lift is required.

Finally pull back by the given lift. The cofiber triangle of
the two source sections used above depends only on
\(M\to L|_Z\to F\). Hence \(v_j\) pulls back to
\(\nu_j+\kappa_j\) with the same sign. The inverse image of the
retained open contains \(Z\) because all \(\nu_j\) are units.
The finite cohomological dimension bound gives the inverse
series there as before. Base change of the determinant and
Cartier counit proves \eqref{eq:cartier}.
\end{proof}

For an unordered finite \'etale family of labels \(a:D\to Z\)
with lines \(B,N\) on \(D\), the coefficient is
\(\det(a_*B)\otimes\det(a_*N)^\vee\). If the comparison is
defined on a neighborhood restricting to the full ordering
torsor, Lemma~\ref{lem:desc} applies with the average over
\(S_r\) in place of the two-term average. This gives \(1/r!\)
times the ordered trace whenever the trace is defined and
compatible with transfer. The proposition alone makes no
assertion about the existence of such a neighborhood or the
comparison with virtual integration.

\section{What the full graph integral determines}\label{sec:fullgraph}
The extraction in \eqref{eq:onegraph} uses one fixed locus.
We compute the entire pushforward before multiplying by the
corrected jet class. This gives a family of identities and locates
the coefficient required in mode two.

\subsection{All fixed loci of the auxiliary degree-one line}
Let \(g\ge1\), take stable old data and keep \(G,\rho,S,M\)
from Proposition~\ref{prop:corrected}. Denote the extra mark by
\(y\). On \(S\) put
\[
  \kappa_j^S=\pi'_* (\psi_*^{j+1}),\qquad
  \pi':\overline{\mathcal{M}}_{g,n+2}(X,\beta)\to S,\quad j\ge0 .
\]
Here pushforward of the universal curve class can equivalently
be defined after any base change, as an operation on cycles.
Write \(z=1/u\) and \(H_h^\pm(z)=\sum_{l=0}^h(\pm1)^l\lambda_l z^l\).
These are normalized Hodge polynomials. The variable \(z\) in
this section is a bookkeeping variable for the torus weight.

\begin{proposition}[A pushforward identity]\label{prop:all-graphs}
Set
\[
 Q(z)=u^{2-g}\rho_*\!\left(\mathrm{ev}_{y,\mathbb{P}^1}^*[\infty]
                                      \cap[G]^{\mathrm{vir}}\right).
\]
The polynomial \(Q(z)\) has degree at most \(g-2\), with \(Q=0\)
for \(g=1\). In equivariant Chow with rational coefficients its
expansion at \(z=0\) is
\begin{equation}\label{eq:allgraph}
\begin{aligned}
 Q(z)={}&\left\{\frac{H_g^-(z)}{1-z\psi_y}
  +(-1)^g H_g^+(z)\sum_{j\ge0}(-z)^j
       \left(\kappa_j^S-\sum_{i=1}^n\psi_i^j\right)\right\}
                                    \cap[S]^{\mathrm{vir}}\\
 &+\sum_{\mathfrak d}(-1)^{b+1}z\,\xi_{\mathfrak d*}
      \left(\frac{H_a^-(z)H_b^+(z)}
                  {(1-z\psi_0)(1+z\psi_\infty)}
                                \cap[D_{\mathfrak d}]^{\mathrm{vir}}\right).
\end{aligned}
\end{equation}
The sum is over stable splittings into two vertices, of genera
\(a,b\) with \(a+b=g\), at \(0,\infty\). The mark \(y\) is on
the second vertex. The class on \(D_{\mathfrak d}\) is the
ordinary refined diagonal pullback of the product of the two
virtual classes. The map \(\xi_{\mathfrak d}\) glues the flags
of cotangent classes \(\psi_0,\psi_\infty\). In particular,
\[
 Q(0)=\big(1+(-1)^g(2g-1)\big)[S]^{\mathrm{vir}} .
\]
\end{proposition}

\begin{proof}
Every fixed map has a unique edge of degree one. The class at
\(y\) restricts to zero at \(0\). Use the normal calculation of
\eqref{eq:normal}, before multiplying by \(\Lambda_g^+(u)\).
There are four possibilities.

\smallskip\noindent
\emph{A marked free end at infinity.}
If \(y\) is alone at the free end, the other end carries the
whole stable core. The contribution before normalization is
\(\Lambda_g^-(u)/(u(u-\psi_y))\) on \(S\).

\smallskip\noindent
\emph{An unmarked free end at zero.}
The core at infinity carries all the markings and an extra
attaching flag. The moving domain automorphism at the unmarked
end removes the corresponding tangent weight. Equivalently,
writing \(w=-u\) at the core, the normal Euler class is
\(w(w-\psi_*)/\Lambda_g^-(w)\). Multiplication by \(w\) from
\([\infty]\) leaves
\(\pi'_*(\Lambda_g^-(-u)/(-u-\psi_*))\), with capping by the
virtual class understood. The term of order \(\psi_*^0\) pushes
to zero by flat pullback along a curve. All other terms give
the displayed \(\kappa_j^S\) series.

\smallskip\noindent
\emph{An old mark at the free end at zero.}
Here \(y\) lies on the core at infinity. Formula~\eqref{eq:normal}
with \(w=-u\), now multiplying by \(w\) at the core, gives
\(\Lambda_g^-(-u)/(u(-u-\psi_i))\) on \(S\). These are exactly
the subtracted old-mark terms.

\smallskip\noindent
\emph{Two stable ends.}
The moving line directions give \(-u^2\). Both endpoint
tangent terms on the cores cancel with matching at the ends.
The two Hodge numerators and two smoothings, together with
\([\infty]|_\infty=-u\), give
\[
    \frac{\Lambda_a^-(u)\Lambda_b^-(-u)}
         {u(u-\psi_0)(-u-\psi_\infty)} .
\]
The map to \(X\) is constant on the edge, so its fixed
deformations impose the ordinary diagonal. The ends are
distinguished by their torus fixed points and there is no
factor \(1/2\). The four cases exhaust the fixed loci.
After multiplying by \(u^{2-g}\) they give \eqref{eq:allgraph}.

The right side has no negative powers of \(z\).
The unnormalized pushforward on the left is defined before
inverting \(u\), by properness and the trivial torus action
on \(S\). Thus \(u^{g-2}Q(1/u)\) has no negative powers of \(u\).
This proves the bound. Finally \(\kappa_0^S\) acts by
\(2g-2+n+1\) by dilaton, which proves the constant term.
\end{proof}

\begin{corollary}[Location of the cubic coefficient]\label{cor:cubic-graph}
Write
\[
 E(u)=F_s\left(C_f-\sum_i d_i[s_i],\,u-\sum_i[s_i]\right)
      =\sum_{j=0}^3 E_j u^j,\qquad
 \mathcal Q_j=[z^j]H_g^+(z)Q(z).
\]
Then \(\mathcal Q_j=0\) for \(j>2g-2\). The constant term in
\eqref{eq:onegraph} with the \emph{whole} equivariant integral
in place of \(\operatorname{Cont}_S\) is
\[
       \sum_{j=0}^3\int_S\pi^*\Gamma\,E_j\cap\mathcal Q_j .
\]
\end{corollary}
\begin{proof}
On multiplication by \(\mathrm{ev}_{y,\mathbb{P}^1}^*[\infty]\), the class
\(U_y\) may be replaced by \(u\). The Hodge bundle is pulled back
from \(S\), since only rational trees are contracted. The projection
formula, \(u^{2-2g}\Lambda_g^+(u)=u^{2-g}H_g^+(1/u)\) and
Proposition~\ref{prop:all-graphs} give the assertion.
\end{proof}

Every coefficient of \eqref{eq:allgraph} above degree \(g-2\)
is a universal relation. For \(g\ge5\), none of the four
coefficients of \(Q\) used in the cubic is beyond this bound.
Moreover the two stable ends give only a separating cut with
ordinary matching. Thus the leading powers alone do not yield
\eqref{eq:goal}. Appendix~\ref{sec:perturb} tests the full
polynomiality argument, including arbitrary ordinary graph
insertions.

\subsection{An obstruction on the reduced tests and its direct evaluation}
\label{sec:line-obstruction}

The example of \cite[Corollary 11.5]{GV} uses fourth powers of
cotangent classes on lines in projective space. Here first powers
suffice, and the computation extends to unobstructed lines in a
smooth projective target. The tests here are the lists in
Corollary~\ref{cor:cubic-tests} before the further reduction to
primary inputs in Lemma~\ref{lem:horizontal}. We use rational
Chow groups for cycles
and complex cohomology for the Hodge-weighted diagonal.

\begin{theorem}[A family of line tests]\label{thm:line-obstruction}
Fix a projective embedding of a smooth connected \(d\)-fold \(X\)
with hyperplane class \(H\). Suppose \(\beta\) is a line class,
\(H\cdot\beta=1\), \(C=c_1(TX)\cdot\beta\ge8\), and
\(H^1(L,TX|_L)=0\) for every line \(L\) of class \(\beta\).
Write \(F\) for the scheme of these lines, \(U\to F\) for the
universal line and \(e:U\to X\) for evaluation. Put
\[
 x=e^*H,\quad l=e^*c_1(TX),\quad N=e^*TX/T_{U/F},
 \qquad A=\int_U x^{C-2}l\,c_{d-1}(N).
\]
For \(g=1,n=2\), consider the linear combination of lists
\[
\begin{gathered}
 u=\mathrm{ev}_1^*H,\quad y=\mathrm{ev}_2^*H,\quad D=y-u,\\
 \Gamma=u^a y^bD^2(\psi_1-D)(\psi_2+D),
 \qquad a+b=C-4,\quad a,b\ge2 .
\end{gathered}
\]
Expand before imposing any relations. Every nonzero term belongs
to \(\mathcal S_2(1,\beta)\) in a Hodge basis containing the
hyperplane powers. Write \(I_2=J-\sum_iT_i\) and let
\(B_{\rm irr},B_{\rm sep}\) be the connected and separating
parts of the ordered sum \(B_2\). Then
\[
 B_{\rm irr}(\Gamma)=12A,\qquad B_{\rm sep}(\Gamma)=0,\qquad
 I_2(\Gamma)=-6A .
\]
Thus the mode-two equation holds on these combinations without
any geometric trace comparison.

On every cut \(\Gamma\) annihilates all cycles supported on equality
of the flag evaluations. It also annihilates all cycles on
\(M=\overline{\mathcal{M}}_{1,2}(X,\beta)\). Hence when \(A\ne0\), no fixed collection
of cycles on the ordinary matching loci, paired against the unchanged
old insertions, can give \(B_2\) on all the original bounded lists.
\end{theorem}

\begin{proof}
The total codimension is \(C\), the Hodge types are diagonal,
and each input has hyperplane exponent at least two and cotangent
exponent at most one. Since \(v=C\), these are the stated tests.

\smallskip\noindent\emph{Line geometry.}
Every positive-degree component maps isomorphically to a line
since the total degree is one. The rational spaces are smooth of
expected dimension with ordinary fundamental classes. In fact
\(H^1(f^*TX)=0\) by normalization, stripping off the contracted
rational trees and using the hypothesis on the line. Thus maps
deform unobstructedly over prestable curves, and the smoothing
parameters of distinct nodes are independent. In particular \(F\)
is smooth of dimension \(d-3+C\), being the unmarked rational
space. The one- and two-point spaces are \(U=\mathbb{P}_F(\mathcal S)\)
and \(U\times_F U\), where \(\mathcal S\) is the restriction of
the tautological rank-two bundle on the Grassmannian. These
identifications follow by successive universal curves. For equal
points insert the unique three-pointed bubble. With
\(H_F=c_1(\mathcal S^\vee)\), the relative diagonal has class
\(u+y-H_F\), so the forgetful formula gives
\[
 \psi_1=H_F-2u+(u+y-H_F)=D,\qquad \psi_2=-D .
\]
Write \(D_I\) for the degree-zero tail with exactly the labels \(I\).
On the three-point space with third mark \(*\), pulling back the
diagonals for \(2,*\) and \(1,*\) gives
\(D_{2*}-D_{1*}=D\), since \(D_{12*}\) cancels. Hence
\begin{equation}\label{eq:line-three}
 \psi_1=D_{2*},\qquad \psi_2=D_{1*},\qquad
 \psi_1-\psi_2=D,\qquad \psi_1\psi_2=0 .
\end{equation}
The two tails are incompatible.

\smallskip\noindent\emph{Support.}
On \(R=\overline{\mathcal{M}}_{0,4}(X,\beta)\) equal evaluations at \(+,-\) put both
flags on a single contracted tree, since the degree-one component
is embedded. If neither old mark lies there, the two old classes
on the remaining rational map satisfy \eqref{eq:line-three}.
If exactly one does, the other cotangent class on the two-point
rational map is \(D\) or \(-D\), making its factor zero.
If both do, \(D=0\). The same proof applies on \(M\), replacing
the flag tree by the connected contracted genus-one subcurve.
Indeed a genus-one component cannot map with degree one to a
line, and no contracted connected subcurve can attach twice to
the embedded line. In each argument take the proper gluing maps
corresponding to the three cases. Their images cover the reduced
locus and the pulled-back product is zero on each source. Every
integral subvariety is dominated generically finitely by a cycle on
one of the sources, by taking a multisection if necessary. The
projection formula gives the assertion on all cycles. For a
matched separating cut, pull the covering gluing maps back along
its map to \(M\). Their base changes still cover, and the old
classes pull back, so the same argument applies there.

\smallskip\noindent\emph{The ordered cuts.}
On \(R\) forget the last flag \(-\) and apply \eqref{eq:line-three}
with \(*=+\). The two corrections give
\[
  (\psi_1-D)(\psi_2+D)=D_{1-}D_{2+}+D_{2-}D_{1+}.
\]
Indeed the two pulled-back cotangents multiply to zero, as do
the two corrections. The extra divisors \(D_{2+-},D_{1+-}\)
in the cross terms are incompatible with \(D_{1-},D_{2-}\),
respectively. Each intersection is \(U\times_F U\). Both flag
cotangents vanish, and \(D^2=(H_--H_+)^2\) there, with
\(H_\pm=\mathrm{ev}_\pm^*H\). In \(H^*(X^2)\), write
\(H_\pm\) also for the two hyperplane pullbacks and
\(\mathcal B=w\partial_w+(1-d)/2\). We have
\[
 (H_--H_+)\Delta_X(w)=(1-w^{-1})H_-\Delta_X(w).
\]
Indeed weighting the first factor by its first Hodge index sends
\((H_--H_+)\Delta_X=0\) to
\((H_--wH_+)\Delta_X(w)=0\). Applying the identity twice and
differentiating gives
\[
 (H_--H_+)^2\left.P'(\mathcal B)\Delta_X(w)\right|_{w=1}
      =6 H_-^2\Delta_X .
\]
The preimage of the diagonal on \(U\times_F U\) is the relative
diagonal, scheme-theoretically since the lines are embedded.
The excess bundle is \(N\), so the pullback of \(\Delta_X\)
is the pushforward of \(c_{d-1}(N)\) by excess intersection.
Each of the two strata therefore contributes \(6A\), using
\(c_+|_U=l\) and \(a+b+2=C-2\).

For a separating cut the degree-one rational factor with both
old marks gives zero by \eqref{eq:line-three}. An old mark on a
constant elliptic factor gives zero since \(H^2\) annihilates
\(c_d(TX)-\lambda_1c_{d-1}(TX)\). A constant rational factor
requires both old marks by stability and has \(D=0\).
These exhaust the splittings.

\smallskip\noindent\emph{The virtual class for the free calculation.}
The unmarked genus-one space of lines is \(U\times\overline{\mathcal{M}}_{1,1}\),
with the elliptic curve attached at the marked point of the line.
To check the scheme structure, the smoothing parameter maps to
\(H^1(\mathcal{O}_E)\otimes T_{f(q)}X\) by the differential of the line
times the connecting map \(T_q E\to H^1(\mathcal{O}_E)\) for
\(\mathcal{O}_E(q)\), where \(q\) is the attachment on the elliptic curve
\(E\). Indeed the local smoothing \(zt=\epsilon\) changes a line
coordinate \(z\) on the other branch to the principal part
\(\epsilon/t\). The connecting map is an isomorphism by duality
and nonvanishing of a dualizing differential at \(q\), also on the
irreducible nodal curve. The smoothing is therefore obstructed
injectively. The gluing map is a closed immersion locally given
by retaining this unique separating node, with source smooth and
with full tangent space everywhere. The tangent dimension equals
the dimension of the reduced space, so the ambient stack is smooth
and the gluing is an isomorphism. Normalization leaves precisely
\(\mathbb{E}^\vee\otimes N\) as obstruction bundle. Its Euler class is
\begin{equation}\label{eq:line-vfc}
 c_{d-1}(N)-\lambda_1 c_{d-2}(N).
\end{equation}
By flat pullback along the two universal curves, integrate this
class on the four gluing products obtained by assigning each
old marking independently to the rational or elliptic side.
Indeed over a general base point these are the four components
with multiplicity one. Flatness and the pure two-dimensional
fibers exclude further components over a proper closed subset.
Each gluing product is birational to the corresponding component,
and the old cotangents are the ones on its factors.

We describe the rational pushforwards used below.
On \(U\) put \(w=H_F-x\), \(\eta=w-x\), so
\(c(T_{U/F})=1-\eta\). For \(j=d-1,d-2\) we have
\begin{equation}\label{eq:line-cancellation}
 x^2\eta c_j(N)=x^2 c_{j+1}(N) .
\end{equation}
Indeed the omitted term is \(-e^*(H^2c_{j+1}(TX))=0\) by
dimension. In a polynomial divisible by \(x^2\), multiplying
by \(c_{d-1}(N)\) therefore keeps just the term of order zero
in \(\eta\). Multiplying by \(c_{d-2}(N)\) discards all terms
of order at least two, and changes the linear factor
\(\eta c_{d-2}(N)\) into \(c_{d-1}(N)\).
For a free copy of the line the pushforward in a variable \(u\)
is \((f(w)-f(x))/(w-x)\), the divided difference of a polynomial,
by the projective bundle formula. The actual Chern factors at
the marks satisfy
\begin{equation}\label{eq:line-c}
 c_1=\mathrm{ev}_1^*c=l+C(u-x),\qquad
 c_2=\mathrm{ev}_2^*c=l+C(y-x).
\end{equation}
Here \(c_1,c_2\) are labels. Indeed \(e^*c-Cx\) is pulled back
from \(F\) by the projective bundle formula and the degree on
each line. This also applies when marks lie on contracted components.

\smallskip\noindent\emph{The dependence on the old labels.}
Although \(\Gamma\) annihilates cycles on \(M\), the class
multiplying it in \eqref{eq:LW} varies with the list. Put
\(r=e^t,\ \delta=r-1,\ D'=y-ru\), and
\[
\begin{gathered}
 G(t)=r^a u^a y^b(D')^2(r\psi_1-D')(\psi_2+D'),\\
 \theta_1=\partial_t+s,\qquad \theta_2=C+2s-\theta_1 .
\end{gathered}
\]
The exponential records \(p_1+a_1\) on each term, and
\(p_1+a_1+p_2+a_2=C\). Expanding the section corrections in
\eqref{eq:LW} and dropping list-independent terms gives
\begin{equation}\label{eq:line-operation}
 -I_2(\Gamma)=
 \int_{[M]^{\mathrm{vir}}}\!
 \left.\sum_{i=1}^2\big(3c_i^2\theta_i+
     3c_i\psi_i\theta_i^2+\psi_i^2 P(\theta_i)\big)G(t)\right|_{t=0}.
\end{equation}
In fact the centered argument at section \(i\) is
\(c_i+(s+1+d_i)\psi_i=c_i+(s+p_i+a_i)\psi_i\).
Subtracting \(c_i^3\), dividing by \(\psi_i\) and discarding
\(-c_i\psi_i G(0)\) gives the displayed operator.

For clarity we evaluate \eqref{eq:line-operation} on the four
products. In the next computations write \(G_0=r^a u^a y^b\).
For a term \(G_0\delta (D')^j\), the lowest powers of \(D\) after
applying \(\theta_i,\theta_i^2,P(\theta_i)\) at zero, omitting
\(G_0(0)\), are respectively
\[
 \epsilon_i D^j,\qquad -2ju D^{j-1},\qquad
 3\epsilon_i j(j-1)u^2D^{j-2},\quad
 \epsilon_1=1,\quad \epsilon_2=-1 .
\]
These follow by taking up to three derivatives of \(\delta(D')^j\).

The powers of \(D\) suffice to control all discarded terms,
including those involving \(c_i\). On a product with one free
point and the other point fixed at the attachment \(x\), a factor
\(D^k\), \(k\ge1\), leaves \(\pm\eta^{k-1}\) times the other
factors evaluated at the free root \(w\), with sign given by the
order of the difference. With two free points \(D^k\), \(k\ge2\),
leaves a multiple of \(\eta^{k-2}\). Indeed only \((x,w)\) and
\((w,x)\) survive in the two divided differences. These rules
apply to products of evaluation classes using \eqref{eq:line-c}.
The map from the three-point rational space to the product of two
free lines over \(U\) is proper birational, so one may use the
product formula there for such classes. All these pushforwards
are divisible by \(x^2\), since either \(u^a\) or \(y^b\) becomes
a power of \(x\) with exponent at least two.

Put \(K_0=\int_U x^{C-1}c_{d-1}(N)\). We record the contribution
of each product to \(-24I_2\). In the surviving terms all factors
other than the indicated powers of \(D\) can be evaluated at
\(u=y=x\) by \eqref{eq:line-cancellation}. Thus one Chern factor
\(c_i\) gives the integral \(A\), and none gives \(K_0\) by degree.

\emph{Both marks rational.}
By \eqref{eq:line-three} we have
\(G=G_0\delta(\psi_1+u)(D')^3\).
The elliptic integral contributes \(-c_{d-2}(N)/24\).
The sum of the first derivatives contains
\((c_1^2-c_2^2)D^3=-C(c_1+c_2)D^4\).
Its two-free-point part leaves a multiple of \(\eta^2\).
Its \(\psi_1\) part lies on one tail and leaves a multiple of
\(\eta^3\). Both vanish by \eqref{eq:line-cancellation}.
On \(\psi_1=D_{2*}\) we have \(y=x,\ \psi_1=D\), and on
\(\psi_2=D_{1*}\) we have \(u=x,\ \psi_2=-D\). In both cases
\(\psi_1+u=x\). After extracting one tail divisor, the second
and third derivatives each start at \(D^2\), leaving just the
linear term in \(\eta\). Thus each tail contributes
\(-(-18A+18K_0)\), for a total of \(36A-36K_0\).

\emph{First mark rational, second elliptic.}
Here \(y=x,\ \psi_1=D=x-u\). Write \(Q=\psi_2\). We have
\(G=G_0\delta x(Q(D')^2+(D')^3)\).
The integrals of \(Q^2\) and \(\lambda_1 Q\) on \(\overline{\mathcal{M}}_{1,2}\)
are both \(1/24\) by string or dilaton. The first derivatives
again acquire the extra factor \(c_1^2-c_2^2\), so contribute
nothing. With \(-\lambda_1\) we keep \(QD^2\). The terms from
\(3c_1\psi_1\theta_1^2,\ \psi_1^2P(\theta_1),\
3c_2Q\theta_2^2\) give \(-12A,6K_0,-18A\), respectively,
before the elliptic minus sign. Without \(\lambda_1\) we keep
\(Q^2 D\), giving \(-12A,-18K_0\) from
\(3c_2Q\theta_2^2,Q^2P(\theta_2)\) before the sign from
\(D=x-u\). Higher powers of \(D\) vanish in each case by
\eqref{eq:line-cancellation}. Thus the answer is \(42A+12K_0\).
Interchanging the two marks and \(a,b\) gives the same result.

\emph{Both marks elliptic.}
Now \(u=y=x\). Put \(P_1=\psi_1,P_2=\psi_2\).
Modulo \(\delta^4\),
\[
 G=G_0x^2\delta^2\big(P_1P_2+
          \delta(P_1P_2+x(P_2-P_1))\big).
\]
The elliptic degree is already at least three after application
of the nonzero terms of the operator. Thus no \(\lambda_1\) term
contributes. On \(\overline{\mathcal{M}}_{1,3}\) the integrals of \(P_1^3,P_1^2P_2\)
are \(1/24,2/24\), respectively, by string and dilaton.
The second derivatives contribute \(24A\) and the third derivatives
\(12K_0\). Consequently
\[
 -24 I_2(\Gamma)=(36A-36K_0)+2(42A+12K_0)+(24A+12K_0)=144A .
\]
This proves the formula directly.
\end{proof}

\begin{example}
For lines in \(\mathbb{P}^d\), \(C=d+1\) and \(A=d+1\). Indeed over each
point \(N\) restricts to the tautological quotient on \(\mathbb{P}^{d-1}\).
For the smooth quadric \(X=Q^d\), \(d\ge8\), one gets instead
\(C=d\) and \(A=4d\). Both targets have globally generated
tangent bundle, giving the required \(H^1\)-vanishing.
For the quadric, \(U\) is the bundle of isotropic tangent lines in
\(p:\mathbb{P}_X(TX)\to X\). A tangent direction to a quadric spans a
line on it precisely when the quadratic form of the second
fundamental form vanishes. The divisor therefore has class
\(2\zeta+2p^*H\), with \(\zeta=c_1(\mathcal{O}(1))\), since the normal
line of \(X\) is \(\mathcal{O}_X(2)\). Write \(\mathcal Q\) for the
tautological quotient of \(p^*TX\). It restricts to \(N\) and
\(-\zeta c_{d-1}(\mathcal Q)=p^*c_d(TX)\). Thus the \(\zeta\)
term contributes zero by dimension, whereas
\(p_*c_{d-1}(\mathcal Q)=1\). This gives
\(A=2d\int_X H^d=4d\).
\end{example}

\section{A limitation of recursion on a fixed target}\label{sec:perturb}

Even the one-mark test at \(v=1\) requires information beyond
the following fixed-target identities. We work in rational Chow
groups. A \emph{face} of the effective monoid here means a
submonoid containing both summands of every effective splitting
of one of its elements. Thus the splitting formulas can be read
entirely on the face.

\begin{theorem}[Variation of the one-mark test]\label{thm:perturb}
Fix \(m\ge3\) and \(g\ge2\). In the convention of lines put
\[
 X=\mathbb{P}_{\mathbb{P}^m}\bigl(\mathcal{O}\oplus\mathcal{O}(-1)^{\oplus m}\bigr),
 \qquad Y=\mathbb{P}(\mathcal{O})\subset X,\qquad
 \beta=B\ell,\quad B=(g-1)(2m-3)+1 ,
\]
where \(\ell\) is a line in \(Y\). On the face \(\mathbb{Z}_{\ge0}\ell\)
there are cycles \(\mathsf V^{(t)}_{h,n,\gamma}\) on
\(\overline{\mathcal{M}}_{h,n}(X,\gamma)\), \(t\in\mathbb{Q}\), equal to the ordinary virtual
classes at \(t=0\) and whenever \((h,\gamma)\ne(g,\beta)\).
They have the expected dimensions and satisfy flat pullback
under forgetting a mark and the separating and nonseparating
splitting formulas. In particular they obey the string, dilaton
and divisor equations, the Hodge grading and the marked
Liu--Pandharipande relations \eqref{eq:lp}. Nevertheless their
normalized defects satisfy
\begin{equation}\label{eq:perturb}
 \begin{aligned}
 R^{(t)}_{1,g,\beta}(\varnothing)-R^{(0)}_{1,g,\beta}(\varnothing)
      &=-2gt,\\
 R^{(t)}_{2,g,\beta}(\tau_0(\mathbf{1}))-R^{(0)}_{2,g,\beta}(\tau_0(\mathbf{1}))
      &=-6gt .
 \end{aligned}
\end{equation}
Here \(v=1\), and the second line is the sole cubic test of
Corollary~\ref{cor:cubic-tests} in this genus and class.
\end{theorem}

\begin{proof}
\emph{The face and the family.}
The dual tautological line on \(X\) is globally generated.
Its degree-zero face is generated by \(\ell\), by the projective
bundle formula. Every positive-degree map in this face has image
in \(Y\). Indeed, on the normalization of a component of positive
base degree the tautological subline has degree zero, so every
projection to a negative summand vanishes. Components of base
degree zero are constant by relative ampleness. Connectedness
gives the assertion. With \(H\) the hyperplane class of \(Y\),
\[
 N_{Y/X}=\mathcal{O}_Y(-1)^{\oplus m},\qquad
 c|_Y=H,\qquad d=2m,\qquad v=(1-g)(2m-3)+B=1 .
\]

Choose a smooth curve \(\Sigma\) of genus \(g\) with a map
\(u:\Sigma\to\mathbb{P}^1\) of degree \(B\). Such a pencil exists since
\(B\ge2g\), so a line bundle of degree \(B\) is globally generated
and two general sections have no common zero. Use
\[
 F:\Sigma\times\mathbb{P}^1
   \xrightarrow{u\times\mathrm{id}}\mathbb{P}^1\times\mathbb{P}^1
   \xrightarrow{\rm Segre} S\subset\mathbb{P}^3\subseteq Y .
\]
Let \(T_n=\{\Sigma\}\times_{\overline{\mathcal{M}}_g}\overline{\mathcal{M}}_{g,n}\) with the identification
of the stabilized unmarked curve included. Set \(A_n=T_n\times\mathbb{P}^1\).
Contract the rational tails to \(\Sigma\), then use \(F\) at the
given parameter. This gives a proper morphism
\(i_n:A_n\to\overline{\mathcal{M}}_{g,n}(X,\beta)\). Put
\[
  \mathsf V^{(t)}_{g,n,\beta}
   =[\overline{\mathcal{M}}_{g,n}(X,\beta)]^{\mathrm{vir}}+t\,i_{n*}[A_n].
\]
The dimension of \(A_n\) is \(n+1\) by successive universal
curves. The identification in \(T_n\) means that integration of
the added term is on \(A_n\), with no extra automorphism factor.
Forgetting the last point pulls the universal stable-map curve
back to \(A_{n+1}\) over \(A_n\). Indeed the core is already stable
as a curve and only constant rational bubbles are inserted.
Flat base change thus gives the required forgetful formula.

\smallskip\noindent\emph{Boundary pullback.}
Work with a specified node and ordered branches. In the family
the node can only cut off a constant rational tree with a set
\(I\) of at least two marks. The inverse image of this boundary
with its chosen node is
\[
       A_{n-|I|+1}\times\overline{\mathcal{M}}_{0,I\cup\{*\}} .
\]
Its multiplicity is one. In local deformation coordinates of the
stable marked curve the nodes have independent smoothing parameters.
The stratum retaining all nodes maps smoothly to the moduli of
the smooth core, since it just adds distinct attachment points
and marked rational components. Consequently the smoothing
parameters remain independent on the fiber over \(\Sigma\).
The refined boundary pullback commutes with the proper pushforward
by \(i_n\) \cite[\S6.2]{Ful}. The displayed divisor therefore
gives the entire additional contribution. On the splitting side
this is exactly the diagonal pullback with the degree-zero
rational factor \(X\times\overline{\mathcal{M}}_{0,I\cup\{*\}}\).

\smallskip\noindent\emph{All other splittings.}
One must also check equations in genera and classes where the
left side is unchanged. If the added cycle meets any
positive-degree vertex, the two evaluations factor on cycle
representatives through \(S\times Y\). Indeed one can use the
reduced support of each cycle, and proper pushforward commutes
with refined pullback. This applies also to two added vertices
and to the two flags of a nonseparating cut on the added cycle.
The pullback of \(\Delta_X\) to \(S\times Y\) is the graph of
\(S\hookrightarrow Y\) with excess bundle \(N_{Y/X}|_S\).
Its top Chern class vanishes since \(m>2=\dim S\). Thus the
refined diagonal operation is zero even after further base change,
by the excess intersection formula \cite[\S6.3]{Ful}.

For a constant vertex of genus \(h\ge1\) with \(k\) flags and
marks, the obstruction class on \(\overline{\mathcal{M}}_{h,k}\times X\) is
\(c_{2mh}(\mathbb{E}_h^\vee\otimes TX)\), where \(\mathbb{E}_h\) is the Hodge
bundle. After diagonal matching this class pulls back from
\(\overline{\mathcal{M}}_h\times S\) if \(h\ge2\), and from
\(\overline{\mathcal{M}}_{1,1}\times S\) if \(h=1\). Their respective dimensions
\(3h-1\) and \(3\) are strictly below \(2mh\). This proves
vanishing and completes the splitting check, including terms
quadratic in \(t\).

The forgetful formulas for cotangent classes apply on the same
universal curves. The degree of a divisor \(D\) on every added
fiber is \(\int_\beta D\). This proves the asserted insertion
equations with unchanged unstable terms. The added cycles are
algebraic of the prescribed dimension, and all odd cohomology
of \(X\) vanishes. Relations obtained by intersecting identities
on pointed curves and evaluating their boundary terms by splitting
therefore still apply. In particular the proof of \eqref{eq:lp}
by the marked relation of \cite[\S2.6]{LP} applies unchanged.

\smallskip\noindent\emph{The varying coefficient.}
For mode one with no old marks the connected cut has genus
\(g-1\). A separating term involving the added cycle would require
an unstable constant rational vertex with one flag. Thus only
the dilaton shift in \eqref{eq:columns} changes the answer.
On \(A_1=\Sigma\times\mathbb{P}^1\) put
\(K=c_1(\omega_\Sigma)\), \(L=u^*c_1(\mathcal{O}(1))\) and
\(U=c_1(\mathcal{O}_{\mathbb{P}^1}(1))\), omitting pullbacks. Then
\(\psi=K\) and \(\mathrm{ev}^*c=L+U\). With \(s=(3-2m)/2\) the added
free-mark integral per unit of \(t\) is
\[
 \begin{aligned}
  \int_{A_1}(L+U+sK)(L+U+(s+1)K)
    &=(4-2m)(2g-2)+2B\\
    &=2g .
 \end{aligned}
\]
Its sign in the defect is negative. Using the string
identity as in Corollary~\ref{cor:cubic-tests} gives
\(R_2(\tau_0(\mathbf{1}))=3R_1(\varnothing)\) in this bidegree.
One can also verify this directly. On
\(T_2=\Sigma^2\) the free cotangent is \(K_x+[\Delta]\), since
the two coincident marks create a bubble. On \(A_2\) it follows
that \(\int\psi_x^2\mathrm{ev}_x^*c=2g-2\),
\(\int\psi_x(\mathrm{ev}_x^*c)^2=2B\), and
\((\mathrm{ev}_x^*c)^3=0\). The last two nonzero moments have the
same values on \(A_1\) after lowering each cotangent exponent
by one. The change in the cuts is zero. With \(P(y)=y^3-y\),
the old term minus the free term per unit of \(t\) is therefore
\[
 (P'(s)-P'(s+1))(2g-2)
       +(P''(s)-P''(s+1))B=-6g.
\]
The projective bundle formula gives Hodge--Tate cohomology,
so the list assertion follows from \(v=1\).
\end{proof}

The parameter changes cycles on the actual stable-map spaces.
There is no assertion that the changed cycles arise from the
ordinary obstruction theory. Thus \eqref{eq:perturb} gives a
limitation on deductions using only the indicated identities
on effective summands, even with all lower genera fixed. It
leaves open arguments using additional geometric information
such as virtual localization on auxiliary targets.

\subsection{What degree-one graph localization adds}
\label{sec:transport}

The variation in Theorem~\ref{thm:perturb} passes a further
test. Take the auxiliary line \(P=\mathbb{P}^1\), with its standard
torus action and weight \(u\) at zero. We let the torus act
trivially on \(X\). For \(h,n\ge0\) and \(\gamma\) in the same
face as before, set
\[
 G_{h,n,\gamma}=\overline{\mathcal{M}}_{h,n}(X\times P,(\gamma,1)).
\]
In the usual virtual localization formula \cite{GP}, change only
the vertex cycles on the stable-map spaces of \(X\), replacing
them by \(\mathsf V^{(t)}\). Retain the ordinary diagonal of \(X\)
when matching two vertices, and retain all moving Euler factors.
Write \(L^{(t)}_{h,n,\gamma}\) for the resulting sum pushed from
the fixed loci to \(G_{h,n,\gamma}\) in localized equivariant Chow.

\begin{proposition}[Transport to the auxiliary line]\label{prop:transport}
The sum \(L^{(t)}_{h,n,\gamma}\) lies in the image of equivariant
Chow before localization. In particular its integral against
every equivariant operational Chow class defined before localization
is polynomial in \(u\). This holds also for products of such
integrals. It includes evaluation and cotangent classes at the
marks, the Hodge classes, equivariant jet Chern classes, and
pullbacks of operational classes along any defined stabilization
map. The variation \eqref{eq:perturb} therefore persists under the
relations obtained by vanishing of negative powers in these full
graph sums.
\end{proposition}

\begin{proof}
Every fixed map has just one component of degree one over \(P\).
It is mapped isomorphically to \(P\) and constantly to \(X\).
At each end there is either a stable vertex mapping to \(X\),
a single marking on the free end, or a free end without markings.
For two stable vertices the fixed virtual cycle is their product
with refined pullback by the diagonal of \(X\). Indeed the constant
map on the edge supplies one copy of \(X\), and matching it to
both ends imposes precisely this diagonal. All deformations in
the \(X\) direction have weight zero. The moving Euler factors
come from the \(P\) direction, the source automorphisms and the
node smoothings.

When one vertex is changed, the excess argument of
Theorem~\ref{thm:perturb} kills the product with any
positive-degree vertex in the face, including a second changed
vertex. It also kills the product with a constant vertex of
positive genus. This vanishing precedes multiplication by the
inverse moving Euler class. Thus every surviving change has a
single vertex of genus \(g\) and degree \(\beta\) and, at the
other end, at most a constant rational vertex. In particular
\(L^{(t)}=L^{(0)}\) unless \((h,\gamma)=(g,\beta)\).

For this remaining type consider the stabilization forgetting
the map and all markings,
\[
 D=\overline{\mathcal{M}}_{g,n}(P,1)\xrightarrow{\ \mathrm{st}\ }\overline{\mathcal{M}}_g,\qquad
 D_\Sigma=D\times_{\overline{\mathcal{M}}_g}\{\Sigma\}.
\]
Let \(\iota:\{\Sigma\}\to\overline{\mathcal{M}}_g\) be the point with its
identification as in Theorem~\ref{thm:perturb}. This representable local complete intersection morphism factors
as a finite \'etale cover of the residual gerbe followed by a
regular immersion into the smooth curve stack. Its refined
pullback has codimension \(3g-3\). The base action is trivial. Write \(P_{\rm par}\)
for the parameter line of \(F\), also with trivial action.
On \(D_\Sigma\) the canonical contraction of the source to
its unmarked stable model gives a map to \(\Sigma\). Composing
with \(F\) at the chosen parameter and keeping the given map to
\(P\) gives a proper equivariant morphism
\[
 j:P_{\rm par}\times D_\Sigma\longrightarrow G_{g,n,\beta}.
\]
The source remains stable since the map to \(P\) already has
finite automorphisms. Define the equivariant cycle
\begin{equation}\label{eq:transport}
 W_n=j_*\big([P_{\rm par}]\times\iota^![D]^{\mathrm{vir}}\big).
\end{equation}
Its virtual dimension is \(1+(2g+n)-(3g-3)=4-g+n\), as required
for \(G_{g,n,\beta}\).

Apply virtual localization on \(D\) before the refined pullback.
The latter commutes with proper pushforward and with capping by the
restricted operational classes \cite[\S6.2]{Ful}, also equivariantly
by applying the same formulas on the mixed quotients. Consequently
we can calculate \eqref{eq:transport} term by term. Since the
unmarked stabilization is the smooth curve \(\Sigma\), a fixed
graph after pullback has exactly one vertex of genus \(g\).
The other end is free or a stable rational vertex. For a vertex
with \(k\) labels including the attaching flag, the genus-\(g\)
factor after pullback is exactly \([T_k]\). Indeed the fixed
vertices for maps to \(P\) carry the ordinary classes of stable
curves, and stabilization on the genus-\(g\) factor is the flat
map \(\overline{\mathcal{M}}_{g,k}\to\overline{\mathcal{M}}_g\) forgetting the labels. A stable rational
factor is unchanged by this pullback.

After adjoining \(P_{\rm par}\), the genus-\(g\) vertex maps to
\(X\) by the morphism \(i_k\) of Theorem~\ref{thm:perturb}.
If the other end has a stable rational vertex with \(l\) labels,
its \(X\)-space is \(X\times\overline{\mathcal{M}}_{0,l}\) with its fundamental class.
The refined diagonal there is just the graph of evaluation at the
genus-\(g\) flag, times \(\overline{\mathcal{M}}_{0,l}\), because projection to \(X\)
is smooth. Thus the fixed cycle pushed forward by \(j\) is exactly
the change per unit of \(t\) in the vertex calculation. Free ends
require no matching. The moving Euler factors pull back unchanged,
since all components, special points and maps to \(P\) are the
same, and the \(X\) direction contributes no moving weight.
There is no edge automorphism factor in degree one. Both choices
of end for the genus-\(g\) vertex occur. We conclude in localized
equivariant Chow that
\[
 L^{(t)}_{g,n,\beta}=[G_{g,n,\beta}]^{\mathrm{vir}}+t W_n .
\]
The right side exists before localization, proving the assertion
by the projection formula and proper pushforward to a point.
\end{proof}

This is a restriction on what follows from polynomiality. It does
not identify \(W_n\) with any change to the ordinary obstruction
theory. In particular it does not rule out a proof using a separate
geometric evaluation of the whole graph integral, a relation between
different auxiliary targets, or an extra comparison on the cut.

In particular, with \(m=3,\ g=2,\ B=4\), the left side of
\eqref{eq:last-number} varies by \(4t\). This is a limitation
of an implication from the specified identities on a fixed
target. It provides no counterexample for ordinary virtual
classes.

\medskip
\noindent\emph{Preparation and computational checks.}
OpenAI's Codex assisted with the derivations, geometric arguments,
exposition and computational checks. 
The authors take full responsibility for all content of this paper.

\end{document}